\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{edgeink}{RGB}{24,58,86}
\definecolor{accentink}{RGB}{160,65,16}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{{\mathbb R}}
\newcommand{\C}{{\mathbb C}}
\newcommand{\Z}{{\mathbb Z}}
\newcommand{\N}{{\mathbb N}}
\newcommand{\PP}{{\mathbb P}}
\newcommand{\EE}{{\mathbb E}}
\newcommand{\bone}{{\mathbf 1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dTV}{d_{\mathrm{TV}}}
\newcommand{\dBL}{d_{\mathrm{BL}}}
\newcommand{\Op}{O_{\PP}}
\newcommand{\op}{o_{\PP}}
\newcommand{\tocP}{\xrightarrow{\ \PP\ }}
\newcommand{\todist}{\Longrightarrow}
\newcommand{\NB}{{\mathcal B}}            
\newcommand{\Ad}{{\vec E}}                
\newcommand{\rev}[1]{\overline{#1}}       
\newcommand{\tbar}{\bar t}                
\newcommand{\Lcal}{{\mathcal L}}          
\newcommand{\Dcal}{{\mathcal D}}          
\newcommand{\Tlog}{\mathsf T}             
\providecommand{\abs}[1]{\lvert#1\rvert}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newcommand{\papertitle}{How Lee--Yang Zeros Fluctuate and Respond to a Single Switch in Random Lifts}
\hypersetup{pdftitle={\papertitle},pdfauthor={Yusuke Watanabe}}
\title{{\small Statistical Mechanics on the Space of Graph Covers, VI}\\[5pt]
\parbox[t]{.74\linewidth}{\centering\papertitle}}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle
\begin{abstract}
How far is a Lee--Yang zero of a random lift from the zero of the same
rank of the averaged Ising polynomial? How far does it move when two
lifted edges exchange endpoints? We study the ferromagnet on uniform
$M$-sheeted lifts of a fixed finite connected simple graph. We write $N$
for the number of vertices of the lift and measure zeros by half-angles.

For regular bases of degree at least three with uniform coupling, the
displacements multiplied by $N$ converge jointly over all ranks and
across the critical temperature. One family of Poisson cycle counts
determines the limiting field.

At high temperature we follow fixed low ranks on any base of minimum
degree at least three with edge-dependent couplings. Stationary switching
gives a limit driven by immigration--death processes. A single switch
moves a zero on the smaller scale $(\log M)/(NM)$. We express the
response to $1\le k=o(M)$ random switches on prescribed base edges
in terms of cycles created and destroyed.

For non-lattice weights the rescaled one-switch response is asymptotically
Cauchy. Fixed couplings with distinct transition matrices give independent
limits. Fisher information governs the dependence at nearby couplings.
For uniform coupling on a $d$-regular base, subsequential limits depend
on $\log_{d-1}(M/k)$ modulo two for bipartite bases and modulo one otherwise.
\end{abstract}

{\renewcommand{\baselinestretch}{0.94}\small\tableofcontents\par}
\clearpage
\section{Introduction}\label{sec:intro}

\subsection{Two scales on the tetrahedron}\label{sec:intro-example}

Let $G=K_4$, so that every vertex has degree $d=3$ and $q=d-1=2$, and give
every edge the coupling $J>0$.  An $M$-lift $H$ of $K_4$ is obtained by
choosing a permutation of $\{1,\dots,M\}$ for each of the six edges; it is a
cubic graph on $N=4M$ vertices.  The Ising partition function of $H$ with a
common imaginary field $\ii t$ at every vertex is, up to a positive factor,
\[
  Z_H(t)=e^{-\ii Nt}\sum_{S\subseteq V(H)}e^{2\ii t\abs S}e^{-2J\abs{\partial S}} ,
\]
a real trigonometric polynomial.  By the Lee--Yang theorem
\cite{leeYang1952lattice} all its zeros are real; in $(0,\pi)$ there are $N$
of them, $t_1\le\dots\le t_N$.  Choose the permutations independently and
uniformly.  Then $\EE Z_H$ is again a Lee--Yang polynomial, with zeros
$\tbar_1\le\dots\le\tbar_N$, and the question is how $t_j$ deviates from
$\tbar_j$. The averaging here precedes the ordering of the zeros.

Assume first $2\tanh J<1$.  The limiting density of zeros vanishes on
$(0,t_*)$, and near $t_*$ the low zeros sit at distance $N^{-2/3}$ from
$t_*$, at the zeros of an Airy function.  Theorem~\ref{thm:static} below
shows that, for every fixed $j$,
\begin{equation}\label{eq:intro-k4}
  N(t_j-\tbar_j)\ \todist\ k(J)\sum_{\ell\ge3}\frac{2\ell}{2^\ell+1}
     \Bigl\{Z_\ell-(1+2^{-\ell})\frac{\tr\NB^\ell}{2\ell}\Bigr\},
\end{equation}
where $\NB$ is the $12\times12$ non-backtracking matrix of $K_4$, the
$Z_\ell$ are independent Poisson variables with means $\tr\NB^\ell/(2\ell)$
(the limits of the numbers of $\ell$-cycles of $H$), and $k(J)>0$ is the
explicit constant \eqref{eq:kJ}.  All fixed ranks have the same limiting
displacement. Thus a single random shift of order $N^{-1}$ moves the low
zeros together, while their spacing is of order $N^{-2/3}$
(Figure~\ref{fig:edge}).  The same family $Z_\ell$
describes the displacements of \emph{all} $N$ zeros, at \emph{all}
temperatures in a compact range, including the critical one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
  \draw[edgeink!55,thin] (0,0) -- (13,0);
  \draw[edgeink,line width=2.5pt] (2.15,0) -- (10.85,0);
  \foreach \x/\lab in {0/0,2.15/t_*,10.85/{\pi-t_*},13/\pi}{
    \draw[edgeink] (\x,-.11) -- (\x,.11);
    \node[below=4pt] at (\x,0) {$\lab$};
  }
  \node[text=edgeink,above=3pt] at (6.5,0) {support of the limiting half-angle distribution};
  \foreach \x in {1.075,11.925}
    \node[above=3pt,text=black!65] at (\x,0) {gap};
  \draw[accentink,thin] (2.15,.18) rectangle (2.78,-.15);
  \draw[accentink,->] (2.78,-.15) -- (3.6,-.84) -- (3.6,-1.25);
  \node[anchor=west,text=accentink] at (3.8,-.85) {left edge, enlarged};
  \draw[edgeink!50] (3.6,-1.37) -- (3.6,-2.8);
  \node[below] at (3.6,-2.8) {$t_*$};
  \node[anchor=west,text=edgeink] at (0,-1.65) {Mean zeros $\bar t_j$};
  \node[anchor=west,text=accentink] at (0,-2.55) {Sample zeros $t_j$};
  \foreach \y in {-1.65,-2.55}
    \draw[black!35] (3.6,\y) -- (13,\y);
  \foreach \x in {6.02,7.84,9.32,10.63,11.83}{
    \draw[black!45,dashed] (\x,-1.65) -- (\x,-2.55);
    \draw[accentink,->,thick] (\x,-2.55) -- (\x+.44,-2.55);
    \draw[edgeink,thick,fill=white] (\x,-1.65) circle (2.45pt);
    \fill[accentink] (\x+.44,-2.55) circle (2.45pt);
  }
  \draw[<->,edgeink] (3.64,-1.95) -- node[below,fill=white,inner sep=1pt] {$N^{-2/3}$} (5.98,-1.95);
  \node[text=accentink,anchor=west] at (7.4,-3.12) {common shift on the $N^{-1}$ scale};
  \draw[accentink,->] (7.35,-3.12) -- (6.25,-2.65);
\end{tikzpicture}
\caption{Two scales at high temperature. The first few mean zeros have
Airy spacings. To first order the sample translates them together.
The shift is exaggerated and can have either sign.}
\label{fig:edge}
\end{figure}

Now fix an edge of $K_4$, choose two of its $M$ lifted copies uniformly
and exchange their endpoints. Write $H'$ for the resulting lift.  Typically no cycle of
bounded length is created or destroyed, and the static theorem cannot see
the change.  Theorem~\ref{thm:switch} shows that $t_1$ moves by an amount
of order $(\log M)/(NM)$, and that along $M$ with
$\log_2M-\lfloor\log_2M\rfloor\to\eta$
\[
  \frac{MN}{\log_2M}\bigl(t_1(H')-t_1(H)\bigr)\ \todist\
  k(J)\sum_{i\in\Z}2^{1+\eta-i}\bigl(V_i^+-V_i^-\bigr),\qquad
  V_i^\pm\sim\Pois\bigl(2^{i-\eta}/6\bigr)
\]
independent (Proposition~\ref{prop:lattice}).  The $V_i^+$ and $V_i^-$ count
created and destroyed cycles of length $\lfloor\log_2 M\rfloor+i$
in the limit. This explains the logarithm in the scale of the response.
At these lengths the counts change by order one and the coefficient
$2\ell/(2^\ell+1)$ in \eqref{eq:intro-k4} is of order $(\log M)/M$.
Different residues modulo one give different laws. Even so, the
probability that the first half-angle increases tends to $1/2$ along
the full sequence, as does the probability that it decreases.  If instead a perfect matching of $K_4$ gets the coupling $\lambda
A$ and the other four edges $\lambda B_0$ with $A\ne B_0$, then for all but
countably many $\lambda$ in a high-temperature interval the response,
scaled by $MN/(2\log(M/2))$, converges to a symmetric Cauchy law, and the
responses at two distinct such values of $\lambda$ are
asymptotically independent (Example~\ref{ex:k4-two}).

\subsection{Main results}\label{sec:intro-results}

All results concern the uniform random lift of a fixed finite connected
simple graph, with no conditioning on connectivity and no tilting.  The
three theorems have different hypotheses, summarised in
Table~\ref{tab:scope}.

\begin{table}[htbp]
\centering
\caption{Which zeros can be followed, and on what scale? The base has
minimum degree at least three. In B and C the couplings lie in a compact
subset of the high-temperature region \eqref{eq:high-temp}.}
\label{tab:scope}
\smallskip
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}
                   >{\raggedright\arraybackslash}p{.355\linewidth}
                   >{\raggedright\arraybackslash}p{.345\linewidth}@{}}
\toprule
Observation & Base and couplings & Ranks and observable\\
\midrule
\textbf{\ref{thm:static}}.\enspace One sample
 & Regular, uniform $J$ in any compact subset of $(0,\infty)$
 & All ranks, interpolated\newline $N(t_j-\tbar_j)$\\
\addlinespace[5pt]
\textbf{\ref{thm:stationary}}.\enspace Stationary process
 & Any base, edge couplings\newline Independent edge clocks
 & Fixed ranks, $0\le s\le T$\newline $N(t_j(H_M(s))-\tbar_{j,M})$\\
\addlinespace[5pt]
\textbf{\ref{thm:switch}}.\enspace Prescribed edges\newline $1\le k=o(M)$ switches
 & Any base, edge couplings\newline Couplings may vary with $M$
 & Fixed ranks, $h=2k/M$\newline $N\Delta t_j/(h\log(1/h))$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Static fluctuations of all zeros (Theorem~\ref{thm:static}).}
For a $d$-regular base and uniform coupling $J$ in a compact interval
$K\subset(0,\infty)$, the displacement $N(t_j-\tbar_j)$, interpolated in $u=(j-\frac12)/N$, converges in
$C(K\times[0,1])$ to
\[
  \Dcal(J,u)=\frac{\Im\Lcal(\beta(J,t))}{\pi F'_J(t)},\qquad t=T_J(u),\qquad
  \Lcal(b)=\sum_{\ell\ge3}\{Z_\ell\log(1+b^\ell)-\mu_\ell b^\ell\},
\]
where $F_J$ is the limiting distribution of zeros, $T_J$ its inverse and
$\beta$ the linearisation of the tree recursion at the physical fixed point.
At the confluence points where $F'_J$ vanishes the field extends
continuously.  The theorem gives the Airy constant of a typical lift at the
high-temperature edge (it equals that of the mean polynomial), a common
displacement of all low zeros, and in the critical window
$J=J_c+\gamma N^{-1/2}$ a next-order term that is a random shift of the
coupling (Proposition~\ref{prop:critical-window}).

\paragraph{Stationary switching (Theorem~\ref{thm:stationary}).}
Give each base edge $e$ an independent clock of rate $Mr_e/2$.
At each ring we exchange the images of two uniformly chosen rows.
For a cycle type $c$, let $R_c$ be the sum of the rates $r_e$ along the
cycle, counting repeated traversals. The limiting cycle count $Y_c(s)$
has immigration rate $\gamma_c R_c$ and death rate $R_c$ per particle.
Its stationary mean $\gamma_c$ is the reciprocal of the repetition
number of $c$ (Proposition~\ref{prop:cycle-process}).

At high temperature, the limiting displacement at every fixed low rank is
\[
 D_J(s)=\sum_c w_c(Y_c(s)-\gamma_c)
        +\sum_c\gamma_c(w_c-G_cb_c).
\]
The first sum fluctuates with the wiring. The second is the deterministic
shift from using the zeros of the mean polynomial as reference.
Along $c$, $b_c$ is the product of the edge weights $\beta_e$
from the tree recursion, and $G_c$ is the sum of their response
coefficients $g_e$. They give $w_c=G_cb_c/(1+b_c)$
by \eqref{eq:edge-weights}--\eqref{eq:cycle-weights}. The clock rates
enter through the processes $Y_c$ alone.

\paragraph{One switch and $o(M)$ switches (Theorem~\ref{thm:switch}).}
Fix the sequence of base edges before sampling the lift. For
$1\le k=o(M)$ let $h=2k/M$ and let $\Delta$ denote the final value
minus the initial value. The change at a fixed rank satisfies
\[
 N\Delta t_j=\sum_{\ell(c)\le\lceil C_0\log M\rceil}w_c\Delta W_c+\Op(k/M),
\]
where $\Delta W_c$ counts cycles created minus cycles destroyed.
After division by $h\log(1/h)$ the error vanishes in probability,
and a weighted sum of differences of independent Poisson variables
approximates the law.

Suppose the proportions of switches on the different edges are fixed.
For fixed couplings such that the values $-\log b_c$ have no common
lattice, the limiting law is Cauchy. Distinct non-backtracking transition
matrices give independent limits. When the couplings approach a common
non-lattice value at distance $(\log(1/h))^{-1/2}$, Fisher information
determines the dependence
(Corollary~\ref{cor:cauchy}, Proposition~\ref{prop:fisher}).  In
particular, at a fixed non-lattice coupling a single random switch moves a
low zero up or down with asymptotic probability $\frac12$ each
(Corollary~\ref{cor:half}). The same sign conclusion holds in the uniform
regular case despite the dependence on subsequences
(Proposition~\ref{prop:lattice}).

\subsection{Proof method}\label{sec:intro-reading}

The three proofs start with the same spherical integral
\eqref{eq:spherical} for moments of the partition function over the lift.
In the bulk, two waves determine the zeros through their relative phase.
At the principal edge and the critical point, the stationary points
merge and one integration variable per configuration remains after
Gaussian integration.  Moments with prescribed cycles, second
moments, and the Dirichlet form of the switching dynamics have explicit
amplitudes on the stationary curves (\eqref{eq:edge-moments},
\eqref{eq:dirichlet}).  A random amplitude with these moments is then
identified with a Poisson product.  At an edge zero of the mean polynomial, the constant term in the
remaining integral drops out to leading order. The first-order term
of the random amplitude then governs the sample
(Lemma~\ref{lem:first-moment} and \eqref{eq:linear-functionals}).

A single switch probes a smaller scale. To resolve a change of order
$(\log M)/M$ in $N t_j$, we subtract a correction indexed by paths
between the four endpoints of the switch
(Proposition~\ref{prop:one-switch}). The leading mean-square term is of
order $M^{-1}$. After its cancellation, summing absolute bounds over
paths of length up to $C_0\log M$ would still lose powers of $\log M$.
The next term from cutting a single path cancels against the interaction
of two different paths. The identity \eqref{eq:two-paths} leaves a
summable remainder, giving a mean-square error of order $M^{-2}$.

\subsection{Relation to earlier work}\label{sec:intro-prior}

\paragraph{Relation to Parts I--V.}
Parts I and II \cite{coversI,coversII} study which lifts are selected
when the sampling weight is a power of the Ising partition function.
Part III \cite{coversIII} relates large deviations of the empirical
Lee--Yang measure to local graph statistics. Part IV \cite{coversIV}
studies structural transitions and slow rewiring under the weighted law.
Here and in Part V \cite{coversV} the lift is uniform. Part V compares
critical antiferromagnetic zeros on two families of lifts with the same
limiting pressure. Here we follow individual ferromagnetic zeros by rank,
both in a single lift and as its wiring changes. The proofs are
independent of Parts I--V.

\paragraph{Cycle counts and linear statistics.}
That short cycle counts of random regular graphs and random lifts are
asymptotically independent Poisson is classical; we use it in the form of
Lemma~\ref{lem:poisson-cycles} (compare
\cite[Lemma~5.1]{greenhillEtAl2009lifts}).  Dumitriu, Johnson, Pal and
Paquette \cite[Lemma~34, Theorem~35]{dumitriuJohnsonPalPaquette2012functional}
show, for the permutation model of random $2d$-regular graphs, that linear
eigenvalue statistics converge to series in the limiting non-backtracking
cycle counts, with one common family of cycle variables for all test
functions.  Theorem~\ref{thm:static} has the same structure, but its
objects are individual zeros at every rank, not linear statistics; a
rank-by-rank statement cannot be read off from linear statistics, and the
transfer to ranks through the confluence points is where most of the work
lies.  Their permutation model is a lift of a bouquet, which has loops and
is not covered by our simple-base assumption.  For the Ising free energy at
zero field, the cycle weight $\log(1+x^\ell)$ occurs with
$x=\tanh\beta$ on Erd\H{o}s--R\'enyi graphs in Coja-Oghlan et al.\
\cite[Theorem~1.2]{cojaEtAl2026fluctuations} and with
$x=-\tanh(\beta/2)$ for the antiferromagnet on random regular graphs
in the convention of Fabian and Loick
\cite[Theorem~1.1]{fabianLoick2021antiferromagnet}. For perfect matchings
in random lifts see Greenhill, Janson and Ruci\'nski
\cite[Corollaries~5.7--5.8]{greenhillEtAl2009lifts}.  Here the
same kind of Poisson product is evaluated at the complex point $\beta(J,t)$
and transported to the zeros.  At mesoscopic spectral scales, Lee
\cite[Theorem~1.1]{lee2026mesoscopic} proves a central limit theorem for
bulk linear eigenvalue statistics of random regular graphs at scales
$(\log N)^{-1}\ll\eta\ll1$ by the method of
\cite{dumitriuJohnsonPalPaquette2012functional} and
\cite{johnson2015exchangeable}; the limits there are Gaussian, whereas the
single-zero limits here are non-Gaussian functionals of Poisson variables.

\paragraph{Switchings and transposition dynamics.}
The immigration--death description of cycle counts under random
transpositions is due to Ganguly and Pal
\cite[Definition~3, Theorem~1]{gangulyPal2014transposition}, for
multigraphs built from several permutations that are all multiplied by the
same transposition.  Proposition~\ref{prop:cycle-process} is the analogue
for lifts of an arbitrary base with independent per-edge clocks; what is new
in Section~\ref{sec:stationary} is this per-edge structure, in which the
death rate of a cycle records which base edges it uses, and the transfer to
the zeros.  Johnson and Pal \cite{johnsonPal2014cycles} study cycle counts
and eigenvalues of random regular graphs as the number of vertices grows;
Johnson \cite{johnson2015exchangeable} uses switchings to prove Poisson
approximation for cycle counts.  Theorem~\ref{thm:switch} describes the effect on a single zero of
one random switch over a prescribed base edge, with an error negligible
on the scale of the response.

\paragraph{The edge of the Lee--Yang spectrum.}
For graphs of maximum degree $q+1$ at high temperature, Peters and Regts
\cite[Theorem~A]{petersRegts2019bounded} identify the largest zero-free arc
around $z=1$; its end is the principal edge $t_*$ of our limiting
distribution (Section~\ref{sec:setting-regular}).  The limiting measure for
finite Cayley trees, which have leaves, is different
\cite{chioEtAl2019cayley}.  The square-root edge and the Airy law of the
mean polynomial (Proposition~\ref{prop:mean-edge}) are proved in
Appendix~\ref{app:one-config}; Corollary~\ref{cor:edge-static} and
Corollary~\ref{cor:typical-airy} show that a typical lift has the same Airy
constants.

\paragraph{The covering conjecture for the first zero.}
Conjecture~1 of \cite{watanabe2026firstcover} asks whether, for a
connected base with positive couplings, every nontrivial finite cover
has its first Lee--Yang zero strictly closer to the positive axis than
the base does. Theorems~A--E there establish several cases, including
two-sheeted covers and their towers. The examples in
\cite[\S13.3]{watanabe2026firstcover} show that one cannot always reach
the trivial cover by switches moving the first zero monotonically.

Here we compare a uniform lift with the lift after a random switch
on a prescribed edge. At a fixed non-lattice high-temperature coupling,
the first half-angle moves towards zero or away from zero with limiting
probability $1/2$ each (Corollary~\ref{cor:half}). The same conclusion
holds for uniform regular lifts at high temperature
(Proposition~\ref{prop:lattice}). Both probabilities average over
the initial wiring and the chosen rows. This comparison leaves the
deterministic covering conjecture open.

\paragraph{Stable laws.}
The limit in Proposition~\ref{prop:fisher} is a symmetric $1$-stable
integral with a Gaussian kernel; compare
\cite[(1.1), (1.3)]{wangStoev2009association}.  The renewal and martingale
limit theorems used in its proof are standard
\cite{feller1971vol2,hallHeyde1980martingale}.

\subsection{How to read the paper}

Section~\ref{sec:setting} defines the reference zeros and the cycle weights.
For all ranks, continue to Section~\ref{sec:static}. For switching, go
directly from Section~\ref{sec:setting} to Section~\ref{sec:stationary}.
The cycle process comes first, followed by the statement of
Theorem~\ref{thm:stationary} in Section~\ref{sec:stationary-statement} and
its proof in Section~\ref{sec:stationary-proof}.
Sections~\ref{sec:switch-statement} and~\ref{sec:switch-consequences}
give the finite-switch result and its limiting laws.
Section~\ref{sec:one-switch} proves the cancellation for one switch,
Section~\ref{sec:switch-proof} passes to $k$ switches, and
Section~\ref{sec:switch-short} derives the short-time laws.
Section~\ref{sec:open} lists open questions.

Appendix~\ref{app:increments} proves the cycle increment estimates in
Proposition~\ref{prop:increments}. Appendix~\ref{app:moments} derives the
moment and Dirichlet form identities \eqref{eq:edge-moments}
and~\eqref{eq:dirichlet}. Appendix~\ref{app:one-config} treats the
principal edge and the localisation of the two-configuration integral.
Appendix~\ref{app:bulk} proves the two-wave representation in the
positive-density region.

\paragraph{Scope of the Lean formalisation.}
The code for Part~VI uses Lean and Mathlib 4.37.0 and is available at
\begin{center}
\url{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.5.0}
\end{center}
It proves the finite sign identity \eqref{eq:finite-sign} for the ranked
zeros of the activity polynomial under any prescribed switch schedule.
For Theorems~\ref{thm:static} and~\ref{thm:stationary} it derives the
edge derivative and the limiting covariance under the stated convergence
and moment hypotheses. For Theorem~\ref{thm:switch} it verifies the two-path
cancellation given the local splicing rules and bounds the displacement of
a zero given local error estimates. It also derives the Cauchy scale,
the Fisher distance formula and the lattice sign limits from the respective
probabilistic inputs. The analytic estimates for lifts, the process coupling,
the Poisson approximation for growing cycle families and the renewal limits
remain outside the formalisation.

\section{Random lifts, Lee--Yang angles and the reference zeros}\label{sec:setting}

\subsection{Lifts and the sample}\label{sec:setting-lifts}

Let $G=(V,E)$ be a finite connected simple graph with $n=\abs V$ vertices.
Fix a reference orientation $u\to v$ of every edge $e=\{u,v\}$.  An
$M$-lift $H$ of $G$ is given by permutations $(\sigma_e)_{e\in E}$ of
$[M]=\{1,\dots,M\}$: its vertex set is $V\times[M]$, and every edge
$e=u\to v$ of $G$ lifts to the $M$ edges $\{(u,i),(v,\sigma_e(i))\}$.  We
write $N=nM$ for the number of vertices of $H$.  Throughout, the
\emph{sample} is the uniform lift: the $\sigma_e$ are independent and
uniform.  We never condition on $H$ being connected, and the projection
$H\to G$ is part of the data.  All statements below concern this untilted law.

The non-backtracking matrix of $G$ acts on the set $\Ad$ of directed edges:
$\NB_{ab}=\bone\{\mathrm{head}(a)=\mathrm{tail}(b),\ b\ne\rev a\}$, where
$\rev a$ is the reversal of $a$.  A \emph{cycle type} $c$ is a closed
non-backtracking walk in $G$ that is also non-backtracking at its base
point, taken up to rotation and reversal.  We write $\ell(c)$ for its length,
$\gamma_c=1/k_c$ if $c$ is the $k_c$-fold repetition of a primitive walk, and
$m_e(c)$ for the number of traversals of the undirected edge $e$.  Sums and
products over $e\in c$ are taken with multiplicity.  For a lift $H$ let
$W_c(H)$ be the number of simple cycles of $H$ whose projection is of type
$c$, counted without base point and orientation.  Since $G$ is simple there
are no cycle types of length $1$ or $2$, and
\begin{equation}\label{eq:mu-ell}
  \mu_\ell:=\sum_{\ell(c)=\ell}\gamma_c=\frac{\tr(\NB^\ell)}{2\ell}.
\end{equation}

\begin{lemma}[Short cycles]\label{lem:poisson-cycles}
For every finite set $\mathcal C$ of cycle types, $(W_c(H))_{c\in\mathcal C}$
converges in total variation to independent Poisson variables with means
$\gamma_c$.  More precisely, every mixed factorial moment of $(W_c)$ equals
the corresponding product of powers of $\gamma_c$ up to $O(M^{-1})$.
\end{lemma}

\begin{proof}
A finite graph $U$ that maps to $G$ injectively at every vertex, with $v_x$
vertices over $x\in V$ and $a_e$ edges over $e\in E$, has
$\prod_x(M)_{v_x}/\prod_e(M)_{a_e}=M^{\sum v_x-\sum a_e}(1+O(M^{-1}))$
expected injective lifts: choose distinct sheet labels and multiply the
probabilities that the independent permutations realise the prescribed
correspondences.  A type $c$ of length $\ell$ has $2\ell/k_c$ distinct
rooted oriented words, and a simple cycle has $2\ell$ such presentations, so
$\EE W_c=\gamma_c+O(M^{-1})$.  In a mixed factorial moment the vertex-disjoint
tuples give the product of the $\gamma_c$, while overlapping tuples form a
graph with more edges than vertices in some component and contribute
$O(M^{-1})$.  The Poisson limit has exponential moments, so moment
convergence identifies it, and on a discrete space weak convergence is
convergence in total variation.
\end{proof}

This is the standard method of moments for random lifts; for the counts of
short cycles in random lifts see \cite[Lemma~5.1]{greenhillEtAl2009lifts},
and for the closed walks that lift to closed walks see
\cite[p.~4]{linialPuder2009words}.

\subsection{Lee--Yang angles}\label{sec:setting-angles}

Give the edges couplings $J_e>0$ and every vertex the same activity $z$.  The
Ising partition function of $H$ in the lattice-gas normalisation is
\[
   P_H(z)=\sum_{S\subseteq V(H)} z^{\abs S}\prod_{f\in\partial S}e^{-2J_f},
\]
where $J_f$ is the coupling of the base edge under $f$.  By the Lee--Yang
circle theorem \cite{leeYang1952lattice} all zeros of $P_H$ lie on the unit
circle; $P_H(1)>0$ and $z^NP_H(1/z)=P_H(z)$.  Writing $z=e^{2\ii t}$ the
function
\[
   Z_H(t)=e^{-\ii Nt}P_H(e^{2\ii t})
\]
is real for real $t$, and its zeros in $(0,\pi)$ are $N$ \emph{half-angles},
symmetric under $t\mapsto\pi-t$.  We list them increasingly with
multiplicity, $0<t_1(H)\le t_2(H)\le\dots\le t_N(H)<\pi$.  The variable
$t$ is the imaginary field per spin: up to a positive factor $Z_H(t)$ is the
Ising partition function with field $\ii t$ at every vertex.

The \emph{mean polynomial} $\EE P_H$ is the average over the sample.  It is
again a Lee--Yang polynomial: in the sheet variables it is a Hadamard
product over the base edges of single-edge averages, each of which is
non-vanishing on the open unit polydisc, and Hadamard products of
multi-affine polynomials with this property keep it by Asano contraction
\cite{asano1970leeYang}, \cite[Appendix~A]{ruelle2010characterization}.
Counting multiplicities, we denote its
half-angles by $0<\tbar_1\le\tbar_2\le\dots\le\tbar_N<\pi$.  We stress
that $\tbar_j$ is the $j$-th zero of $\EE P_H$, \emph{not} $\EE t_j$; the
mean polynomial is the reference because its zeros can be analysed by a
deterministic saddle point, while the sample is compared with it on the
same probability space.  The cover average is Vontobel's
\cite[Definition~32, Theorem~33]{vontobel2012countingv2}; Ruozzi
\cite[Theorems~3.8,~4.1]{ruozzi2012bethe} compares it with the Bethe
partition function on the real axis.  None of these real-axis statements is
used below.

To compare all ranks at once we interpolate: put $u_j=(j-\tfrac12)/N$, let
$u\mapsto t(u)$ be linear between consecutive $u_j$ and constant on
$[0,u_1]$ and $[u_N,1]$.  We use the same interpolation for $\tbar$.

\subsection{The regular base: physical branch and limiting distribution}
\label{sec:setting-regular}

In Theorem~\ref{thm:static} the base is $d$-regular, $d\ge3$, $q=d-1$, and
the coupling $J>0$ is uniform.  Put $a=e^{-2J}$.  For $\abs z<1$ the
equations
\begin{equation}\label{eq:physical-branch}
   x=zy^q,\qquad y=\frac{a+x}{1+ax}
\end{equation}
have a unique solution $x=x(J,z)$ in the open unit disc, the \emph{physical
branch} (Rouch\'e's theorem on $\abs x=1$).  It is the belief-propagation
message of the infinite $d$-regular tree with all fields equal to $z$.  We
set
\begin{equation}\label{eq:beta}
  \beta(J,t)=\frac{(1-a^2)x}{(1+ax)(a+x)},\qquad z=e^{2\ii t},
\end{equation}
the linearisation of the tree recursion per edge; at the boundary we take
the continuation from inside the disc.

Let $F_J$ be the distribution function of half-angles of the probability
measure defined by the physical branch through its Herglotz transform
(Definition~\ref{def:oc-nu}),
\[
  \frac{1-xy}{1+xy}=\int_{(0,\pi]}\frac{e^{2\ii u}+z}{e^{2\ii u}-z}\,\dd
  F_J(u)\qquad(\abs z<1),
\]
so $\pi F'_J(t)$ is the boundary value of the real part of the left side.
By Proposition~\ref{prop:mean-support} it is the limit of the empirical
distribution of the half-angles of $\EE P_H$, and by
Theorem~\ref{thm:static} also of $\frac1N\sum_j\delta_{t_j(H)}$.
There are three regimes \cite{petersRegts2019bounded,chioEtAl2019cayley}:
\begin{enumerate}[label=(\roman*)]
\item \emph{High temperature} $q\tanh J<1$.  The support of $\dd F_J$ is
$[t_*,\pi-t_*]$ with $t_*=t_*(J)>0$, and $F'_J(t_*+s)\sim c_J\sqrt s$ at the
\emph{principal edge}.  At $t_*$ the branch point satisfies
$q\beta(J,t_*)=1$, $x_*=e^{\ii\alpha_*}$ with $0<\alpha_*<\pi$ and
$\abs{1+ax_*}^2=q(1-a^2)$.
\item \emph{Criticality} $q\tanh J=1$: the support is $[0,\pi]$ and
$F_J$ has a quartic edge at $0$.
\item \emph{Low temperature} $q\tanh J>1$: the support is $[0,\pi]$.
\end{enumerate}
Inside the support $F'_J$ is positive and real-analytic except at the
principal edges and at the critical zero angle and its reflection; we call
the complement of these points the \emph{positive-density region}.  Let
$T_J:[0,1]\to[0,\pi]$ be the inverse of $F_J$ on the support.

\begin{remark}[The principal edge is the Peters--Regts arc]
Peters and Regts \cite[Theorem~A]{petersRegts2019bounded} show that for
every graph of maximum degree at most $q+1$ and every $b\in((q-1)/(q+1),1)$
the Ising polynomial $\sum_U\xi^{\abs U}b^{\abs{\delta U}}$ has no zero on
the arc $\abs{\arg\xi}<\theta_b$, and that zeros of graphs in this class
accumulate at the end of the arc.  The angle $\theta_b$ is defined by a
parabolic fixed point of $R\mapsto\xi((R+b)/(bR+1))^q$.  With $b=a$ and
$\xi=z$ this is the map \eqref{eq:physical-branch}, and parabolicity is
$q\beta=1$.  Hence $2t_*=\theta_a$: the left end of the limiting support of
random lifts of a $(q+1)$-regular graph is the Peters--Regts boundary for
maximum degree $q+1$.  We use this only as an orientation; it explains why
the principal edge depends on $G$ only through $q$.  For finite Cayley trees
the limiting measure is different \cite{chioEtAl2019cayley}, because of the
leaves.
\end{remark}

The following inputs describe the mean polynomial.  The first two are
proved in Appendix~\ref{app:one-config}, the third in
Appendix~\ref{app:bulk}.

\begin{proposition}[Location of the mean zeros]\label{prop:mean-support}
Let $G$ be $d$-regular, $d\ge3$, and $K\Subset(0,\infty)$ compact.  All
half-angles of $\EE P_H$ lie in the support of $\dd F_J$, and if
$J_M\to J_*$ in $K$ then the empirical measure of the $\tbar_j(J_M)$
converges weakly to $\dd F_{J_*}$.  Consequently $\tbar_j(J_M)\to
T_{J_*}(u)$ whenever $u_j\to u$.
\end{proposition}

The proof is in Appendix~\ref{app:oc-mean-support}.  The normalised
logarithm $M^{-1}\log\EE P_H$ is a normal family on the disc, because the
zeros lie on the circle.  Its Taylor coefficients at $z=0$ converge to those
of the Bethe factor of the physical branch: in the gauge of the physical
fixed point the lift contributes only through subgraphs of minimum degree
two, whose weights vanish to the order of their number of vertices and whose
expected numbers stay bounded (Lemma~\ref{lem:oc-loops}).  The derivative of
the Bethe factor gives the magnetisations, hence the Herglotz function of
$\dd F_J$.  That no zero lies in the gap $\abs t\le t_*$ holds for all finite
lifts, by the angle certificate of Proposition~\ref{prop:oc-zerofree} at the
fold.

\begin{proposition}[The mean at the principal edge]\label{prop:mean-edge}
Let $G$ be connected, simple, of minimum degree at least three, with
couplings $J_e>0$ such that $\rho(\NB\diag(\tanh J_e))<1$.  Let $t_*$ be the
left end of the limiting support.  There are $B_*>0$, $L>0$ and an
analytic non-vanishing normalising factor such that the normalised mean
$A_M^{\rm edge}(u)$ at $t=t_*+M^{-2/3}u$ converges, locally uniformly for complex $u$,
to a nonzero multiple of
\[
  \int_\Gamma e^{-\ii B_*v^3+\ii Luv}\dd v
  \ \propto\ \Ai\bigl(-Lu/(3B_*)^{1/3}\bigr),
\]
where $\Gamma$ is a ray pair in the sectors of cubic decay.  In particular
$M^{2/3}(\tbar_j-t_*)$ converges to the $j$-th zero of this function, which
is simple, and no finite lift has a zero with $0<t\le t_*$.
\end{proposition}

Here $M$ counts sheets. If $\zeta_j$ is the $j$-th positive zero of
$\Ai(-\,\cdot\,)$, the limit on this scale is
$\zeta_j(3B_*)^{1/3}/L$. On the vertex scale used in
Section~\ref{sec:static} it is larger by the factor $n^{2/3}$,
since $N=nM$. Corollary~\ref{cor:edge-static} expresses the latter
constant in terms of the density of half-angles.

The proof is in Appendix~\ref{app:oc-mean-edge}.  At $t_*$ the mean is a
spherical integral (Section~\ref{sec:spherical}) of vertex forms written in
the gauge of the boundary belief-propagation fixed point
(Lemma~\ref{lem:oc-exact}).  Each vertex form is bounded by the product of
the norms of its legs: with $\xi^2=1-2\ii s\xi$, $\abs s<1$, $\mathcal E1=1$,
$\mathcal E\xi=0$ and $t_\ell=\sqrt{p_\ell/(1-p_\ell)}$, $\sum p_\ell=1$,
\[
 \Bigl|\mathcal E\prod_{\ell=1}^{d}(x_\ell+t_\ell\xi y_\ell)\Bigr|
  \le\prod_{\ell=1}^d(\abs{x_\ell}^2+\abs{y_\ell}^2)^{1/2},
\]
with equality for $d\ge3$ only if all $y_\ell=0$ (Lemma~\ref{lem:oc-vertex}:
for $d=3$ from the extreme cases $s=\pm1$, for $d\ge4$ by merging two legs
with an auxiliary leg $t'=1/t_{12}$).  So the integral localises at one
point; the only flat direction there is a real axis along a positive edge
vector, the transverse Gaussian is non-degenerate, and the axis carries the
cubic phase $-\ii B_*x^3+\ii L\delta x$ (Lemma~\ref{lem:oc-hessian}).  The
absence of zeros up to $t_*$ is the angle certificate of
Proposition~\ref{prop:oc-zerofree} at the fold.

\begin{proposition}[Two waves in the bulk]\label{prop:bulk}
Let $G$ be $d$-regular, $d\ge3$, let $\Omega$ be the set of $(J,t)$,
$J>0$, $t\in\R$ modulo $\pi$, with $F'_J(t)>0$ (the positive-density region
in the $(J,t)$-plane; it is open), and let $\Gamma=K_1\times I$ be a compact
rectangle contained in $\Omega$.  There are real-analytic functions $g,w$ on a
neighbourhood of $\Gamma$ with $\partial_tw=\pi F'_J(t)$ and random
complex-valued functions $B_N$, real-analytic in $(J,t)$ on $\Gamma$ such that, with
$\beta=\beta(J,t)$,
\begin{equation}\label{eq:two-waves}
\begin{gathered}
  e^{-Ng}Z_H=2\Re\{e^{-\ii Nw}B_N\}\ \text{on }\Gamma,\\
  B_N\todist C(\beta)e^{\Lcal(\beta)}\quad\text{in }C^1(\Gamma),\qquad
  \EE B_N\to C(\beta)\ \text{in }C^1(\Gamma),
\end{gathered}
\end{equation}
jointly with $(W_c(H))_c\todist(Y_c)_c$, where
$C(b)=\exp\sum_{\ell\ge3}\mu_\ell b^\ell=\det(I-b\NB)^{-1/2}$ and
\[
  \Lcal(b)=\sum_{\ell\ge3}\bigl\{Z_\ell\log(1+b^\ell)-\mu_\ell b^\ell\bigr\},
  \qquad Z_\ell=\sum_{\ell(c)=\ell}Y_c,
\]
with $(Y_c)$ the Poisson limits of Lemma~\ref{lem:poisson-cycles}.  In
particular the statement holds jointly for any two parameters
$(J,t),(J',t')\in\Gamma$, with the same cycle variables.  One may take
$B_N=e^{\ii Nw}H_*(-\partial_w/(\ii N))(e^{-Ng}Z_H)$, where
$H_*(s)=\int_{-1}^s(1-y^2)^5\dd y/\int_{-1}^1(1-y^2)^5\dd y$ and $\partial_w$ is
taken at fixed $J$.
\end{proposition}

The series defining $\Lcal(b)$ converges almost surely and in mean square for
$\abs b<q^{-1/2}$, and $q\abs\beta<1$ in the positive-density region; the
factor $C(b)$ is the edge-zeta factor that appears in the Bethe
approximation \cite{watanabe2009zeta}, \cite[\S VI.A]{moriTanaka2012asymptotic}.

The proof is in Appendix~\ref{app:bulk}.  In a complex orthogonal gauge in
which both belief-propagation fixed points are real, $Z_H$ is a contraction of
the vertex tensors $T_t=e^{-\ii t}p_0^{\otimes d}+e^{\ii t}p_1^{\otimes d}$
(Lemma~\ref{lem:bulk-gauge}).  Their norm, and that of $T_t\otimes T_{t'}$, is
attained only at the two fixed points, respectively at their four products
(Lemma~\ref{lem:bulk-norm}); so the first and second moments of
$e^{-Ng}Z_H$, also with prescribed cycles, are spherical integrals that
localise there.  The Gaussian fluctuation at each fixed point produces
$C(\beta)$, $C(\beta)C(\beta')C(\beta\beta')$ and a factor
$\gamma_c(1+b_c)$ per prescribed cycle (Lemma~\ref{lem:bulk-moments}).  The
filter $H_*$, whose sixth-order zero at $-1$ kills the opposite wave, gives
bounds on three derivatives and hence tightness in $C^1$, and the limit is
identified by $L^2$-approximation by polynomials in finitely many cycle
counts.

\subsection{The spherical integral}\label{sec:spherical}

All moment computations rest on one identity.  Let each vertex of $G$
carry a multilinear form $\mathcal T_x$ on $(\C^{k+1})^{\otimes\deg x}$,
and let the $M$ copies of $\mathcal T_x$ be contracted along the lifts of
the edges.  Averaging over independent uniform permutations gives
\begin{equation}\label{eq:spherical}
 \EE\ \text{(contraction over $H$)}
  =\prod_{e\in E}\binom{M+k}{k}\int\prod_{x\in V}\mathcal T_x^M\dd\mu ,
\end{equation}
where on every edge an independent uniform unit vector $\xi_e\in\C^{k+1}$
is inserted on one leg and $\bar\xi_e$ on the other, and $\mu$ is the
product of the uniform measures.  The identity is the statement that the
average of $\phi^{\otimes M}\otimes\bar\phi^{\otimes M}$ over the sphere is a
multiple of the projection onto the symmetric subspace
\cite{harrow2013symmetric}; in the language of graph covers it is Huang's
symmetric-subspace transform \cite[Chapter~5, Proposition~90]
{huang2024finiteGraphCoverThesis}.  One configuration uses $k=1$ and
$\mathcal T_x$ the vertex form of the Ising model; two configurations of
the same lift (for second moments) use $k=3$ and the tensor product of two
vertex forms.  What is specific to this paper is the holomorphic dependence
of the forms on complex parameters and the insertion of prescribed cycles
and of switches into \eqref{eq:spherical}.

\subsection{An irregular base: weights at the principal edge}
\label{sec:setting-irregular}

In Sections~\ref{sec:stationary}--\ref{sec:switch} the base is connected,
simple, of minimum degree at least three, with couplings $J_e>0$ in the
\emph{high-temperature region}
\begin{equation}\label{eq:high-temp}
   \rho\bigl(\NB\diag(\tanh J_e)\bigr)<1 .
\end{equation}
Let $F_G$ be the distribution function of half-angles of the probability
measure $\nu_G$ whose Herglotz transform is $-\frac1n\sum_im_i$, the
magnetisations of the physical belief-propagation branch in the open disc
(Definition~\ref{def:oc-nu}); for a regular base $F_G=F_J$.  Let $t_*>0$ be
the left end of its support (Proposition~\ref{prop:oc-fold}).  Put
$f_e(x)=2\arctan(\tanh J_e\tan(x/2))$ and define cavity angles on directed
edges by
\[
   s_{i\to j}=2t+\sum_{k\sim i,\ k\ne j}f_{\{k,i\}}(s_{k\to i}),
\]
taking the smallest branch continued from $t=0$.  Define
\begin{equation}\label{eq:edge-weights}
 \beta_e(t)=\sqrt{f_e'(s_{i\to j}(t))f_e'(s_{j\to i}(t))},\qquad
 \beta_e=\beta_e(t_*),\qquad
 g_e=\lim_{\eps\downarrow0}\frac{\Im\log\beta_e(t_*+\eps)}{\pi F'_G(t_*+\eps)},
\end{equation}
continuing from the upper half plane, with the positive real branches at
$t_*$.  For a cycle type $c$ put
\begin{equation}\label{eq:cycle-weights}
 b_c=\prod_{e\in c}\beta_e,\quad S_c=-\log b_c,\quad
 G_c=\sum_{e\in c}g_e,\quad w_c=\frac{G_c}{e^{S_c}+1}.
\end{equation}

\begin{lemma}[Weights at the principal edge]\label{lem:edge-weights}
Under \eqref{eq:high-temp}, $0<t_*<\pi/2$, $0<\beta_e<1$, $g_e>0$, and
$\NB\diag(\beta_e)$ is irreducible with $\rho(\NB\diag(\beta_e))=1$.  The
numbers $t_*,\beta_e,g_e$ and the normalised Perron vectors of
$\NB\diag(\beta_e)$ are real-analytic functions of $(J_e)$ on the open set
\eqref{eq:high-temp}; in particular, on every compact subset they satisfy
the uniform bounds \eqref{eq:oc-uniform}.  For $e=\{x,y\}$ there are
$t_{xe},t_{ye}>0$ with $t_{xe}t_{ye}=\beta_e$ and, with
$p_{xe}=t_{xe}^2/(1+t_{xe}^2)$, $\sum_{e\ni x}p_{xe}=1$ at every vertex.
Finally $\sum_c\gamma_cw_c^2<\infty$, uniformly on compact sets.  For a
$d$-regular base with uniform $J$ one has $\beta_e=1/q$, $g_e=q\,k(J)$ and
$w_c=k(J)\,\ell(c)q/(q^{\ell(c)}+1)$, where
\begin{equation}\label{eq:kJ}
  k(J)=\frac{(q-1)^2\sin\alpha_*}{a(q+1)q^2}>0 .
\end{equation}
\end{lemma}

The proof is in Appendix~\ref{app:oc-weights}.  Its main points are the
following.  The phase equations have a smallest solution for $2t<2t_*$,
which is the boundary value of the physical branch, and at $t_*$ it ends in
a non-degenerate fold with all vertex angles below $\pi$.  The derivative of
the update across a dart $i\to j$ is $\beta_e\cos(S_j/2)/\cos(S_i/2)$, $S$
the vertex angles, so the linearisation is diagonally similar to
$\NB\diag(\beta_e)$ and has spectral radius one at the fold.  Since
$f_e'(\pi-f_e(x))f_e'(x)=1$ and the vertex angles stay below $\pi$,
$\beta_e<1$.  The cavity angles move into the upper half plane like
$\sqrt{t-t_*}$ along the positive Perron direction, which gives $g_e>0$ in
the closed form \eqref{eq:oc-ge}.

The numbers $\beta_e$ and $g_e$ are determined by the Ising couplings.  The
rates $r_e$ of the switching dynamics, introduced in
Section~\ref{sec:stationary}, are external.  The two enter the cycle model
through $S_c$ and $R_c=\sum_{e\in c}r_e$ respectively.

\section{The static theorem: all ranks and all temperatures}\label{sec:static}

\subsection{Statement}

Throughout this section $G$ is a finite connected simple $d$-regular graph,
$d\ge3$, $q=d-1$, the coupling $J$ is uniform, and $K\Subset(0,\infty)$ is a
compact interval; it may contain the critical value $J_c=\operatorname{artanh}(1/q)$.  Let
$(Y_c)_c$ be independent Poisson variables with means $\gamma_c$,
$Z_\ell=\sum_{\ell(c)=\ell}Y_c$, and
\begin{equation}\label{eq:L-static}
  \Lcal(b)=\sum_{\ell\ge3}\bigl\{Z_\ell\log(1+b^\ell)-\mu_\ell b^\ell\bigr\},
  \qquad \abs b<q^{-1/2}.
\end{equation}
The centring term is $\mu_\ell b^\ell$ and not $\mu_\ell\log(1+b^\ell)$: the
difference is a deterministic shift which is already contained in the mean
polynomial.  For $J>0$ and $u\in[0,1]$ put
\begin{equation}\label{eq:D-static}
  \Dcal(J,u)=\frac{\Im\Lcal\bigl(\beta(J,T_J(u))\bigr)}{\pi F'_J(T_J(u))},
\end{equation}
with $\beta$ from \eqref{eq:beta}.

\begin{lemma}[Continuity of the displacement field]\label{lem:D-continuous}
Almost surely $\Lcal$ is holomorphic on $\abs b<q^{-1/2}$, and $\Dcal$
extends continuously to $(0,\infty)\times[0,1]$, including the points where
$F'_J$ vanishes.  At $u=0$ the extension is $0$ if $q\tanh J\ge1$ and
$k(J)\Lcal'(1/q)$ if $q\tanh J<1$, where $k(J)$ is \eqref{eq:kJ}; the values
at $u=1$ follow by the reflection $t\mapsto\pi-t$.
\end{lemma}

\begin{proof}
We first control the random series and select the boundary fixed point.
The key to continuity at zero density is that $\Im\beta$ and $\pi F'_J$
both contain the factor $1-\abs x^2$.

\emph{Holomorphy.}  $\mu_\ell\le ndq^\ell/(2\ell)$ and
$\EE\abs{Z_\ell-\mu_\ell}\le\mu_\ell^{1/2}$.  Split each term as
$(Z_\ell-\mu_\ell)\log(1+b^\ell)+\mu_\ell(\log(1+b^\ell)-b^\ell)$; on a closed
disc $\abs b\le\varrho<q^{-1/2}$ the first parts have
$\EE\sum_\ell\sup\abs\cdot\le C\sum_\ell\mu_\ell^{1/2}\varrho^\ell<\infty$ and
the second parts are bounded by $C\mu_\ell\varrho^{2\ell}$, summable.  So the
series converges absolutely and uniformly on the disc almost surely.

\emph{The boundary fixed point.}  Put $a=e^{-2J}\in(0,1)$, $y(x)=(a+x)/(1+ax)$
and $g(x)=g_{J,z}(x)=zy(x)^q$.  The map $y$ is an automorphism of the unit
disc $\mathbb D$, holomorphic on a neighbourhood of $\bar{\mathbb D}$, so for
$\abs z\le1$, $g$ maps $\bar{\mathbb D}$ into $\bar{\mathbb D}$, and for
$\abs z=1$ it is a finite Blaschke product of degree $q\ge2$.  At a fixed
point, $g'(x)=qxy'(x)/y(x)=q\beta$ with
$\beta=(1-a^2)x/((1+ax)(a+x))$ as in \eqref{eq:beta}.  We claim:
\emph{for $\abs z\le1$, $g_{J,z}$ has exactly one fixed point $x$ in
$\bar{\mathbb D}$ with $\abs{g'(x)}\le1$.}

For $\abs z<1$ this is the physical
branch: $g$ maps $\bar{\mathbb D}$ into $\{\abs x\le\abs z\}$, it has a fixed
point in $\mathbb D$, which is unique and has $\abs{g'}<1$ by the Schwarz lemma
(after conjugating the fixed point to $0$), and it has no fixed point on the
circle.

Now let $\abs z=1$. If $g$ has a fixed point $x_0\in\mathbb D$, it is
unique and $\abs{g'(x_0)}<1$ by the Schwarz lemma, $g$ not being an
automorphism.  Conjugating $x_0$ to $0$ by an automorphism $\varphi$, the
Blaschke product $h=\varphi\circ g\circ\varphi^{-1}$ has $h(0)=0$, and at a
fixed point $\zeta$ on the circle
$\abs{h'(\zeta)}=\sum_k(1-\abs{c_k}^2)/\abs{\zeta-c_k}^2$, the sum over its
zeros $c_k$ with multiplicity; the zero $c=0$ contributes $1$ and the
others, which exist since $q\ge2$, contribute positive amounts.  The
multiplier at a fixed point is invariant under conjugation (chain rule), so
every boundary fixed point of $g$ has $\abs{g'}>1$.

If $g$ has no fixed point in $\mathbb D$,
consider boundary fixed points $x=e^{\ii\alpha}$, $-\pi<\alpha\le\pi$.
There $\abs{y(x)}=1$ and
\[
 \abs{g'(e^{\ii\alpha})}=p(\alpha):=\frac{q(1-a^2)}{\abs{1+ae^{\ii\alpha}}^2},
\]
which is even, increasing in $\abs\alpha$, with minimum $p(0)=q\tanh J$.  So
$\{p\le1\}$ is empty, $\{0\}$, or an interval $[-\alpha_*,\alpha_*]$ with
$0<\alpha_*<\pi$.  The fixed-point equation is
$\psi(\alpha):=\alpha-q\arg y(e^{\ii\alpha})\equiv2t\pmod{2\pi}$, $z=e^{2\ii t}$,
with the argument continued from $\arg y(1)=0$; since
$\frac{\dd}{\dd\alpha}\arg y(e^{\ii\alpha})=(1-a^2)/\abs{1+ae^{\ii\alpha}}^2$,
$\psi'=1-p$.  On $[-\alpha_*,\alpha_*]$, $\psi$ is odd and strictly
increasing, and $\psi(\alpha_*)<\alpha_*<\pi$; so the congruence has at most
one solution there.

Finally a fixed point with $\abs{g'}\le1$ exists: take
any limit point of the physical branch $x(J,rz)$ as $r\uparrow1$; it is a
fixed point of $g_{J,z}$, and $\abs{g'}\le1$ passes to the limit.  This
proves the claim.

\emph{Continuity of the branch.} Write $x(J,t)$ for this fixed point at $z=e^{2\ii t}$.  The set of
$(J,z,x)$ with $J\in K$, $\abs z\le1$, $x\in\bar{\mathbb D}$, $g_{J,z}(x)=x$ and
$\abs{g'_{J,z}(x)}\le1$ is closed, and above each $(J,z)$ it has exactly one
point; by compactness $x$ is a continuous function of $(J,z)$ on
$K\times\bar{\mathbb D}$.  In particular $x(J,t)$ is the boundary value of the
physical branch, jointly continuous in $(J,t)$, and
$q\abs{\beta(J,t)}=\abs{g'(x)}\le1$.  The denominators below do not vanish:
$1+ax\ne0$ as $\abs{ax}<1$; $x\ne-a$, since $g(-a)=0\ne-a$; and
$1+2ax+x^2\ne0$, because its roots $-a\pm\ii\sqrt{1-a^2}$ lie on the circle
with $\cos\alpha=-a$, where $p(\alpha)=q>1$.

\emph{Density and imaginary part.}  With $B=1+2ax+x^2$ one has
$1+xy=B/(1+ax)$ and
$\abs{1+ax}^2-\abs x^2\abs{a+x}^2=(1-\abs x^2)(1+\abs x^2+2a\Re x)$; and
$\Im\{x\,\overline{(1+ax)(a+x)}\}=a(1-\abs x^2)\Im x$.  Hence
\begin{equation}\label{eq:density-imbeta}
 \Re\frac{1-xy}{1+xy}=\frac{(1-\abs x^2)(1+\abs x^2+2a\Re x)}{\abs B^2},\qquad
 \Im\beta=\frac{a(1-a^2)(1-\abs x^2)\Im x}{\abs{(1+ax)(a+x)}^2},
\end{equation}
both continuous in $(J,t)$, and $1+\abs x^2+2a\Re x\ge(1-a)(1+\abs x^2)>0$.
The left side of the first formula is the Poisson integral of $2\pi$ times
the measure $\dd F_J$ pushed to the circle by $u\mapsto e^{2\ii u}$ (the
Herglotz representation of Section~\ref{sec:setting-regular}).  It extends
continuously to the closed disc, so the measure is absolutely continuous
with continuous density and $\pi F'_J(t)$ is the first formula at the
boundary value $x(J,t)$; in particular $F'_J(t)>0$ if and only if
$\abs{x(J,t)}<1$.

\emph{Support and inverse.} By the claim, $\abs{x(J,t)}=1$ exactly when $2t$ is a value
of $\psi$ on $\{p\le1\}$ modulo $2\pi$: no $t$ if $q\tanh J>1$; $t\in\{0,\pi\}$
if $q\tanh J=1$; and $t$ in the closed gap $[0,t_*]\cup[\pi-t_*,\pi]$,
$2t_*=\psi(\alpha_*)$, if $q\tanh J<1$, where $\alpha_*$ and hence $t_*$ are
continuous in $J$ and $t_*\to0$ as $q\tanh J\uparrow1$.  So the support of
$\dd F_J$ is an interval on which $F_J$ is strictly increasing, its ends are
continuous in $J$, $F_J(t)$ is jointly continuous, and so is the inverse
$T_J(u)$ on $K\times[0,1]$.

\emph{Continuity of $\Dcal$.}  $\Lcal$ has real coefficients, so
$\Lcal(\Re\beta)$ is real and
\[
 \Im\Lcal(\beta)=\Im\beta\int_0^1\Re\Lcal'(\Re\beta+\ii v\Im\beta)\dd v ,
\]
the segment lying in $\abs b\le\abs\beta\le1/q<q^{-1/2}$.  Dividing by the
first formula of \eqref{eq:density-imbeta}, the common factor $1-\abs x^2$
cancels: wherever $F'_J>0$,
\begin{equation}\label{eq:D-kappa}
\begin{gathered}
 \Dcal(J,u)=\kappa(J,t)\int_0^1\Re\Lcal'(\Re\beta+\ii v\Im\beta)\dd v,\qquad
 t=T_J(u),\\
 \kappa=\frac{a(1-a^2)\,\Im x\,\abs B^2}
   {\abs{(1+ax)(a+x)}^2(1+\abs x^2+2a\Re x)}.
\end{gathered}
\end{equation}
The right side is continuous on $K\times[0,1]$ (with $\Lcal'$ continuous on
$\abs b\le1/q$, almost surely), and the set where $F'_J(T_J(u))>0$ is dense,
which gives the continuous extension.

\emph{End values.}  If $q\tanh J\ge1$, $T_J(0)=0$ and $z=1$; then
$g_{J,1}(\bar x)=\overline{g_{J,1}(x)}$, so $\bar x$ is again a fixed point
with $\abs{g'}\le1$, and by uniqueness $x$ is real.  So $\Im x=0$ and
$\Dcal(J,0)=0$.  If $q\tanh J<1$, $T_J(0)=t_*$, $x_*=e^{\ii\alpha_*}$ with
$0<\alpha_*<\pi$, and $g'(x_*)$, being the angular derivative at a boundary
fixed point, equals $p(\alpha_*)=1$; so $\beta=1/q$ and
$\Dcal(J,0)=\kappa(J,t_*)\Lcal'(1/q)$.  With $\abs{1+ax_*}^2=\abs{a+x_*}^2
=q(1-a^2)$ one finds $\cos\alpha_*+a=(q-1)(1-a^2)/(2a)$,
$1+a\cos\alpha_*=(q+1)(1-a^2)/2$, $\abs B^2=4(\cos\alpha_*+a)^2$, and
\[
 \kappa(J,t_*)=\frac{(q-1)^2\sin\alpha_*}{a(q+1)q^2}=k(J),
\]
which is \eqref{eq:kJ}.  The value at $u=1$ follows from the reflection
$t\mapsto\pi-t$.
\end{proof}

\begin{maintheorem}[Static displacements of all zeros]\label{thm:static}
Let $t_j(J)$ and $\tbar_j(J)$ be the half-angles of $P_H$ and of $\EE P_H$
at coupling $J$, and interpolate $N(t_j(J)-\tbar_j(J))$ in the rank as in
Section~\ref{sec:setting-angles}.  Then, as $M\to\infty$,
\[
  \Bigl(N\bigl(t_j(J)-\tbar_j(J)\bigr)\Bigr)_{J\in K,\ u_j\in[0,1]}
  \ \todist\ \Dcal(J,u)\qquad\text{in } C(K\times[0,1]).
\]
The limit uses one and the same family $(Z_\ell)$ for all couplings and all
ranks, and the convergence holds jointly with the cycle counts
$(W_c(H))_c\todist(Y_c)_c$.
\end{maintheorem}

The theorem is uniform across the critical temperature: the same random
analytic function $\Lcal$ governs the high-temperature edge, the bulk, and
the low-temperature side of the spectrum, and there is no rank slip
anywhere.  Two consequences make this concrete.

\begin{corollary}[High-temperature edge]\label{cor:edge-static}
Let $J\in K$ with $q\tanh J<1$, and write $F'_J(t_*+s)\sim c_J\sqrt s$.
For every fixed $j$,
\[
  N^{2/3}(t_j-t_*)\tocP\zeta_j(\pi c_J)^{-2/3},\qquad
  \Ai(-\zeta_j)=0,\quad 0<\zeta_1<\zeta_2<\cdots,
\]
so the typical lift has the same Airy constant as the mean polynomial.
Moreover, for any fixed finite set of ranks, and also along any $j=j_M$
with $j=o(N)$,
\[
  N(t_j-\tbar_j)\todist k(J)\,\Lcal'(1/q)
  =k(J)\sum_{\ell\ge3}\frac{\ell q}{q^\ell+1}
     \bigl\{Z_\ell-(1+q^{-\ell})\mu_\ell\bigr\},
\]
the \emph{same} random variable for all these ranks.  It is non-degenerate.
In particular $N\{(t_{j'}-t_j)-(\tbar_{j'}-\tbar_j)\}\tocP0$ for fixed
$j,j'$.
\end{corollary}

\begin{proof}
\emph{Airy scale.} On a regular base with uniform coupling $F_G=F_J$.
The expansion \eqref{eq:airy-density} in Appendix~\ref{app:oc-ident} gives
\[
 n\pi c_J=\frac{L^{3/2}}{\sqrt{3B_*}}=\sqrt{2}\,\gamma D,
 \qquad
 n^{2/3}\frac{(3B_*)^{1/3}}{L}=(\pi c_J)^{-2/3}.
\]
Here $\gamma,D$ are the fold constants in
Proposition~\ref{prop:oc-fold}, with the factor $\sqrt{2}$ coming from
$\theta=2t$. Thus multiplying the limit in
Proposition~\ref{prop:mean-edge} by $n^{2/3}$ gives the stated constant
for $\tbar_j$. Theorem~\ref{thm:static} gives
$N^{2/3}(t_j-\tbar_j)=\Op(N^{-1/3})$, so the same limit holds for $t_j$.

\emph{Displacement scale.} If $j=o(N)$, then $u_j\to0$.
Theorem~\ref{thm:static} and continuity in Lemma~\ref{lem:D-continuous}
give the common limit at $u=0$, even when $j$ grows. This step uses no
uniform Airy asymptotics in the rank.
At $x_*=e^{\ii\alpha_*}$, \eqref{eq:D-kappa} gives
$\Dcal(J,0)=k(J)\Lcal'(1/q)$. Differentiating
\eqref{eq:L-static} at $1/q$ yields the displayed series.
Its variance is positive since the independent counts have nonzero
coefficients and $\mu_\ell>0$ for at least one cycle length.
Subtracting two coordinates of the joint limit proves the spacing claim.
\end{proof}

\begin{proposition}[Critical window]\label{prop:critical-window}
Let $q\tanh J_c=1$ and $J=J_c+\gamma N^{-1/2}$ with $\gamma$ in a compact
real interval.  Put $A=d(q^2-1)/(2q)$, $D=d^2(d-2)/(12q)$, $B=d/\sqrt q$,
\[
  \Psi(\gamma,u)=\int_\R\exp\bigl(-Dx^4+A\gamma x^2-\ii Bux\bigr)\dd x ,
\]
and let $u^*_j(\gamma)$ be its $j$-th positive zero.  Then $(u_j^*)'<0$ and,
for fixed ranks, uniformly in $\gamma$,
\[
  N^{3/4}\tbar_j(J)\to u_j^*(\gamma),\qquad
  N^{5/4}\bigl(t_j(J)-\tbar_j(J)\bigr)\todist
   -\frac{2}{dq}\,\Lcal'(1/q)\,(u_j^*)'(\gamma),
\]
jointly with Theorem~\ref{thm:static} and Corollary~\ref{cor:edge-static}.
\end{proposition}

Thus in the critical window the random next-order term of every low zero is
the effect of shifting the coupling of the mean polynomial by
$-2\Lcal'(1/q)/(dqN)$.  The deterministic next term of the mean
polynomial itself cancels in the difference.  On the high-temperature side,
$\lim_{J\uparrow J_c}k(J)/t_*'(J)=-2/(dq)$, so the coefficient of
Corollary~\ref{cor:edge-static} converts into the coefficient of
Proposition~\ref{prop:critical-window}; this is a comparison of two limit
formulas, not an exchange of limits.

\subsection{Plan of the proof}

Away from confluence points Proposition~\ref{prop:bulk} already contains the
answer: the sample and the mean are two waves with the same phase $Nw$, and
the random amplitude rotates the sample's wave by $\Im\Lcal(\beta)$.  At
the principal edges and at the critical angle the two waves merge, both
amplitudes $B_N$ blow up, and the bulk representation is useless.  We
therefore return to a one-variable integral that is valid through the
confluence (Section~\ref{sec:static-reduction}), make its amplitude random
on the same probability space as the sample (Section~\ref{sec:static-amplitude}),
and evaluate it at the zeros of the mean, where the constant term
vanishes and the first-order term survives (Sections~\ref{sec:static-contour}
and \ref{sec:static-ranks}).

\subsection{Reduction to one variable at a confluence point}
\label{sec:static-reduction}

Fix a confluence point $\lambda_*=(J_*,t_*)$ with $q\tanh J_*\le1$, on the
left; the right ones follow by $t\mapsto\pi-t$.  Write $\lambda=(J,t)$.  In
the complex orthogonal gauge of Proposition~\ref{prop:bulk} at $\lambda_*$
we compose with a \emph{fixed} complex rotation $O$ that moves the
stationary vector to the first coordinate, and write the rows of the gauge
matrix as $p_0,p_1$, $v(r)=(\cos r,\sin r)^{\mathsf T}$,
\[
  \mathcal T_\lambda(v)=e^{-\ii t}p_0^{\otimes d}(v)+e^{\ii t}p_1^{\otimes d}(v),
  \qquad
  \phi_\lambda(r)=\log\frac{\mathcal T_\lambda(v(r))}{c_*},\quad
  c_*=\mathcal T_{\lambda_*}(v(0))\in\R\setminus\{0\}.
\]
For real parameters $\phi_\lambda(-\bar r)=\overline{\phi_\lambda(r)}$.

\begin{lemma}[Local phase]\label{lem:local-phase}
With $\xi^2=1-2\ii s\xi$, $\abs s<1$, the centred vertex form at $\lambda_*$
is $\mathcal E\prod_i(u_i+q^{-1/2}\xi w_i)$, $\mathcal E1=1$,
$\mathcal E\xi=0$, and
\[
  \phi_{\lambda_*}(r)=-2\ii s\binom d3q^{-3/2}r^3-Dr^4+O(r^5),\qquad
  D=\frac{d^2(d-2)}{12q}+\frac{4s^2}{q^2}\binom d4>0.
\]
At a high-temperature edge $s\ne0$; at the critical point $s=0$.  Moreover
$\phi_{rt}(\lambda_*,0)$ is purely imaginary and non-zero.
\end{lemma}

\begin{proof}
The two row values have ratio of modulus one and different from $-1$; the
two-valued variable $\xi=\sqrt q\,p_jv'(0)/(p_jv(0))$ is centred with unit
second moment because the stationary condition and the two-leg eigenvalue
$\beta_*=1/q$ hold.  The expansion follows from $\mathcal E\xi^3=-2\ii s$ and
$\mathcal E\xi^4=1-4s^2$.  For the last claim write
$\phi_t=\ii(X-1)/(X+1)$ with $X=e^{2\ii t}(p_1v/p_0v)^d$ and use that the
derivative of $p_1v(r)/p_0v(r)$ does not vanish.
\end{proof}

We now use \eqref{eq:spherical}.  In one configuration every edge carries
$v(r)+z_ev'(r)$ (normalised), with a common real axis variable $r$ and
transverse variables subject to $\sum_e\Re z_e=0$; in two configurations
two common axis variables $r,r'$ and, on each edge,
$v\otimes w+z_{1e}v'\otimes w+z_{2e}v\otimes w'+z_{3e}v'\otimes w'$,
$v=v(r)$, $w=v(r')$.  These are local real-analytic coordinates with
non-vanishing Jacobian.  At the centre every transverse quadratic form has
negative definite real part. Indeed, in the single-leg sector
the real quadratic part is bounded above by
$-\sum_e|z_e|^2+q^{-1}\sum_x\sum_{e<f\ni x}|z_e z_f|\le0$,
with equality requiring equal moduli at every vertex and all pair
products real nonnegative (use the conjugate variables at heads).
Since $d\ge3$ and $G$ is connected, only the common real direction
can be flat. It has been removed. In the product form the two single
sectors are separate and the mixed sector has coefficient $q^{-2}$
instead of $q^{-1}$, hence is strictly negative. The global strict
bounds off the centre are Lemmas~\ref{lem:oc-vertex}
and~\ref{lem:two-config-max} with $p_i=1/d$ by Lemma~\ref{lem:local-phase}.

\begin{lemma}[Exact phase separation]\label{lem:phase-separation}
Put $Z^*=c_*^{-N}Z_H$.  There are $\delta,\eps>0$ and complex neighbourhoods
of the parameters and of $[-\delta,\delta]$ on which
\begin{align*}
 \EE Z^*(\lambda)&=\sqrt N\int_{-\delta}^{\delta}e^{N\phi_\lambda(r)}a_N(\lambda,r)\dd r+O(e^{-\eps N}),\\
 \EE[Z^*(\lambda)Z^*(\lambda')]&=N\iint e^{N(\phi_\lambda(r)+\phi_{\lambda'}(r'))}
     k_N(\lambda,r,\lambda',r')\dd r\dd r'+O(e^{-\eps N}),
\end{align*}
with $a_N,k_N$ holomorphic and uniformly bounded, and $a_N\to a_\infty$
locally uniformly, $a_\infty\ne0$.
\end{lemma}

\begin{proof}
Outside a small transverse box the integrand is exponentially small by the
strict inequality away from the maximiser, uniformly under small complex
perturbations of the parameters.  The transverse stationary point is
holomorphic by the implicit function theorem.  In one configuration the
transverse first-order coefficients are $\phi_r/d$ per leg and cancel
between the two ends of an edge because of $\sum\Re z_e=0$.  In two
configurations the only first-order transverse term is in the mixed
direction, with coefficient $\phi_r\phi'_{r'}/d^2$; hence the transverse
stationary point is a holomorphic multiple of $\phi_r\phi'_{r'}$ and the
stationary value is
$\phi_\lambda(r)+\phi_{\lambda'}(r')+\phi_r^2\phi'^2_{r'}H$ with $H$
holomorphic.  The change of axis variable $R=r+\phi_r\phi'^2_{r'}h$ with
$h+\phi'^2_{r'}h^2H_1=H$, solved holomorphically at the centre, turns the
last term into $\phi_\lambda(R)-\phi_\lambda(r)$, so the phases separate
exactly.  The shift is $O(\delta^6)$ on the interval and does not destroy
the quartic decay $D\delta^4$ at the ends.  The powers of $N$ come from
$2m-1$ and $6m-2$ transverse dimensions against the binomial prefactors of
order $M^m$ and $M^{3m}$, $m=\abs E$.  The limit $a_\infty$ is a Jacobian
times a non-degenerate complex Gaussian integral, hence non-zero.
\end{proof}

\subsection{A random amplitude on the sample space}
\label{sec:static-amplitude}

\begin{lemma}[Random amplitude]\label{lem:random-amplitude}
On a slightly smaller neighbourhood one can write, on the probability space
of the sample,
\[
  Z^*(\lambda)=\sqrt N\int_{-\delta}^\delta e^{N\phi_\lambda(r)}
     a_N(\lambda,r)V_N(\lambda,r)\dd r+e^{-\eps'N}R_N(\lambda),
\]
where $V_N,R_N$ are random holomorphic functions whose suprema are
$\Op(1)$, and $V_N(\lambda,-\bar r)=\overline{V_N(\lambda,r)}$ for real
$\lambda$.
\end{lemma}

\begin{proof}
Expand the two-point kernel $k_N$ in monomials $p_\alpha$ of
$(\lambda-\lambda_*,r)$, rescaled so that the coefficients are bounded by
$C\rho^{\abs\alpha+\abs\beta}$ with $\rho<1$; reflect the second argument
$r'\mapsto-r'$ to replace the second factor by its conjugate.  With
$f_\alpha(\lambda)=\sqrt N\int e^{N\phi_\lambda}p_\alpha\dd r$ we obtain,
for every finite complex combination $T_0$ of evaluations at real
parameters,
\[
 \EE\abs{T_0Z^*}^2\le C'\sum_\alpha\rho^{\abs\alpha}\abs{T_0f_\alpha}^2
   +C'e^{-\eps N}\sum_\nu\rho^{\abs\nu}\abs{T_0g_\nu}^2 ,
\]
$g_\nu$ the analogous monomials for the error kernel.  Hence the map that
sends the weighted vector $(\sqrt{C'}\rho^{\abs\alpha/2}f_\alpha(\lambda))_\alpha$
to $Z^*(\lambda)\in L^2(\Omega)$ extends to a contraction; the images of the
basis vectors are random coefficients of mean square at most one, and the
resulting series of monomials converges absolutely and uniformly on a
smaller complex neighbourhood with bounded expected supremum.  The identity
holds on a countable dense set and then everywhere by continuity.
Symmetrising under $r\mapsto-\bar r$ and dividing by $a_N$, which is
non-zero near the centre (its limit is a real positive Gaussian integral at
the centre), gives the claim.  No positivity of $k_N$ is used.
\end{proof}

The amplitude $V_N$ is not unique, but its values at the stationary points
are.  Inside the positive-density region near $\lambda_*$ the physical
stationary vector is $v(r_-)$ in the fixed gauge and the other is
$r_+=-\overline{r_-}$; they satisfy
\begin{equation}\label{eq:stationary-points}
  \phi_r(r_\pm)=0,\quad c_*e^{\phi(r_-)}=e^{g-\ii w},\quad
  \Im\phi_t(r_-)=-\pi F'_J(t),\quad
  \phi_{rr}(r_\pm)=d(q\beta_\pm-1),\quad\beta_-=\beta,\ \beta_+=\bar\beta .
\end{equation}

\begin{lemma}[Values at the stationary points]\label{lem:amplitude-values}
Every subsequential limit $V$ of $V_N$, taken jointly with
Proposition~\ref{prop:bulk} and all cycle counts, satisfies
$V(\lambda,r_-)=\exp\Lcal(\beta)$ and $V(\lambda,r_+)=\overline{V(\lambda,r_-)}$.
\end{lemma}

\begin{proof}
At a fixed interior point move the contour to the horizontal line through
both saddles; by \eqref{eq:phase-real} below these are the only maxima of
the real part and both are non-degenerate.  The leading Laplace coefficients
of the two oscillations are those of the mean multiplied by $V(\lambda,r_\pm)$,
uniformly under $t\mapsto t+O(1/N)$.  Evaluating at $w$ and at
$w+\pi/(2N)$ separates the two coefficients (the phase multipliers are
$\mp\ii$), and Proposition~\ref{prop:bulk} identifies them as
$C(\beta)e^{\Lcal(\beta)}$ and its conjugate, against $C(\beta)$ for the
mean.
\end{proof}

\subsection{The contour through a confluence and the zeros of the mean}
\label{sec:static-contour}

Write the two stationary points near the centre as $r_\pm=\ii y_0\pm p$ with
$p\ge0$, $y_0$ real.  The symmetry and Lemma~\ref{lem:local-phase} give, for
real $s$,
\begin{equation}\label{eq:phase-real}
  \phi_r(\ii y_0+s)=(s^2-p^2)\{-sA(s^2)+\ii B(s^2)\},\qquad A\ge c>0,
\end{equation}
with $A,B$ holomorphic and bounded and $A(0)\to4D$ at the centre.  Hence
$\Re\phi(\ii y_0+s)-g_0\le-c'(s^2-p^2)^2$, $g_0$ the common real part at the
saddles.  Put $b=B(0)$, $h=[N(\abs b+p+N^{-1/4})]^{-1/3}$, $l=p+h$, and
deform to $r=\ii y_0+s+\ii\tau(s)$,
$\tau(s)=\kappa\sgn(b)(s^2-p^2)/Q$, $Q=(s^2+p^2+h^2)^{1/2}$, with a small
fixed $\kappa$.  Then
$\Re\phi-g_0\le-c_1(s^2-p^2)^2(1+\abs b/Q)$ on the contour.  Let
\[
 I_k=\sqrt N\int e^{N\phi_\lambda(r)}a_N(\lambda,r)(r-\ii y_0)^k\dd r ,
 \qquad
 W_N=\sqrt Ne^{Ng_0}\times\begin{cases}h,& p/h\ \text{bounded},\\
   [Np(p+\abs b)]^{-1/2},& p/h\to\infty.\end{cases}
\]

\begin{lemma}[The first moment survives]\label{lem:first-moment}
Let $\lambda=(J,\tbar_j(J))$ approach a confluence point.  Then
$I_0=O(e^{-\eps N})$, $\int\abs{e^{N\phi}a_N(r-\ii y_0)^k}\abs{\dd r}=O_k(W_Nl^k)$
on the contour, and along every convergent subsequence $\abs{I_1}\gtrsim W_Nl$.
\end{lemma}

\begin{proof}
$I_0$ is the mean at its own zero.  If $p/h\to P<\infty$, pass to a
subsequence with $Nh^4\to c_4$, $Nbh^3\to c_3$, not both zero; after
$r=\ii y_0+hz$ the limiting phase is
$-c_4A_*(z^4/4-P^2z^2/2)+\ii c_3(z^3/3-P^2z)$.  If $c_4>0$, a purely
imaginary shift removes the cubic term and the integral becomes, up to a
constant, $F(u)=\int_\R e^{-D_0x^4+a_0x^2+\ii ux}\dd x$ with $D_0>0$.  Since
$I_0\to0$ the limit sits at a zero $u_0$ of $F$, and the first moment is a
non-zero multiple of $F'(u_0)$.  Integration by parts gives
$4D_0F'''+2a_0F'-uF=0$; multiplying by $F$ and integrating from $u_0\ge0$ to
$\infty$,
\[
  2D_0F'(u_0)^2=\int_{u_0}^\infty uF(u)^2\dd u>0 ,
\]
and negative $u_0$ follow by evenness.  If $c_4=0$ the limit is an Airy
integral, a non-zero multiple of $\Ai(-\abs{c_3}^{2/3}P^2)$, whose zeros
are simple.  If $p/h\to\infty$, then $Np^3(p+\abs b)\to\infty$, and the two
saddles contribute separate Gaussian integrals of width
$[Np(p+\abs b)]^{-1/2}=o(p)$; their sum is $I_0\to0$, so each has modulus
bounded below and $I_1/(pW_N)$ is essentially their difference, again
bounded below.
\end{proof}

\subsection{From the first-order term to all ranks}\label{sec:static-ranks}

Work on a subsequence along which Lemma~\ref{lem:random-amplitude},
Lemma~\ref{lem:amplitude-values} and Proposition~\ref{prop:bulk} converge
almost surely (Skorokhod), jointly with all cycle counts.  At a mean zero $t$
near a confluence, with centre $r_c=\ii y_0$, uniformly for bounded real
$v$,
\begin{equation}\label{eq:first-order}
\frac{\EE Z^*(J,t+v/N)}{e^{v\phi_t(r_c)}I_1}=v\phi_{tr}(r_c)+o(1),\qquad
\frac{Z^*(J,t+v/N)}{e^{v\phi_t(r_c)}I_1}=(V_N)_r(r_c)+v\phi_{tr}(r_c)V_N(r_c)+o(1),
\end{equation}
with derivatives in $v$.  Indeed the remaining factor is
$e^{v\phi_t}[1+v\phi_{tr}(r-r_c)+O(\abs{r-r_c}^2+1/N)]$, the constant term
is controlled by $I_0$ and the quadratic terms by $O(W_N(l^2+1/N))=o(W_Nl)$.
By reflection $I_1$ and $\phi_{tr}(r_c)$ are purely imaginary and the latter
is bounded away from $0$.  In particular the gaps of the mean near a
confluence, multiplied by $N$, tend to infinity.  At the limit point
$(\lambda_0,r_0)$ of the confluence, $V(\lambda_0,r_0)=e^{\Lcal(1/q)}>0$
and
\begin{equation}\label{eq:predicted-shift}
 -\frac{V_r(\lambda_0,r_0)}{V(\lambda_0,r_0)\,\phi_{tr}(\lambda_0,r_0)}
   =\Dcal\bigl(J_0,F_{J_0}(t_0)\bigr),
\end{equation}
because approaching from the positive-density region along
$r_-=\ii y_0\pm p$ one has $\log V(\lambda,r_-)=\Lcal(\beta)$ and
$\Im\phi_t(r_-)=-\pi F'_J$, and dividing both by the common signed real
displacement $\pm p$ gives the two sides.  The value does not depend on the
non-unique choice of $V$ off the stationary points.

The second identity in \eqref{eq:first-order} therefore changes sign on
both sides of the predicted shift \eqref{eq:predicted-shift}.  In the
positive-density region the same is obtained from
Proposition~\ref{prop:bulk}: at a mean zero
$e^{-\ii Nw}\EE B_N=\pm\ii\abs{\EE B_N}$, and after shifting by $v/N$ the
normalised real function tends to $\sin(vw_t-\Im\Lcal(\beta))$ up to sign,
which changes sign at $v=\Im\Lcal(\beta)/w_t=\Dcal$.  (The phase is not
reduced modulo $2\pi$.)  Hence for every rank, interior or confluent,
\[
  \text{there is a zero of } Z_H \text{ within } o(1/N)\text{ of }
  \tbar_j(J)+\Dcal(J,u_j)/N ,
\]
uniformly in $j$ and $J\in K$: otherwise pass to a failing subsequence of
$(J,u_j,\tbar_j)$ and of the case distinction of
Lemma~\ref{lem:first-moment}, and use the sign change at a fixed small
width.  The same subsequence argument shows that the gaps of the mean are
uniformly at least $c/N$.  Since $\Dcal$ is uniformly continuous and the
lattice step of $u$ is $1/N$, the predicted points keep their order and are
$c/(2N)$-separated.  At the end points of the circle, where the support
reaches $0$ or $\pi$, $\Dcal$ vanishes and the first mean angle is at
least $\pi/(2N)$ (because $Z_H$ is a positive combination of $\cos(kt)$,
$\abs k\le N$), so no predicted point leaves $(0,\pi)$.  The $N$ zeros found
are therefore distinct and are all the zeros; the rank of every zero is the
rank of its predicted point.  Interpolation and uniform continuity give the
convergence in $C(K\times[0,1])$ along the subsequence, and since every
subsequence has a further subsequence with the same limit law, the theorem
follows.

\subsection{The critical window}\label{sec:static-critical}

\begin{proof}[Proof of Proposition~\ref{prop:critical-window}]
At the critical centre the rotation $O$ is the identity and
$\phi(J,-t,-r)=\phi(J,t,r)$; at $t=0$, $\phi_{rr}=d(q\tanh J-1)$, and at the
centre $\phi_{rt}=-\ii B$.  With $t=N^{-3/4}u$ and $r=N^{-1/4}x$,
$N(\phi(J,t,r)-\phi(J,t,0))\to-Dx^4+A\gamma x^2-\ii Bux$, with domination
$C\exp(-cx^4+Cx^2+C\abs x)$ on the real contour.  Hence the normalised mean
$\mathscr M_N(\gamma,u)$ converges to $\Psi(\gamma,u)$ with all derivatives.
For real $\gamma$ all zeros of $\Psi$ are real (mean Lee--Yang property and
Hurwitz), simple (Lemma~\ref{lem:first-moment}), and there are infinitely
many positive ones ($\Psi$ is entire of order at most $4/3$ and tends to $0$
in both real directions).  This gives the first claim.  For monotonicity,
let $\Omega(a,v)=\int e^{-Dx^4+ax^2-\ii vx}\dd x$ and denote its positive
zeros by $v_j(a)$. Differentiation and integration by parts give
$\Omega_a=-\Omega_{vv}$ and $4D\Omega_{vvv}+2a\Omega_v-v\Omega=0$.
At a stationary point of $v_j$, $\Omega=\Omega_{vv}=0$, so differentiating
the latter identity in $v$ gives $4D\Omega_{vvvv}=v_j\Omega_v$.
Thus $v_j''=-\Omega_{aa}/\Omega_v=-v_j/(4D)<0$ by simplicity.
As $a\to-\infty$, substituting $x=y/\sqrt{-a}$ gives
$\sqrt{-a}\,\Omega(a,v)\to\sqrt\pi$ uniformly for bounded real $v$ by
Gaussian domination. Hence $v_j(a)\to+\infty$. Every stationary point
would be a strict maximum, which is incompatible with this left limit:
a positive derivative anywhere would force an earlier interior minimum.
Consequently $v_j'<0$ everywhere, and $u_j^*(\gamma)=v_j(A\gamma)/B$.

Symmetrise amplitudes and errors under $(t,r)\mapsto(-t,-r)$; then
$(V_N)_r(J,0,0)=0$ exactly, and along the subsequence
\[
 \frac{V_{rr}(J_c,0,0)}{2V(J_c,0,0)}=-\frac{12D}{dq}\Lcal'(1/q),
\]
obtained from Lemma~\ref{lem:amplitude-values} on the line $J=J_c$, $t\downarrow0$,
where $t=O(r^3)$ on the stationary curve and
$\beta=1/q+\phi_{rr}/(dq)=1/q-12Dr^2/(dq)+O(r^3)$.  Let $\mathscr S_N$ be
$\mathscr M_N$ with the mean replaced by the sample.  Inserting $x^2$ is
$\Psi_\gamma/A$, and $12D/(dqA)=2/(dq)$; hence
\[
  N^{1/2}\Bigl(\frac{\mathscr S_N(\gamma,u)}{V_N(J,t,0)}-\mathscr M_N(\gamma,u)\Bigr)
  \to-\frac{2}{dq}\Lcal'(1/q)\Psi_\gamma(\gamma,u)
\]
locally uniformly.  Near a simple zero, $(u_j^*)'=-\Psi_\gamma/\Psi_u$ gives
the displacement; the ranks agree by Theorem~\ref{thm:static}.
\end{proof}

\subsection{What the static theorem does not give}\label{sec:static-limits}

Theorem~\ref{thm:static} compares one sample with the mean polynomial with
an error $\op(1/N)$.  Two samples that differ by one switch are not
resolved by it: Section~\ref{sec:switch} shows that one switch moves a
low zero by an amount of order $(\log M)/(NM)$, far below $o(1/N)$.  The
theorem also does not distinguish two bases with the same adjacency
spectrum, since $\mu_\ell$ depends only on $\tr\NB^\ell$.  Irregular bases
in the positive-density region are not covered; at the principal edge they
are covered by Theorem~\ref{thm:stationary} at a fixed time.

\section{Stationary switching}\label{sec:stationary}

\subsection{The dynamics and the cycle process}\label{sec:stationary-cycles}

Let $G$ be finite, connected, simple, of minimum degree at least three, and
fix rates $r_e\ge0$.  Start from a uniform lift and let every base edge $e$
carry an independent Poisson clock of rate $Mr_e/2$.  When it rings, choose
two distinct rows $i\ne j$ uniformly and exchange their images,
$\sigma_e\leftarrow\sigma_e\circ(i\,j)$; in the lift, the two edges over $e$
starting at $(u,i)$ and $(u,j)$ exchange their endpoints.  This is the
\emph{switch} of \cite[\S13.3]{watanabe2026firstcover}.  A given pair of
rows is switched at rate $r_e/(M-1)$, and a given edge of the lift takes
part in a switch at rate $r_e$.  We write $H_M(s)$ for the lift at time $s$.
Since every move is an involution and the rates do not depend on the state,
the process is stationary and reversible with respect to the uniform law.
Time measures rewiring, not any spin dynamics.  For a cycle type $c$ put
\begin{equation}\label{eq:Rc}
   R_c=\sum_{e}m_e(c)\,r_e .
\end{equation}

\begin{proposition}[Cycle process]\label{prop:cycle-process}
Fix a finite set $\mathcal C$ of cycle types and $T_M=o(M)$.  The law of the
path $(W_c(H_M(s)))_{c\in\mathcal C,\ 0\le s\le T_M}$ is within $o(1)$ in
total variation of the law of independent stationary immigration--death
processes $(Y_c(s))$, where $Y_c(0)\sim\Pois(\gamma_c)$, and
\[
  Y_c\to Y_c+1\ \text{at rate}\ \gamma_cR_c,\qquad
  Y_c\to Y_c-1\ \text{at rate}\ Y_cR_c .
\]
If $R_c=0$ the process is constant.
\end{proposition}

The Poisson birth--and--death description of cycle counts under a
transposition dynamics is due to Ganguly and Pal
\cite[Definition~3, Theorem~1]{gangulyPal2014transposition}.  In their model
the regular multigraph is built from several permutations and the
\emph{same} transposition multiplies all of them, and the limit is a field
indexed jointly by the size and the time.  Here the base is an arbitrary
simple graph of minimum degree three, each base edge has its own clock and
its own transpositions, and the death rate $R_c$ records which base edges the
cycle uses. This dependence appears in the covariance of the limiting
displacement in Corollary~\ref{cor:increments}. For the evolution of cycle
counts as the number of vertices grows see Johnson and Pal
\cite{johnsonPal2014cycles}; for switchings as a tool for Poisson
approximation of cycle counts see Johnson \cite{johnson2015exchangeable}.
We include the proof for the per-edge model.

\begin{proof}
By Lemma~\ref{lem:poisson-cycles} the initial vector is close to independent
Poisson.  Let $W=\sum_{c\in\mathcal C}W_c$; its second moment is bounded and
the expected number of pairs of distinct overlapping cycles in $\mathcal C$
is $O(M^{-1})$.  In a switch call the two removed edges \emph{old} and the
two added edges \emph{new}.  A \emph{death mark} is a pair (cycle of
$\mathcal C$, old edge on it); a \emph{birth mark} is a pair (cycle after the
switch, new edge on it).  Let $D$ and $A$ be their numbers; both are
bounded because a given edge lies on a bounded number of cycles of length at
most $\max\ell(c)$.

\emph{Switches with two marks are rare.}  The stationary expected rate of
switches with $D\ge2$ is $O(M^{-1})$: if the two marks have different old
edges, the switch is determined by them and the rate is $O(W^2/M)$; if they
share an old edge the two cycles overlap.  By reversibility the same holds
for $A\ge2$.  Also the rate of switches with $D\ge1$ and $A=1$ is $O(W/M)$:
fix the dying cycle and its old edge; the new edge of the born cycle shares
an end with that old edge, the rest of the born cycle existed before, and
there are boundedly many short paths from the shared end, each fixing the
partner row.  Hence $\EE\,\mathrm{rate}\{D+A\ge2\}=O(M^{-1})$.

\emph{Birth and death rates.}  Let $d_c(H)$ (resp.\ $b_c(H)$) be the rate of
switches with exactly one mark, which is a death (resp.\ birth) mark of type
$c$.  The total rate of death marks of type $c$, with multiplicity, is
exactly $W_cR_c$; hence $0\le W_cR_c-d_c$ and
$\EE\abs{W_cR_c-d_c}=O(M^{-1})$.  Reversal exchanges births and deaths, so
$\EE b_c=\EE d_c=\gamma_cR_c+O(M^{-1})$.  There is also a pathwise upper
bound: start a word of type $c$ at a new edge in reference direction; there
are $m_e(c)/k_c$ such words starting with $e$; choosing the row of the new
edge determines the rest of the cycle by lifting the remaining path
backwards, hence the partner row.  So
$b_c(H)\le\sum_e\frac{m_e(c)}{k_c}M\frac{r_e}{M-1}=\frac{M}{M-1}\gamma_cR_c$,
and with the mean, $\EE\abs{b_c-\gamma_cR_c}=O(M^{-1})$.

\emph{Coupling.}  Couple the initial vectors in total variation.  While they
agree, run the one-mark switches of each type $c$ and the corresponding
moves of the immigration--death process simultaneously at the smaller of the
two rates (thinning the switches of that kind by a common ratio), and run
the rest separately; switches without marks move only the lift.  Decouple at
the first switch with two or more marks or at the first unilateral move.  The
lift keeps its rates, the comparison process keeps its rates, and no two
coordinates jump together. In addition to the $o(1)$ probability of an
initial mismatch, the probability of decoupling by $T_M$ is bounded by
the expected time integral over $[0,T_M]$ of
\[
 \mathrm{rate}\{D+A\ge2\}+\sum_{c\in\mathcal C}\bigl(\abs{d_c-W_cR_c}+\abs{b_c-\gamma_cR_c}\bigr),
\]
which is $O(T_M/M)=o(1)$ by stationarity.
\end{proof}

\subsection{Statement}\label{sec:stationary-statement}

Let the couplings $J=(J_e)$ range over a compact subset $K$ of the
high-temperature region \eqref{eq:high-temp}, and use the weights
\eqref{eq:edge-weights}--\eqref{eq:cycle-weights}.  Let $t_j(H,J)$ be the
$j$-th half-angle of $P_H$ and $\tbar_{j,M}(J)$ that of $\EE P_H$.

\begin{maintheorem}[Stationary switching]\label{thm:stationary}
Fix $T>0$ and $j_0\ge1$.  On a common probability space with independent
stationary immigration--death processes $(Y_c)$ as in
Proposition~\ref{prop:cycle-process}, for all cycle types,
\[
 \sup_{0\le s\le T}\ \sup_{J\in K}\ \max_{j\le j_0}
 \Bigl|N\bigl\{t_j(H_M(s),J)-\tbar_{j,M}(J)\bigr\}-D_J(s)\Bigr|\tocP0,
\]
\begin{equation}\label{eq:DJs}
 D_J(s)=\sum_c\Bigl\{w_c(J)\bigl(Y_c(s)-\gamma_c\bigr)
   +\gamma_c\bigl(w_c(J)-G_c(J)b_c(J)\bigr)\Bigr\}.
\end{equation}
The deterministic series converges absolutely.  In particular the process
converges in law in the Skorokhod $J_1$ topology with values in
$C(K)^{j_0}$.
\end{maintheorem}

The limit does not depend on the rank: all fixed ranks see the same
displacement.  It depends on the couplings only through the weights
$w_c(J)$ and $G_cb_c$, and on the rates only through the law of $(Y_c)$.

\begin{corollary}[Increments]\label{cor:increments}
Put $X_J(s)=\sum_cw_c(J)(Y_c(s)-\gamma_c)$.  For finitely many times,
couplings in $K$ and fixed ranks, jointly,
\[
  N\bigl\{t_j(H_M(s),J)-t_j(H_M(0),J)\bigr\}\todist X_J(s)-X_J(0).
\]
For a $d$-regular base with uniform $J$ and $q\tanh J<1$,
$X_J=k(J)\sum_\ell\frac{\ell q}{q^\ell+1}(Z_\ell-\mu_\ell)$ and
\[
 \Cov\bigl(X_J(s),X_J(s+\tau)\bigr)=k(J)^2\sum_c\gamma_c
   \Bigl(\frac{\ell(c)q}{q^{\ell(c)}+1}\Bigr)^2e^{-R_c\abs\tau}.
\]
\end{corollary}

\begin{proof}
The first claim is Theorem~\ref{thm:stationary} at two times.  For the
covariance, $\EE[Y_c(s+\tau)\mid Y_c(s)]=\gamma_c+(Y_c(s)-\gamma_c)e^{-R_c\tau}$
and $\Var Y_c=\gamma_c$; use Lemma~\ref{lem:edge-weights}.  This is a
covariance of the limit, not a statement about second moments at finite
$M$.
\end{proof}

\begin{corollary}[Typical Airy constant]\label{cor:typical-airy}
Under the assumptions of Theorem~\ref{thm:stationary}, for fixed $j$,
$M^{2/3}(t_j(H)-t_*)$ and $M^{2/3}(\tbar_{j,M}-t_*)$ have the same limit in
probability, namely $\zeta_j(3B_*)^{1/3}/L$ in the notation of
Proposition~\ref{prop:mean-edge}.
\end{corollary}

\begin{proof}
At time zero Theorem~\ref{thm:stationary} gives
$M^{2/3}(t_j-\tbar_{j,M})=\Op(M^{-1/3})$.
Apply Proposition~\ref{prop:mean-edge}. For a comparison with
Corollary~\ref{cor:edge-static}, multiply both limits by $n^{2/3}$.
\end{proof}

For a regular base with uniform coupling the static theorem also holds at
finitely many times simultaneously: Theorem~\ref{thm:static},
Corollary~\ref{cor:edge-static} and Proposition~\ref{prop:critical-window}
hold jointly at times $s_1,\dots,s_m$ with $Z_\ell$ replaced by
$Z_\ell(s_i)=\sum_{\ell(c)=\ell}Y_c(s_i)$.  Indeed in each one-time limit the
displacement is an almost sure function of the cycle counts of that time,
and Proposition~\ref{prop:cycle-process} identifies the joint law of the
cycle counts.  This finite-dimensional statement is not a path statement.

\subsection{Proof of Theorem~\ref{thm:stationary}}\label{sec:stationary-proof}

\paragraph{Vertex forms at the edge.}
Fix real couplings $J$ in the high-temperature region, let $t_*$ be the
principal edge and $\delta=t-t_*$.  At $t_*$ let $\pi_x$ be the vertex
beliefs, $\xi_x$ the standardised spin with $\mathcal E_x\xi_x=0$,
$\xi_x^2=1-2\ii s_x\xi_x$, $\abs{s_x}<1$, and
$t_{xe}=\sqrt{p_{xe}/(1-p_{xe})}$ with $p_{xe}>0$, $\sum_{e\ni x}p_{xe}=1$, so
that $t_{xe}t_{ye}=\beta_e$ for $e=\{x,y\}$.  The vertex form
$T_x(\delta)=\mathcal E_xe^{\ii\delta\sigma_x}\prod_{e\ni x}(x_e+t_{xe}\xi_xy_e)$,
contracted along the lift, gives the function
\[
 \widehat Z_H(\delta)=\mathcal Z_*^{-M} Z_H(t_*+\delta)
   =\mathcal Z_*^{-M} e^{-\ii N(t_*+\delta)}
      P_H(e^{2\ii(t_*+\delta)})
\]
by Lemma~\ref{lem:oc-exact}. Here $\mathcal Z_*$ is the fixed Bethe
factor per sheet at the edge. The phase in the last expression is
already included in $Z_H$ as defined in Section~\ref{sec:setting-angles}.
The one- and two-configuration means are the spherical
integrals \eqref{eq:spherical} with $k=1$ and $k=3$.

\emph{The maximiser in two configurations.} At $\delta=0$ the vertex
forms are $T_{p_x,s_x}$ with $\abs{s_x}<1$, in the notation of
Appendix~\ref{app:oc-vertex}. No common coupling is needed: the two factors are only ever bounded
separately, the first through its two end forms and the second through
Lemma~\ref{lem:oc-vertex}\ref{it:O-bound}.  Lemma~\ref{lem:two-config-max} gives
$\abs{\mathcal T_x}\le1$ for unit inputs at $\delta=\delta'=0$, with equality
only at the centre; this is the uniqueness of the maximiser used in
Lemma~\ref{lem:localisation} and in Appendix~\ref{app:moments}.  It is a
statement at real couplings and fields; the strict inequality away from
the centre, with a margin, persists on sufficiently small complex
neighbourhoods by continuity and compactness, which is how it enters
Lemma~\ref{lem:localisation}.

\paragraph{Transverse elimination.}
In one configuration, split the real coordinates into the axis $x\chi$
along the positive edge vector $\chi$ and transverse coordinates $Y$; at the
origin $\Re f_{YY}<0$, $f_{xY}=0$, $f_{xx}=0$, where $f=\sum_x\log T_x$.
Solving $f_Y=0$ gives
\begin{equation}\label{eq:edge-phase}
  \phi(x,\delta)=\phi(0,\delta)-\ii B_*x^3+\ii L\delta x
   +O(\abs x^4+\abs\delta\abs x^2+\abs\delta^2\abs x),\qquad B_*,L>0,
\end{equation}
with $\phi(-\bar x,\delta)=\overline{\phi(x,\delta)}$ for real parameters.
In two configurations add on every edge a mixed coordinate $\zeta$ in front
of $\hat v\otimes\hat v'$ ($\hat v$ the dual basis vector).  At $\zeta=0$ the
phase is $\phi+\phi'$; the first-order coefficient in $\zeta$ is the product
of the two one-configuration ratios $(1+z\tilde z)\partial_zf$, hence
divisible by $\phi_x\phi'_{x'}$.  At the common real centre the mixed
quadratic form has off-diagonal entries $(t_{xe}t_{xf})^2$ and zero
diagonal; since $p_{xe}+p_{xf}<1$ (minimum degree three) these are in
$(0,1)$, and the mixed real part is negative definite: the largest
eigenvalue of each vertex block is below one exactly because of this
condition, also for two different real couplings
(Lemma~\ref{lem:app-mixed}\ref{it:app-negdef}).  Therefore the
two-configuration stationary value is
\begin{equation}\label{eq:two-config-phase}
  \Phi=\phi+\phi'+(\phi_x\phi'_{x'})^2H,\qquad H\ \text{bounded holomorphic}.
\end{equation}
The real parameters extend holomorphically.  The contours are the axis rays
$x=a-\ii\eta_0\abs a$, $\abs a\le r_0$; with $u=M^{2/3}\delta$ in a complex
compact set $\abs u\le R_0$ and $x=M^{-1/3}v$, \eqref{eq:edge-phase} gives,
for $r_0$ small,
\begin{equation}\label{eq:axis-bound}
 \Re M\bigl(\phi(x,\delta)-\phi(0,\delta)\bigr)\le-c\abs v^3+C(\abs v+1),
 \qquad
 \abs{\phi_x(x,\delta)}\le CM^{-2/3}(1+\abs v^2):
\end{equation}
on the rays $\Re(-\ii x^3)=-(3\eta_0-\eta_0^3)\abs a^3$, the term
$\ii L\delta x$ contributes at most $C\abs v$ after multiplication by $M$, and
the remainder of \eqref{eq:edge-phase} contributes at most
$Cr_0\abs v^3+C(\abs v+1)$; the second bound is
$\phi_x=-3\ii B_*x^2+\ii L\delta+O(\abs x^3+\abs\delta\abs x+\abs\delta^2)$.
The constants $c,C,r_0$ are uniform for couplings in a small complex
neighbourhood of a point of $K$.  The last term of
\eqref{eq:two-config-phase} does not spoil this bound, and it is negligible:

\begin{lemma}[Interpolated axis phase]\label{lem:interp-decay}
Let $E$ be the last term of \eqref{eq:two-config-phase}, or more generally
any holomorphic function with $\abs E\le C\abs{\phi_x\phi'_{x'}}^2$ on the
neighbourhood; put $x=M^{-1/3}v$, $x'=M^{-1/3}v'$ on the
rays, $r=\max(\abs v,\abs{v'})$, and
$\Phi_0=\phi(0,\delta)+\phi'(0,\delta')$.  If $r_0$ is small enough, then for
all $0\le\lambda\le1$ and all $x,x'$ on the rays,
\[
 \Re\Bigl(M(\phi+\phi'-\Phi_0)+\lambda ME\Bigr)\le-\tfrac c2r^3+C(r+1),
\]
and for every amplitude $A$ bounded on the rays,
\[
 \iint\Bigl|e^{M(\phi+\phi'+E-\Phi_0)}-e^{M(\phi+\phi'-\Phi_0)}\Bigr|\,
 \abs A\,\abs{\dd v}\,\abs{\dd v'}\le CM^{-5/3}\sup\abs A .
\]
\end{lemma}

\begin{proof}
By \eqref{eq:axis-bound} for both axes and $\abs E\le C\abs{\phi_x\phi'_{x'}}^2$,
\[
 M\abs E\le CM\cdot M^{-8/3}(1+\abs v^2)^2(1+\abs{v'}^2)^2
 \le CM^{-5/3}(1+r^8).
\]
Since $r\le r_0M^{1/3}$ (up to the factor $\abs{1-\ii\eta_0}$), 
$M^{-5/3}r^8=r^3(rM^{-1/3})^5\le Cr_0^5r^3$, so
$M\abs E\le CM^{-5/3}+Cr_0^5r^3$.  Adding \eqref{eq:axis-bound} for the
two axes and using $\abs v^3+\abs{v'}^3\ge r^3$,
\[
 \Re\Bigl(M(\phi+\phi'-\Phi_0)+\lambda ME\Bigr)
 \le-cr^3+2C(r+1)+CM^{-5/3}+Cr_0^5r^3,
\]
which is the first claim once $Cr_0^5\le c/2$.  For the second write the
difference as
\[
 \int_0^1ME\,e^{M(\phi+\phi'-\Phi_0)+\lambda ME}\dd\lambda ;
\]
the
first claim and the first bound on $M\abs E$ bound it by
$CM^{-5/3}(1+r^8)e^{-cr^3/2+C(r+1)}$, which is integrable in $(v,v')$.
\end{proof}

The point of the interpolation is that $E$ need not be uniformly small on
the whole contour ($M\abs E$ is of order $r_0^5r^3$ at $\abs x\sim r_0$); it
is dominated by the cubic decay instead.  With the normalisation of
$I_M\otimes I'_M$ (one factor $M^{1/3}$ per axis, cancelled by
$\dd x\dd x'=M^{-2/3}\dd v\dd v'$), replacing $e^{M\Phi(W_*)}$ by
$e^{M(\phi+\phi')}$ on the product of the axis contours costs $O(M^{-5/3})$,
uniformly for $\abs u,\abs{u'}\le R_0$.  The parts of the real axes with
$\abs a>r_0$ and the walls at $\abs a=r_0$ of the contour deformation (of
either axis, the other being real or on its rays) are exponentially small by
Lemma~\ref{lem:oc-two-walls}, the two-configuration analogue of
Lemma~\ref{lem:oc-contour} with Lemma~\ref{lem:two-config-max} in place of
the one-configuration inequality; at the ends of the rays the first
bound of Lemma~\ref{lem:interp-decay} with $r\asymp r_0M^{1/3}$ gives
$e^{-cr_0^3M}$.

\paragraph{Prescribed cycles and two configurations.}
Put $F_M(u)=M^{-1/6}e^{-M\phi(0,\delta)}\widehat Z_H(\delta)$, $A_M=\EE F_M$, and
$I_M[Q](u)=M^{1/3}\int e^{M(\phi(x,\delta)-\phi(0,\delta))}a(x,\delta)Q(x,\delta)\dd x$
on the tilted contour, with $a$ the transverse Gaussian factor (holomorphic,
non-zero at the origin). Throughout the two-configuration formulas,
$F'_M(u')$, $I'_M$ and $b'_c(x')$ refer to the second coupling $J'$
on the same lift. Derivatives of the mean, such as $A'_M(u)$, are
taken in $u$.

On the stationary curve $\delta=d(x)=3B_*x^2/L+O(x^3)$
write $\beta_e(x)$ and $b_c(x)=\prod_{e\in c}\beta_e(x)$.  With
$P_\nu(W)=\prod_c(W_c)_{\nu_c}$ (falling factorials),
\begin{equation}\label{eq:edge-moments}
\begin{aligned}
 A_M(u)&=I_M[1](u)+O(M^{-1}),\\
 \EE[F_M(u)P_\nu(W)]&=I_M[Q_\nu](u)+O(M^{-1}),\qquad
   Q_\nu|=\textstyle\prod_c\{\gamma_c(1+b_c(x))\}^{\nu_c},\\
 \EE[F_M(u)F'_M(u')]&=(I_M\otimes I'_M)[Q_2](u,u')+O(M^{-1}),\qquad
   Q_2|=\mathcal K(x,x')=\exp\textstyle\sum_c\gamma_cb_c(x)b'_c(x'),
\end{aligned}
\end{equation}
where $Q|$ is the restriction to the stationary curves.  The amplitudes
$Q_\nu,Q_2$ are holomorphic and independent of $M$ on a fixed neighbourhood
$\{\abs x,\abs\delta<\rho\}$ of the centre (a product of two such in two
configurations, with complex couplings near two real points of $K$); the
restrictions are identified on the whole disc $\abs x<\rho_1$ on which the
curve is defined and are differentiated only afterwards; the errors are
absolute and uniform for $u,u'$ in compact sets.  The second and third lines
are proved in Appendix~\ref{app:moments}
(Proposition~\ref{prop:app-moments}); we summarise the mechanism.  At a
stationary point (a critical point of $f$ in all coordinates) replacing a
leg $v$ by its dual $\hat v$ multiplies the spin weight by $h_{xe}$ times
the standardised spin of the tilted vertex belief, with
$h_{xe}h_{ye}=\beta_e(x)$ (Lemma~\ref{lem:app-legs}).  A cycle prescribed
in the lift is contracted directly; inserting
$I=v\tilde v^{\mathsf T}+\hat v\hat{\tilde v}^{\mathsf T}$ on its edges leaves
only the all-plain and the all-dual terms, $1+b_c(x)$
(Lemma~\ref{lem:app-cycle}), while overlapping families have expected
number $O(M^{-1})$.  In two configurations, on the product of the
stationary curves, the transverse Hessian is block diagonal and only the
mixed Gaussian remains, with exponent
$-\sum_{e=xy}y_{xe}y_{ye}+\sum_x\sum_{e<f}\ell_{xe}\ell_{xf}y_{xe}y_{xf}$,
$\ell_{xe}=h_{xe}h'_{xe}$; with the normalisation $\dd^2y/\pi$ coming from
the Fubini--Study densities, the Gaussian integral is $\det(I-RS)^{-1/2}$
with $R$ the half-edge reversal, and $\tr(RS)^k=\tr(\NB D)^k$ with
$D=\diag(\beta_e(x)\beta'_e(x'))$ gives $\mathcal K$
(Lemma~\ref{lem:app-mixed}).  The remainder $O(M^{-1})$ is the error of the
transverse Laplace method, which we now state with the uniformity used
later.

\begin{lemma}[Transverse integration]\label{lem:transverse}
Let $W$ be all coordinates other than the axes (transverse and, in two
configurations, mixed), and $W_*$ the critical point of $\Phi$ in $W$ at
fixed axes and fields.  There are $0<r'<r$ and $C$, uniform for $J$ in a compact
subset of \eqref{eq:high-temp}, such that for complex axes and fields of
modulus at most $r'$ and every $q$ holomorphic and bounded by $\|q\|_r$ on the
polydisc $U_r$ of radius $r$ around the centre,
\[
  \int\chi\,e^{M\Phi}\mu\,q\dd W=G_M\,e^{M\Phi(W_*)}\bigl\{q(W_*)+R_q\bigr\}
  +O\bigl(e^{-cM}\|q\|_r\,\abs{G_Me^{M\Phi(W_*)}}\bigr),
  \qquad \abs{R_q}\le CM^{-1}\|q\|_r ,
\]
where $\chi$ is a cut-off equal to one near the centre, $\mu$ the density,
and
\[
 G_M=\mu(W_*)\det(-M\Phi_{WW}(W_*)/2\pi)^{-1/2}.
\]  Both $G_Me^{M\Phi(W_*)}$
and $R_q$ are holomorphic in the axes and fields.
\end{lemma}

\begin{proof}
Choose the transverse box inside $U_{r/2}$ and take $r'$ sufficiently
small that its shifts by $W_*$ stay strictly inside $U_r$.
Shift the real transverse box to $W_*+s$, $s$ real; the walls are
exponentially small as explained above, and so is the region where the
cut-off differs from a fixed cut-off in $s$.  On the box put
$H=-\Phi_{WW}(W_*)$. Its real part is uniformly positive definite, so
$\Re(\Phi(W_*+s)-\Phi(W_*))\le-c\abs s^2$ on a sufficiently small box.
With $z=\sqrt M s$, the region $\abs z>M^{1/12}$ gives an exponentially
small Gaussian tail in $M^{1/6}$. On the remaining ball the integrand
after removing the value of the exponential at the critical point is
\[
 e^{-z^{\mathsf T}Hz/2}
 \left[(\mu q)(W_*)+M^{-1/2}P_q(z)
       +O\bigl(M^{-1}(1+\abs z^6)\|q\|_r\bigr)\right].
\]
Here $P_q$ is the linear term of the amplitude plus its constant term
times the cubic term of the phase. The uniform error follows from Taylor's
formula, $M^{-1/2}\abs z^3\le M^{-1/4}$ and Cauchy's estimates on the
smaller box. The odd polynomial integrates to zero. The Gaussian integral
gives the branch of the determinant continued from real positive definite
matrices. The shifted integral with fixed cut-off is holomorphic in the
parameters, as is its remainder after division by the nonzero leading
factor. The wall and cut-off errors are kept separate.
\end{proof}

Integrating the axes afterwards, the remainder $R_q$ contributes
$O(M^{-1}\|q\|_r)$ to $I_M[\cdot]$ and to the two-configuration analogue,
by the bound $-c\abs v^3+C\abs v$ on the real part of the axis exponent.
This gives the $O(M^{-1})$ in \eqref{eq:edge-moments}.

\paragraph{One switch inside the integral.}
Let $L_M$ be the generator of the switching dynamics and
$\mathscr E_M(F,G)=-\EE[F\,L_MG]$ its complex bilinear Dirichlet form.  Then
\begin{equation}\label{eq:dirichlet}
 \mathscr E_M(F_M(u),F'_M(u'))=(I_M\otimes I'_M)[Q_{\mathscr E}](u,u')+O(M^{-1}),
 \qquad Q_{\mathscr E}|=\mathcal K(x,x')\sum_c\gamma_cR_cb_c(x)b'_c(x').
\end{equation}
Here, too, $Q_{\mathscr E}$ is a holomorphic amplitude independent of $M$, and the
error is absolute.  The proof is in Appendix~\ref{app:moments}
(Proposition~\ref{prop:app-moments}\ref{it:app-dirichlet}); the mechanism is
as follows.  To switch two rows in the second configuration only, exchange
the second index of the two copies of the input $X_e$ at the tail of $e$.
Writing the tail form as $\sum_{a,b}A_{ab}(X_e)_{ab}$, the difference of the
two-sheet factor before and after is
\[
  \mathcal T^2-\sum A_{ab}A_{cd}(X_e)_{ad}(X_e)_{cb}=2\det X_e\det A ,
\]
so that, exactly, $\mathscr E_M(F_M,F'_M)$ is the two-configuration integral
with insertion
\[
 \sum_e Mr_e\det X_e\det A/\mathcal T^2
\]
since the rate $Mr_e/2$ multiplies the factor $2$.  With $\det X_e=\zeta_e/(1+\zeta_e\tilde\zeta_e)$ and
$A$ of rank at most one when all mixed coordinates vanish,
$\det X_e\det A/\mathcal T^2$ is of second order in the mixed coordinates;
on the stationary curves its quadratic part is
$\zeta_{xe}\sum_{f\ni x,f\ne e}\ell_{xe}\ell_{xf}\zeta_{xf}$ ($x$ the tail),
and off the curves its value and gradient at the transverse critical point
are $O(\abs{\phi_x\phi'_{x'}}^2)$ and $O(\abs{\phi_x\phi'_{x'}})$.  The
quadratic part is the derivative of the mixed Gaussian exponent with respect
to $\ell_{xe}\mapsto e^v\ell_{xe}$ at $v=0$, which multiplies every closed
walk in the trace series by $e^v$ to the number of its traversals of $e$;
multiplying by $r_e$ and summing gives \eqref{eq:dirichlet}.

\paragraph{The first-order term at the mean zeros.}
By \eqref{eq:edge-phase},
\[
 A_M(u)\to A_\infty(u)=a(0,0)\int_\Gamma e^{-\ii B_*v^3+\ii Luv}\dd v,
\]
a non-zero multiple of
$\Ai(-Lu/(3B_*)^{1/3})$. The normalisation of $A_M$ here uses the
transverse stationary value $\phi(0,\delta)$, whereas $A_M^{\rm edge}$
in Appendix~\ref{app:oc-mean-edge} uses the value at the origin
before transverse elimination. At $x=0$ the transverse critical point is $O(\delta)$ from
the origin, so the two phase values differ by $O(\delta^2)$.
The ratio of normalising factors is therefore $\exp(O(M\delta^2))=
1+O(M^{-1/3})$ on compact $u$-sets. The zeros agree exactly.
Write $a_{j,M}=M^{2/3}(\tbar_{j,M}-t_*)$ for the zero of $A_M$
near the simple zero $a_j$ of $A_\infty$. It continues holomorphically
in $J$. Define
\begin{equation}\label{eq:linear-functionals}
\begin{gathered}
  D_{0,M}=\frac{F_M(0)}{A_M(0)},\qquad
  D_{j,M}=-\frac{nM^{1/3}F_M(a_{j,M})}{A'_M(a_{j,M})},\\
  \Lambda_0Q=Q(0,0),\qquad \Lambda_jQ=-\frac{n}{\ii L}\partial_xQ(x,d(x))\big|_{x=0}.
\end{gathered}
\end{equation}
At a mean zero the constant term of $I_M[Q]$ is $I_M[1](a_{j,M})=O(M^{-1})$,
while $M^{1/3}I_M[x](a_{j,M})\to A'_\infty(a_j)/(\ii L)$; so $\Lambda_j$ is
the limit action of $D_{j,M}$ on \eqref{eq:edge-moments} and
\eqref{eq:dirichlet}, in each configuration separately; the parts of an
amplitude vanishing on the stationary curve contribute $O(M^{-1})$ by an
integration by parts in the axis (Lemma~\ref{lem:app-evaluation}).

\paragraph{Identification with a Poisson product.}
Let
\[
  \mathcal W(x,J)=\exp\sum_c\bigl\{Y_c\log(1+b_c(x))-\gamma_cb_c(x)\bigr\}.
\]
For the immigration--death process, with Dirichlet form $\mathscr E$, the
Poisson generating function gives
\begin{gather*}
 \EE[\mathcal W\,P_\nu(Y)]=Q_\nu|,\qquad
 \EE[\mathcal W(x)\mathcal W(x')]=\mathcal K(x,x'),\\
 \mathscr E(\mathcal W(x),\mathcal W(x'))=\mathcal K(x,x')\sum_c\gamma_cR_cb_c(x)b'_c(x').
\end{gather*}
Hence, with $f_M$ any of $F_M(u),D_{0,M},D_{j,M}$ and $f$ the corresponding
$A_\infty(u)\mathcal W(0)$, $\mathcal W(0)$,
$-\frac n{\ii L}\partial_x\mathcal W(0)$, we have
$\EE[f_MP_\nu(W)]\to\EE[fP_\nu(Y)]$, $\EE\abs{f_M}^2\to\EE\abs f^2$ and
$\mathscr E_M(f_M,\bar f_M)\to\mathscr E(f,\bar f)$ (for the last two use
conjugate parameters in the second configuration).

\paragraph{From moments to paths.}
Let $\|f\|_1^2=\EE\abs f^2+\mathscr E(f,\bar f)$ and $\|\cdot\|_{1,M}$ its
finite-$M$ analogue.  We give details of the uniform approximation, since the number of
switches observed later need not stay bounded.

\emph{Energy convergence.} For every polynomial $p$ in finitely many
cycle counts,
\[
 \|f_M-p(W)\|_{1,M}^2\longrightarrow\|f-p(Y)\|_1^2 .
\]
The mean-square part follows from the mixed moments above. For the energy
let $L_M^{(1)}$ retain only switches with at most one mark among the
chosen cycle types. Reversal interchanges the two kinds of marks, so the
restriction is symmetric. Its action on $p$ differs in $L^2$ by $o(1)$
from the Poisson generator applied to $p$ and evaluated at $W$: each
rate error tends to zero in $L^1$ by Proposition~\ref{prop:cycle-process}
and is bounded by $C(1+\sum W_c)$. Interpolation and the bounded moments
of every fixed order give the assertion also after multiplication by
polynomial differences. Integration against $f_M$ thus gives the desired
cross term by the mixed moment limits. For the omitted switches the
total rate $B_M\le CM$ has expectation $O(M^{-1})$, so
$\EE B_M^{3/2}=O(M^{-1/2})$. A switch changes the chosen counts by a
bounded amount. H\"older's inequality bounds the omitted energy of $p$
by $C\|B_M\|_{3/2}\|(1+\sum W_c)^{2\deg p}\|_3=o(1)$. Cauchy--Schwarz
and bounded total energy of $f_M$ control the omitted cross term. These
arguments are uniform on smaller complex parameter charts for each
fixed polynomial with holomorphic coefficients.

\emph{Choice of polynomials.} On a slightly enlarged chart,
$\sum_c\gamma_c(1+R_c)|b_c(x)|^2$ has exponentially small length tails:
the squared edge weights give a non-backtracking matrix of spectral
radius strictly below one at the real centre, by
Lemma~\ref{lem:edge-weights}, and the strict inequality persists on
shrinking the chart. The trace formula for closed walks gives the bound
also with any fixed polynomial in the length. For a finite product use
the expansion in $z$ of
\[
 \prod_{\ell(c)\le m}e^{-\gamma_c z b_c(x)}
             (1+z b_c(x))^{Y_c}.
\]
Its Taylor coefficients are polynomials in the counts. On $|z|\le2$
the squared $L^2$ norm is $A=\exp\sum_{\ell(c)\le m}\gamma_c|zb_c(x)|^2$,
and the energy is $A$ times
$\sum_{\ell(c)\le m}\gamma_cR_c|zb_c(x)|^2$, by the add-one difference.
The products are Cauchy in $\|\cdot\|_1$ by the same identities for cross
terms (only common factors contribute). Truncating the product and then
its Taylor series at $z=1$ gives uniform polynomial approximants.
Cauchy's formula in $x$ gives the same conclusion for the derivative
defining the limit of $D_{j,M}$. Thus the approximants work simultaneously
for finitely many ranks and the functions $F_M(u)$ on compact $u$-sets.

\emph{Time and parameter suprema.} For the stationary reversible chains here and
the functions used below,
\begin{equation}\label{eq:path-bound}
  \EE\sup_{0\le s\le T}\abs{g(H_s)}^2\le C\bigl\{\EE\abs g^2+T\,\mathscr E(g,\bar g)\bigr\}.
\end{equation}
Indeed, for the finite chains and for cylinder polynomials of the limiting
process let $M^+,M^-$ be the compensated forward and reversed martingales
on $[0,T]$. At deterministic times,
\[
 2(g(H_s)-g(H_0))=M^+_s-(M^-_T-M^-_{T-s}).
\]
The compensators cancel in the difference and each terminal second
moment is $2T\,\mathscr E(g,\bar g)$. Apply Doob's inequality on a
countable dense set including the endpoints, then use right continuity.
For the limiting functions take the uniform-in-time $L^2$ completion
of the cylinder approximations, using the resulting c\`adl\`ag versions.

For a smaller compact parameter set $K'$ inside a bounded chart $V$,
the submean inequality gives
\[
 \EE\sup_{\theta\in K',\,s\le T}|g_\theta(H_s)|^2
 \le C_{K',V}\int_V\EE\sup_{s\le T}|g_\theta(H_s)|^2\,d\theta .
\]
Apply this first to polynomial differences and to the finite-chain
errors on charts with compact closure in the domain of convergence.
Cover the parameter compacta by finitely many such charts. For any
prescribed precision the same finite list of polynomials now approximates
both families with arbitrarily small probability of failure, for all
large $M$. Couple their union of cycle types by
Proposition~\ref{prop:cycle-process}. On agreement of the paths the
polynomials agree at every parameter and time. Taking successively
finer precisions and increasing the threshold on $M$ at each stage
gives the asserted coupling. One may use a single family $Y$ throughout
by sampling each lift path conditionally on the coupled finite set of
$Y$-paths.

Finally, the centred sum of $(Y_c-\gamma_c)\log(1+b_c(0))$ has summable
squared form norms by the same length bound and orthogonality, and the
deterministic correction $\sum_c\gamma_c(\log(1+b_c(0))-b_c(0))$
converges absolutely. The same maximal and submean estimates give a
bounded version of the real logarithm on $[0,T]\times K$, hence
\begin{equation}\label{eq:W-positive}
  \inf_{0\le s\le T,\ J\in K}\mathcal W(0,J;s)>0\quad\text{almost surely}.
\end{equation}

\paragraph{Zeros.}
By \eqref{eq:W-positive} the limit of $F_M(u)$ keeps the simple zeros of
$A_\infty$; finite lifts have no zero with $0<t\le t_*$
(Proposition~\ref{prop:mean-edge}).  Rouch\'e's theorem and real symmetry
give, with probability $1-o(1)$ for all times and couplings, that the first
$j_0$ zeros correspond to the first $j_0$ zeros of $A_\infty$.  The mean
slope of $F_M$ between the $j$-th sample zero and $a_{j,M}$ is
$A'_M(a_{j,M})\mathcal W(0,J;s)+\op(1)$, hence
\[
  N\{t_j(H_M(s),J)-\tbar_{j,M}(J)\}=-\frac n{\ii L}\partial_x\log\mathcal W(0,J;s)+\op(1)
\]
uniformly.  Finally, by Lemma~\ref{lem:oc-ident}, the physical stationary
point $x_-$ has $\Im\phi_\delta(x_-,\delta)=-n\pi F'_G(t_*+\delta)$ (the
Herglotz representation) and $\beta_e(x_-)=\beta_e(t_*+\delta)$, so
$L\Re x_-\sim-n\pi F'_G$ and $g_e=-\frac n{\ii L}\partial_x\log\beta_e(0)$.  Differentiating $\log\mathcal W$
gives $Y_cw_c-\gamma_cG_cb_c$ per cycle type, and
$\abs{w_c-G_cb_c}\le G_cb_c^2$ is summable.  This is \eqref{eq:DJs}.
\qed

\section{One switch and up to \texorpdfstring{$o(M)$}{o(M)} switches}\label{sec:switch}

\subsection{Statement}\label{sec:switch-statement}

The base $G$ and the couplings are as in Section~\ref{sec:stationary}.  Fix
in advance a sequence of base edges $e_1,\dots,e_k$ (it may depend on $M$),
start from a uniform lift $H$, and at step $i$ choose two distinct rows of
$e_i$ uniformly, independently of everything else, and switch them.  Let
$H'$ be the result and $k_e$ the number of steps that use $e$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[y=.92cm,font=\small,>=stealth,
    point/.style={circle,inner sep=0pt,minimum size=5.6mm,draw=edgeink,fill=white},
    fixed/.style={draw=edgeink,line width=.95pt},
    pairing/.style={draw=accentink,line width=1.3pt,dashed}]
  \foreach \offset/\titletext in {0/Before,7/After}{
    \begin{scope}[xshift=\offset cm]
      \node[font=\small\bfseries] at (1.65,2.23) {\titletext};
      \coordinate (a) at (0,.72);
      \coordinate (b) at (0,-.72);
      \coordinate (c) at (3.3,.72);
      \coordinate (d) at (3.3,-.72);
      \coordinate (w) at (1.65,1.64);
      \coordinate (z) at (1.65,-1.64);
      \draw[fixed] (a) -- (w) -- (c);
      \draw[fixed] (a) .. controls (-1.28,-.60) and (-.62,-1.64) .. (z) -- (d);
      \ifnum\offset=0
        \draw[pairing] (a) -- (c) (b) -- (d);
      \else
        \draw[pairing] (a) -- (d);
        \draw[pairing,preaction={draw=white,line width=4pt,solid}] (b) -- (c);
      \fi
      \node[point] at (a) {$u_1$};
      \node[point] at (b) {$u_2$};
      \node[point] at (c) {$v_1$};
      \node[point] at (d) {$v_2$};
      \node[point] at (w) {$w$};
      \node[point] at (z) {$z$};
    \end{scope}
  }
  \draw[->,edgeink,thick] (4.1,0) -- node[above] {switch} (5.9,0);
\end{tikzpicture}
\caption{A switch over one base edge. The dashed edges exchange heads.
The triangle through $w$ disappears and the one through $z$ appears.
These cycles may have different types but have equal weight for
uniform coupling on a regular base. Other edges are omitted.}
\label{fig:switch}
\end{figure}

We measure the number of switches by
\begin{equation}\label{eq:h-T}
  1\le k=o(M),\qquad h=\frac{2k}M,\qquad \Tlog=\log\frac1h,\qquad r_e=\frac{k_e}k,
\end{equation}
and use these proportions $r_e$ in \eqref{eq:Rc} to define $R_c$.
For one switch $k=1$ and $r_e=\bone\{e=e_1\}$.
Here $h$ counts the two rows per switch relative to $M$, allowing
repeated choices. Let $(P_c^+,P_c^-)_c$ be independent Poisson
variables with
\[
  P_c^\pm\sim\Pois\bigl(\gamma_c(1-e^{-hR_c})\bigr);
\]
$P_c^+-P_c^-$ has the law of $Y_c(h)-Y_c(0)$ for the cycle process of
Proposition~\ref{prop:cycle-process}.  Let $W_c$ count simple cycles of type
$c$ and $\Delta$ denote ``after minus before''.

Remove the two edges of a switch. Each path between a tail and a head
that avoids the other endpoints closes a cycle under exactly one pairing
(Figure~\ref{fig:switch}). Thus it contributes $-1$ to $\Delta W_c$ if
closed before the switch and $+1$ if closed afterwards.
Section~\ref{sec:switch-proof} bounds the contribution of cycles that
meet additional endpoints.

\begin{maintheorem}[One switch to $o(M)$ switches]\label{thm:switch}
Let finitely many coupling vectors $J^{(1)},\dots,J^{(m)}$ range in a
compact subset of the high-temperature region \eqref{eq:high-temp}; they may
depend on $M$.  Fix ranks $j_1,\dots,j_m\ge1$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:switch-cycle-sum} There is $C_0$ such that, with
$D=\lceil C_0\log M\rceil$, for each $i$,
\[
  N\Delta t_{j_i}(J^{(i)})=\sum_{\ell(c)\le D}w_c(J^{(i)})\,\Delta W_c+\Op(k/M).
\]
\item\label{it:switch-law} The bounded-Lipschitz distance between the laws
of
\[
  \Bigl(\frac{N\Delta t_{j_i}(J^{(i)})}{h\Tlog}\Bigr)_{i\le m}
  \qquad\text{and}\qquad
  \Bigl(\frac{\sum_cw_c(J^{(i)})(P_c^+-P_c^-)}{h\Tlog}\Bigr)_{i\le m}
\]
tends to $0$.  The Poisson variables are the same for all couplings and all
ranks.
\end{enumerate}
\end{maintheorem}

For one switch $h\Tlog=(2/M)\log(M/2)$, so a low zero moves by an amount of
order $(\log M)/(NM)$.  This is far below the $\op(1/N)$ accuracy of
Theorem~\ref{thm:static}, and the error in \ref{it:switch-cycle-sum},
divided by $h\Tlog$, is $\Op(1/\Tlog)=\op(1)$.

\begin{remark}[Order of limits]\label{rem:order}
Theorem~\ref{thm:stationary} lets $M\to\infty$ at a fixed time $s$, during
which $\asymp sM$ switches occur, and cycles of every fixed length can be
cut off before $M$ grows.  Nothing about a single switch can be deduced by
letting $s\downarrow0$ afterwards: for $k=o(M)$ no cycle of fixed length
changes with probability bounded away from zero, and the response comes
from cycles of length about $\log(M/k)$.  Theorem~\ref{thm:switch} is
proved directly at finite $M$.  Note also that $k=1$ means exactly one
switch; a Poisson clock with mean one would leave the lift unchanged with
positive probability and give a different law.
\end{remark}

\subsection{Cauchy responses, Fisher distance and lattice effects}
\label{sec:switch-consequences}

The right-hand side of Theorem~\ref{thm:switch}\ref{it:switch-law} is a
functional of the cycle model only, and its $h\downarrow0$ limit can be
computed in closed form.  Recall from Lemma~\ref{lem:edge-weights} that
$\NB_\beta=\NB\diag(\beta)$ has spectral radius one.  Let $u>0$ be a right Perron
vector and
\[
  P_{ab}=(\NB_\beta)_{ab}u_b/u_a,\quad pP=p,\ \sum_ap_a=1,\quad
  \alpha=\sum_ap_a(-\log\beta_a),\quad \bar r=\sum_ap_ar_a,\quad
  \bar g=\sum_ap_ag_a ,
\]
quantities on directed edges carrying the value of the underlying edge.
$P$ is the non-backtracking walk obtained from the linearised belief
propagation at the principal edge; it is irreducible because $G$ is
connected with minimum degree at least three.  A cycle of the walk has
probability $e^{-S_c}$.  We call the weights \emph{lattice} if all $S_c$
lie in a common $d_0\Z$, $d_0>0$, and \emph{non-lattice} otherwise.  If two
weight vectors give the same $P$ they give the same $\beta$.
Indeed, with $v_a=u'_a/u_a$, equality of the two kernels gives
$v_a=(\beta'_b/\beta_b)v_b$ whenever $\NB_{ab}=1$. Two darts entering
the same vertex have a common successor, so $v_a$ depends only on the
head of $a$. Applying the relation to the two orientations of an edge
shows that $(\beta'_e/\beta_e)^2=1$, and both weights are positive.

\begin{proposition}[Short-time limit of the cycle model]\label{prop:cycle-short}
Let $(\beta^{(i)},g^{(i)})_{i\le m}$ satisfy $0<\beta_e<1$, $g_e>0$,
$\rho(\NB\diag\beta)=1$, be non-lattice, and let the rates $r_e\ge0$, not
all zero, be common.  For $X_{\beta,g}(s)=\sum_c\frac{G_c}{e^{S_c}+1}(Y_c(s)-\gamma_c)$
and $D_h(\beta,g)=(X_{\beta,g}(h)-X_{\beta,g}(0))/(h\Tlog)$,
\[
 \bigl(D_h(\beta^{(i)},g^{(i)})\bigr)_{i}\todist\bigl(\sigma_i\,C_{P_i}\bigr)_i,
 \qquad \sigma_i=\frac{\pi\bar r_i\bar g_i}{2\alpha_i^2},
\]
as $h\downarrow0$, where $(C_P)$ are independent standard symmetric Cauchy
variables (characteristic function $e^{-\abs\theta}$), one for each
distinct transition matrix $P$.
\end{proposition}

\begin{proposition}[Nearby couplings and the Fisher metric]\label{prop:fisher}
Let $\lambda\mapsto(\beta(\lambda),g(\lambda))$, $\lambda\in\R^k$, be $C^2$
and continuous respectively, satisfy the assumptions of
Proposition~\ref{prop:cycle-short}, and be non-lattice at $\lambda_0$.  Let
$\psi_{ab}=\nabla\log P_{ab}$ at $\lambda_0$,
\[
  I=\sum_{\NB_{ab}=1}p_aP_{ab}\psi_{ab}\psi_{ab}^{\mathsf T},\qquad
  Z\sim\mathcal N(0,I/\alpha),\qquad
  L_v(Z)=\exp\Bigl(v^{\mathsf T}Z-\frac{v^{\mathsf T}Iv}{2\alpha}\Bigr).
\]
For fixed $v_1,\dots,v_m$ and $\lambda_i=\lambda_0+v_i/\sqrt\Tlog$ the joint
characteristic function of $(D_h(\beta(\lambda_i),g(\lambda_i)))_i$
converges to
\[
  \exp\Bigl(-\sigma_0\,\EE\Bigl|\sum_i\theta_iL_{v_i}(Z)\Bigr|\Bigr),\qquad
  \sigma_0=\frac{\pi\bar r\bar g}{2\alpha^2}.
\]
Each coordinate is Cauchy with scale $\sigma_0$, and the difference of the
coordinates $v,w$ is Cauchy with scale
$\sigma_0\{4\Phi(d/2)-2\}$, $d^2=(v-w)^{\mathsf T}I(v-w)/\alpha$, $\Phi$ the
standard normal distribution function. A scale of zero denotes a point
mass at zero; $I$ need not be invertible.
\end{proposition}

$I$ is the Fisher information per step of the walk $P$.  The exponent in
Proposition~\ref{prop:fisher} is that of a symmetric $1$-stable integral
with Gaussian kernel; compare the representation of stable integrals in
\cite[(1.1), (1.3)]{wangStoev2009association}.  The step from actual
switches to this finite-dimensional limit is Theorem~\ref{thm:switch}.

\begin{corollary}[Cauchy response to a switch]\label{cor:cauchy}
In Theorem~\ref{thm:switch} assume that the couplings $J^{(i)}$ and the
rates $r_e=k_e/k$ are fixed and that the weights of every $J^{(i)}$ are
non-lattice.  Then $(N\Delta t_{j_i}(J^{(i)})/(h\Tlog))_i$ converges to
$(\sigma_iC_{P_i})_i$.  In particular, for one switch on a fixed edge,
write $e$ for its reference orientation and $\rev e$ for the reverse.
Then
\[
  \frac{\Delta t_j}{(2/(MN))\log(M/2)}\todist\frac{\pi(p_e+p_{\rev e})\bar g}{2\alpha^2}\,C,
\]
the same Cauchy variable for every fixed rank $j$; observations at two
non-lattice couplings with the same $P$ are proportional, and with different
$P$ they are asymptotically independent.  Near a non-lattice coupling,
observations at $\lambda_0+v/\sqrt\Tlog$ have the joint law of
Proposition~\ref{prop:fisher}.
\end{corollary}

\paragraph{Finite-size sign symmetry.}
For any $M\ge2$ and any prescribed list of base edges, $(H,H')$ and
$(H',H)$ have the same law. Conditional on the list of row pairs, the
final wiring is uniform, since the composition of the switches is a
bijection. It is therefore independent of the list. To undo the switches
one can keep the prescribed edge order and reverse the row pairs within
each edge, since switches on different base edges commute. The resulting
list has the original law. Thus, for any rank (counting multiplicities),
\begin{equation}\label{eq:finite-sign}
 \PP(\Delta t_j>0)=\PP(\Delta t_j<0)
   =\tfrac12\{1-\PP(\Delta t_j=0)\}.
\end{equation}
This averages over the initial lift as well as the row pairs; it does not
assert symmetry conditional on a given lift.

\begin{corollary}[A random switch moves the first zero either way]
\label{cor:half}
Under the assumptions of Corollary~\ref{cor:cauchy},
$\PP(\Delta t_j>0)\to\tfrac12$ and $\PP(\Delta t_j<0)\to\tfrac12$ for every
fixed rank.
\end{corollary}

\begin{proof}
The limiting Cauchy scale is positive, so the limit has no atom at $0$.
The closed-set bound for $\{0\}$ and \eqref{eq:finite-sign} give the claim.
\end{proof}

Corollary~\ref{cor:half} is a statement about typical lifts at high
temperature.  It is consistent with \cite[\S13.3]{watanabe2026firstcover},
where specific connected three-sheeted covers are exhibited from which
\emph{every} switch moves the first zero towards the origin: such covers are
atypical, and Corollary~\ref{cor:half} says nothing about whether they exist
for large $M$.  Neither statement bears on the covering conjecture of
\cite{watanabe2026firstcover}, which compares every cover with the trivial
one.

For uniform coupling on a regular base, $S_c=\ell(c)\log q$.
The relevant lengths are close to $m=\log_q(M/k)$. A bipartite base
admits only even lengths, so the position of $m$ relative to the
allowed lengths is measured modulo two. For a non-bipartite base the
period is one.

\begin{proposition}[Uniform regular base]\label{prop:lattice}
Let $G$ be $d$-regular, $q=d-1$, with uniform $J$, $q\tanh J<1$; put $b=1$
if $G$ is not bipartite and $b=2$ otherwise.  Along a subsequence with
$m=\log_q(M/k)$ and $m-b\lfloor m/b\rfloor\to\eta$,
\[
  \frac{MN}{k\,m\,k(J)}\bigl(t_j(H')-t_j(H)\bigr)\todist
  \sum_{i\in\Z}q^{1+\eta-bi}\bigl(V_i^+-V_i^-\bigr),\qquad
  V_i^\pm\sim\Pois\Bigl(\frac{2b\,q^{bi-\eta}}{nd}\Bigr),
\]
all independent; the same limit for all fixed ranks and all couplings with
$q\tanh J<1$.  Different residues $\eta$ modulo $b$ give different laws, so for $k=1$
the full sequence does not converge in law. Nevertheless, for every
$1\le k=o(M)$ and every fixed rank, the two sign probabilities in
\eqref{eq:finite-sign} tend to $\tfrac12$ along the full sequence.
\end{proposition}

\begin{proof}
Let $L=b\lfloor m/b\rfloor$. The non-backtracking walk on the $nd$ darts
is doubly stochastic, irreducible and of period $b$. Indeed, in its
cyclic partition all outgoing darts at a vertex have the same class
(any two share a predecessor), so traversal of an edge in either
direction advances the vertex class by one. The period divides two
and is two exactly for bipartite $G$. Thus for either orientation $a$
of $e$, rooting a cycle at an occurrence of $e$ gives
\[
 \sum_{\ell(c)=\ell}\gamma_c R_c
 =\sum_e r_e(\NB^\ell)_{aa}
 \sim bq^\ell/(nd)\qquad(b\mid\ell).
\]
Here $a=a(e)$ and the asymptotic is uniform over the probability
vectors $(r_e)$. For $\ell=L+bi$ with $i$ fixed, $hR_c\le h\ell=o(1)$.
Consequently each Poisson mean summed over this length tends to
$2bq^{bi-\eta}/(nd)$. By Lemma~\ref{lem:edge-weights} the normalised
coefficient $Mw_c/(km k(J))$ tends to $q^{1+\eta-bi}$.
The probability of any change at $i<-A$ is bounded by
$C\sum_{\ell<L-bA} hq^\ell=O(q^{-bA})$. Independence and centring
bound the variance for $i>A$ by $C\sum_{i>A}(1+i)^2q^{-bi}$.
Both bounds also apply to the limiting sum. Truncation now proves
joint convergence by Theorem~\ref{thm:switch}\ref{it:switch-law}, since
$Mh\Tlog/(km)$ stays bounded. The positive atoms of the L\'evy measure
are precisely $q^{1+\eta-bi}$, so uniqueness of the L\'evy measure
distinguishes different residues. For $k=1$ take $M$ nearest to
$q^{bj+\eta}$ to realise each residue.

Every subsequential limit displayed above is atomless. Indeed, condition
on all variables except $V_i^+$ for any fixed $i$. Its coefficient is
nonzero, so the mass of any point is bounded by the largest point mass of
this Poisson variable. For mean $\lambda$ the mass is maximal at
$\lfloor\lambda\rfloor$ and is $O(\lambda^{-1/2})$ as $\lambda\to\infty$
by Stirling's formula. Let $i\to+\infty$. Every sequence of residues has
a convergent subsequence in $[0,b]$ (the endpoints give the same law
by reindexing), so the tie probability tends to zero along the full
sequence. Now apply \eqref{eq:finite-sign}.
\end{proof}

For uniform couplings on a regular base, the edge weights
$\beta_e=1/q$ give the same transition matrix $P$ throughout the
high-temperature region. The following example keeps the base
regular and varies the edge couplings. The lattice restriction and
the common transition matrix then both disappear at generic parameters.

\begin{example}[Two couplings on $K_4$]\label{ex:k4-two}
Give a perfect matching of $K_4$ the coupling $\lambda A$ and the other four
edges $\lambda B_0$, with $A\ne B_0$ positive.  On an open interval of
$\lambda$ adjacent to the critical value on the high-temperature side, $P$
depends injectively on $\lambda$, the Fisher information is positive, and
the weights are non-lattice except for countably many $\lambda$.  Hence the
responses of the first zero to one switch, observed at two distinct
non-lattice values of $\lambda$ in this interval, are asymptotically
independent Cauchy variables.
\end{example}

\begin{proof}
By symmetry the total angle $S$ is the same at every vertex, and for an
edge of type $C\in\{A,B_0\}$ the cavity angle solves $x_C+f_C(x_C)=S$ with
$\beta_C=f_C'(x_C)$.  The Perron condition is
$\sum_Cm_C\beta_C/(1+\beta_C)=1$ with $m_A=1$, $m_{B_0}=2$.  As
$\lambda\uparrow\lambda_c$, $S\to0$ and
$\log\beta_C=\log\tanh(\lambda C)+\tfrac14e^{-2\lambda C}S^2+O(S^4)$; the implicit function theorem applies to the Perron condition in
$S^2$ since the displayed expansion gives strictly positive derivative
of its left side in $S^2$ at zero. Thus $S^2$ and the log weights
extend analytically to $\lambda_c$. If both left derivatives of $\log\beta_C$ vanished at $\lambda_c$ one would get
$-\tfrac14(S^2)'(\lambda_c)=4C/(1-e^{-4\lambda_cC})$ for both $C$, which is
impossible because the right side is strictly increasing in $C$.  Differentiating the Perron condition shows that the two log derivatives
are non-zero with opposite signs. Both log weights are strictly negative,
so their ratio has non-zero derivative there. Shrinking the interval,
$\log\beta_A/\log\beta_{B_0}$ is strictly monotone on an interval, the
two kinds of four-cycles ($B_0$ only, and alternating) have $S_c$ with an
irrational ratio except at countably many $\lambda$, and the product of $P$
along the first kind equals $\beta_{B_0}^4$ and has non-zero derivative. This product distinguishes the kernels. At least one positive transition has non-zero derivative, hence the stationary mean square score is positive. The joint response follows from the non-lattice limit above.
\end{proof}

\subsection{The one-switch estimate}\label{sec:one-switch}

We derive the single-step estimate for
Theorem~\ref{thm:switch}\ref{it:switch-cycle-sum}.
After the leading terms cancel, two contributions of order $M^{-2}$
must be summed over words of length up to $D=\lceil C_0\log M\rceil$.
Cutting a long path gives the negative term in \eqref{eq:cut-path}.
Pairing that path with a shorter one gives the opposite term through
\eqref{eq:two-paths}. Their difference is the missing diagonal
$(\ell-2)b_w^r$, multiplied by the weight of the long path. This
extra weight makes the sum over lengths bounded uniformly in $D$.

\paragraph{Local coordinates.}
Use the edge gauge, the normalised polynomial $F_M$, the phase $\phi$ and
axis $x$ of Section~\ref{sec:stationary-proof}, with $\phi_{x\delta}(0,0)=\ii L$.
Fix a rank $j$ and let $a_{j,M}$ be the corresponding zero of $A_M$.  Put
\[
  y=N(t-\tbar_{j,M}),\qquad \delta=M^{-2/3}a_{j,M}+y/N,\qquad
  f_H(y)=M^{1/3}F_M\bigl(a_{j,M}+M^{-1/3}y/n\bigr).
\]
Remove the two lifted edges of $e$ that are switched and call the four ends
$u_1,u_2$ (tails) and $v_1,v_2$ (heads); the old connection joins equal
indices, the new one different indices.  For a simple path $\eta$ in the
remaining lift from $v_i$ to $u_j$ with no end among its interior vertices,
put $s_\eta=+1$ if the edge closing it is new ($i\ne j$) and $s_\eta=-1$ if
it is old.  Its projection closes to a cycle word
$w=(a_0=e,a_1,\dots,a_{\ell-1},a_\ell=e)$ of length $\ell$, and we write
$b_w,G_w$ for \eqref{eq:cycle-weights} along $w$.  On the stationary curve
$\delta=d(x)=3B_*x^2/L+O(x^3)$ let
\[
  c_w(x)=\frac{2b_w(x)}{2+b_w(x)},\qquad
  p(x)=\frac{\phi_\delta(x,d(x))-\phi_\delta(0,d(x))}n .
\]
There are unique holomorphic $A_w,B_w$ with
\begin{equation}\label{eq:AwBw}
  c_w(x)=A_w(d(x))+B_w(d(x))\,p(x),\qquad
  B_w(0)=-\frac{4G_wb_w}{(2+b_w)^2}:
\end{equation}
take $\sqrt{d(x)}$ as coordinate and separate even and odd parts, using
\[
 p'(0)=\ii L/n,\qquad -n\,\partial_x\log\beta_e(0)/(\ii L)=g_e.
\]  They are real
for real $\delta$, bounded by $C_\eps b_we^{\eps\ell}$ on a small complex
neighbourhood, and $A_w=O(b_w)$, $B_w=O(\ell b_w)$ for
$\abs\delta\le c/\ell^2$.  Note that $-B_w(0)=w_c+O(\ell b_w^2)$ where $c$
is the cycle type of the closed word.

\begin{proposition}[One switch]\label{prop:one-switch}
Let $H^\tau$ be $H$ after one switch on $e$, $U=(f_{H^\tau}+f_H)/2$,
$D_f=f_{H^\tau}-f_H$, and
\[
  \mathcal R(y)=D_f(y)-\sum_{\eta:\ \ell\le D}s_\eta\bigl\{A_w(\delta)U(y)+B_w(\delta)U'(y)\bigr\}.
\]
For every fixed $R_0$, $\EE\sup_{\abs y\le R_0}\abs{\mathcal R(y)}^2\le C_{R_0}M^{-2}$.
\end{proposition}

The correction uses both the height $U$ and the slope $U'$.
Near a simple zero the height is small, so the slope term will determine
the displacement. We first estimate the residual on a whole disc to
control the error at a random zero.

\paragraph{The two-configuration integral.}
Take two independent complex $y,y'$ with $\abs y,\abs{y'}\le R_0$ and the
two-configuration integral \eqref{eq:spherical} ($k=3$) of
Section~\ref{sec:stationary-proof}, with forms
$\mathcal T_x=T_x(\delta)\otimes T_x(\delta')$ and phase
$\Phi=\sum_x\log\mathcal T_x-\phi(0,\delta)-\phi(0,\delta')$.  Near the
centre we use a holomorphic chart $z$: the complexified projective
coordinates of all base edges, those of the two ends of an edge being
complex conjugate on the real domain.  The number of coordinates depends on
$G$ only.  Let $\mu$ be the density and $U_r$ the complex polydisc of radius
$r$ around the centre in $(z,\delta,\delta')$; $\|Q\|_r$ is the supremum of
$\abs Q$ on $U_r$.  The couplings range in a compact set $K$ of
\eqref{eq:high-temp}, and all constants below are uniform in $J\in K$,
$\abs y,\abs{y'}\le R_0$ and $M$.

Write $\Phi_0=\phi(0,\delta)+\phi(0,\delta')$ and
$\mathcal N_0=M^{1/3}\prod_{e\in E}\binom{M+3}{3}$, independent of the fields.
An \emph{insertion} is a polynomial $P$ in the inputs together with
integers $0\le n_x\le n_*$; its integral is
$\mathcal N_0 e^{-M\Phi_0}\int\prod_x\mathcal T_x^{M-n_x}P\dd\mu$.
Indeed $f_H$ carries $M^{1/3-1/6}$ besides its exponential, so $P=1$,
$n_x=0$ gives $\EE[f_H(y)f_H(y')]$ by \eqref{eq:spherical}. We use only
insertions for which the integrand is invariant under each edge phase:
direct contraction removes one leg at each end of the edge. Near the
centre $P=Q\prod_x\mathcal T_x^{n_x}$, and we call $Q$ the amplitude.  The
insertions used below fix directly at most $CD$ vertices and edges, so
$n_*\le CD$ and $\abs P\le C^{D}$ on unit inputs (a contraction of $O(D)$
vertex forms along edges); the four ways of connecting the switched edges
are combined linearly.  For $\chi$ a smooth cut-off with $0\le\chi\le1$,
equal to one on $U_{r/2}$ and supported in $U_r$ (on the real domain), put
\[
  \mathcal I[Q]=\mathcal N_0\int\chi\,e^{M\Phi}\mu\,Q\dd z .
\]

\begin{lemma}[Localisation]\label{lem:localisation}
For every sufficiently small fixed $r>0$ there are $c,c_1>0$ such that, if $n_*+\log(2+\sup\abs P)\le c_1M$,
the integral of the insertion equals $\mathcal I[Q]+O(e^{-cM})$, and
$\abs{\mathcal N_0\int\psi e^{M\Phi}\mu Q\dd z}\le e^{-cM}\|Q\|_r$ for every
$\psi$ with $\abs\psi\le1$ supported in $U_r\setminus U_{r/2}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:two-config-max} (for two real couplings of $K$, equal or
not), $\abs{\mathcal T_x}\le1$ on unit inputs at $\delta=\delta'=0$, with equality
only if all legs of $x$ are on the first coordinate.  A point outside
$U_{r/2}$ has an edge whose input is at distance at least $cr$ from the
first coordinate, and by compactness one endpoint $x$ of it has
$\abs{\mathcal T_x}\le1-c_0$.  At the fields of the window,
$\abs\delta,\abs{\delta'}\le CM^{-2/3}$, the forms change by at most
$CM^{-2/3}$ on unit inputs.  Hence outside $U_{r/2}$
\[
  \Bigl|\prod_x\mathcal T_x^{M-n_x}\Bigr|\le(1-c_0/2)^{M-n_*}e^{CM^{1/3}} .
\]
The normalisation is at most $M^Ce^{CM^{1/3}}$ (binomial coefficients, the
powers of $M$ in $f_H$, and $\abs{e^{-M\phi(0,\delta)}}\le e^{CM\abs\delta}$),
and $\abs P\le e^{c_1M}$.  Choosing $c_1$ small gives both bounds.
\end{proof}

\begin{lemma}[Calculus rules]\label{lem:calculus}
There is $r_0>0$ such that for $0<r\le r_0$ and sufficiently small
$0<r'<r$ the following hold with constants depending on $K,R_0,r,r'$ only.
The cut-off may be supported in a smaller fixed neighbourhood whenever
needed, by Lemma~\ref{lem:localisation}; it is independent of the fields.
\begin{enumerate}[label=(R\arabic*)]
\item $\abs{\mathcal I[Q]}\le C\|Q\|_r$.
\item Let $g=\partial_z\Phi$ and $\Sigma=\{g=0\}$.  On $U_{r_0}$ the
functions $x,x',g$ form a holomorphic chart of $(z,\delta,\delta')$, and
$\Sigma$ is the product of the two one-configuration stationary curves
(mixed coordinates zero, transverse coordinates at their critical point,
$\delta=d(x)$, $\delta'=d(x')$).  If $Q$ vanishes on $\Sigma\cap U_r$ then
$Q=\sum_ag_aQ_a$ with $\|Q_a\|_{r'}\le C\|Q\|_r$.  For every coordinate $a$,
\[
 \mathcal I[g_aQ]=-M^{-1}\mathcal I[\mu^{-1}\partial_{z_a}(\mu Q)]+O(e^{-cM}\|Q\|_r).
\]
Consequently $\abs{\mathcal I[Q-\widetilde Q]}\le CM^{-1}\|Q\|_r$, where
$\widetilde Q$ is the extension of $Q|_\Sigma$ constant in $g$ (a function of
$x,x'$ only), and for $C$ a holomorphic matrix
\begin{equation}\label{eq:ibp}
  \mathcal I[g^{\mathsf T}Cg]=M^{-1}\mathcal I\bigl[\widetilde{-\tr(C\Phi_{zz})}\bigr]
   +O(M^{-2}\|C\|_r).
\end{equation}
On $\Sigma$ the scalar $\tr(C\Phi_{zz})$ does not depend on the chart, so it
may be computed at each point of $\Sigma$ in coordinates adapted to it.
\item $\partial_y$ applied in the first configuration inserts
$(\Phi_\delta/n)Q+\partial_\delta Q/(nM)$, and on $\Sigma$
$\Phi_\delta/n=p(x)$.  Hence $A_w+B_w\partial_y$ acts with leading
multiplier $A_w(d(x))+B_w(d(x))p(x)=c_w(x)$ on $\Sigma$, plus
$B_w\partial_\delta/(nM)$.  The same holds in the second configuration.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(R1).} By localisation we may replace the smooth cut-off by the
indicator of a small fixed real box inside the chart, with an exponentially
small error; only the holomorphic integrand on this box is deformed.
Integrate first over the coordinates $W$ other than the axes,
by Lemma~\ref{lem:transverse}, then deform the axes to the tilted rays of
Section~\ref{sec:stationary-proof}; the walls are exponentially small.  The
result is
\[
 \mathcal I[Q]=\mathcal N'\!\iint e^{M(\Phi_{\rm red}(x,x')-\Phi_0)}a(x)a'(x')\,
 A(x,x')\dd x\dd x'+O(e^{-cM}\|Q\|_r),
\]
with $\Phi_{\rm red}=\phi+\phi'+(\phi_x\phi'_{x'})^2H$ by
\eqref{eq:two-config-phase}, $A=\widehat G\{Q(W_*)+R_Q\}$, $\widehat G$ the
two-configuration Gaussian factor divided by $a(x)a'(x')$ (holomorphic and
bounded), so that $\|A\|\le C\|Q\|_r$ on a polydisc in $(x,x')$, and
$\mathcal N'=M^{4/3}$ (each $f_H$ carries $M^{1/3}$, each $I_M$ another
$M^{1/3}$; the powers of $M$ from the Gaussian factors and the binomial
coefficients cancel as in \eqref{eq:edge-moments}). First replace
$\Phi_{\rm red}$ by $\phi+\phi'$.  On the rays $x=M^{-1/3}v$, the real part
of $M(\Phi_{\rm red}-\phi(0,\delta)-\phi(0,\delta'))$ with the last term
multiplied by any $t\in[0,1]$ is at most $-\frac c2r^3+C(r+1)$,
$r=\max(\abs v,\abs{v'})$, and the replacement costs $O(M^{-5/3})$ in the
normalisation of $I_M\otimes I'_M$ (Lemma~\ref{lem:interp-decay}), that is
$O(M^{-1}\|A\|)$ after the factor $\mathcal N'$.  Next write, by Hadamard's lemma on a
smaller polydisc,
$A(x,x')=A(0,0)+x'A_1(x')+xA_2(x)+xx'A_3(x,x')$ with $\|A_i\|\le C\|A\|$.
With $J_0(u)=\int e^{M(\phi(x,\delta)-\phi(0,\delta))}a\dd x=M^{-1/3}I_M[1](u)$,
\[
  \abs{J_0(u)}\le CM^{-2/3},\qquad
  \Bigl|\int e^{M(\phi-\phi(0,\delta))}a\,x\,A_2\dd x\Bigr|\le C\|A\|M^{-2/3}:
\]
the first because $I_M[1](u)=A_M(u)+O(M^{-1})$ by
\eqref{eq:edge-moments} and Lemma~\ref{lem:transverse}, $A_M(a_{j,M})=0$,
$u-a_{j,M}=M^{-1/3}y/n$ and $A_M'$ is bounded; the second from $x=M^{-1/3}v$.
The four terms of the decomposition are therefore $O(\|A\|M^{-4/3})$ before
the factor $\mathcal N'$, and $O(\|A\|)$ after it.  (The term $xx'A_3$ is not
a product, but the absolute bound suffices for it; for $xA_2(x)$ and
$x'A_1(x')$ the other axis supplies $J_0$.)

\emph{(R2).}  At the centre order the coordinates as the two axes, the
remaining coordinates $W$, and the fields.  The Jacobian of
$(x,x',g)$ with respect to $(z,\delta,\delta')$ is block triangular with
diagonal blocks the identity, $\Phi_{WW}$ (invertible) and
$\bigl(\begin{smallmatrix}\ii L&0\\0&\ii L\end{smallmatrix}\bigr)$, because
$\Phi_{xx}=\Phi_{xW}=0$ at the centre (\eqref{eq:edge-phase} and the
decoupling of the mixed block), $\phi_{x\delta}=\ii L$ and
$\phi_{x\delta'}=0$.  The inverse function theorem gives the chart on a
fixed polydisc, uniformly in $J\in K$.  On $g=0$ the mixed coordinates
vanish (the first-order mixed coefficient is divisible by
$\phi_x\phi'_{x'}$), $W$ is at its critical point and $\phi_x=\phi'_{x'}=0$,
which is the product of the two stationary curves by local uniqueness.
Choose a product polydisc in $(x,x',g)$ with closure inside the image of
$U_r$ and take $U_{r'}$ inside its inverse image. Then $(x,x',tg)$ stays
in the chart for $0\le t\le1$. In the chart, a function
vanishing at $g=0$ is $\sum_ag_a\int_0^1\partial_{g_a}Q(x,x',tg)\dd t$, and
Cauchy's estimates bound the coefficients on a smaller polydisc.  For the
integration by parts, on the real domain $\partial_{z_a}$ restricted to
holomorphic functions is a Wirtinger derivative, so
$\int\partial_{z_a}(\chi e^{M\Phi}\mu Q)\dd z=0$; the term with
$\partial_{z_a}\chi$ is supported in $U_r\setminus U_{r/2}$ and is
$O(e^{-cM}\|Q\|_r)$ by Lemma~\ref{lem:localisation}, and
$\partial_{z_a}e^{M\Phi}=Mg_ae^{M\Phi}$.  Applying this to $Q-\widetilde Q$
and (R1) to the right side gives the gain $M^{-1}$.  For
\eqref{eq:ibp}, one integration by parts gives
\[
 \mathcal I[g_ag_bC_{ab}]=-M^{-1}\mathcal I[\Phi_{z_az_b}C_{ab}]
   -M^{-1}\mathcal I[g_b\,\mu^{-1}\partial_{z_a}(\mu C_{ab})]+O(e^{-cM}\|C\|_r);
\]
the second term is $O(M^{-2}\|C\|_r)$ by a second integration by parts and
(R1), and replacing $\tr(C\Phi_{zz})$ by its extension costs
$O(M^{-2}\|C\|_r)$ by the gain just proved (the number of coordinates is
fixed).  Under a change of chart $z=z(w)$ with Jacobian $T$ one has
$g_w=T^{\mathsf T}g_z$, $C_w=T^{-1}C_zT^{-\mathsf T}$, and on $\Sigma$
$\Phi_{ww}=T^{\mathsf T}\Phi_{zz}T$; hence the invariance of the trace on
$\Sigma$.

\emph{(R3).}  By the chain rule, $\partial_y=(nM)^{-1}\partial_\delta$, and
the integral is a finite-dimensional integral of a function holomorphic in
$\delta$, so the derivative passes under it and acts on $e^{M\Phi}$ and on
$Q$.  On $\Sigma$, since $g=0$, $\Phi_\delta$ equals the $\delta$-derivative
of the reduced phase; by \eqref{eq:two-config-phase} and $\phi_x=0$ this is
$\phi_\delta(x,\delta)-\phi_\delta(0,\delta)$ at $\delta=d(x)$, that is
$np(x)$.  The identity for $c_w$ is \eqref{eq:AwBw}.
\end{proof}

Only a bounded number of applications of Lemma~\ref{lem:calculus} per
term is needed, each on a smaller polydisc. The radii are fixed once
$\eps$ is fixed (see the end of the proof of Lemma~\ref{lem:cut-path}).
The bound $C^D$ on the original contractions suffices for localisation,
even after summing over $\exp(O(D\log D))$ possible words and intersection
patterns. We give sharper bounds for the local amplitudes below.
A model Laplace integral with the same structure (one cubic axis,
two transverse coordinates, a density) reproduces \eqref{eq:ibp} with an
error $M^{-2}$ times a bounded factor for $200\le M\le3200$, while the
variants $+\tr$ and $-\tfrac12\tr$ leave errors of order $M^{-1}$.

By relabelling sheets we can fix the four ends of the switched edges.
Conditional on their old pairing, the other $M-2$ entries over $e$ form
a uniform bijection. When paths are fixed directly, divide the original vertex forms at the used
vertices and contract the fixed legs; the two switched edges can be
connected old or new in each configuration; the number of remaining
injective assignments times their probability, for a compatible pattern, is
\begin{equation}\label{eq:assignments}
  M^{v-a}\bigl(1+O((1+\ell+\ell')^2/M)\bigr),
\end{equation}
$v$ the number of used vertices other than the four ends and $a$ the number
of used edges other than the switched ones. There is also a sphere
normalisation factor. If $d_f$ correspondences over $f$ are contracted
directly (including the two switched correspondences on $e$), the
remaining permutation is uniform on $M-d_f$ letters. Relative to
$\mathcal N_0$, \eqref{eq:spherical} therefore contributes
\[
 \prod_{f\in E}\frac{\binom{M-d_f+3}{3}}{\binom{M+3}{3}}
 =\prod_{f\in E}\prod_{j=1}^3\left(1-\frac{d_f}{M+j}\right)
 =1+O((1+\ell+\ell')/M).
\]
We absorb this in the relative error of \eqref{eq:assignments}. Without
prescribed paths the factor is $1+O(M^{-1})$ and multiplies the entire
alternated integral, itself $O(M^{-1})$ by \eqref{eq:no-path} below.

At a point of $\Sigma$ use the dual bases of Section~\ref{sec:stationary-proof}
in each configuration: on half-edges $d$ (with reverse $\bar d$) we have
components $r=1,2,3$ (complementary leg in the first, the second, both
configurations) with coefficients $h_{d,1},h_{d,2}$, $h_{d,3}=h_{d,1}h_{d,2}$,
and
\[
  \lambda_{a,r}=h_{d,r}h_{\bar d,r},\qquad
  L^r_{df}=\bone\{d\ne f\text{ at the same vertex}\}h_{d,r}h_{f,r},\qquad
  R_{df}=\bone\{\bar d=f\}.
\]
Thus $\lambda_{\cdot,1},\lambda_{\cdot,2},\lambda_{\cdot,3}$ are
$\beta(x),\beta(x'),\beta(x)\beta(x')$, and on $\Sigma$
\begin{equation}\label{eq:hessian}
  \Phi_{zz}=\bigoplus_{r=1}^3(L^r-R),
\end{equation}
because single legs are centred and two legs contribute only in the same
component.  We use, for some $\rho<1$,
\begin{equation}\label{eq:rho-bounds}
  \sum_{\abs w=\ell}b_w\le C,\qquad b_w\le\rho^\ell,\qquad
  \abs{h_{d,r}h_{f,r}}\le\rho\ \ (d\ne f\text{ at one vertex}),
\end{equation}
the first by conjugating with the Perron vector, the others from
Lemma~\ref{lem:edge-weights} and $p_{xd}+p_{xf}<1$.  On complex
neighbourhoods each $b_w(x)$ is allowed an extra factor $e^{\eps\ell}$.

\paragraph{The diagonal: no prescribed path, and one path.}
Expand $\EE[\mathcal R(y)\mathcal R(y')]$ into $D_fD'_f$, the two cross terms
with one correction, and the product of two corrections.  In $D_fD_f'$
without prescribed paths, alternate old and new in both configurations; the
insertion is $4\det A_d\det A_{\bar d}$ times a factor equal to $1$ on
$\Sigma$, where $A_d=(1,a_{d,1},a_{d,2},a_{d,3})$ are the four components of
the vertex with the switched leg removed, divided by the principal one, and
$\det A_d=a_{d,3}-a_{d,1}a_{d,2}$.  Its linear part is $(L^3z_3)_d$, the
mixed gradient is $(L^3-R)z_3$ to first order, and $R-L^3$ is invertible.
By \eqref{eq:ibp} the term equals $4/M$ times the integral of
\begin{equation}\label{eq:no-path}
  [L^3(R-L^3)^{-1}L^3]_{d\bar d}=\sum_{\ell\ge3}\sum_{\abs w=\ell}b_w(x)b_w(x'),
\end{equation}
up to $O(M^{-2})$: expanding the inverse chooses two different legs at each
vertex, crosses edges in between, and closes with $\lambda_{e,3}$; there is
no word of length two because $G$ is simple.  The tail $\ell>D$ is
$O(M^{-1})$ once $C_0$ is large.  (At BP points of $K_4$, $K_{3,3}$ and the
triangular prism with random complex fields, $-\frac12\tr(\Phi_{zz}^{-1}H)$
for the Hessian $H$ of the actual alternated insertion agrees with
$4[L^3(R-L^3)^{-1}L^3]_{d\bar d}$ and with the word series to the accuracy
of the finite differences, while the blocks $r=1,2$ do not.)

For a single prescribed path the leading factor in \eqref{eq:assignments}
is $1/M$.  On $\Sigma$ only the connection that closes the path gives the
cycle factor $1+b_w(x)$, the other gives $1$; so the difference is
$s_\eta b_w(x)$, the average is $u_w(x)=1+b_w(x)/2$, and $c_wu_w=b_w$.
Summing over the four choices of ends, the $1/M$ coefficients of
$b_w(x)b_w(x')$ are
\begin{equation}\label{eq:diag-table}
 \begin{array}{c|cccc}
   & D_fD_f' & -D_f\cdot\text{corr}' & -\text{corr}\cdot D_f' & \text{corr}\cdot\text{corr}'\ (\text{same path})\\\hline
   & 4 & -4 & -4 & 4
 \end{array}
\end{equation}
and they cancel.  For the product of two corrections on the same path all
errors (from \eqref{eq:assignments}, derivatives, restriction to $\Sigma$)
are $O(M^{-2})$, since $b_w^2$ times polynomials in $\ell$ and $e^{O(\eps)\ell}$
is summable.  For the cross terms only one correction is present and the
next order must be computed.

\paragraph{The cross term at next order: the cut path.}
Fix a word $w$ of length $\ell\le D$ and ends $v_i,u_j$, and consider the
cross term $-D_f\cdot s_\eta\{A_w(\delta')U'+B_w(\delta')\partial_{y'}U'\}$:
the first configuration carries the difference, the second the average and
the correction.  By (R3) the correction acts in the second configuration
with a multiplier equal to $c_w(x')$ on $\Sigma$, plus a term
$B_w\partial_{\delta'}/(nM)$.  Split the direct contraction of $w$ at its
middle edge $a_p$, $p=\lfloor\ell/2\rfloor$, into the rank-one part $P$ that
reinserts the original integration inputs at both cut ends (normalised so
that their pairing is $1$) and $Q=I-P$.  Throughout, $\eps>0$ is small, the
complex neighbourhood of the centre is chosen for $\eps$ as in
\eqref{eq:rho-bounds}, so that every same-vertex two-leg product and every
$\lambda_{a,1}$ has modulus at most $\rho e^{\eps}$ there, and
$\rho_1=\rho^{1/2}e^{\eps}<1$.

\emph{The part $Q$.} The joining difference changes sign under exchange
of the two first-configuration indices on either side of the switch. Thus
we may apply $(I-S_1)/2$ on each side, where $S_1$ exchanges these indices.
In particular two principal rows on one side are annihilated.
Along a long chain the two-leg matrices are diagonal
on $\Sigma$, with entry $1$ on the principal component and of modulus
$\le\rho e^\eps$ on the others.  In $Q$ the middle edge carries a
complementary component.  A side of the chain that is not differentiated
transports it to its switched end, at cost $(\rho e^\eps)^{\ell/2}$; if each side is differentiated once, a conversion to the principal
component at either differentiated vertex gives the generic row at that end
and is killed by alternation. Thus in a surviving term a complementary
component traverses at least one half, apart from the differentiated sites.
Derivatives with respect to the inputs of the middle edge do not act on the
principal--principal part of $Q$, to first order since $P$ is normalised. A first derivative at the cut
leaves a complementary index on at least one side. A second derivative
there with two principal indices is killed by alternation. Hence on $\Sigma$
the value and the derivatives of order one and two of the $Q$ insertion are
$O(\ell^2\rho_1^\ell)$, and its third derivatives are
$O(\ell^3e^{\eps\ell})$ on the neighbourhood. The value on $\Sigma$ gives
the entry of \eqref{eq:diag-table}. To bound the rest, expand this
alternated insertion in the gradient coordinates:
\[
 q_0+\sum_a g_aq_a+\sum_{a,b}g_ag_bq_{ab}
      +\sum_{a,b,c}g_ag_bg_cq_{abc}.
\]
Through degree two the coefficients are constant in $g$ and bounded
by $C\ell^2\rho_1^\ell$ by the preceding estimates and the bounded
derivatives of the inverse chart. The holomorphic remainder coefficients
are bounded by $C(1+\ell)^3e^{\eps\ell}$ on a smaller polydisc.
The leading multiplier from (R3) is bounded by $Cb_we^{\eps\ell}$ there.
For its product with $q_0$ subtract the extension of the restriction to
$\Sigma$; (R2) gains $M^{-1}$. One integration by parts also suffices
for degrees one and two. For degree three the first integration leaves
at least one gradient factor, so a second gains another $M^{-1}$.
For the term with $B_w\partial_{\delta'}/(nM)$ the derivative on $\Sigma$
is exponentially small as above; use (R2) on the difference from its
extension. Thus before the assignment factor the error is at most
\[
 Cb_we^{\eps\ell}\bigl(M^{-1}\ell^2\rho_1^\ell+
                  M^{-2}(1+\ell)^3e^{\eps\ell}\bigr).
\]

\begin{lemma}[The cut path]\label{lem:cut-path}
The $P$ part of the cross term, summed over the four choices of ends, is
the integral of the insertion
\begin{equation}\label{eq:cut-path}
  -\frac4{M^2}\,c_w(x')\sum_{r=1,3}\alpha_r\sum_{\substack{i,j\ge1\\ i+j\le\ell-1}}
   U_i^rV_j^r\,(R-L^r)_{d_if_j},\qquad \alpha_1=1,\ \alpha_3=\tfrac12 ,
\end{equation}
up to an error whose sum over all words with $\ell\le D$ is $O(M^{-2})$,
where $d_i$ is the arriving half-edge of $a_i$ ($d_0$ on the $v$ side of
$e$), $f_j$ the departing half-edge of $a_{\ell-j}$ ($f_0$ on the $u$ side),
\[
  U_i^r=h_{d_0}h_{\bar d_i}\prod_{k=1}^{i-1}\lambda_{a_k,r},\qquad
  V_j^r=h_{f_0}h_{\bar f_j}\prod_{b=1}^{j-1}\lambda_{a_{\ell-b},r},
\]
all $h=h_{\cdot,r}$.
\end{lemma}

\begin{proof}
We factor holomorphically in a fixed chart. To compute the quadratic
coefficient at a given point of $\Sigma$, choose the adapted dual bases
there and hold them fixed when taking differentials. All inputs and
vertex outputs then have vanishing complementary components at that
point. The trace in (R2) is independent of this choice.

\emph{Step 1: the changed row is a telescoping sum.}  For $1\le k\le p-1$ let
$\varphi_k$ be the output of the vertex $\mathrm{head}(a_k)$ along $d_k$, as
a function of the input on its leg $\bar d_{k+1}$, the other legs carrying
the integration inputs; $\varphi_0$ is the output of $v_i$ along $d_0$ as a
function of the input on $\bar d_1$.  All outputs are divided by their
principal component.  Put $\Psi_i=\varphi_0\circ\dots\circ\varphi_{i-1}$ and
let $r_i=\varphi_i(z_{\bar d_{i+1}})-z_{\bar d_i}$ be the defect of belief
propagation on $a_i$.  The cut chain feeds $z_{\bar d_p}$ into $\bar d_p$, so
the row of $v_i$ is $\Psi_p(z_{\bar d_p})$, the generic row of $v_{i'}$ is
$\Psi_1(z_{\bar d_1})$, and exactly
\[
  \Psi_p(z_{\bar d_p})-\Psi_1(z_{\bar d_1})
  =\sum_{i=1}^{p-1}\bigl\{\Psi_i(z_{\bar d_i}+r_i)-\Psi_i(z_{\bar d_i})\bigr\},
\]
because $\Psi_i(z_{\bar d_i}+r_i)=\Psi_{i+1}(z_{\bar d_{i+1}})$.  There is no
induction and no accumulation of errors.  In the local coordinates
$g_{d,r}=a_{d,r}/(1+\sum_sa_{d,s}z_{d,s})-z_{\bar d,r}/(1+\sum_sz_{d,s}z_{\bar d,s})$
and $r_i$ both vanish on $\Sigma$ with the same differential (in $z$ and in
$\delta,\delta'$), so $r_i=\sum_bS_{ib}g_b$ with $S$ holomorphic and equal on
$\Sigma$ to the identity on the coordinates of $d_i$.  The linearisation of
$\varphi_k$ on $\Sigma$ is diagonal in $r$ with entry $h_{d_k,r}h_{\bar d_{k+1},r}$
by \eqref{eq:hessian}, hence $\Psi_i'=\diag_r(U_i^r)$ on $\Sigma$; on the
neighbourhood $\abs{\Psi_i'}\le C(\rho e^\eps)^i$, since each factor
contracts by $\rho e^\eps$.  Indeed the finitely many local maps fix
zero at the centre. Choose a small common ball of radius $a$ with this
derivative bound and shrink the parameter neighbourhood so their values at
zero have norm below $(1-\rho e^\eps)a$.  The ball is then invariant and
contains the interpolating segments.  With
$\int_0^1\Psi_i'(z_{\bar d_i}+tr_i)\,\dd t$ as coefficient of $r_i$, the
difference of the left rows is
\[
  \omega^{\rm L}_r=\sum_{i=1}^{p-1}\sum_bQ^{\rm L}_{i,b}\,g_b,\qquad
  Q^{\rm L}_{i,b}\ \text{holomorphic},\quad
  \abs{Q^{\rm L}_{i,b}}\le C(\rho e^\eps)^i,\quad
  Q^{\rm L}_{i,b}\big|_\Sigma=U_i^r\,\bone\{b=(d_i,r)\} ,
\]
exactly.  In the same way the difference of the right rows is
$\omega^{\rm R}_r=\sum_{j=1}^{\ell-1-p}\sum_bQ^{\rm R}_{j,b}g_b$ with
$Q^{\rm R}_{j,b}|_\Sigma=V_j^r\bone\{b=(f_j,r)\}$.

\emph{Step 2: joining.}  Write the rows as $2\times2$ arrays (first index:
first configuration) with principal entry $1$.  The insertion is
$\frac12\{(\mathrm n,\mathrm n)+(\mathrm n,\mathrm o)-(\mathrm o,\mathrm n)-(\mathrm o,\mathrm o)\}$,
where $(\mathrm c_1,\mathrm c_2)$ contracts the first indices of the four
rows according to $\mathrm c_1$ and the second according to $\mathrm c_2$.
Expanding the four contractions with the left row $a^0+\omega^{\rm L}$ at $v_i$,
$a^0$ at $v_{i'}$, the right row $b^0+\omega^{\rm R}$ at $u_j$, $b^0$ at $u_{j'}$,
gives exactly
\[
  s_\eta\bigl(\omega^{\rm L}_1\omega^{\rm R}_1+\tfrac12\omega^{\rm L}_3\omega^{\rm R}_3\bigr)
  +\text{(terms containing $\omega^{\rm L}$, $\omega^{\rm R}$ and $a^0$ or $b^0$)} ;
\]
in the quadratic part at the chosen point there is no term in
$\omega^{\rm L}_2\omega^{\rm R}_2$, none quadratic in $\omega^{\rm L}$
or in $\omega^{\rm R}$ alone, and no cross term between different components.
The first configuration joins its two chosen rows only through the new or
the old edge, which gives $s_\eta$; a complementary leg of the second
configuration survives in one of its two connections, which gives the
factor $\frac12$ for $r=3$ and the factor $0$ for $r=2$.  The generic
complementary entries $a^0,b^0$ vanish at the point of $\Sigma$.  Hence the
insertion is exactly $g^{\mathsf T}Cg$ with $C$ holomorphic, bounded by
$C'$ on the neighbourhood, and
\[
  C_{(d,r),(f,r')}\big|_\Sigma
  =s_\eta\bone\{r=r'\}\alpha_r
    \sum_{\substack{1\le i<p,\ d_i=d\\1\le j<\ell-p,\ f_j=f}} U_i^rV_j^r
  \qquad(\alpha_2=0).
\]
Here we take the left factor as the row index of $C$.  Several positions
may give the same base half-edge, even on a simple lifted path.  Dividing the rows by their
principal components multiplies $C$ by a factor equal to $1$ on $\Sigma$.

\emph{Step 3: integration by parts.}  By \eqref{eq:ibp} and
\eqref{eq:hessian}, $-\tr(C\Phi_{zz})=s_\eta\sum_r\alpha_r\sum_{i,j}U_i^rV_j^r(R-L^r)_{d_if_j}$,
and the insertion contributes $M^{-1}$ times its integral.  Multiplying by
$-s_\eta c_w(x')$ (the sign of the cross term and the correction), by $1/M$
from \eqref{eq:assignments}, and summing over the four choices of ends gives
\eqref{eq:cut-path} with the ranges $i\le p-1$, $j\le\ell-1-p$.

\emph{Step 4: errors.}  Use nested fixed complex neighbourhoods.  The
norms of $A_w,B_w,c_w$ are at most $Cb_we^{\eps\ell}$ by their product
formulas and \eqref{eq:rho-bounds}.  The scalar factors removed in normalising
the rows have product bounded by $Ce^{\eps\ell}$: the finitely many local
factors equal one at the centre, and there are $O(\ell)$ of them.
The geometric bounds of Step 1 are summable.  Differentiating a fixed
number of times or dividing a vanishing function by the coordinates $g$
(by integration along $tg$, $0\le t\le1$) costs a constant on a smaller
neighbourhood.  These bounds also apply to the holomorphic extensions
taken constant in $g$ in (R2).

The variation of the quadratic coefficient or of the leading multiplier
off $\Sigma$ leaves at least three factors of $g$ before integration by
parts, hence at least one after the first integration.  The term
$B_w\partial_{\delta'}/(nM)$ leaves at least one and already carries
$M^{-1}$.  Applying (R2) again and then (R1), including the outer $1/M$,
bounds these errors and the remainder of \eqref{eq:ibp} by
$Cb_w M^{-3}e^{2\eps\ell}$.  Allowing also for \eqref{eq:assignments} and
the estimate for $Q$ gives a bound per word of
\[
 Cb_w\{M^{-2}\ell^2\rho_1^\ell e^{\eps\ell}
           +M^{-3}(1+\ell)^4 e^{2\eps\ell}\}.
\]
Now $\sum_{\abs w=\ell} b_w\le C$ by \eqref{eq:rho-bounds},
and the sum over $\ell\le D$ is
\[
  O\Bigl(M^{-2}\sum_\ell\ell^2\rho_1^\ell e^{\eps\ell}\Bigr)
  +O\bigl(M^{-3}D^5e^{2\eps D}\bigr)=O(M^{-2}),
\]
provided $\rho_1e^{\eps}<1$ and $2\eps C_0\le\frac12$.

\emph{Step 5: the ranges.}  The pairs with $i,j\ge1$, $i+j\le\ell-1$ and
$i\ge p$ or $j\ge\ell-p$ have $i+j\ge p+1$; since
$\abs{U_i^r}\le(\rho e^\eps)^i$, $\abs{V_j^r}\le(\rho e^\eps)^j$ and the
entries of $R-L^r$ are at most $1$, they add at most
$C\ell(\rho e^\eps)^{\ell/2}$ per word.  With the weight $\abs{c_w(x')}$ and
$4/M^2$ this is $O(M^{-2}\sum_\ell\ell\rho_1^{\ell}e^{\eps\ell})=O(M^{-2})$.
The replacement is not an identity: for a single short word the two ranges
give different values.
\end{proof}

The constants are chosen in this order: first $\eps_0$ with
$\rho^{1/2}e^{3\eps_0}<1$, then $C_0$ so large that
$\sum_{\ell>D}(\rho e^{2\eps_0})^\ell=O(M^{-1})$ in \eqref{eq:no-path}, then
$\eps\le\eps_0$ with $4\eps C_0\le\frac12$; the neighbourhood depends on
$\eps$ only.  The polynomial losses $e^{O(\eps)D}=M^{O(\eps C_0)}$ are
therefore absorbed by the extra factor $M^{-1}$ in every error term above.

\paragraph{Two different paths and the cancellation.}
Now let the two corrections use different simple paths: $w$ (longer, second
configuration) and $v$ (length $m\le\ell$, first configuration).  Decompose
the short path at visits to known vertices (those of the long path and
the four ends). A run uses new edges, with both ends known and all
interior vertices new; a single new edge counts as a run. Zero runs
would give the same path. Each run of length $j$ adds $j$ edges and
$j-1$ free vertices, giving $M^{-1-s}$ in \eqref{eq:assignments} for
$s$ runs. For fixed words, specifying run boundaries, attachment vertices
and directions of the shared stretches gives at most $(CD)^{C(s+1)}$
patterns. There are $O(s+1)$ ends and branching vertices. On the remaining
chains each two-leg matrix has norm at most $e^\eps$ on a small fixed
neighbourhood, by its diagonal form at the centre. Thus the amplitude
is bounded by $C^{s+1}e^{\eps(\ell+m)}$, also for a bounded number of
derivatives on smaller neighbourhoods. Including both correction
multipliers and summing by \eqref{eq:rho-bounds}, the total for $s\ge2$
is bounded by
\[
 \frac{D^2 e^{4\eps D}}{M}
 \sum_{s=2}^D \frac{(CD)^{C(s+1)}}{M^s}
 =O(M^{-3}D^{C'}e^{4\eps D})=o(M^{-2}),
\]
since the ratio is $(CD)^C/M=o(1)$. For $s=1$, replacing the assignment
factor by its leading term and retaining only the leading multipliers
and the restriction to $\Sigma$ costs the same bound, with possibly
larger $C'$, by \eqref{eq:assignments} and (R2)--(R3).

For one run let $P_0,Q_0$ be the longest common prefix and suffix of the
words of $v$ and $w$ with the closing $e$ removed.  If the two paths start at
the same end the shared prefix has length $P_0$ (equal base steps from the
same vertex force equal lifted edges), otherwise $0$; similarly at the
other end.  A one-run configuration with shared lengths $a,b$ exists, and is
unique, exactly when $a+b\le m-2$.  The unshared part of the long path has
length $\ell-1-a-b$; passing only principal components through its middle
cuts it, the two averages give $u_v(x)u_v(x')$, and the complementary
error at the centre is bounded by $C\rho^{\ell-2-a-b}$, with an additional
$e^{\eps\ell}$ allowed on the complex neighbourhood. For fixed $w,m,a,b$
the sum of $b_v$ over short words with these shared lengths is
$O(\rho^{a+b})$: the prescribed letters contribute this factor, and
the remaining fixed-length transition sum is bounded by conjugating
with the Perron vector. Thus after both corrections the error is
summable even with the polynomial number of choices of $m,a,b$, since
$\rho e^{3\eps}<1$. Fix the ends of the long path and sum the sign
$s_{\rm long}s_{\rm short}$ over the four ends of the short one: it is $+1$
if both ends agree or both differ, $-1$ if exactly one agrees.  Hence the
total sign is
\begin{equation}\label{eq:H}
\begin{aligned}
 H(v,w)&=\bone_{P_0+Q_0<m-1}-\bone_{P_0<m-1}-\bone_{Q_0<m-1}+1\\
   &=\sum_{\substack{i,j\ge1\\i+j=m}}\bone_{P_0\ge i,\,Q_0\ge j}
    -\sum_{\substack{i,j\ge1\\i+j=m-1}}\bone_{P_0\ge i,\,Q_0\ge j},
\end{aligned}
\end{equation}
the second line counting lattice points on two adjacent diagonals of the
rectangle $[0,P_0]\times[0,Q_0]$ off the axes.  If $H\ne0$ then
$P_0+Q_0\ge m-1$. For $m=\ell$ this forces identical projected words;
their total at each length is bounded by $CM^{-2}e^{O(\eps)\ell}\sum_w b_w^2$.
Thus the equal-length contribution, counted only once, can be absorbed
in $O(M^{-2})$.

Write $b_v^r$ for the product of $\lambda_{\cdot,r}$ along $v$.  The
combinatorial heart of the argument is the identity, for every closed word
$w$ of length $\ell$ through $e$ and $r=1,3$,
\begin{equation}\label{eq:two-paths}
 \sum_{3\le m<\ell}\ \sum_{\abs v=m}H(v,w)\,b_v^r
 =\sum_{\substack{i,j\ge1\\ i+j\le\ell-1}}U_i^rV_j^r(R-L^r)_{d_if_j}
  +(\ell-2)\,b_w^r .
\end{equation}
In the positive sum of \eqref{eq:H} prefix and suffix overlap in one edge,
which forces $a_i=a_{\ell-j}$, i.e.\ $R_{d_if_j}=1$, and the two half-edges
of the overlapping edge form one $\lambda$, so the weight is $U_i^rV_j^r$.
In the negative sum prefix and suffix are joined at a vertex, which forces
$\NB_{a_ia_{\ell-j}}=1$, and the two missing half-edges give
$L^r_{d_if_j}$.  The terms with $i+j=\ell-1$ of the negative sum reproduce
the word $w$ itself, which is excluded on the left; this is the last term.
There are $\ell-2$ positive integer pairs on this missing diagonal,
and every cut of the original word is admissible.  Each missing term
has sign $-1$, which gives the plus sign on the right of
\eqref{eq:two-paths}.  At the other end the prospective overlap of
length $m=2$ would be a nonbacktracking two-cycle, excluded by simplicity.

The product of a short correction with the averages is
$c_v(x)u_v(x)u_v(x')=b_v^1+\tfrac12b_v^3$.  With four choices of ends for
the long path, the off-diagonal two-path term is therefore
$+\frac4{M^2}c_w(x')\sum_{r=1,3}\alpha_r\sum_vH(v,w)b_v^r$, which by
\eqref{eq:two-paths} cancels \eqref{eq:cut-path} up to
$\frac4{M^2}c_w(x')(\ell-2)\sum_r\alpha_rb_w^r$; its absolute sum is
$O(M^{-2})$.  Indeed, on a sufficiently small complex neighbourhood
\eqref{eq:rho-bounds} gives
$\abs{c_w(x')b_w^r}\le C e^{3\eps\ell}b_w^2$ for $r=1,3$, with
$b_w$ evaluated at the edge.  Choose $\eps$ so that
$e^{3\eps}\rho<1$ and use
$\sum_{\abs w=\ell} b_w^2\le C\rho^\ell$.
The reverse order of lengths is the same. With \eqref{eq:diag-table} we get
$\EE[\mathcal R(y)\mathcal R(y')]=O_{R_0}(M^{-2})$. Taking $y'=\bar y$
gives the pointwise second moment by real symmetry. Cauchy's formula
and Cauchy--Schwarz bound the squared supremum on the disc by a constant
times the integral of $|\mathcal R|^2$ on a slightly larger circle.
Taking expectations proves Proposition~\ref{prop:one-switch}, also for derivatives.
\qed

\paragraph{Signs and orientation.}
In \eqref{eq:H} and \eqref{eq:two-paths} the closing edge carries the
sign $s_\eta$.  Prefixes start at the $v$ side of $e$ and suffixes at
the $u$ side, as in the definitions of $d_0$ and $f_0$.
The factors $1$ and $1/2$ in \eqref{eq:cut-path} match those in
$c_vu_vu'_v=b^1_v+\frac12b^3_v$ from \eqref{eq:diag-table}.

\subsection{Proof of Theorem~\ref{thm:switch}}\label{sec:switch-proof}

\paragraph{Part \ref{it:switch-cycle-sum}.}
For each step put
$b_*=\sum_{\eta:\ell\le D}(1+\ell)b_w$; then $\EE b_*^2=O(M^{-1})$ (the
diagonal by \eqref{eq:assignments} and \eqref{eq:rho-bounds}, distinct
paths by the run counting above).  Let $r_*$ be the supremum of
$\abs{\mathcal R}$ on a slightly larger disc, so $\EE r_*^2=O(M^{-2})$ by
Proposition~\ref{prop:one-switch}.  Switches on different base edges
commute, so the steps can be regrouped edge by edge using the same row
pairs; the initial and final lifts are unchanged, the regrouped steps are
again independent uniform switches on prescribed edges, and every group
starts from a uniform lift, because a switch at uniformly chosen rows
preserves the uniform law.  In particular the lift before each step is
uniform, and the moment bounds hold at every step.

\emph{All intermediate lifts at once.}  Fix a group, with base edge $e$,
$k_e\le k$ steps and uniform initial lift $H_0$.  Run the dynamics of
Theorem~\ref{thm:stationary} with $r_e=1$ and all other rates zero, started
from $H_0$, on $[0,1]$.  Its jump chain consists of independent uniform
switches on $e$, so its first $k_e$ jumps have the law of the group, and the
number of jumps by time $1$ is Poisson with mean $M/2$, hence at least
$k_e$ with probability $1-o(1)$ since $k=o(M)$.  By the proof of
Theorem~\ref{thm:stationary} (the coupling in which $F_M$, $D_{0,M}$ and
$D_{j,M}$ are uniformly close to their limits on $[0,1]$, uniformly in
$J\in K$ and on complex compact sets of $u$, together with
\eqref{eq:W-positive} and the paragraph on zeros), the suprema of $|D_{j,M}|$ and of $|F_M|$ on any fixed compact
$u$-set are tight. The reciprocal of $|\partial_u F_M(a_{j,M})|$ is tight as well,
since $A'_\infty(a_j)$ is bounded away from zero on $K$ and the infimum
in \eqref{eq:W-positive} is almost surely positive. Derivative convergence
here follows from Cauchy's formula on a larger compact set.

More precisely, fix $\varepsilon>0$. By the uniform zero statement of
Theorem~\ref{thm:stationary} first choose a deterministic $R_0$ so that
the scaled $j$-th zeros of all intermediate lifts lie in $|y|\le R_0/2$
except on an event of probability at most $\varepsilon/2$ for large $M$.
Then choose finite bounds for the preceding suprema and reciprocal with
additional failure probability at most $\varepsilon/2$, allowing for the
finitely many groups, ranks and parameters. The Poisson jump-count
failure adds $o(1)$. On the resulting event, call the lifts \emph{good}.
Uniformly on $|y|\le R_0+1$,
\[
 f_H(y)=-\frac{A'_M(a_{j,M})D_{j,M}}{n}
       +\frac yn \partial_u F_M(a_{j,M})+O_\varepsilon(M^{-1/3}).
\]
Cauchy's estimates give the differentiated bounds on $|y|\le R_0$,
so $f_H$ and its first two derivatives are bounded there and $|f_H'|$
is bounded away from zero. The constants may depend on $\varepsilon$.
Only a maximum of the one-step sizes will be needed; their sum need
not tend to zero.

\emph{One step.}  By Chebyshev's inequality and a union bound,
$\PP(\max_{\rm steps}(b_*+r_*)>\eta)\le Ck/(M\eta^2)\to0$ for every
$\eta>0$.  With $A=\sum s_\eta A_w$ and $B_0=\sum s_\eta B_w$, at the old
root $y_-$ of a good lift we have $U=D_f/2$, so
$(1-A/2)D_f(y_-)=B_0U'(y_-)+\mathcal R(y_-)$, whence
$\abs{y_+-y_-}=O(b_*+r_*)$, $\abs{D_f'(y_-)}=O(b_*+r_*)$, and
\[
  y_+-y_-=-B_0(\delta(y_-))+O(b_*^2+r_*),
\]
where $y_+$ is the $j$-th zero of $f_{H^\tau}$. Indeed the residual
identity on the larger disc bounds $D_f$ and, on the smaller disc by
Cauchy's estimate, its derivative by $O_\varepsilon(b_*+r_*)$.
Taylor expansion at $y_-$ and Rouch\'e's theorem then give a nearby zero.
The uniform affine approximation for the new lift gives at most one zero
in $|y|\le R_0$ (its derivative differs uniformly from a nonzero constant
by $O_\varepsilon(M^{-1/3})$), identifying the rank. In the linear term
one may replace $U'$ by $f_{H^\tau}'$ at cost $O_\varepsilon(b_*^2+r_*)$.
On this event and for $\max(b_*+r_*)\le\eta$ with sufficiently
small fixed $\eta=\eta(\varepsilon)$, the sum of absolute errors is
bounded by $C_\varepsilon\sum(b_*^2+r_*)$. The latter has unconditional
expectation $O_\varepsilon(k/M)$. Thus the probability of error larger
than $A k/M$ is at most $\varepsilon+o(1)+C_\varepsilon/A$. Taking $A$
large after fixing $\varepsilon$ gives $\Op(k/M)$. On the same good
event, replacing $\delta(y_-)$ by $0$ costs at most the supremum of this
error over the fixed $y$-disc. Its expectation is
$O_\varepsilon(M^{-2/3}\mathrm{poly}(D)/M)$ per step, and $-B_w(0)=w_c+O(\ell b_w^2)$ costs $O(1/M)$ per step.
Finally, the simple cycles created or destroyed by the step that contain
exactly one of the two old (resp.\ new) edges and avoid the other two ends
are in bijection with the signed paths; the cycles that leak (through the
other two ends) have expected total weight $O(\mathrm{poly}(D)/M^2)$ per
step, because given the lift and one chosen row the other row is uniform and
lies on a given cycle with probability at most $2\ell/(M-1)$.  Summing gives
\ref{it:switch-cycle-sum}.  The same proof applies to every fixed rank with
the same right-hand side.

\paragraph{Why the maximum matters.}\label{par:unsigned-mass}
For fixed couplings, write $b_{*,i}$ for the unsigned path mass at step $i$.
Orient each base edge as in the switch, put $a_w=(1+\ell)b_w$, and set
\[
 S_e(D)=\sum_{w:a_0=e,\ \ell\le D}a_w
       =\sum_{\ell=3}^D(1+\ell)(\NB_\beta^\ell)_{ee}
       =\tfrac12 p_eD^2+O(D).
\]
The last equality follows from the similarity to $P$ and bounded partial
sums of $(P^\ell)_{ee}-p_e$, also in the periodic case. We claim that
\begin{equation}\label{eq:unsigned-mass}
 \EE\left|\sum_{i=1}^k b_{*,i}-\frac4M\sum_{i=1}^k S_{e_i}(D)\right|
 \le C\bigl(\sqrt{k/M}+k/M\bigr).
\end{equation}
Hence the unsigned sum tends to zero in probability exactly when
$kD^2/M\to0$. For $e_i=e$ and $k\sim cM/(\log M)^2$ with $c>0$ it tends
in $L^1$ to $2cC_0^2p_e$. This concerns the majorant for the paths, not
the signed displacement.

Indeed, let $Z_e=\sum_w a_w N_w$ over the same words, where $N_w$ counts
starting rows giving a simple lifted cycle with the indicated first edge.
There is no division by a period. The ratio of the products of falling
factorials for the vertex labels and for the prescribed permutation entries
gives $\EE N_w=1+O(D^2/M)$, and the same estimate holds for the expected
count of disjoint presentations of two prescribed words. Thus
$\EE Z_e=S_e(D)+O(D^4/M)$ and the disjoint term in $\EE Z_e^2$ differs
from $(\EE Z_e)^2$ by $O(D^6/M)$.

Intersecting pairs contribute $O(1)$. For each underlying cycle there are
at most $2\ell$ presentations of equal weight, giving a bound
$C\sum_w\ell a_w^2=O(1)$ by exponential decay of $\max_{\abs{w}=\ell}b_w$
and boundedness of $(\NB_\beta^\ell)_{ee}$. For distinct cycles, expose the first
cycle and start the second at a common vertex, allowing at most $D^2$
choices of vertex and cyclic shift for its fixed word. A simple distinct
cycle must leave the exposed edges and hit the first cycle by a fresh
permutation entry. Until a vertex repeats there are at most $D$ such
queries, each with hit probability at most $D/(M-2D)$. This bounds the
expected count by $O(D^4/M)$ per word pair and the weighted sum by
$O(D^8/M)$. In particular $\operatorname{Var} Z_e=O(1)$.

Given the lift before a step, the old part of $b_{*,i}$ has conditional
mean $2Z_e/M+O(DZ_e/M^2)$, since the other selected row has at most
$2D$ forbidden choices per cycle. This mean differs from $2S_e(D)/M$
by $O(1/M)$ in $L^1$. The second moment of the old part is $O(1/M)$
by the intersecting-pair bound, applied to each selected row separately.
Subtracting the conditional means gives martingale differences whose
sum has $L^2$ norm $O(\sqrt{k/M})$. Conditional on the entire list of row
pairs the final lift is uniform. Reversing the list therefore gives the
same argument for the new part, proving \eqref{eq:unsigned-mass}.

\paragraph{Part \ref{it:switch-law}.}
It remains to compare the increment of the truncated cycle sum
$F_i(H)=\sum_{\ell(c)\le L}w_c(J^{(i)})W_c(H)$, $L=\lfloor C_0\log M\rfloor$,
with the Poisson sum.  Here $C_0$ is the constant of
\ref{it:switch-cycle-sum}; its proof works for every sufficiently large
$C_0$, so we may assume $C_0>1/s_{\min}$, where $s_{\min}$ is the minimum of
$-\log\beta_e(J)$ over the edges and the couplings in the compact set.  The
error of \ref{it:switch-cycle-sum} is $\op(h\Tlog)$ because $k/M=h/2$ and
$\Tlog\to\infty$, and replacing $\lceil C_0\log M\rceil$ by $L$ changes the
increment by $\op(h\Tlog)$ (Remark~\ref{rem:inc-cutoff}).

\begin{proposition}[Cycle increments]\label{prop:increments}
In the setting of Theorem~\ref{thm:switch}, with
$D_c^\pm$ the numbers of simple cycles of type $c$ in $H'$ but not in $H$,
resp.\ in $H$ but not in $H'$:
\begin{enumerate}[label=(\alph*)]
\item for every fixed $A>0$ and $\mathcal C=\bigcup_i\{c:\abs{S_c^{(i)}-\Tlog}\le A\}$,
$\dTV\bigl((D_c^+,D_c^-)_{c\in\mathcal C},(P_c^+,P_c^-)_{c\in\mathcal C}\bigr)\to0$;
\item $\dBL\bigl((\Delta F_i/(h\Tlog))_i,(U_i/(h\Tlog))_i\bigr)\to0$, where
$U_i=\sum_cw_c(J^{(i)})(P_c^+-P_c^-)$.
\end{enumerate}
\end{proposition}

The number of types in the window $\mathcal C$ in (a) may grow with $M$;
the statement is a total variation bound for the whole vector at once, not
for each fixed finite subfamily, and its proof depends on the window only
through its total Poisson mass, which is bounded.

\begin{proof}[Outline]
The proof is given in Appendix~\ref{app:increments}; we describe its
structure.  (a) A closed word at a fixed directed edge with cost in
$[x,x+1)$ has probability $e^{-S_c}$ under the walk $P$, so there are
$O(e^x)$ of them, and $O(e^{x-s_{\min}j})$ if $j$ letters at one end are
prescribed (Lemma~\ref{lem:inc-words}); a fixed word lifted from a fixed
row closes into a simple cycle with probability $M^{-1}(1+O(\ell^2/M))$
(Lemma~\ref{lem:inc-one-word}).  Reveal the switched rows and their old and
new edges (the \emph{principal} edges), then explore the common part of
the two lifts from the ends of the principal edges (the \emph{roots}) to
depth $\kappa=\lfloor\varrho\Tlog\rfloor$, declaring bad the roots that carry
two roles or whose trees collide; their expected number is $o(k)$, and the
unrevealed part of each permutation stays uniform
(Lemma~\ref{lem:inc-explore}).  The changed cycles with one good principal
edge whose middle path, between a leaf of each tree, avoids the explored
vertices are counted exactly by indicators of labelled middle paths.  The
expected number of all other changed window cycles, in particular of those
through colliding roots and of those through two or more touched rows, tends
to zero, by comparing the expected number of changed cycles with the sum of
the conditional means of the indicators; the latter also identifies the
Poisson means in $\ell^1$ over the whole window
(Lemma~\ref{lem:inc-leak}).  Given the exploration, the coupling form of
Stein's method for Poisson process approximation
(Lemma~\ref{lem:inc-stein}, after \cite{barbour1988stein}), with the
coupling obtained by forcing a middle path through switches
(Lemma~\ref{lem:inc-forcing}), reduces the approximation of all indicators
at once to counts of pairs: disjoint middle paths interact at relative
order $O(\Tlog^2/M)$, overlapping ones contribute $O(\Tlog^9/M)$ and, when
they share a leaf, $O(\Tlog^6e^{-s_{\min}\kappa})$
(Lemma~\ref{lem:inc-pairs}).

(b) Long side $S_c>\Tlog+A$: two different words through the same row have
covariance $O(L^3/M^3)$ (Lemma~\ref{lem:inc-cov}), so the change of the
weighted long cycle sum caused by one switch has second moment
$O((\Tlog+A+1)^2he^{-A}/M+L^7/M^3)$ (Lemma~\ref{lem:inc-one-long}); the
averaging operators of switches are commuting self-adjoint contractions, so
these bounds add over the $k$ steps (Lemma~\ref{lem:inc-many}) and give
$Ce^{-A}$ after normalisation.  Short side $S_c<\Tlog-A$: some change happens
with probability $O(he^{\Tlog-A})=O(e^{-A})$.  The window
$\abs{S_c-\Tlog}\le A$ is (a).  The Poisson side has the same tails.
\end{proof}

Combining Proposition~\ref{prop:increments}(b) with
\ref{it:switch-cycle-sum} proves \ref{it:switch-law}.  \qed

\subsection{Proof of the short-time limits}\label{sec:switch-short}

\begin{proof}[Proof of Proposition~\ref{prop:cycle-short}]
\emph{Walk representation.}  Let $(A_i)$ be the Markov chain with
transition $P$, $S_n=\sum_{i=1}^ns_{A_i}$, $s_a=-\log\beta_a$, and similarly
$R_n,G_n$.  On closed paths the Doob transform cancels and a path has
probability $e^{-S_n}$.  Counting rooted oriented presentations
($2n/k$ for a $k$-fold repetition; reversal never coincides with a rotation
because a non-backtracking closed walk has no reflection symmetry), for
every non-negative $F$ that does not depend on root and orientation,
\begin{equation}\label{eq:walk-rep}
  2\sum_c\gamma_cF(c)=\sum_{n\ge1}\sum_a\EE_a\Bigl[\bone\{A_n=a\}\frac{e^{S_n}}nF(c)\Bigr].
\end{equation}
\emph{Characteristic function.}  The particles present at time $0$ and dead
by time $h$, and those born afterwards and alive at $h$, are independent
Poisson with means $\gamma_c(1-e^{-hR_c})$.  So the joint characteristic
function is $e^{-\Xi_h}$ with
\[
 \Xi_h=2\sum_c\gamma_c(1-e^{-hR_c})(1-\cos Q_c),\qquad
 Q_c=\sum_i\frac{\theta_iG^{(i)}_c}{h\Tlog(e^{S^{(i)}_c}+1)},
\]
and by \eqref{eq:walk-rep} with $e^{\Tlog}=1/h$,
\[
 \Xi_h=\sum_n\sum_a\EE_a\Bigl[\bone\{A_n=a\}e^{S_n-\Tlog}\frac{1-e^{-hR_n}}{nh}(1-\cos Q_c)\Bigr].
\]
\emph{Renewal.}  For $f$ continuous with bounded support,
$\sum_n\sum_a\EE_a[\bone\{A_n=a\}f(S_n-\Tlog)]\to\alpha^{-1}\int f$.  Indeed
the first return cost to $a$ has mean $\alpha/p_a$, and it is non-lattice:
otherwise inserting any closed walk into a return path would put all $S_c$
in one lattice.  Blackwell's renewal theorem \cite[\S XI.1]{feller1971vol2}
gives density $p_a/\alpha$ at $a$; other initial states are handled by the
first hitting time of $a$, since a path visits each unit interval of cost
at most $1+1/\min s_a$ times.  On $\abs{S_n-\Tlog}\le L$ the ergodic theorem
gives $n/\Tlog\to1/\alpha$, $G_n/n\to\bar g$, $R_n/n\to\bar r$, and
$(1-e^{-hR_n})/(nh)\to\bar r$.

\emph{One transition matrix.}  If all $P_i$ coincide, the truncated
exponent converges to
$\frac{\bar r}\alpha\int_{-L}^{L}e^y\bigl(1-\cos(e^{-y}\sum_i\theta_i\bar g_i/\alpha)\bigr)\dd y$;
the left tail is $O(e^{-L})$, the right tail is bounded by
$C(1+y/\Tlog)^2e^{-y}$, and
\[
  \int_\R e^y\bigl(1-\cos(xe^{-y})\bigr)\dd y=\int_0^\infty\frac{1-\cos(xt)}{t^2}\dd t=\frac\pi2\abs x .
\]
This is the Cauchy limit with scales $\pi\bar r\bar g_i/(2\alpha^2)$.

\emph{Different transition matrices.}  View $\Xi_h$ as half the squared norm
of $(e^{\ii Q_c}-1)_c$ in $\ell^2$ with weights $2\gamma_c(1-e^{-hR_c})$; the
tails are controlled as before.  In the window $\abs{S_n-\Tlog}\le L$ of
$P$, the cost of $P'\ne P$ has $P$-stationary mean
\[
  \sum_bp_bs'_b=\alpha+\sum_{a,b}p_aP_{ab}\log\frac{P_{ab}}{P'_{ab}}>\alpha ,
\]
where the sum is over allowed transitions. Indeed the log ratio of the
Perron vector factors cancels by stationarity, and the remaining relative
entropy is strictly positive since $p_a>0$ and at least one row differs.
Thus $S'_n/\Tlog$ tends to a constant larger than one in the $P$ window.
For fixed $L$, the number of visits there is bounded deterministically;
on each such visit $e^{S_n-\Tlog}(1-e^{-hR_n})/(nh)$ is bounded as well.
Dominated convergence therefore gives vanishing weight to the intersection
of the two windows. Group coordinates by their kernel and write $x,y$
for the phases of two groups. The bound
\[
 |(1-\cos(x+y))-(1-\cos x)-(1-\cos y)|
 \le 2\sqrt{1-\cos x}\sqrt{1-\cos y}
\]
follows by taking the real part of $(e^{\ii x}-1)(e^{\ii y}-1)$.
Outside the intersection at least one phase is outside its own window.
Cauchy--Schwarz bounds the summed cross term there by the square root of
the corresponding tail energy times a bounded factor. First let $h\downarrow0$,
then $L\to\infty$. For finitely many groups use
$|e^{\ii\sum x_j}-1|\le\sum_j|e^{\ii x_j}-1|$ to reduce to pairs.
The exponents therefore add, giving independence.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fisher}]
Let $U_n=\sum_{i\le n}\psi_{A_{i-1}A_i}$ and $H_{ab}=\nabla^2\log P_{ab}$.
Row sums give $\sum_bP_{ab}\psi_{ab}=0$ and
$\sum_bP_{ab}(H_{ab}+\psi_{ab}\psi_{ab}^{\mathsf T})=0$, so $U_n$ is a martingale
with bounded increments, predictable quadratic variation divided by $n$
converging to $I$, and stationary mean of $H$ equal to $-I$. On a fixed
window the following is convergence of finite measures, not of the law
at one fixed time:
\[
 \sum_a\sum_{n\ge1}\PP_a\bigl(A_n=a,\ |S_n-\Tlog|\le L,\
 (S_n-\Tlog,U_n/\sqrt\Tlog)\in\dd y\,\dd z\bigr)
 \ \Longrightarrow\
 \alpha^{-1}\bone_{[-L,L]}(y)\dd y\,\mathcal L(Z)(\dd z).
\]
Indeed, stop at the first $\tau$ with $S_\tau\ge\Tlog-\Tlog^{1/4}$.
The costs are bounded above and bounded away from zero. Thus $\tau=O(\Tlog)$
and $\tau/\Tlog\to1/\alpha$ almost surely. For each initial state the
stopped martingale array has limiting quadratic variation $I/\alpha$
after scaling and increments $O(\Tlog^{-1/2})$; apply the martingale
central limit theorem \cite[Theorem~3.2]{hallHeyde1980martingale} to each
scalar projection. In the window, replacing $U_n$ by $U_\tau$ costs
$O(\Tlog^{1/4})$ before scaling and the number of visits is bounded for
fixed $L$. Conditional on the stopped path, the remaining distance is
$\Tlog^{1/4}+O(1)$. The renewal limit for returns to $a$ is uniform over
the finitely many restart states and all such distances. Testing first
against products of bounded continuous functions gives the asserted
limit with contribution $p_a/\alpha$ from each $a$. For
$P^{(v)}=P(\lambda_0+v/\sqrt\Tlog)$ the log-likelihood ratio on closed
paths is $\Lambda_{v,n}=S_n-S_n^{(v)}=v^{\mathsf T}U_n/\sqrt\Tlog+\frac1{2\Tlog}\sum
v^{\mathsf T}H_{A_{i-1}A_i}v+o(1)$, so $e^{\Lambda_{v,n}}\to L_v(Z)$ jointly.  The
phase coefficients are
$\frac{G_n^{(v)}}{\Tlog}e^{-(S_n-\Tlog)}e^{\Lambda_{v,n}}(1+o(1))$, and the
window exponent becomes
$\frac{\bar r}\alpha\int e^y\EE[1-\cos(e^{-y}\frac{\bar g}\alpha\sum_i\theta_iL_{v_i}(Z))]\dd y$.
The right tail with squared likelihood ratios is controlled by the change
of measure $\widehat P_{ab}=(P^{(v)}_{ab})^2/(P_{ab}C_a)$ on allowed
transitions, zero otherwise, with
$C_a=1+\sum_{b:P_{ab}>0}(P^{(v)}_{ab}-P_{ab})^2/P_{ab}\le1+C/\Tlog$.
On a unit cost strip $S_n-\Tlog\in[j,j+1)$, $j\ge0$, one has
$n\le(\Tlog+j+1)/\min s_a$. The product of the $C_a$ factors is thus
bounded by $C'\exp(C'j/\Tlog)$. The visit bound still holds under
$\widehat P$, so $1-\cos x\le x^2/2$ and Cauchy--Schwarz over the finitely
many coordinates bound the strip contribution by
$C''(1+j/\Tlog)^2 e^{-j/2}$ for large $\Tlog$. The left tail uses
$1-\cos x\le2$ as before. The integral
formula above gives the exponent.  For the difference,
$\sigma_0\EE\abs{L_v-L_w}$: under $L_v$-tilting $\log(L_v/L_w)$ is normal with
mean $d^2/2$ and variance $d^2$, and with sign reversed under $L_w$; this
gives $\sigma_0\{4\Phi(d/2)-2\}$ for $d>0$ by splitting at $L_v=L_w$.
For $d=0$ the two likelihoods agree almost surely and the difference
vanishes, as the formula also gives.
\end{proof}

\section{Open problems}\label{sec:open}

\paragraph{One switch at low temperature.}
Theorem~\ref{thm:switch} is restricted to the high-temperature region
\eqref{eq:high-temp} and to fixed ranks at the principal edge.  At low
temperature the low zeros lie in the positive-density region near $t=0$,
where the sample is a superposition of two waves
(Proposition~\ref{prop:bulk}). For a regular base with uniform coupling,
does $N\Delta t_j$ admit an approximation by the imaginary part of
the cycle increment with weights $\log(1+\beta^\ell)$ divided by
$\pi F'_J$, as suggested by \eqref{eq:D-static}? The weights now decay
like $\abs\beta^\ell$ with $q\abs\beta<1$, so the high-temperature
scale need not persist. The analogue of the cancellation
\eqref{eq:two-paths} has to be carried out for two waves.

\paragraph{Irregular bases in the positive-density region.}
Theorem~\ref{thm:static} assumes a regular base and uniform coupling, where
the bulk two-wave representation and the confluence analysis are
available.  For an irregular base, or for edge-dependent couplings, the
positive-density region is not described here; neither the uniform spacing
of zeros nor the displacement field is known there.

\paragraph{Growing ranks under one switch.}
Theorem~\ref{thm:switch} concerns fixed ranks.  By
Corollary~\ref{cor:edge-static} the static displacement is common to all
ranks $j=o(N)$, but the one-switch estimate uses the Airy scale at a fixed
mean zero.  Does $N\Delta t_j/(h\log(1/h))$ have the same limit for
$j=j_M\to\infty$, and how does it cross over to the bulk?

\paragraph{The static error at the scale of one switch.}
Theorem~\ref{thm:static} has error $\op(1/N)$; the effect of one switch is
of order $(\log M)/(NM)$.  Is there a static expansion of $t_j-\tbar_j$ to
order $1/(NM)$ that would contain Theorem~\ref{thm:switch} as a difference?

\paragraph{Second moments.}
Corollary~\ref{cor:increments} gives covariances of the limit.  Convergence
of the second moments of the finite-$M$ displacements, and limits for time
differences that shrink with $M$ other than those of
Theorem~\ref{thm:switch}, are not proved.

\appendix
\section{Cycle increments under \texorpdfstring{$o(M)$}{o(M)} switches}\label{app:increments}

This appendix proves Proposition~\ref{prop:increments}.  The setting is that
of Theorem~\ref{thm:switch}: the base $G=(V,E)$ is connected, simple, of
minimum degree at least three, and $d_G$ denotes its maximum degree; the
switched base edges $e_1,\dots,e_k$ are prescribed, $1\le k=o(M)$,
$h=2k/M$, $\Tlog=\log(1/h)$.  The couplings $J^{(1)},\dots,J^{(m)}$ range in
a compact subset $K$ of \eqref{eq:high-temp} and may depend on $M$.  We write
$\beta^{(i)},g^{(i)},S^{(i)}_c,w^{(i)}_c$ for the quantities
\eqref{eq:edge-weights}--\eqref{eq:cycle-weights} at $J^{(i)}$ and
$s^{(i)}_a=-\log\beta^{(i)}_a$ for a directed edge $a$ (the value of the
underlying edge).  By Lemma~\ref{lem:edge-weights} and compactness there are
constants with
\[
  0<s_{\min}\le s^{(i)}_a\le s_{\max},\qquad 0<g^{(i)}_a\le g_{\max},
\]
and, if $u^{(i)}>0$ is a right Perron vector of $\NB\diag(\beta^{(i)})$ (whose
spectral radius is one), $\max_au^{(i)}_a/\min_au^{(i)}_a\le c_u$.  Let
$P^{(i)}_{ab}=\NB_{ab}\beta^{(i)}_bu^{(i)}_b/u^{(i)}_a$ be the
non-backtracking walk of Section~\ref{sec:switch-consequences}.

\emph{Constants.}  $C$ denotes a constant depending only on $G$, $K$ and $m$;
$C_A$ may depend in addition on the window parameter $A$.  Neither depends
on $M$, $k$, the sequence of switched edges, or on the number of cycle types
in the window.  This last point is the reason for the form of the argument:
the number of types in the window $\mathcal C$ of
Proposition~\ref{prop:increments}(a) may grow with $M$, so a Poisson
approximation for a fixed finite family of types, followed by a diagonal
argument, would not suffice.  (It need not grow, and it can even vanish
along a sequence of $M$: for $K_4$ with a constant coupling all costs are
integer multiples of one number.)  Every estimate below is in terms of the
total Poisson mass of the window, which is bounded
(Lemma~\ref{lem:inc-words}), and of counts of pairs; the number of types
never enters.

\emph{Scales.}  Put $\ell_A=\lfloor(\Tlog+A)/s_{\min}\rfloor$ and fix
$\varrho>0$ with $2\varrho s_{\max}<1$ and $2\varrho\log d_G<1$; the
exploration depth is $\kappa=\lfloor\varrho\Tlog\rfloor$.  We use repeatedly
\begin{equation}\label{eq:inc-scales}
  ke^{\Tlog}=\frac M2,\qquad \Tlog\le\log M,\qquad
  \frac{k\,d_G^{2\kappa}}M\le\tfrac12e^{-(1-2\varrho\log d_G)\Tlog},
\end{equation}
so that $\Tlog^p/M$, $\Tlog^pk\,d_G^{2\kappa}/M$, $\Tlog^ph$ and
$\Tlog^pe^{-s_{\min}\kappa}$ tend to zero for every fixed $p$, while
$\Tlog\to\infty$.  All statements ``for large $M$'' are uniform in the
remaining data.

\subsection{Words}\label{app:inc-words}

For a directed edge $a$, a \emph{closed word at $a$} of length $\ell$ is a
sequence $w=(a_0,a_1,\dots,a_{\ell-1})$ with $a_0=a$ and
$\NB_{a_{t-1}a_t}=1$ for $1\le t\le\ell$, where $a_\ell:=a$.  Its cost is
$S^{(i)}_w=\sum_{t=1}^{\ell}s^{(i)}_{a_t}$ and its type $c(w)$ is the class of
the closed walk up to rotation and reversal; $S^{(i)}_w=S^{(i)}_{c(w)}$.  A base
edge $e$ with its reference orientation $u_e\to v_e$ is also regarded as a
directed edge.

\begin{lemma}[Counting words]\label{lem:inc-words}
\begin{enumerate}[label=(\roman*)]
\item For every base edge $e$ and type $c$, the closed words at $e$ of type
$c$ are exactly $\gamma_cm_e(c)$ in number.
\item For every $i$, every directed edge $a$, every $x\ge0$, $j\ge0$ and
prescribed $b_1,\dots,b_j$, counting only words with $\ell>j$,
\[
  \#\{w\ \text{closed at }a:\ (a_1,\dots,a_j)=(b_1,\dots,b_j),\
     x\le S^{(i)}_w<x+1\}\le Ce^{x-s_{\min}j},
\]
and the same holds with the last $j$ letters $(a_{\ell-j},\dots,a_{\ell-1})$
prescribed.  For every $\ell$, $\sum_{w}e^{-S^{(i)}_w}\le1$ over the closed
words at $a$ of length $\ell$.
\item Consequently, with $\mathcal C$ as in Proposition~\ref{prop:increments}
and $R_c=\sum_em_e(c)r_e$: the closed words at $e$ with type in
$\mathcal C$ are at most $C_Ae^{\Tlog}$ in number, at most
$C_Ae^{\Tlog-s_{\min}j}$ if $j$ first or last letters are prescribed, all
have length between $(\Tlog-A)/s_{\max}$ and $\ell_A$, and
\[
  \sum_{c\in\mathcal C}\gamma_cm_e(c)\le C_Ae^{\Tlog},\qquad
  \sum_{c\in\mathcal C}h\gamma_cR_c\le C_A,\qquad
  \sum_{c:\,S^{(i)}_c<\Tlog-A}h\gamma_cR_c\le Ce^{-A}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A type of length $\ell$ that is the $k_c$-th power of a primitive walk
has $2\ell/k_c$ distinct rooted oriented representatives (rotations of the
walk and of its reversal; a reversal is never a rotation, see
\eqref{eq:walk-rep}), each representative arising from $k_c$ of the $2\ell$
pairs (rotation, orientation).  Each of the $m_e(c)$ traversals of $e$ is
traversed $u_e\to v_e$ in exactly one of the two orientations, so exactly
$m_e(c)$ of these $2\ell$ pairs start with $e$ in the reference
orientation, giving $m_e(c)/k_c=\gamma_cm_e(c)$ distinct words.  (For
$\ell\le10$ on $K_4$, $K_{3,3}$ and the prism this is checked against
$\sum_{\ell(c)=\ell}\gamma_cm_e(c)=(\NB^\ell)_{ee}$.)

(ii) Let $(A_t)$ be the Markov chain with transition $P^{(i)}$ started at
$A_0=a$, and $S_t=\sum_{r=1}^ts^{(i)}_{A_r}$.  For a closed word $w$ of
length $\ell$ the Perron factors telescope, so
$\PP(A_1=a_1,\dots,A_\ell=a_\ell)=e^{-S_w}$.  A closed word at $a$ of length
$\ell$ is the same as a path of the chain with $A_\ell=a$; hence for fixed
$\ell$ the sum of $e^{-S_w}$ is $\PP(A_\ell=a)\le1$, and
\[
  \sum_{w}e^{-S_w}
  =\EE\bigl[\#\{t\ge j+1:A_t=a,\ S_t\in[x,x+1)\};\
       (A_1,\dots,A_j)=(b_1,\dots,b_j)\bigr],
\]
the sum being over the words in the statement.  Since $S_t$ increases by at
least $s_{\min}$ per step, the count is at most $1+1/s_{\min}$, and
$\PP((A_1,\dots,A_j)=(b_1,\dots,b_j))\le c_ue^{-s_{\min}j}$.  Each word in the
sum has $e^{-S_w}\ge e^{-x-1}$, which gives the bound with
$C=e(1+1/s_{\min})c_u$.  For the last letters apply this to the reversed
words: $w\mapsto(\rev a,\rev a_{\ell-1},\dots,\rev a_1)$ is a bijection onto
the closed words at $\rev a$ that preserves the cost, because $\beta$ is
the same on both orientations.

(iii) A type in $\mathcal C$ has $\abs{S^{(i)}_c-\Tlog}\le A$ for some $i$,
hence $s_{\min}\ell\le S^{(i)}_c\le s_{\max}\ell$ gives the bounds on the
length.  Sum (ii) over the $m$ couplings and the $2A+2$ unit intervals
meeting $[\Tlog-A,\Tlog+A]$.  With (i), $\sum_{c\in\mathcal C}\gamma_cm_e(c)$
is the number of window words at $e$, and
$h\sum_c\gamma_cR_c=h\sum_er_e\sum_c\gamma_cm_e(c)\le C_Ahe^{\Tlog}=C_A$.  For
the last bound sum (ii) over the unit intervals below $\Tlog-A$.
\end{proof}

\begin{lemma}[One lifted word]\label{lem:inc-one-word}
Let $e$ be a base edge, $x\in[M]$ a row, and $w$ a closed word at $e$ of
length $\ell<M$ that visits the base vertex $z$ exactly $v_z$ times and
traverses the base edge $e'$ exactly $m_{e'}$ times.  In a uniform lift,
the probability that the lift of $w$ starting with the $e$-edge at
$(u_e,x)$ is a simple cycle equals
\[
  \frac{\prod_z(M)_{v_z}}{M\prod_{e'}(M)_{m_{e'}}},
\]
and it lies between $M^{-1}(1-\ell/M)^{\ell}$ and
$M^{-1}(1-\ell/M)^{-\ell}$.  In particular, for every $C'>0$ there is
$M_0(C')$ such that for $M\ge M_0(C')$ and $\ell\le C'\log M$ it equals
$M^{-1}(1+\theta\,2\ell^2/M)$ with $\abs\theta\le1$.  We use the lemma only
in this range.
\end{lemma}

\begin{proof}
Since $\sum_zv_z=\sum_{e'}m_{e'}=\ell<M$, no factor vanishes and the
bounds follow from $(M-\ell)^{v}\le(M)_v\le M^v$; for $\ell\le C'\log M$
and $M$ large, $(1-\ell/M)^{\ell}\ge1-\ell^2/M$ and
$(1-\ell/M)^{-\ell}\le e^{\ell^2/(M-\ell)}\le1+2\ell^2/M$.  For the
formula:
The lift is a simple cycle exactly when there are labels for positions
$1,\dots,\ell-1$, distinct within each fibre and different from $x$ in the
fibre of $u_e$, such that the $\ell$ prescribed correspondences hold.  There
are $\prod_z(M)_{v_z}/M$ such labellings.  Their correspondences are
distinct pairs (row, image), injective for each base edge because the
vertices are distinct and $G$ is simple, and the independent uniform
permutations realise them with probability $\prod_{e'}1/(M)_{m_{e'}}$.  The
events for different labellings are disjoint.
\end{proof}

\subsection{Switches, principal edges and roots}\label{app:inc-roots}

Let $\mathcal S$ be the list of selected row pairs.  For a base edge $e$ let
$\tau_e=t_1\circ t_2\circ\dots$ be the product of the transpositions of the
steps on $e$, in their order, and $I_e=\{x:\tau_e(x)\ne x\}$.  Then
given $\mathcal S$, each of $H=(\sigma_e)_e$ and $H'=(\sigma_e\circ\tau_e)_e$
is marginally uniform, since right multiplication by fixed permutations
is a bijection. We do not assert independence of $\mathcal S$ from the
pair $(H,H')$. A row occupying
exactly one of the $2k_e$ slots of the steps on $e$ is moved, and a row
$x$ is selected at a given step with probability $2/M$; hence
\begin{equation}\label{eq:inc-moved}
  \PP(x\in I_e)\le\frac{2k_e}M,\qquad
  \EE\sum_e\bigl(2k_e-\abs{I_e}\bigr)\le\frac{4k^2}M,
\end{equation}
the second because $2k_e-\abs{I_e}$ is at most twice the number of pairs
of slots in different steps carrying the same row.

For $x\in I_e$ the \emph{old} and \emph{new principal edges} are
\[
  \pi^-_{e,x}=\{(u_e,x),(v_e,\sigma_e(x))\},\qquad
  \pi^+_{e,x}=\{(u_e,x),(v_e,\sigma_e\tau_e(x))\}.
\]
All other edges are common to $H$ and $H'$; let $H_0$ be the common
subgraph, i.e.\ the permutations $\sigma_e$ restricted to $[M]\setminus I_e$.
A \emph{role} is a tail role $(u_e,x)$ or a head role $(v_e,\sigma_e(x))$,
$x\in I_e$; its vertex is a \emph{root}.  Each role lies on exactly one
principal edge of each sign ($\pi^\pm_{e,x}$ for the tail role at $x$;
$\pi^-_{e,x}$ and $\pi^+_{e,\tau_e^{-1}x}$ for the head role at
$\sigma_e(x)$).  Let $\mathcal G_0$ be generated by $\mathcal S$ and the
restrictions $\sigma_e|_{I_e}$.  Given $\mathcal G_0$, the restrictions
$\sigma_e|_{[M]\setminus I_e}$ are independent uniform bijections onto
$[M]\setminus\sigma_e(I_e)$, and $\sigma_e(I_e)$ is a uniform
$\abs{I_e}$-subset of $[M]$, independent over $e$, given $\mathcal S$.
Together with \eqref{eq:inc-moved} and the independence of the $I_e$ for
different $e$, this gives
\begin{equation}\label{eq:inc-double-role}
  \EE\,\#\{\text{roots carrying two or more roles}\}\le\frac{Ck^2}M .
\end{equation}

\begin{lemma}[Changed cycles]\label{lem:inc-changed}
A simple cycle of $H$ (of $H'$) is in $H$ but not in $H'$ (in $H'$ but not
in $H$) if and only if it contains an old (new) principal edge.  The
cycles of $H^\pm$ ($H^-=H$, $H^+=H'$) containing exactly one principal edge,
$\pi^\pm_{e,x}$, are in bijection with the pairs $(\pi^\pm_{e,x},w)$, $w$ a
closed word at $e$, such that the $H^\pm$-lift of $w$ from $(u_e,x)$ is a
simple cycle containing no other principal edge; removing $\pi^\pm_{e,x}$
leaves the $H_0$-path from the head of $\pi^\pm_{e,x}$ to $(u_e,x)$ along
$a_1,\dots,a_{\ell-1}$.
\end{lemma}

\begin{proof}
Since $G$ is simple, an edge of a lift joining $(u_e,x)$ and $(v_e,y)$ lies
over $e$ and is present if and only if the permutation of $e$ sends $x$ to
$y$; the edge $\pi^-_{e,x}$ is present in $H'$ iff $\tau_e(x)=x$, and
similarly for $\pi^+_{e,x}$ in $H$.  A simple cycle traverses its unique
principal edge once; reading it from $(u_e,x)$ across that edge in the
reference direction gives the word, and conversely.
\end{proof}

\subsection{Exploration around the roots}\label{app:inc-explore}

Order the roots in a way determined by $\mathcal G_0$.  The registered set
$\mathfrak N$ is initially the set of roots. Mark all roots carrying
multiple roles bad. Skip a root if it is already bad when its turn comes.
For each remaining root $\rho$, explore $H_0$ breadth first, breaking ties
by a fixed order: for every vertex $z$ of the tree of $\rho$ at
depth less than $\kappa$ and every $H_0$-edge at $z$ other than the edge to
its parent, reveal the other endpoint $z'$ (a \emph{query} if the edge was
not yet revealed).  If $z'\in\mathfrak N$, this is a \emph{collision}: the
root $\rho$ and the root whose tree contains $z'$ (or $z'$ itself, if it is
a root) are declared \emph{bad}, and the exploration of $\rho$ stops.
Otherwise $z'$ is registered in the tree of $\rho$ at depth one more than
$z$. Trees of bad roots, including skipped roots, stay registered.
Let $\mathcal F$ be generated by $\mathcal G_0$
and the exploration.

\begin{lemma}[Exploration]\label{lem:inc-explore}
\begin{enumerate}[label=(\roman*)]
\item $\EE\,\#\{\text{bad roots}\}\le Ck^2d_G^{2\kappa}/M=o(k)$.
\item Given $\mathcal F$, for each base edge $e'$ the unrevealed part of
$\sigma_{e'}$ is a uniform bijection between the unrevealed rows and the
unrevealed images, independently over $e'$; at most
$n^{\rm rev}:=16k\,d_G^{\kappa}$ pairs of each $\sigma_{e'}$ and vertices in
each fibre are revealed or registered.
\item Let $\rho$ be a good root.  The vertex set of the tree
$\mathcal T_\rho$ is the vertex set of the ball of radius $\kappa$ around
$\rho$ in $H_0$, the depth of a vertex is its $H_0$-distance from $\rho$, and
every vertex of depth less than $\kappa$ has all its $H_0$-edges in
$\mathcal T_\rho$; in particular every non-backtracking walk of length at
most $\kappa$ in $H_0$ from $\rho$ runs down $\mathcal T_\rho$.  No vertex
of $\mathcal T_\rho$ other than $\rho$ is a root, $\mathcal T_\rho$ is
disjoint from all other registered vertices, and every vertex of depth
$\kappa$ (a \emph{leaf}) has exactly one revealed edge, the edge to its
parent.  The only edges of $H$ or $H'$ at $\rho$ that are not in $H_0$ are
the principal edges of its unique role.
\end{enumerate}
\end{lemma}

The subgraph of $H_0$ induced on the ball need not be a tree: two leaves,
of the same tree or of different trees, may be joined by an $H_0$-edge (for
$K_4$ and $\kappa=1$ the two children of $\rho$ other than the end of a
principal edge are adjacent in the base, and their lifts may be adjacent).
Such an edge is never queried, so it stays unrevealed; it is not added to
the exploration, and it remains available for the middle paths of
Section~\ref{app:inc-means}, where it can be a middle path of length one.

\begin{proof}
(ii) The exploration is adaptive: each query and the stopping rules are
functions of $\mathcal G_0$ and earlier answers. Given $\mathcal G_0$, for
every feasible transcript the event that it occurs is exactly the event
that the permutations contain the queried pairs, and
all completions are equally likely.  There are at most $4k$ roots, each tree
has at most $\sum_{j\le\kappa}d_G^j\le\frac32d_G^\kappa$ non-root vertices,
and the revealed pairs are the $\abs{I_{e'}}\le2k$ root pairs and the answers
to queries.

(i) A non-parent edge examined in an active tree is fresh: a previous
query incident with this vertex, other than the one that discovered it
or a tree edge already processed, would have hit a registered vertex and
marked its root bad. In particular an earlier collision at a pending root
cannot be counted again. By (ii), a query is answered uniformly among at least $M-n^{\rm rev}\ge
M/2$ candidates, of which at most $n^{\rm rev}$ are registered; there are at
most $n^{\rm rev}$ queries and each collision makes at most two roots bad.
So the expected number of collisions is at most $2(n^{\rm rev})^2/M$; add
\eqref{eq:inc-double-role} and use \eqref{eq:inc-scales}.

(iii) Since $\rho$ was never part of a collision, every edge examined from
its tree led to a vertex that was unregistered at that moment, and no later
query, from this tree or another, landed in it.  So every vertex $z$ of
depth $j<\kappa$ has all its $H_0$-edges in the tree, the other ends being
its parent and its children of depth $j+1$, and $\mathcal T_\rho$ is a tree
(a second edge into a registered vertex would have been a collision).  By
induction on $j\le\kappa$, the vertices at $H_0$-distance $j$ from $\rho$
are exactly the vertices of depth $j$: a vertex at distance $j+1$ is a
neighbour of one at distance $j<\kappa$, hence a child of it, and a child of
a vertex of depth $j$ is at distance at most $j+1$, and not at distance at
most $j$, because by induction those vertices have depth at most $j$ and
every vertex is registered only once.  A non-backtracking walk of length at most $\kappa$ from $\rho$ stays
at vertices of depth less than $\kappa$ before its last step, so it uses only
tree edges, and being non-backtracking in a tree it increases the depth at
every step.  The edges at a leaf are not examined from it.  A second
revealed edge at a leaf would be a principal edge (then the leaf is a root,
registered before it was reached, a collision) or the answer to a query
from another vertex of depth less than $\kappa$ (then that query landed in a
registered vertex, a collision).  A root with a single role is the endpoint
of the principal edges of that role only.
\end{proof}

\subsection{Candidates and their conditional means}\label{app:inc-means}

A principal edge is \emph{good} if both its end roots are good.  Fix a good
$\pi=\pi^\pm_{e,x}$ with head root $\rho^{\rm h}$ and tail root
$\rho^{\rm t}=(u_e,x)$, and a closed word $w=(e,a_1,\dots,a_{\ell-1})$ at $e$
with $c(w)\in\mathcal C$.  By Lemma~\ref{lem:inc-words}(iii) and
$2\varrho s_{\max}<1$, $\ell\ge2\kappa+2$ for large $M$.  By
Lemma~\ref{lem:inc-explore}(iii) the walk $a_1,\dots,a_\kappa$ from
$\rho^{\rm h}$ exists in $\mathcal T_{\rho^{\rm h}}$ (no step is
principal, as $a_1$ is not over $e$) and ends at the \emph{head leaf}
$\lambda^{\rm h}$; the reversed walk
$\rev a_{\ell-1},\dots,\rev a_{\ell-\kappa}$ from $\rho^{\rm t}$ ends at the
\emph{tail leaf} $\lambda^{\rm t}$ of $\mathcal T_{\rho^{\rm t}}$.  The two
trees are disjoint.  The \emph{middle path} has $l=\ell-1-2\kappa\ge1$
edges, along $a_{\kappa+1},\dots,a_{\ell-1-\kappa}$ from $\lambda^{\rm h}$ to
$\lambda^{\rm t}$.  Its first and last edges are not the parent edges of the
two leaves, because $w$ does not backtrack.  For $l=1$ the middle path is a
single edge joining two leaves of different trees, of the kind discussed
after Lemma~\ref{lem:inc-explore}; it is unrevealed.

A \emph{candidate} is $\mathbf i=(\pi,w,\zeta)$, where
$\zeta=(\zeta_1,\dots,\zeta_{l-1})$ are labels of the interior vertices of
the middle path (in the fibres prescribed by $w$), pairwise distinct as
vertices and not registered.  Let $X_{\mathbf i}$ be the indicator that the
$l$ edges of the labelled middle path are in $H_0$, and
$q_{\mathbf i}=\PP(X_{\mathbf i}=1\mid\mathcal F)$.  We call $(\pi,w)$ the
\emph{skeleton} of $\mathbf i$; for a sign $\pm$ and a type $c\in\mathcal C$,
$\mathcal I^\pm_c$ is the set of candidates of that sign and type, and
\[
  Y^\pm_c=\sum_{\mathbf i\in\mathcal I^\pm_c}X_{\mathbf i},\qquad
  m^\pm_c=\sum_{\mathbf i\in\mathcal I^\pm_c}q_{\mathbf i},\qquad
  \lambda_c=\gamma_c\bigl(1-e^{-hR_c}\bigr).
\]

\begin{lemma}[Candidates]\label{lem:inc-candidates}
\begin{enumerate}[label=(\roman*)]
\item If $X_{\mathbf i}=1$, the lift of $w$ along $H^\pm$ from
$\rho^{\rm t}$ is a simple cycle of type $c(w)$ whose only principal edge
is $\pi$; distinct candidates with $X_{\mathbf i}=1$ give distinct cycles.
Hence $Y^\pm_c\le D^\pm_c$ for every $c\in\mathcal C$.
\item $q_{\mathbf i}=\prod_{e'}1/(n_{e'})_{a_{e'}}$, where $a_{e'}$ is the
number of middle edges over $e'$ and $n_{e'}\ge M-n^{\rm rev}$ the number of
unrevealed rows of $e'$.  For every skeleton,
\[
  \sum_\zeta q_{(\pi,w,\zeta)}=\frac{1+\theta\eps_1}M,\qquad
  \abs\theta\le1,\qquad
  \eps_1=\frac{2\ell_A(n^{\rm rev}+\ell_A)}M\to0 .
\]
\item $\sum_{\mathbf i}q_{\mathbf i}\le C_A$ and
$\max_{\mathbf i}q_{\mathbf i}\le2/M$ for large $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The cycle consists of $\pi$, the head branch in $\mathcal T_{\rho^{\rm
h}}$, the middle path and the tail branch in $\mathcal T_{\rho^{\rm t}}$.  The
trees are disjoint, the interior labels are distinct and unregistered, so
the vertices are distinct; all edges other than $\pi$ are in $H_0$.
Lemma~\ref{lem:inc-changed} identifies the cycle with $(\pi,w)$, and its
vertices determine $\zeta$.

(ii) The interior vertices are unregistered, so none of their edges is
revealed, and the edge of each leaf into the middle path is unrevealed by
Lemma~\ref{lem:inc-explore}(iii).  The $l$ correspondences are distinct and
injective for each base edge, and Lemma~\ref{lem:inc-explore}(ii) gives the
product.  The number of admissible $\zeta$ lies between
$(M-n^{\rm rev}-\ell_A)^{l-1}$ and $M^{l-1}$, and $(n_{e'})_{a_{e'}}$ between
$(M-n^{\rm rev}-\ell_A)^{a_{e'}}$ and $M^{a_{e'}}$, with $\sum a_{e'}=l\le\ell_A$.

(iii) There are at most $4k$ principal edges and, by
Lemma~\ref{lem:inc-words}(iii), at most $C_Ae^{\Tlog}$ window words per
principal edge; use (ii) and \eqref{eq:inc-scales}.  A single candidate has
$q_{\mathbf i}\le(M-n^{\rm rev}-\ell_A)^{-1}$.
\end{proof}

\begin{lemma}[No leak; conditional means]\label{lem:inc-leak}
\[
  \EE\sum_\pm\sum_{c\in\mathcal C}\bigl(D^\pm_c-Y^\pm_c\bigr)\to0,
  \qquad
  \EE\sum_\pm\sum_{c\in\mathcal C}\abs{m^\pm_c-\lambda_c}\to0 .
\]
In particular, the expected number of window cycles that change and pass
through a bad root (for instance through a root carrying two roles, or one
whose tree collided), or that contain two or more principal edges, tends to
zero.
\end{lemma}

\begin{proof}
\emph{Upper bound for the changed cycles.}  By Lemma~\ref{lem:inc-changed}
each cycle counted by $D^-_c$ is the $H$-lift of a closed word at some $e$
from some $(u_e,x)$, $x\in I_e$.  Given $\mathcal S$, $H$ is uniform, so by
Lemmas~\ref{lem:inc-one-word} and~\ref{lem:inc-words}(i) and $\abs{I_e}\le2k_e$,
\[
  \EE D^-_c\le\sum_e2k_e\gamma_cm_e(c)\,\frac{(1-\ell_A/M)^{-\ell_A}}M
  \le h\gamma_cR_c\Bigl(1+\frac{2\ell_A^2}M\Bigr),
\]
and the same holds for $D^+_c$ with $H'$, which is also uniform given
$\mathcal S$.

\emph{Lower bound for the captured cycles.}  Let $g^\pm_e$ be the number of
good principal edges $\pi^\pm_{e,x}$.  By Lemma~\ref{lem:inc-candidates}(ii)
and Lemma~\ref{lem:inc-words}(i),
\[
  \frac{1-\eps_1}M\sum_eg^\pm_e\gamma_cm_e(c)\le m^\pm_c
  \le\frac{1+\eps_1}M\sum_eg^\pm_e\gamma_cm_e(c),
\]
and since $g^\pm_e\le\abs{I_e}\le2k_e$,
\[
  \Bigl|m^\pm_c-h\gamma_cR_c\Bigr|\le\eps_1h\gamma_cR_c
   +\frac{\gamma_c}M\sum_em_e(c)\bigl(2k_e-g^\pm_e\bigr).
\]
A root carries at most $d_G$ roles and each role lies on one principal edge
of each sign, so $\sum_e(2k_e-g^\pm_e)\le\sum_e(2k_e-\abs{I_e})+d_G\#\{\text{bad
roots}\}$, whose expectation is $o(k)$ by \eqref{eq:inc-moved} and
Lemma~\ref{lem:inc-explore}(i).  Summing over $c\in\mathcal C$ with
Lemma~\ref{lem:inc-words}(iii),
\[
  \EE\sum_{c\in\mathcal C}\abs{m^\pm_c-h\gamma_cR_c}
  \le C_A\eps_1+C_A\frac{e^{\Tlog}}M\,o(k)=o(1).
\]
Moreover $0\le h\gamma_cR_c-\lambda_c\le\frac12\gamma_c(hR_c)^2\le
h\ell_A\cdot h\gamma_cR_c$, and $\sum_{c\in\mathcal C}h\gamma_cR_c\le C_A$;
this proves the second claim.

\emph{Sandwich.}  Since $\EE Y^\pm_c=\EE m^\pm_c$,
\[
  \EE\sum_{c\in\mathcal C}\bigl(D^\pm_c-Y^\pm_c\bigr)
  \le\sum_{c\in\mathcal C}h\gamma_cR_c\,\frac{2\ell_A^2}M
   +\EE\sum_{c\in\mathcal C}\abs{h\gamma_cR_c-m^\pm_c}\to0,
\]
and each summand on the left is non-negative by
Lemma~\ref{lem:inc-candidates}(i).  Every changed window cycle through a bad
root, or through two principal edges, is counted by some $D^\pm_c$ but not
by $Y^\pm_c$.
\end{proof}

\begin{remark}[A direct bound for cycles through two touched rows]
The last assertion about two principal edges can also be seen directly.
In either endpoint lift the touched rows are independent of the lift.  For
two distinct entries of a simple cycle the probability that both rows are
touched is $O(h^2)$, by a union bound over ordered pairs of switches,
including a common switch.  Summing over rooted words in the window gives
an upper bound $O_A(e^{\Tlog}\Tlog^2h^2)=o(1)$ for the expected number of
such cycles.  The point of Lemma~\ref{lem:inc-leak} is that the same
sandwich also disposes of the cycles through colliding roots and through
the explored neighbourhoods, without estimating the correlation between
the collisions and the cycles: only the number of good principal edges
enters, and it enters linearly.
\end{remark}

\subsection{Poisson approximation by forcing}\label{app:inc-stein}

The following inequality is the coupling form of Stein's method for
Poisson process approximation with the immigration--death generator of
Barbour \cite{barbour1988stein}.  The bound $1$ on the second differences
of the Stein solution below is the finite-type case of
\cite[\S2, Lemma~2]{barbour1988stein}; the monograph
\cite{barbourHolstJanson1992poisson} develops the method in general, and
we use no statement from it.  We include the short proof, because we use
the inequality for a vector whose dimension grows with $M$, and only with
this crude bound.

\begin{lemma}[Stein coupling]\label{lem:inc-stein}
Let $\mathcal I$ be finite and $X=(X_{\mathbf i})_{\mathbf i\in\mathcal I}$
random variables with values in $\{0,1\}$, $q_{\mathbf i}=\EE X_{\mathbf i}$.
Suppose that for every $\mathbf i$ with $q_{\mathbf i}>0$ a random vector
$X^{(\mathbf i)}$ on the same probability space has the law of $X$
conditioned on $X_{\mathbf i}=1$.  Then, with $\mathbf e_{\mathbf i}$ the
unit vectors,
\[
  \dTV\Bigl(\mathcal L(X),\textstyle\bigotimes_{\mathbf i}\Pois(q_{\mathbf
  i})\Bigr)\le\sum_{\mathbf i}q_{\mathbf i}\,
  \EE\bigl\|X-X^{(\mathbf i)}+\mathbf e_{\mathbf i}\bigr\|_1 .
\]
\end{lemma}

\begin{proof}
Let $(Z_t)$ be the process on $\N^{\mathcal I}$ in which particles of type
$\mathbf i$ immigrate at rate $q_{\mathbf i}$ and each particle dies at rate
one, with semigroup $Q_t$ and generator
$\mathcal Ag(x)=\sum_{\mathbf i}q_{\mathbf i}(g(x+\mathbf e_{\mathbf i})-g(x))
+\sum_{\mathbf i}x_{\mathbf i}(g(x-\mathbf e_{\mathbf i})-g(x))$; its
stationary law is $\Pi=\bigotimes\Pois(q_{\mathbf i})$.  Started from $x$,
$Z_t$ is the sum of the surviving initial particles, each surviving with
probability $e^{-t}$ independently, and of an independent copy of the
process started from $0$; the same holds from $\Pi$.  Hence for an indicator
$f=\bone_B$, $\abs{Q_tf(x)-\Pi f}\le(\abs x+\sum q_{\mathbf i})e^{-t}$, and
$g=-\int_0^\infty(Q_tf-\Pi f)\dd t$ is well defined and solves
$\mathcal Ag=f-\Pi f$ (integrate $\frac{d}{dt}Q_tf=\mathcal AQ_tf$ on $[0,S]$,
let $S\to\infty$; $\mathcal A$ involves finitely many neighbours of each
point).  Adding two marked particles to an initial configuration, only the
event that both survive to time $t$ contributes to a second difference, and
$f$ takes values in $\{0,1\}$, so
\[
 \bigl|\Delta_{\mathbf j}\Delta_{\mathbf i}g(x)\bigr|
 \le\int_0^\infty2e^{-2t}\dd t=1,\qquad
 \Delta_{\mathbf i}g(x):=g(x+\mathbf e_{\mathbf i})-g(x),
\]
also for $\mathbf j=\mathbf i$.  Using
$\EE[X_{\mathbf i}\phi(X)]=q_{\mathbf i}\EE\phi(X^{(\mathbf i)})$,
\[
 \EE f(X)-\Pi f=\EE\mathcal Ag(X)
 =\sum_{\mathbf i}q_{\mathbf i}\,
  \EE\bigl[\Delta_{\mathbf i}g(X)-\Delta_{\mathbf i}g(X^{(\mathbf i)}-\mathbf
  e_{\mathbf i})\bigr].
\]
Joining $X^{(\mathbf i)}-\mathbf e_{\mathbf i}\in\N^{\mathcal I}$ to $X$ by
unit steps in $\N^{\mathcal I}$ bounds the bracket by
$\|X-X^{(\mathbf i)}+\mathbf e_{\mathbf i}\|_1$.  Take the supremum over $B$.
\end{proof}

\begin{lemma}[Forcing]\label{lem:inc-forcing}
Let $\varsigma$ be a uniform bijection between finite sets $\mathsf A$ and
$\mathsf B$, and $R=\{(r_1,y_1),\dots,(r_a,y_a)\}\subset\mathsf A\times\mathsf
B$ injective in both coordinates.  For $t=1,\dots,a$ in turn replace
$\varsigma$ by $\varsigma\circ(r_t\,r'_t)$ with $r'_t=\varsigma^{-1}(y_t)$ (the
identity if $r'_t=r_t$).  The result $\varsigma^R$ is a uniform bijection
containing $R$.  A pair $(r,y)$ of $\varsigma$ with $r\notin\{r_t\}$ and
$y\notin\{y_t\}$ is a pair of $\varsigma^R$.
\end{lemma}

\begin{proof}
Step $t$ maps the uniform law on the bijections containing
$(r_s,y_s)_{s<t}$ to the uniform law on those containing also $(r_t,y_t)$:
it does not move $r_s$ for $s<t$ (as $\varsigma(r_s)=y_s\ne y_t$ and
$r_s\ne r_t$), and every target has exactly
$\abs{\mathsf A}-t+1$ preimages.  Step $t$ removes only the pairs
$(r_t,\varsigma(r_t))$ and $(r'_t,y_t)$.
\end{proof}

\begin{lemma}[Poisson approximation of the middle paths]\label{lem:inc-pairs}
For large $M$ and every value of $\mathcal F$,
\[
  \dTV\Bigl(\mathcal L(X\mid\mathcal F),\textstyle\bigotimes_{\mathbf
  i}\Pois(q_{\mathbf i})\Bigr)
  \le C_A\Bigl(\frac{\ell_A^9}M+\ell_A^6e^{-s_{\min}\kappa}\Bigr)\to0 .
\]
\end{lemma}

\begin{proof}
Work given $\mathcal F$.  For $\mathbf i$ apply Lemma~\ref{lem:inc-forcing}
to the unrevealed part of each $\sigma_{e'}$, with $R$ the middle edges of
$\mathbf i$ over $e'$ (all unrevealed, Lemma~\ref{lem:inc-candidates}(ii)),
and let $X^{(\mathbf i)}$ be computed from the result.  It has the law of
$X$ given $X_{\mathbf i}=1$, and $X^{(\mathbf i)}_{\mathbf i}=1$, so in
Lemma~\ref{lem:inc-stein} the coordinate $\mathbf i$ contributes
$q_{\mathbf i}^2$; by Lemma~\ref{lem:inc-candidates}(iii) these sum to at
most $2C_A/M$.  Call $\mathbf i\ne\mathbf j$ \emph{disjoint} if their middle
paths, leaves included, have no common vertex.

\emph{Disjoint pairs.}  A middle edge of $\mathbf j$ over $e'$ joins
vertices not on $\mathbf i$, so its row and image differ from those of
every middle edge of $\mathbf i$ over $e'$, and by
Lemma~\ref{lem:inc-forcing} $X^{(\mathbf i)}_{\mathbf j}\ge X_{\mathbf j}$.
Hence
\[
 q_{\mathbf i}\EE\bigl|X^{(\mathbf i)}_{\mathbf j}-X_{\mathbf j}\bigr|
 =\PP(X_{\mathbf i}=X_{\mathbf j}=1)-q_{\mathbf i}q_{\mathbf j}
 =q_{\mathbf i}q_{\mathbf j}\Bigl(\prod_{e'}\frac{(n_{e'})_{a_{e'}}(n_{e'})_{b_{e'}}}
   {(n_{e'})_{a_{e'}+b_{e'}}}-1\Bigr)
 \le\frac{4\ell_A^2}M\,q_{\mathbf i}q_{\mathbf j},
\]
$a_{e'},b_{e'}$ being the numbers of middle edges of $\mathbf i,\mathbf j$
over $e'$; the sum over disjoint pairs is at most $4\ell_A^2C_A^2/M$.

\emph{Intersecting pairs.}  Here we use
$q_{\mathbf i}\EE\abs{X^{(\mathbf i)}_{\mathbf j}-X_{\mathbf j}}
\le\PP(X_{\mathbf i}=X_{\mathbf j}=1)+q_{\mathbf i}q_{\mathbf j}$.
There are at most $N:=4C_Ake^{\Tlog}=2C_AM$ skeletons.  Since the trees of
good roots are disjoint, a common leaf of $\mathbf i$ and $\mathbf j$ is the
head leaf of both or the tail leaf of both, so the two skeletons share the
corresponding root and the first (last) $\kappa$ letters.  Given the skeleton
of $\mathbf i$ there are therefore at most
$N_\kappa:=16C_Ae^{\Tlog-s_{\min}\kappa}$ skeletons of candidates $\mathbf j$
sharing a leaf with it (two ends, at most two principal edges at a root
with one role, and Lemma~\ref{lem:inc-words}(iii)); this includes the
skeleton of $\mathbf i$ itself.

For the products: the pairs sharing a leaf contribute at most
$N\cdot N_\kappa\cdot(2/M)^2\le C_Ae^{-s_{\min}\kappa}$, by
Lemma~\ref{lem:inc-candidates}(ii).  If they share an interior vertex, fix
the positions of a common interior vertex in both (at most $\ell_A^2$
choices); the labellings of $\mathbf j$ with one interior label prescribed
have $\sum q_{\mathbf j}\le2/M^2$, so these pairs contribute at most
$N^2\ell_A^2(2/M)(2/M^2)\le C_A\ell_A^2/M$.

For the joint probabilities fix two skeletons.  For two labellings, regard
the labelled middle paths $P_{\mathbf i},P_{\mathbf j}$ as graphs (vertices with labels,
leaves included).  Let $\Gamma$ be the graph whose vertices are the common
vertices and whose edges are the common edges.  It is a subgraph of
$P_{\mathbf i}$ and of $P_{\mathbf j}$, and the connected components of a
subgraph of a path, isolated vertices included, are subpaths.  Hence every
component of $\Gamma$ is a set of consecutive vertices of $P_{\mathbf i}$
and a set of consecutive vertices of $P_{\mathbf j}$, traversed in the same
or in the opposite direction; $\Gamma$ itself need not be connected, and its
components may occur in different orders along the two paths.  Let $z\ge1$
be the number of components, $\mu$ the number of common edges, so that
$\Gamma$ has $\mu+z$ vertices, and $p$ the number of common leaves.  Since
the interior labels of each candidate avoid the registered set, a common
vertex is a leaf of one candidate exactly when it is a leaf of the other.
A component containing two common leaves contains both ends of
$P_{\mathbf i}$ and both ends of $P_{\mathbf j}$, hence is all of both;
then $P_{\mathbf i}=P_{\mathbf j}$, the two head leaves coincide (a good root
has one role, so a leaf of its tree is a head leaf of every candidate or a
tail leaf of every candidate), the leaves determine the roots, the first and
last $\kappa$ letters and the sign (the tail fixes $x$ and the two possible
head labels differ since $\tau_e(x)\ne x$), and the middle path determines the
middle letters and the labels; so $\mathbf j=\mathbf i$.  Therefore, for
$\mathbf i\ne\mathbf j$, every component contains at most one common leaf
and $z\ge p$.  The \emph{pattern} records, for each component, its first
position in each path, its number of vertices and the relative direction:
at most $4\ell_A^3$ choices per component, as each path has at most
$\ell_A+1$ vertices.  Given the pattern, the union
$P_{\mathbf i}\cup P_{\mathbf j}$ has
$(l_{\mathbf i}-1)+(l_{\mathbf j}-1)-(\mu+z-p)$ free labels (the interior
labels of the two candidates, those of the $\mu+z-p$ common interior
vertices counted once) and $l_{\mathbf i}+l_{\mathbf j}-\mu$ edges, all
unrevealed and forming, for each base edge, an injective set of
correspondences (otherwise the probability is zero).  Summing
$\prod_{e'}1/(n_{e'})_{(\cdot)}$ over the free labels gives at most
$M^{(l_{\mathbf i}+l_{\mathbf j}-2)-(\mu+z-p)}(M-n^{\rm
rev}-2\ell_A)^{-(l_{\mathbf i}+l_{\mathbf j}-\mu)}\le2M^{-(2+z-p)}$ for
large $M$, uniformly in the pattern.  The exponent $2+z-p$ is what makes the
sum over patterns work: each component that is not attached to a common
leaf costs a factor $M^{-1}$, and a component through a common leaf costs
nothing but forces the skeletons to share that leaf.  If $z>p$ we bound the number of skeleton pairs by $N^2$:
\[
 N^2\sum_{p\le2}(4\ell_A^3)^p\sum_{z>p}(4\ell_A^3)^{z-p}\,2M^{-2-(z-p)}
 \le C_A\frac{\ell_A^9}M .
\]
If $z=p\ge1$ the two candidates share a leaf, and the skeleton pairs are at
most $N\cdot N_\kappa$:
\[
 N\cdot N_\kappa\sum_{p=1}^2(4\ell_A^3)^p\,2M^{-2}
 \le C_A\ell_A^6e^{-s_{\min}\kappa}\frac{e^{\Tlog}}{M}\,\frac NM
 \le C_A\ell_A^6e^{-s_{\min}\kappa} .
\]
Insert these bounds in Lemma~\ref{lem:inc-stein}; the limit is
\eqref{eq:inc-scales}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:increments}(a)]
Write $D=(D^\pm_c)_{c\in\mathcal C}$, $Y=(Y^\pm_c)_{c\in\mathcal C}$,
$\Pi_\lambda=\bigotimes_{c,\pm}\Pois(\lambda_c)$ and
$\Pi_m=\bigotimes_{c,\pm}\Pois(m^\pm_c)$.  Since $D\ge Y$ coordinatewise
(Lemma~\ref{lem:inc-candidates}(i)) and $Y$ is a function of $X$ that maps
$\bigotimes\Pois(q_{\mathbf i})$ to $\Pi_m$,
\[
 \dTV(\mathcal L(D),\Pi_\lambda)
 \le\EE\sum(D-Y)
   +\EE\,\dTV\bigl(\mathcal L(X\mid\mathcal F),\textstyle\bigotimes\Pois(q_{\mathbf i})\bigr)
   +\EE\,\dTV(\Pi_m,\Pi_\lambda).
\]
The first and the last terms tend to zero by Lemma~\ref{lem:inc-leak}, since
$\dTV(\Pois(a),\Pois(b))\le\abs{a-b}$ and total variation is subadditive
over independent coordinates; the middle term by
Lemma~\ref{lem:inc-pairs}.  The type count of $\mathcal C$ entered only
through Lemma~\ref{lem:inc-words}(iii).
\end{proof}

\subsection{The long side}\label{app:inc-long}

\begin{lemma}[Two words through one row]\label{lem:inc-cov}
Let $e$ be a base edge, $x$ a row, and $w\ne w'$ closed words at $e$ of
lengths at most $L'$, with $4L'^3\le M$.  Let $\xi,\xi'$ indicate that
their lifts from $(u_e,x)$ in a uniform lift are simple cycles.  Then
$\Cov(\xi,\xi')\le CL'^3/M^3$.
\end{lemma}

\begin{proof}
If both occur, the two cycles share the edge at $(u_e,x)$.  The component
of their intersection containing it is the maximal segment on which the
words agree, forwards and backwards from the first letter: after the first
disagreement the next vertices lie in different fibres.  It is a proper
subpath of both, for otherwise the cycles, hence the words, coincide.  So
it is determined by $(w,w')$.  Let there be $z\ge0$ further components and
$\mu$ common edges in total, hence $\mu+z+1$ common vertices; the vertex
$(u_e,x)$ is fixed.  The union has
$\ell+\ell'-\mu-z-2$ free labels and $\ell+\ell'-\mu$ edges.  As in
Lemma~\ref{lem:inc-one-word} the probability of a pattern is at most
$M^{-2-z}(1-2L'/M)^{-2L'}$, and there are at most $(2L'^3)^z$ patterns with
$z$ further components.  For $z=0$ the bound is
$M^{-2}(1+8L'^2/M)$, while $\EE\xi\,\EE\xi'\ge M^{-2}(1-L'^2/M)^2$ by
Lemma~\ref{lem:inc-one-word}; the patterns with $z\ge1$ add at most
$8L'^3/M^3$.
\end{proof}

\begin{lemma}[One switch on the long side]\label{lem:inc-one-long}
Fix one coupling, a deterministic $L'\le C'\log M$ and $A\ge0$.  Let
$\mathcal A$ be a set of types with $S_c\ge\Tlog+A$ and $\ell(c)\le L'$, and
let $0\le v_c\le g_{\max}\ell(c)e^{-S_c}$ be deterministic.  Put
$F_{\mathcal A}=\sum_{c\in\mathcal A}v_cW_c$.  For a uniform lift and one
switch at two uniform distinct rows of a fixed base edge $e$, for large $M$,
\[
  \EE\abs{\Delta_eF_{\mathcal A}}^2\le C(\Tlog+A+1)^2\frac{e^{-(\Tlog+A)}}M
  +C\frac{L'^7}{M^3} .
\]
\end{lemma}

\begin{proof}
For a lift and a row $x$ let $F_x$ be the sum of $v_c$ over the simple
cycles of type in $\mathcal A$ through the $e$-edge at $(u_e,x)$; by
Lemma~\ref{lem:inc-changed}, $F_x=\sum_wv_{c(w)}\xi_w$ over the closed words
at $e$ with type in $\mathcal A$.  By Lemma~\ref{lem:inc-words}(ii),
$\sum_wv_{c(w)}\le g_{\max}\sum_{\ell\le L'}\ell\le g_{\max}L'^2$ and
\[
 \sum_wv_{c(w)}^2\le\sum_{j\ge0}Ce^{\Tlog+A+j}\,g_{\max}^2
 \Bigl(\frac{\Tlog+A+j+1}{s_{\min}}\Bigr)^2e^{-2(\Tlog+A+j)}
 \le C(\Tlog+A+1)^2e^{-(\Tlog+A)}.
\]
By Lemmas~\ref{lem:inc-one-word} and~\ref{lem:inc-cov}, with non-negative
weights,
\[
 \EE F_x\le\frac{2g_{\max}L'^2}M,\qquad
 \Var F_x\le\sum_wv_{c(w)}^2\EE\xi_w+\Bigl(\sum_wv_{c(w)}\Bigr)^2\frac{CL'^3}{M^3}
 \le C(\Tlog+A+1)^2\frac{e^{-(\Tlog+A)}}M+C\frac{L'^7}{M^3}.
\]
Let $x,y$ be the switched rows, $D_{xy}$ the sum over cycles through both
$e$-edges at $x$ and $y$, and $F'_x,F'_y,D'_{xy}$ the same quantities in the
switched lift $H'$.  By inclusion--exclusion and
Lemma~\ref{lem:inc-changed},
$\Delta_eF_{\mathcal A}=(F'_x+F'_y-D'_{xy})-(F_x+F_y-D_{xy})$.  The pair $(x,y)$
is independent of $H$ and of $H'$, and both are uniform, so the four terms
$F_x,F_y,F'_x,F'_y$ have the same mean, which cancels, and each has variance
$\Var F_x$.  Given the lift and $x$, the other row is uniform, so
$\EE_yD_{xy}\le\frac{L'}{M-1}F_x$ and $D_{xy}^2\le F_xD_{xy}$; hence
$\EE D_{xy}^2\le\frac{L'}{M-1}\EE F_x^2$, and the same for $D'_{xy}$.  Thus
\[
 \EE\abs{\Delta_eF_{\mathcal A}}^2\le6\bigl(4\Var F_x+\tfrac{2L'}{M-1}
 (\Var F_x+(\EE F_x)^2)\bigr),
\]
which is the claim.
\end{proof}

\begin{lemma}[Many switches]\label{lem:inc-many}
For every real function $F$ of the lift,
$\EE\abs{F(H')-F(H)}^2\le\sum_{t=1}^k\EE\abs{\Delta_{e_t}F}^2$, where the
$t$-th term is the one-switch quantity of Lemma~\ref{lem:inc-one-long} for
the edge $e_t$.
\end{lemma}

\begin{proof}
On $L^2$ of the uniform law let $Q_ef(H)=\EE f(H_e)$, $H_e$ being $H$ after
one switch on $e$ at uniform distinct rows.  The switch kernel is
symmetric, so $Q_e$ is a self-adjoint contraction, and the $Q_e$ commute
(different base edges act on independent coordinates).  The lifts after
every step are uniform, so
\[
 \EE\abs{F(H')-F(H)}^2=2\bigl\langle F,(I-Q_{e_1}\cdots Q_{e_k})F\bigr\rangle,
 \qquad
 \EE\abs{\Delta_eF}^2=2\langle F,(I-Q_e)F\rangle .
\]
Diagonalise the $Q_e$ simultaneously on the finite-dimensional space and
use $1-\prod_t\lambda_t\le\sum_t(1-\lambda_t)$ for $\lambda_t\in[-1,1]$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:increments}(b)}\label{app:inc-b}

Fix $A>0$.  For coupling $i$ let $\mathcal C_i=\{c:\abs{S^{(i)}_c-\Tlog}\le
A\}\subset\mathcal C$.  Since $C_0>1/s_{\min}$ and $\Tlog\le\log M$, every
$c\in\mathcal C$ has $\ell(c)\le\ell_A\le L$ for large $M$.  Split
\[
 \Delta F_i=\Delta F_i^<+\Delta F_i^=+\Delta F_i^>,\qquad
 U_i=U_i^<+U_i^=+U_i^>,
\]
according to $S^{(i)}_c<\Tlog-A$, $c\in\mathcal C_i$, and $S^{(i)}_c>\Tlog+A$
(with $\ell(c)\le L$ for $\Delta F_i$, and all types for $U_i$).  Here
$\Delta W_c=D^+_c-D^-_c$.

\emph{Short side.}  By the upper bound in the proof of
Lemma~\ref{lem:inc-leak}, valid for every type of length at most $\ell_A$,
and Lemma~\ref{lem:inc-words}(iii),
\[
 \PP\bigl(\Delta F_i^<\ne0\bigr)\le\sum_{S^{(i)}_c<\Tlog-A}\EE(D^+_c+D^-_c)
 \le3\sum_{S^{(i)}_c<\Tlog-A}h\gamma_cR_c\le Ce^{-A},
\]
and likewise $\PP(U^<_i\ne0)\le2\sum_{S^{(i)}_c<\Tlog-A}\gamma_chR_c\le
Ce^{-A}$, since $1-e^{-hR_c}\le hR_c$.

\emph{Long side.}  Apply Lemma~\ref{lem:inc-one-long} with $L'=L$,
$\mathcal A=\{c:S^{(i)}_c>\Tlog+A,\ \ell(c)\le L\}$ and $v_c=w^{(i)}_c\le
G_ce^{-S_c}$, and Lemma~\ref{lem:inc-many}:
\[
 \frac{\EE\abs{\Delta F_i^>}^2}{(h\Tlog)^2}
 \le\frac{k}{h^2\Tlog^2}\Bigl(C(\Tlog+A+1)^2\frac{he^{-A}}M+C\frac{L^7}{M^3}\Bigr)
 =C\Bigl(\frac{\Tlog+A+1}{\Tlog}\Bigr)^2\frac{e^{-A}}2+\frac{CL^7}{4kM\Tlog^2},
\]
whose upper limit is at most $Ce^{-A}$ with $C$ independent of $A$.  On the
Poisson side, by Lemma~\ref{lem:inc-words}(ii) as in the proof of
Lemma~\ref{lem:inc-one-long},
\[
 \EE\abs{U^>_i}^2=2\sum_{S^{(i)}_c>\Tlog+A}\gamma_c(1-e^{-hR_c})w_c^2
 \le2h\sum_er_e\sum_{S^{(i)}_c>\Tlog+A}\gamma_cm_e(c)w_c^2
 \le Ch^2(\Tlog+A+1)^2e^{-A}.
\]

\emph{Window.}  The vectors $(\Delta F^=_i)_i$ and $(U^=_i)_i$ are the same
function of $(D^\pm_c)_{c\in\mathcal C}$ and of $(P^\pm_c)_{c\in\mathcal C}$,
so by part (a) the total variation distance between their laws tends to
zero.

\emph{Conclusion.}  For $f$ with $\abs f\le1$ and Lipschitz constant at
most one, $\abs{f(a+b+c)-f(b)}\le2\cdot\bone\{a\ne0\}+\abs c$, so
\begin{multline*}
 \Bigl|\EE f\Bigl(\frac{\Delta F}{h\Tlog}\Bigr)-\EE f\Bigl(\frac U{h\Tlog}\Bigr)\Bigr|
 \le2\dTV\bigl(\mathcal L(\Delta F^=),\mathcal L(U^=)\bigr)\\
 +\sum_i\Bigl(2\PP(\Delta F^<_i\ne0)+2\PP(U^<_i\ne0)
 +\frac{\|\Delta F^>_i\|_2+\|U^>_i\|_2}{h\Tlog}\Bigr).
\end{multline*}
The upper limit as $M\to\infty$ is at most $Cm(e^{-A}+e^{-A/2})$; let
$A\to\infty$.  \qed

\begin{remark}[Changing the cut-off]\label{rem:inc-cutoff}
Let $1/s_{\min}<C_0<C'_0$.  The types with $C_0\log M<\ell(c)\le\lceil C'_0\log M\rceil$
have $S_c\ge\Tlog+A_M$ with $A_M=s_{\min}C_0\log M-\Tlog\ge(s_{\min}C_0-1)\log
M$.  Lemmas~\ref{lem:inc-one-long} and~\ref{lem:inc-many} with $A=A_M$ and
$L'=\lceil C'_0\log M\rceil$ (using $C'=C'_0+1$) give $\EE\abs{\Delta F}^2/(h\Tlog)^2\le
C(1+A_M/\Tlog)^2e^{-A_M}+o(1)\to0$ for their weighted count.  So the
increments of the truncated sums with cut-offs $\lfloor C_0\log M\rfloor$,
$\lceil C_0\log M\rceil$ and $\lceil C_0'\log M\rceil$ differ by
$\op(h\Tlog)$.
\end{remark}

\section{Cycles, two configurations and one switch in the spherical integral}
\label{app:moments}

This appendix proves the second and third lines of \eqref{eq:edge-moments}
and the formula \eqref{eq:dirichlet}.  The first line of
\eqref{eq:edge-moments} is Proposition~\ref{prop:mean-edge} together with
Lemma~\ref{lem:transverse} and the axis bound of
Section~\ref{sec:stationary-proof}, and we take it as known.  The proof has
three independent parts: a cycle prescribed in the lift is contracted
directly (\S\ref{app:mom-cycles}); in two configurations the mixed
coordinates are integrated out as a Gaussian (\S\ref{app:mom-two}); and one
switch is written as an exact insertion into the two-configuration integral
(\S\ref{app:mom-switch}).  Throughout, vertices of $G$ are denoted by $w,w'$,
since $x$ is the axis coordinate.

\subsection{Neighbourhoods, amplitudes and the order of the errors}
\label{app:mom-setting}

Fix a compact set $K$ of real couplings in \eqref{eq:high-temp}.  For a real
$J_0\in K$ (and, in two configurations, a pair $J_0,J'_0\in K$, not
necessarily equal) we work on a small complex neighbourhood $\mathcal J$ of
$J_0$ (resp.\ $\mathcal J\times\mathcal J'$); finitely many such
neighbourhoods cover $K$ (resp.\ $K\times K$).  All constants below depend
only on $K$, on a bound $R_0$ for $\abs u,\abs{u'}$, on the radius $r$ of the
polydiscs and, in Proposition~\ref{prop:app-moments}\ref{it:app-cycles}, on
the finite family $\nu$.

\paragraph{Coordinates.}
Every base edge $e$ carries complexified projective coordinates
$(z_e,\tilde z_e)$, with $\tilde z_e=\bar z_e$ on the real domain.  The tail
of $e$ receives $v_e=(1,z_e)/\sqrt{1+z_e\tilde z_e}$ and the head receives
$\tilde v_e=(1,\tilde z_e)/\sqrt{1+z_e\tilde z_e}$; we also put
$\hat v_e=(-\tilde z_e,1)/\sqrt{1+z_e\tilde z_e}$ and
$\hat{\tilde v}_e=(-z_e,1)/\sqrt{1+z_e\tilde z_e}$.  Then
\begin{equation}\label{eq:app-dual}
 \tilde v_e^{\mathsf T}v_e=\hat{\tilde v}_e^{\mathsf T}\hat v_e=1,\qquad
 \tilde v_e^{\mathsf T}\hat v_e=\hat{\tilde v}_e^{\mathsf T}v_e=0,\qquad\text{hence}\qquad
 I_2=v_e\tilde v_e^{\mathsf T}+\hat v_e\hat{\tilde v}_e^{\mathsf T}.
\end{equation}
For a half-edge $(w,e)$ we write $v_{we}$ for the input at $w$ ($v_e$ if
$w$ is the tail, $\tilde v_e$ if it is the head), $\hat v_{we}$ for its
hatted partner, $z_{we}$ for the coordinate appearing in $v_{we}$ and
$\check z_{we}$ for the other one.  On the real domain the uniform measure
of \eqref{eq:spherical} with $k=1$ is the Fubini--Study probability measure
of $\mathbb{CP}^1$ in each edge; in these coordinates its density is
$\pi^{-1}(1+z_e\tilde z_e)^{-2}$, which we continue holomorphically.  The
axis $x$ and the transverse coordinates $Y$ are the real-linear coordinates
of Section~\ref{sec:stationary-proof}, complexified; $U_r$ is the polydisc of
radius $r$ about the centre in all coordinates and in the field $\delta$, and
$\|q\|_r=\sup_{U_r\times\mathcal J}\abs q$.

\paragraph{Amplitudes and restriction.}
An \emph{amplitude} is a function holomorphic and bounded on
$\Omega_\rho=\{\abs x<\rho,\ \abs\delta<\rho\}\times\mathcal J$ (in two
configurations on $\Omega_\rho\times\Omega'_\rho$), where $\rho>0$ is fixed
and small.  By \eqref{eq:edge-phase} and $\partial_\delta\phi_x(0,0)=\ii L\ne0$
the zero set of $\phi_x$ in $\Omega_\rho$ is the graph of the holomorphic
function $\delta=d(x)$ on a disc $\abs x<\rho_1$; this is the stationary
curve.  For an amplitude $Q$, $Q|$ denotes the function $x\mapsto Q(x,d(x))$
on $\abs x<\rho_1$ (in two configurations $(x,x')\mapsto Q(x,d(x),x',d'(x'))$).
The identities \eqref{eq:edge-moments} and \eqref{eq:dirichlet} are
identities between such amplitudes: $Q|$ is identified as a holomorphic
function on the whole disc $\abs x<\rho_1$, and only afterwards is it
differentiated at $x=0$ (by $\Lambda_j$ in \eqref{eq:linear-functionals});
derivatives are bounded by Cauchy's estimate on $\abs x\le\rho_1/2$.

\paragraph{Order of the errors.}
An error $O(M^{-1})$ means an \emph{absolute} error at most $CM^{-1}$,
uniformly for $\abs u,\abs{u'}\le R_0$ and parameters in $\mathcal J$
(resp.\ $\mathcal J\times\mathcal J'$).  No relative statement is made; near
the zeros of $A_M$ only absolute errors are meaningful.  After the
functionals of \eqref{eq:linear-functionals} are applied, which multiply by
$M^{1/3}$ per configuration, these errors become $O(M^{-2/3})$ and
$O(M^{-1/3})$ (Lemma~\ref{lem:app-evaluation}).

\subsection{The Laplace method with a vanishing amplitude}

\begin{lemma}[Higher order transverse integration]\label{lem:app-laplace}
Assume the setting of Lemma~\ref{lem:transverse}, let $p\ge0$ be an integer
and let $q$ be holomorphic on $U_r$ whose Taylor polynomial of degree $p-1$
in $W$ at $W_*$ vanishes identically in the remaining variables.  Let $q_p$
be its homogeneous Taylor term of degree $p$ in $W-W_*$, $H=-\Phi_{WW}(W_*)$,
and $\EE_H$ the expectation of the centred Gaussian with covariance
$H^{-1}$ (continued from real positive definite $H$).  Then
\[
 \int\chi\,e^{M\Phi}\mu\,q\dd W
 =G_Me^{M\Phi(W_*)}\Bigl\{M^{-p/2}\,\EE_H[q_p]+R\Bigr\}
 +O\bigl(e^{-cM}\|q\|_r\abs{G_Me^{M\Phi(W_*)}}\bigr),
\]
where $\abs R\le CM^{-\lfloor p/2\rfloor-1}\|q\|_r$.
In particular $\EE_H[q_p]=0$ and $\abs R\le CM^{-(p+1)/2}\|q\|_r$ for odd
$p$.
\end{lemma}

\begin{proof}
Proceed as in the proof of Lemma~\ref{lem:transverse}: shift to $W_*$, put
$z=\sqrt M(W-W_*)$, and discard $\abs z>M^{1/12}$ at a cost $e^{-cM^{1/6}}$.
By Cauchy's estimates on the smaller box, $q(W_*+s)=q_p(s)+q_{p+1}(s)+\rho_q(s)$
with coefficients of $q_p,q_{p+1}$ bounded by $C\|q\|_r$ and
$\abs{\rho_q(s)}\le C\|q\|_r\abs s^{p+2}$.  Likewise
$M(\Phi(W_*+s)-\Phi(W_*))=-\tfrac12z^{\mathsf T}Hz+M^{-1/2}c_3(z)+O(M^{-1}\abs z^4)$
and $\mu(W_*+s)/\mu(W_*)=1+M^{-1/2}\mu_1(z)+O(M^{-1}\abs z^2)$ with $c_3$
cubic and $\mu_1$ linear.  Since $M^{-1/2}\abs z^3\le M^{-1/4}$ on the ball,
the integrand divided by $\mu(W_*)e^{M\Phi(W_*)}e^{-z^{\mathsf T}Hz/2}$ is
\[
 M^{-p/2}\Bigl[q_p(z)+M^{-1/2}\bigl\{q_{p+1}(z)+q_p(z)\bigl(c_3(z)+\mu_1(z)\bigr)\bigr\}
   +O\bigl(M^{-1}\|q\|_r(1+\abs z)^{p+8}\bigr)\Bigr].
\]
The first polynomial has the parity of $p$ and the second the parity of
$p+1$; odd polynomials integrate to zero against the Gaussian.  If $p$ is
even the $M^{-1/2}$ term vanishes and the error is $M^{-p/2-1}$; if $p$ is
odd the leading term vanishes and what remains is $O(M^{-(p+1)/2})$.  The
walls and the cut-off are treated as in Lemma~\ref{lem:transverse}, and so
is the holomorphic dependence on the parameters.
\end{proof}

For $p=0$ this is Lemma~\ref{lem:transverse}.

\subsection{Leg replacement at a stationary point}

The vertex forms are
$T_w(\delta)=\mathcal E_w e^{\ii\delta\sigma_w}\prod_{e\ni w}(a_e+t_{we}\xi_wb_e)$
with the input $(a_e,b_e)$ on the leg $e$ (Section~\ref{sec:stationary-proof}).
With the inputs $v_{we}$,
\[
 T_w=\prod_{e\ni w}(1+z_{we}\check z_{we})^{-1/2}\
   \mathcal E_w\Bigl[e^{\ii\delta\sigma_w}\prod_{e\ni w}(1+z_{we}t_{we}\xi_w)\Bigr],
\]
and near the centre $T_w\ne0$.  Let $\pi^\sharp_w$ be the complex weight on
$\{\pm1\}$ proportional to
$\pi_w(\sigma)e^{\ii\delta\sigma}\prod_{e\ni w}(1+z_{we}t_{we}\xi_w(\sigma))$,
normalised to total mass one, $\mathcal E^\sharp_w$ its expectation, and
\[
  m_{we}=\frac{-\check z_{we}+t_{we}\xi_w}{1+z_{we}t_{we}\xi_w},
\]
the factor by which the spin weight changes when $v_{we}$ is replaced by
$\hat v_{we}$.  For a set $S$ of legs at $w$ let $r_{w,S}$ be the ratio of
$T_w$ with $\hat v_{we}$ on the legs $e\in S$ to $T_w$; thus
$r_{w,S}=\mathcal E^\sharp_w\prod_{e\in S}m_{we}$.  We write $r_{we}$ for
$S=\{e\}$.

\begin{lemma}[Stationary points]\label{lem:app-legs}
Near the centre:
\begin{enumerate}[label=(\alph*)]
\item\label{it:app-grad} $(1+z_e\tilde z_e)\partial_{z_e}f=r_{we}$ for the tail
$w$ of $e$ and $(1+z_e\tilde z_e)\partial_{\tilde z_e}f=r_{w'e}$ for the head
$w'$.  Hence $(x,Y,\delta)$ is a critical point of $f$ in all coordinates
if and only if all $r_{we}$ vanish, and these points are the
$(x,Y_*(x,\delta),\delta)$ with $\delta=d(x)$.
\item\label{it:app-axisgrad} At $Y=Y_*(x,\delta)$ every $r_{we}$ is a
holomorphic multiple of $\phi_x(x,\delta)$.
\item\label{it:app-h} On the stationary curve there are a standardised spin
$\xi^\sharp_w$ ($\mathcal E^\sharp_w\xi^\sharp_w=0$,
$\mathcal E^\sharp_w(\xi^\sharp_w)^2=1$) and holomorphic $h_{we}(x)$ with
$m_{we}=h_{we}\xi^\sharp_w$ and $h_{we}(0)=t_{we}$.  Consequently, for
distinct legs, $r_{w,S}=\prod_{e\in S}h_{we}\cdot\mathcal E^\sharp_w(\xi^\sharp_w)^{\abs S}$;
in particular $r_{we}=0$ and $r_{w,\{e,f\}}=h_{we}h_{wf}$.
\end{enumerate}
We put $\beta_e(x)=h_{we}(x)h_{w'e}(x)$ for $e=\{w,w'\}$; then
$\beta_e(0)=t_{we}t_{w'e}=\beta_e$ is the weight \eqref{eq:edge-weights}.
\end{lemma}

\begin{proof}
\ref{it:app-grad} The coordinate $z_e$ enters the tail form through the
unnormalised vector $(1,z_e)$ and both end forms through the factor
$(1+z_e\tilde z_e)^{-1/2}$.  Writing the unnormalised tail form as
$A+Dz_e$,
\[
 \partial_{z_e}f=\frac{D}{A+Dz_e}-\frac{\tilde z_e}{1+z_e\tilde z_e}
 =\frac{D-\tilde z_eA}{(1+z_e\tilde z_e)(A+Dz_e)},
\]
and $(D-\tilde z_eA)/(A+Dz_e)$ is the ratio of the form with
$\hat v_e\propto(-\tilde z_e,1)$ to the form with $v_e$, that is, $r_{we}$.
The head is symmetric.  The coordinates $(x,Y)$ are a linear change of the
real and imaginary parts of the $z_e$, so the critical points are the points
where $f_Y=0$ and $\phi_x=0$, i.e.\ $Y=Y_*$ and $\delta=d(x)$.
\ref{it:app-axisgrad} At $Y=Y_*$ the gradient of $f$ in the coordinates
$(x,Y)$ is $(\phi_x,0)$; by the linear change of coordinates each
$\partial_{z_e}f$ and $\partial_{\tilde z_e}f$ is a constant multiple of
$\phi_x$, and \ref{it:app-grad} gives the claim.
\ref{it:app-h} At the centre $\pi^\sharp_w=\pi_w$, which is not a point mass
($\xi_w$ is defined), so the variance of $\sigma$ under $\pi^\sharp_w$ is
non-zero nearby; let $\xi^\sharp_w$ be the standardised spin, with the branch
of the square root continued from $\xi^\sharp_w=\xi_w$ at the centre.  On a
two-point space the functions of mean zero are the multiples of
$\xi^\sharp_w$.  By \ref{it:app-grad}, $\mathcal E^\sharp_wm_{we}=r_{we}=0$
on the curve, so $m_{we}=h_{we}\xi^\sharp_w$ with
$h_{we}=\mathcal E^\sharp_w[m_{we}\xi^\sharp_w]$.  At the centre
$z=0$ and $m_{we}=t_{we}\xi_w$.  The formula for $r_{w,S}$ follows from
$r_{w,S}=\mathcal E^\sharp_w\prod_{e\in S}m_{we}$.
\end{proof}

\begin{lemma}[A prescribed cycle]\label{lem:app-cycle}
Let $C$ be a simple cycle of a lift, with lifted vertices over
$w_1,\dots,w_\ell$ and edges over $e_1,\dots,e_\ell$, $e_k=\{w_{k-1},w_k\}$
(indices mod $\ell$), and let $\mathrm{Cont}_C$ be the contraction of the
$\ell$ vertex forms of its vertices in which the legs along $C$ are
contracted directly and every other leg receives its input $v_{w e}$.  On the
stationary curve
\[
  \frac{\mathrm{Cont}_C}{\prod_{k}T_{w_k}}=1+b_C(x),\qquad
  b_C(x)=\prod_{k=1}^{\ell}\beta_{e_k}(x).
\]
\end{lemma}

\begin{proof}
Insert \eqref{eq:app-dual} on each edge of $C$: the direct contraction of the
tail and head legs is the sum of the contraction with $(v_e,\tilde v_e)$ and
with $(\hat v_e,\hat{\tilde v}_e)$.  Expanding, each term chooses
\emph{plain} or \emph{hatted} on every edge of $C$.  A lifted vertex of $C$
has exactly two legs on $C$, on distinct base edges because $C$ projects to
a non-backtracking walk.  By Lemma~\ref{lem:app-legs}\ref{it:app-h} its ratio
is $1$ if both are plain, $0$ if exactly one is hatted and
$h_{we}h_{wf}$ if both are hatted.  Hence only the all-plain and the
all-hatted terms survive, and the latter is
$\prod_k h_{w_{k-1}e_k}h_{w_ke_k}=b_C(x)$.
\end{proof}

\subsection{The two-configuration chart and the mixed Gaussian}

In two configurations every edge carries $(z_e,\tilde z_e)$,
$(z'_e,\tilde z'_e)$ and a mixed pair $(\zeta_e,\tilde\zeta_e)$, and the
tail and the head receive
\begin{equation}\label{eq:app-X}
 X_e=\frac{v_e\otimes v'_e+\zeta_e\,\hat v_e\otimes\hat v'_e}{\sqrt{1+\zeta_e\tilde\zeta_e}},\qquad
 \tilde X_e=\frac{\tilde v_e\otimes\tilde v'_e+\tilde\zeta_e\,\hat{\tilde v}_e\otimes\hat{\tilde v}'_e}{\sqrt{1+\zeta_e\tilde\zeta_e}} .
\end{equation}
On the real domain ($\tilde z=\bar z$, $\tilde\zeta=\bar\zeta$) $X_e$ is a
unit vector of $\C^2\otimes\C^2$ and $\tilde X_e=\bar X_e$.  We write
$\zeta_{we}$ for $\zeta_e$ at the tail and $\tilde\zeta_e$ at the head, and
$\check\zeta_{we}$ for the other one.  Let $\Phi=\sum_w\log\mathcal T_w$ with
$\mathcal T_w=T_w\otimes T'_w$ evaluated on these inputs,
$W=(Y,Y',\zeta,\tilde\zeta)$, and let $W^{(0)}=(Y_*(x,\delta),Y'_*(x',\delta'),0,0)$.

\begin{lemma}[Two-configuration chart]\label{lem:app-chart}
\begin{enumerate}[label=(\alph*)]
\item\label{it:app-density} The map $(z,z',\zeta)\mapsto[X_e]$ is a chart of
$\mathbb{CP}^3$ near the centre, and on $\zeta_e=\tilde\zeta_e=0$ the
Fubini--Study probability density of $\mathbb{CP}^3$ equals $6/\pi$ times
the product of the two $\mathbb{CP}^1$ densities.  Consequently
$\binom{M+3}{3}\mu_3=\frac M\pi(1+O(M^{-1}))\,(M+1)^2\mu_1\mu'_1$ per edge on
$\zeta=\tilde\zeta=0$.
\item\label{it:app-expansion} For each vertex,
\[
 \frac{\mathcal T_w}{T_wT'_w}
 =\prod_{e\ni w}(1+\zeta_{we}\check\zeta_{we})^{-1/2}
   \sum_{S}\ \prod_{e\in S}\zeta_{we}\ r_{w,S}\,r'_{w,S},
\]
the sum running over the sets $S$ of legs of $w$; thus
$\Phi=f+f'+\Psi$ with $\Psi=0$ on $\zeta=\tilde\zeta=0$.
\item\label{it:app-Wstar} $\nabla_W\Phi(W^{(0)})=O(\abs{\phi_x\phi'_{x'}})$;
hence $W_*-W^{(0)}=O(\abs{\phi_x\phi'_{x'}})$ and
$\Phi(W_*)=\phi(x,\delta)+\phi'(x',\delta')+O(\abs{\phi_x\phi'_{x'}}^2)$.  On
the product of the stationary curves $W_*=W^{(0)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:app-density} The vectors $v\otimes v'$, $\hat v\otimes v'$,
$v\otimes\hat v'$, $\hat v\otimes\hat v'$ form an orthonormal basis of
$\C^4$ on the real domain, so $(z,z',\zeta)$ is a chart.  At $\zeta=0$ the
tangent vectors are $(\partial_zv)\otimes v'$, $v\otimes\partial_{z'}v'$ and
$\hat v\otimes\hat v'$; their components orthogonal to $v\otimes v'$ are
$(\partial_zv)^\perp\otimes v'$, $v\otimes(\partial_{z'}v')^\perp$ and
$\hat v\otimes\hat v'$, which are mutually orthogonal, and the first two
have the same lengths as $(\partial_zv)^\perp$ and $(\partial_{z'}v')^\perp$
in $\C^2$.  So the Fubini--Study metric is block diagonal, with the
$\mathbb{CP}^1$ metrics in $z,z'$ and the unit metric in $\zeta$.  The
Fubini--Study probability density of $\mathbb{CP}^k$ is $k!/\pi^k$ times the
determinant of the Hermitian metric in any holomorphic chart, which gives
$6/\pi^3$ against $(1/\pi)^2$.  The identity holds on the real domain and
continues holomorphically.  Finally
$\binom{M+3}3\cdot6/\pi=\frac M\pi\cdot(M+1)^2\cdot\frac{(M+3)(M+2)}{M(M+1)}$.
\ref{it:app-expansion} Expand the multilinear form $T_w\otimes T'_w$ on the
tensor product of the legs \eqref{eq:app-X}; choosing
$\hat v\otimes\hat v'$ on the legs of $S$ produces
$T_w(\hat v\text{ on }S)\,T'_w(\hat v'\text{ on }S)=r_{w,S}r'_{w,S}T_wT'_w$.
\ref{it:app-Wstar} By \ref{it:app-expansion}, $\partial_Y\Phi=f_Y=0$ and
$\partial_{Y'}\Phi=0$ at $W^{(0)}$, while $\partial_{\zeta_{we}}\Phi$ at
$W^{(0)}$ is $r_{we}r'_{we}$ (the term $\abs S=1$), which is
$O(\abs{\phi_x\phi'_{x'}})$ by Lemma~\ref{lem:app-legs}\ref{it:app-axisgrad}.
The Hessian $\Phi_{WW}$ is invertible near the centre, so the implicit
function theorem gives the bound on $W_*-W^{(0)}$, and Taylor's formula at
the critical point $W_*$ gives
$\Phi(W^{(0)})-\Phi(W_*)=O(\abs{\nabla_W\Phi(W^{(0)})}^2)$, with
$\Phi(W^{(0)})=\phi+\phi'$.  On the curves the gradient vanishes.
\end{proof}

\begin{lemma}[Mixed Gaussian]\label{lem:app-mixed}
Let $(x,\delta)$, $(x',\delta')$ lie on the two stationary curves, let
$\ell_{we}=h_{we}(x)h'_{we}(x')$, let $R$ be the half-edge reversal and $S$
the symmetric matrix on half-edges with $S_{(we),(wf)}=\ell_{we}\ell_{wf}$ for
$e\ne f$ at the same vertex and zero otherwise.
\begin{enumerate}[label=(\alph*)]
\item\label{it:app-block} At $W_*=W^{(0)}$ the Hessian $\Phi_{WW}$ is block
diagonal with blocks $f_{YY}$, $f'_{Y'Y'}$ and the mixed block, and the mixed
quadratic part of $\Phi$ is $-\tfrac12\eta^{\mathsf T}(R-S)\eta$, where
$\eta_{we}=\zeta_{we}$.
\item\label{it:app-negdef} At the real centre (any $J_0,J'_0\in K$) the real
part of $-\tfrac12\eta^{\mathsf T}(R-S)\eta$ is negative definite on
$\C^{E}$ and $\rho(RS)<1$; both persist on a small complex neighbourhood.
\item\label{it:app-gauss} With $\eta$ as in \ref{it:app-block},
\[
 \int_{\C^{E}}e^{-\frac12\eta^{\mathsf T}(R-S)\eta}\prod_e\frac{\dd^2\zeta_e}{\pi}
 =\det(I-RS)^{-1/2}=\det\bigl(I-\NB\diag(\beta_e(x)\beta'_e(x'))\bigr)^{-1/2}
 =\mathcal K(x,x'),
\]
with the principal branches, and the series defining $\mathcal K$ converges
absolutely.
\item\label{it:app-deriv} For every base edge $e$ with tail $w$, the
expectation of $\eta_{we}\sum_{f\ni w,f\ne e}\ell_{we}\ell_{wf}\eta_{wf}$
under the normalised Gaussian weight of \ref{it:app-gauss} is
$\sum_c\gamma_cm_e(c)b_c(x)b'_c(x')$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:app-block} On the curves $r_{we}=r'_{we}=0$ for all half-edges.
By Lemma~\ref{lem:app-chart}\ref{it:app-expansion}, the terms of $\Psi$
linear in $\zeta$ are $\sum\zeta_{we}r_{we}r'_{we}$, whose derivatives in
$Y,Y'$ vanish where $r=r'=0$; and $\Psi=0$ on $\zeta=0$.  So the mixed block
is decoupled.  The terms of second order in the mixed coordinates are
$-\sum_e\zeta_e\tilde\zeta_e$ from the normalisations (one half from each
end) and, from the logarithm of the sum,
$\sum_w\sum_{e<f}\zeta_{we}\zeta_{wf}r_{w,\{e,f\}}r'_{w,\{e,f\}}
-\tfrac12\sum_w(\sum_e\zeta_{we}r_{we}r'_{we})^2$; the last sum vanishes and
$r_{w,\{e,f\}}r'_{w,\{e,f\}}=\ell_{we}\ell_{wf}$ by
Lemma~\ref{lem:app-legs}\ref{it:app-h}.  Since
$\eta^{\mathsf T}R\eta=2\sum_e\zeta_e\tilde\zeta_e$ and
$\tfrac12\eta^{\mathsf T}S\eta=\sum_w\sum_{e<f}\ell_{we}\ell_{wf}\eta_{we}\eta_{wf}$,
the claim follows.

\ref{it:app-negdef} At the real centre $\ell_{we}=t_{we}t'_{we}>0$ and
$S=\bigoplus_wS_w$.  Put $u_e=p_{we}/(1-p_{we})=t_{we}^2$.  The matrix
$S_w(J_0,J_0)=uu^{\mathsf T}-\diag(u^2)$ has largest eigenvalue $\lambda_w$
given by the largest root of $\sum_eu_e^2/(\lambda+u_e^2)=1$, so $\lambda_w<1$
if and only if $\sum_eg(p_{we})<1$, where
$g(p)=u^2/(1+u^2)=p^2/(p^2+(1-p)^2)$.  Now $g(p)\le p$ for $p\le\tfrac12$,
with equality only at $p=\tfrac12$, and $g(p)/p$ is increasing on
$(0,1/\sqrt2)$.  If all $p_{we}\le\frac12$, then, since $\deg w\ge3$ and all
$p_{we}>0$, some $p_{we}<\frac12$ and $\sum g(p_{we})<\sum p_{we}=1$.  If
$p_1:=p_{we_1}>\frac12$, the others are at most $1-p_1<\frac12$ and, by the
monotonicity of $g(p)/p$ and the presence of at least two of them,
$\sum_{e\ne e_1}g(p_{we})<g(1-p_1)=1-g(p_1)$.  So $\lambda_w<1$.  For two
couplings the entries of $S_w(J_0,J'_0)$ are the geometric means of those of
$S_w(J_0,J_0)$ and $S_w(J'_0,J'_0)$, so by Cauchy--Schwarz
$\abs\eta^{\mathsf T}S_w(J_0,J'_0)\abs\eta\le(\lambda_w\lambda'_w)^{1/2}\abs\eta^2$.
Since $\abs{\Re(\eta_{we}\eta_{wf})}\le\abs{\zeta_e}\abs{\zeta_f}$ and
$\sum_w\abs{\eta_w}^2=2\sum_e\abs{\zeta_e}^2$,
\[
 \Re\Bigl(-\tfrac12\eta^{\mathsf T}(R-S)\eta\Bigr)\le
  -\bigl(1-\max_w(\lambda_w\lambda'_w)^{1/2}\bigr)\sum_e\abs{\zeta_e}^2 .
\]
For the spectral radius, identify the half-edge $(w,e)$ with the directed edge
leaving $w$ along $e$.  Then $(RS)_{ab}=\NB_{ab}\,\ell_{w'e}\ell_{w'f}$ for
$a=(w\to w')$ along $e$ and $b$ leaving $w'$ along $f$, and the weight of a
closed non-backtracking walk is the product over its steps; each traversal
of an edge $e=\{w,w'\}$ contributes the two factors $\ell_{we}\ell_{w'e}$,
once at each end, that is $\beta_e(x)\beta'_e(x')$.  Hence
\begin{equation}\label{eq:app-traces}
 \tr\bigl((RS)^k\bigr)=\tr\bigl((\NB D)^k\bigr),\qquad
 D=\diag\bigl(\beta_e(x)\beta'_e(x')\bigr)\ \text{on directed edges},\qquad k\ge1,
\end{equation}
so $RS$ and $\NB D$ have the same characteristic polynomial.  At the real
centre $\NB D$ is non-negative and, by Cauchy--Schwarz over closed walks,
$\tr((\NB D)^k)\le\tr((\NB\diag\beta^2)^k)^{1/2}\tr((\NB\diag\beta'^2)^k)^{1/2}$,
so $\rho(\NB D)\le\rho(\NB\diag\beta^2)^{1/2}\rho(\NB\diag\beta'^2)^{1/2}<1$
by Lemma~\ref{lem:edge-weights}.  Both strict inequalities are open
conditions.

\ref{it:app-gauss} Write $\zeta_e=a_e+\ii b_e$.  The integral is a real
Gaussian integral whose quadratic form has positive definite real part by
\ref{it:app-negdef}; it is a holomorphic function of the entries of $S$ and
equals $1$ at $S=0$.  For real $S$ the change of variables gives
$\pi^{-\abs E}(2\pi)^{\abs E}\det(U^{\mathsf T}(R-S)U)^{-1/2}$ with $U$ the
block matrix sending $(a_e,b_e)$ to $(\zeta_e,\bar\zeta_e)$; since
$\det(U)^2=(-4)^{\abs E}$ and $\det R=(-1)^{\abs E}$ this is
$\det(R^{-1}(R-S))^{-1/2}=\det(I-RS)^{-1/2}$, with the branch equal to $1$ at
$S=0$; the scaling $S\mapsto sS$, $0\le s\le1$, stays in the region of
\ref{it:app-negdef}, so the branch is the principal one defined by
$-\frac12\log\det(I-RS)=\sum_{k\ge1}\tr((RS)^k)/(2k)$.  By
\eqref{eq:app-traces} this equals $\sum_k\tr((\NB D)^k)/(2k)$.  The closed
non-backtracking walks counted by $\tr(\NB^k)$ are those that are also
non-backtracking at the base point; a cycle type $c$ of length $\ell$ which
is a $k_c$-fold repetition has $2\ell/k_c$ rooted oriented representatives,
each of weight $b_c(x)b'_c(x')$, so the sum is
$\sum_c\gamma_cb_c(x)b'_c(x')$, absolutely convergent because
$\rho(\NB\abs D)<1$ near the centre.

\ref{it:app-deriv} Replace $\ell_{we}$ by $e^v\ell_{we}$ for the tail $w$ of
$e$ only.  The derivative at $v=0$ of $\tfrac12\eta^{\mathsf T}S\eta$ is
$\eta_{we}\sum_{f\ne e}\ell_{we}\ell_{wf}\eta_{wf}$, so the expectation is
$\frac{\dd}{\dd v}\log$ of the integral in \ref{it:app-gauss}.  In a closed
walk the half-edge $(w,e)$ appears in $S$ once for each traversal of $e$, in
either direction (as the half-edge left when going $w\to w'$, as the one
entered when going $w'\to w$).  So the weight of each walk is multiplied by
$e^{vm_e}$, where $m_e$ is its number of traversals of $e$, and the
logarithm becomes $\sum_c\gamma_cb_c(x)b'_c(x')e^{vm_e(c)}$.
\end{proof}

\subsection{The identities}\label{app:mom-identities}

We use the contraction $\widehat Z_H(\delta)=
\mathcal Z_*^{-M}Z_H(t_*+\delta)$ of Section~\ref{sec:stationary-proof}.
A prime on $\widehat Z_H$, $F_M$ or $I_M$ denotes the second
configuration with coupling $J'$.
Let $\mathcal N_1=(M+1)^{\abs E}$ and $\mathcal N_2=\binom{M+3}3^{\abs E}$,
so that $\EE \widehat Z_H(\delta)=\mathcal N_1\int\prod_wT_w^M\dd\mu_1$ and
$\EE[\widehat Z_H(\delta)\widehat Z'_H(\delta')]=\mathcal N_2\int\prod_w\mathcal T_w^M\dd\mu_3$
by \eqref{eq:spherical}.  The transverse factor of
\eqref{eq:edge-moments} is $a(x,\delta)=\mu_1(Y_*)\det(-f_{YY}(Y_*)/2\pi)^{-1/2}$,
so that $M^{-1/6}\mathcal N_1G_M=M^{1/3}a(1+O(M^{-1}))$ for the factor
$G_M$ of Lemma~\ref{lem:transverse} in one configuration.  In particular,
for every amplitude $q$ on $U_r$,
\begin{equation}\label{eq:app-one-config}
 M^{-1/6}e^{-M\phi(0,\delta)}\mathcal N_1\int\chi\,e^{Mf}\mu_1q
 =I_M[q(x,Y_*(x,\delta),\delta)](u)+O(M^{-1}\|q\|_r),
\end{equation}
by Lemma~\ref{lem:transverse} and the axis bound $-c\abs v^3+C\abs v$
(this is the first line of \eqref{eq:edge-moments} when $q=1$).

\begin{proposition}\label{prop:app-moments}
There are amplitudes $Q_\nu$, $Q_2$ and $Q_{\mathscr E}$, holomorphic on
$\Omega_\rho$ (resp.\ $\Omega_\rho\times\Omega'_\rho$) and independent of $M$,
such that, with absolute errors $O(M^{-1})$ uniform for
$\abs u,\abs{u'}\le R_0$ and parameters in $\mathcal J$ (resp.\
$\mathcal J\times\mathcal J'$):
\begin{enumerate}[label=(\roman*)]
\item\label{it:app-cycles}
$\EE[F_M(u)P_\nu(W)]=I_M[Q_\nu](u)+O(M^{-1})$ and
$Q_\nu|=\prod_c\{\gamma_c(1+b_c(x))\}^{\nu_c}$;
\item\label{it:app-second}
$\EE[F_M(u)F'_M(u')]=(I_M\otimes I'_M)[Q_2](u,u')+O(M^{-1})$ and
$Q_2|=\mathcal K(x,x')$;
\item\label{it:app-dirichlet}
$\mathscr E_M(F_M(u),F'_M(u'))=(I_M\otimes I'_M)[Q_{\mathscr E}](u,u')+O(M^{-1})$
and $Q_{\mathscr E}|=\mathcal K(x,x')\sum_c\gamma_cR_cb_c(x)b'_c(x')$.
\end{enumerate}
\end{proposition}

\subsubsection*{Proof of \ref{it:app-cycles}: prescribed cycles}
\label{app:mom-cycles}

By definition $P_\nu(W)$ is the number of ordered families of distinct
simple cycles of $H$, $\nu_c$ of them of each type $c$.  Call a family
\emph{potential} if it is a family of cycles in the complete graph on
$V\times[M]$ that project to walks of the prescribed types; then
\[
  \EE[\widehat Z_HP_\nu(W)]=\sum_{\mathcal F}\PP(\mathcal F\subseteq H)\,
  \EE[\widehat Z_H\mid\mathcal F\subseteq H].
\]
Let $U$ be the union graph of $\mathcal F$, with $k_e$ lifted edges over $e$
and $n_w$ lifted vertices over $w$.  Conditionally on
$\mathcal F\subseteq H$ the permutation $\sigma_e$ is uniform among the
bijections extending the $k_e$ prescribed pairs; applying
\eqref{eq:spherical} to the remaining $M-k_e$ rows,
\[
 \EE[\widehat Z_H\mid\mathcal F\subseteq H]=\prod_e(M-k_e+1)
  \int\prod_wT_w^{M-n_w}\,\mathrm{Cont}_U\dd\mu_1,
\]
where $\mathrm{Cont}_U$ contracts the vertex forms of the vertices of $U$
along the edges of $U$ directly and feeds the inputs to all other legs.  By
the invariance of the uniform lift under relabelling the rows of each base
vertex, the integral depends only on the isomorphism class (the \emph{shape})
of $(U,\mathcal F)$ over $G$, and the sum over potential families of a
given shape of $\PP(\mathcal F\subseteq H)$ is the expected number of copies
of that shape.  There are finitely many shapes.  For the shape in which the
cycles are vertex-disjoint this expectation is
$\prod_c\gamma_c^{\nu_c}+O(M^{-1})$, and for every other shape it is
$O(M^{-1})$, because some component of $U$ has more edges than vertices
(Lemma~\ref{lem:poisson-cycles} and its proof).  The insertion
$\mathrm{Cont}_U$ is a bounded polynomial in the inputs and $n_w$ is bounded,
so the argument of Lemma~\ref{lem:localisation} (which applies verbatim to
one configuration) localises the integral to $U_{r}$ up to $O(e^{-cM})$;
there $\mathrm{Cont}_U=q_U\prod_wT_w^{n_w}$ with $q_U$ holomorphic and bounded.
The ratio $\prod_e(M-k_e+1)/(M+1)$ is $1+O(M^{-1})$.  By
\eqref{eq:app-one-config},
\[
 \EE[F_M(u)P_\nu(W)]=I_M[Q_\nu](u)+O(M^{-1}),\qquad
 Q_\nu(x,\delta)=\prod_c\gamma_c^{\nu_c}\,q_{U_0}(x,Y_*(x,\delta),\delta),
\]
where $U_0$ is the disjoint shape.  For vertex-disjoint cycles
$\mathrm{Cont}_{U_0}$ is the product over the cycles, and on the stationary
curve, where $(x,Y_*,\delta)$ is a critical point of $f$
(Lemma~\ref{lem:app-legs}\ref{it:app-grad}), Lemma~\ref{lem:app-cycle} gives
$q_{U_0}=\prod_c(1+b_c(x))^{\nu_c}$.  This is \ref{it:app-cycles}.  Off the
curve $Q_\nu$ is a different holomorphic function; it is defined and used
only through the integral.

\subsubsection*{Proof of \ref{it:app-second}: two configurations}
\label{app:mom-two}

By Lemma~\ref{lem:two-config-max} (for the two real couplings $J_0,J'_0$,
equal or not) and Lemma~\ref{lem:localisation}, the integral localises at
the centre.  Apply Lemma~\ref{lem:transverse} in $W$
with $q=1$ and then integrate the two axes as in
Section~\ref{sec:stationary-proof}:
\[
 \EE[F_M(u)F'_M(u')]=M^{-1/3}e^{-M(\phi(0,\delta)+\phi'(0,\delta'))}
  \mathcal N_2\iint G^{(2)}_Me^{M\Phi(W_*)}(1+R_1)\dd x\dd x'+O(e^{-cM}),
\]
with $\abs{R_1}\le CM^{-1}$.  The transverse dimension is $6\abs E-2$, so
$M^{-1/3}\mathcal N_2G^{(2)}_M=M^{2/3}a\,a'\,Q_2\,(1+O(M^{-1}))$ with
\[
 Q_2=6^{-\abs E}\,\frac{\mu_3(W_*)\det\bigl(-\Phi_{WW}(W_*)/2\pi\bigr)^{-1/2}}{a(x,\delta)\,a'(x',\delta')},
\]
holomorphic and independent of $M$.  By
Lemma~\ref{lem:app-chart}\ref{it:app-Wstar}, $\Phi(W_*)=\phi+\phi'+E$ with
$E=O(\abs{\phi_x\phi'_{x'}}^2)$, which is the form \eqref{eq:two-config-phase};
by Lemma~\ref{lem:interp-decay}, the axis integral of $e^{M\Phi(W_*)}$ times a
bounded amplitude has the cubic decay $e^{-cr^3/2+C(r+1)}$ on the whole
contour, and replacing $e^{M\Phi(W_*)}$ by $e^{M(\phi+\phi')}$ costs
$O(M^{-5/3})$ after integration; the factor $1+R_1$ then costs $O(M^{-1})$ by
the same decay.  Hence the third line of
\eqref{eq:edge-moments}.  On the product of the curves, $W_*=W^{(0)}$ has
$\zeta=0$, so by Lemma~\ref{lem:app-chart}\ref{it:app-density}
$\mu_3=(6/\pi)^{\abs E}\mu_1\mu'_1$, and by
Lemma~\ref{lem:app-mixed}\ref{it:app-block} the determinant factorises into
the two transverse determinants, which give $a\,a'$, and the mixed one.  Thus
\[
 Q_2|=\pi^{-\abs E}\det\bigl(-\Phi_{\zeta\zeta}/2\pi\bigr)^{-1/2}
 =\int e^{-\frac12\eta^{\mathsf T}(R-S)\eta}\prod_e\frac{\dd^2\zeta_e}\pi
 =\mathcal K(x,x')
\]
by Lemma~\ref{lem:app-mixed}\ref{it:app-gauss}; here $\Phi_{\zeta\zeta}$ is
the Hessian in the real coordinates of the mixed variables.

\subsubsection*{Proof of \ref{it:app-dirichlet}: one switch}
\label{app:mom-switch}

\emph{The exact insertion.}  The generator gives
\[
\begin{aligned}
 \mathscr E_M(F,G)=-\EE[F\,L_MG]
 &=\sum_e\frac{r_e}{M-1}\sum_{\{i,j\}}\EE\bigl[F(H)\bigl(G(H)-G(H^{e;ij})\bigr)\bigr]\\
 &=\sum_e\frac{Mr_e}2\,\EE\bigl[F(H)\bigl(G(H)-G(H^{e;12})\bigr)\bigr],
\end{aligned}
\]
where $H^{e;ij}$ is $H$ switched at rows $i,j$ of $e$ and the last step uses
the exchangeability of the rows.  In $H^{e;12}$ the tail $(w,1)$ of $e$ is
joined to $(w',\sigma_e(2))$ and $(w,2)$ to $(w',\sigma_e(1))$.  So
$F(H)G(H^{e;12})$ is the contraction over $H$ of the two-configuration forms
in which the second-configuration indices of the tail legs of $e$ at the
rows $1,2$ are exchanged before the pairing by $\sigma_e$.  The
exchange is a fixed linear map on the tail side, so \eqref{eq:spherical}
still applies, and on the two rows the product
$\mathcal T_w^2=\sum_{a,b,c,d}A_{ab}A_{cd}(X_e)_{ab}(X_e)_{cd}$, with $A$ the
$2\times2$ matrix of the tail form in the leg $e$ (all other legs fed their
inputs; it is the same for both rows), becomes
$\sum A_{ab}A_{cd}(X_e)_{ad}(X_e)_{cb}$.  For $2\times2$ matrices
\[
 \sum_{a,b,c,d}A_{ab}A_{cd}\bigl\{(X_e)_{ab}(X_e)_{cd}-(X_e)_{ad}(X_e)_{cb}\bigr\}
 =2\det X_e\det A,
\]
since the bracket vanishes unless $a\ne c$ and $b\ne d$, and then equals
$\pm\det X_e$ with the sign of $(a-c)(b-d)$.  Therefore, exactly,
\begin{equation}\label{eq:app-switch}
 \mathscr E_M(F_M(u),F'_M(u'))=\sum_eMr_e\,
 \frac{\mathcal N_2}{M^{1/3}e^{M(\phi(0,\delta)+\phi'(0,\delta'))}}
 \int\prod_{w}\mathcal T_w^{M}\,\mathcal D_e\dd\mu_3,\qquad
 \mathcal D_e=\frac{\det X_e\det A}{\mathcal T_w^2},
\end{equation}
where near the centre the integrand is written with all $M$ factors at $w$
and the division is harmless; outside $U_{r/2}$ the insertion
$2\det X_e\det A$ is a bounded polynomial with $n_w=2$, and
Lemma~\ref{lem:localisation} applies.

\emph{The order of vanishing of $\mathcal D_e$.}  In the bases
$(v_e,\hat v_e)$ and $(v'_e,\hat v'_e)$, both of determinant one,
$\det X_e=\zeta_e/(1+\zeta_e\tilde\zeta_e)$ and $\det A=\det\widetilde A$,
where $\widetilde A_{11},\widetilde A_{12},\widetilde A_{21},\widetilde A_{22}$
are the tail form with $v\otimes v'$, $v\otimes\hat v'$, $\hat v\otimes v'$,
$\hat v\otimes\hat v'$ in the leg $e$.  At $\zeta=\tilde\zeta=0$ all other
legs carry product vectors, so $\widetilde A$ is the outer product of the
two one-configuration rows and has rank at most one.  Hence $\det A=O(\zeta)$
and $\mathcal D_e=O(\abs\zeta^2)$ on $U_r$, uniformly in the remaining
variables; in particular every derivative of $\mathcal D_e$ of order at most
two that contains at most one derivative in the mixed coordinates vanishes on
$\zeta=\tilde\zeta=0$.  On the product of the curves, by
Lemma~\ref{lem:app-chart}\ref{it:app-expansion} and
Lemma~\ref{lem:app-legs}\ref{it:app-h} (all $r_{we},r'_{we}$ vanish), the
entries divided by $T_wT'_w$ are
\[
 \widetilde A_{11}=1+O(\abs\zeta^2),\quad
 \widetilde A_{22}=\sum_{f\ni w,f\ne e}\ell_{we}\ell_{wf}\zeta_{wf}+O(\abs\zeta^2),\quad
 \widetilde A_{12},\widetilde A_{21}=O(\abs\zeta^2),
\]
because the constant and linear terms of $\widetilde A_{12}$ are $r'_{we}$
and $\sum_f\zeta_{wf}r_{wf}r'_{w,\{e,f\}}$, and symmetrically for
$\widetilde A_{21}$.  Also $\mathcal T_w=T_wT'_w(1+O(\abs\zeta^2))$ there.
Since $\zeta_*=0$ on the product of the curves, the quadratic Taylor term of
$\mathcal D_e$ at $W_*$ is
\begin{equation}\label{eq:app-Dquad}
 \zeta_{we}\sum_{f\ni w,\ f\ne e}\ell_{we}\ell_{wf}\,\zeta_{wf}
\end{equation}
($w$ the tail of $e$, so $\zeta_{we}=\zeta_e$).  Off the curves, at $W_*$,
$\det X_e$ and $\det A$ are $O(\abs{\zeta_*})$, so by
Lemma~\ref{lem:app-chart}\ref{it:app-Wstar}
\[
 \mathcal D_e(W_*)=O(\abs{\phi_x\phi'_{x'}}^2),\qquad
 \nabla_W\mathcal D_e(W_*)=O(\abs{\phi_x\phi'_{x'}}).
\]

\emph{Integration.}  Split
$\mathcal D_e=\mathcal D_e(W_*)+\nabla\mathcal D_e(W_*)\cdot(W-W_*)
+\mathcal D_{e,2}+\mathcal D_{e,3}$, with $\mathcal D_{e,2}$ the quadratic
Taylor term at $W_*$ and $\mathcal D_{e,3}$ vanishing to third order; all
four are amplitudes on a smaller polydisc, bounded by $C$.  Apply
Lemma~\ref{lem:app-laplace} with $p=0,1,2,3$ and multiply by $M$:
\[
 M\!\int\!\chi e^{M\Phi}\mu_3\mathcal D_e\dd W
 =G^{(2)}_Me^{M\Phi(W_*)}\Bigl\{M\mathcal D_e(W_*)(1+R_1)
   +O\bigl(\abs{\nabla\mathcal D_e(W_*)}\bigr)
   +\EE_H[\mathcal D_{e,2}]+O(M^{-1})\Bigr\}.
\]
The first two terms are $O(M\abs{\phi_x\phi'_{x'}}^2)$ and
$O(\abs{\phi_x\phi'_{x'}})$.  On the tilted axis contours
$\abs{\phi_x}\le CM^{-2/3}(1+\abs v^2+\abs u)$, so after the axis
integration, with the decay of Lemma~\ref{lem:interp-decay}, they
contribute $O(M^{-5/3})$ and $O(M^{-4/3})$.  The term
$\EE_H[\mathcal D_{e,2}]$ is holomorphic and independent of $M$.
Comparing with the proof of \ref{it:app-second} and summing over $e$ with
the weights $r_e$,
\[
 \mathscr E_M(F_M(u),F'_M(u'))=(I_M\otimes I'_M)[Q_{\mathscr E}]+O(M^{-1}),\qquad
 Q_{\mathscr E}=Q_2\sum_er_e\,\EE_{H}[\mathcal D_{e,2}] .
\]
On the product of the curves the covariance $H^{-1}$ is block diagonal
(Lemma~\ref{lem:app-mixed}\ref{it:app-block}) and $\mathcal D_{e,2}$ is
\eqref{eq:app-Dquad}, which involves the mixed coordinates only.  So
$\EE_H[\mathcal D_{e,2}]$ is the expectation of \eqref{eq:app-Dquad} under
the mixed Gaussian, which is $\sum_c\gamma_cm_e(c)b_c(x)b'_c(x')$ by
Lemma~\ref{lem:app-mixed}\ref{it:app-deriv}.  Since
$\sum_er_em_e(c)=R_c$, we get
$Q_{\mathscr E}|=\mathcal K(x,x')\sum_c\gamma_cR_cb_c(x)b'_c(x')$.  This
completes the proof of Proposition~\ref{prop:app-moments}.\qed

\begin{remark}[Where the constants come from]\label{rem:app-constants}
The rate $Mr_e/2$ and the factor $2$ in $2\det X_e\det A$ combine to the
factor $Mr_e$ in \eqref{eq:app-switch}, and the scaling
$\zeta=M^{-1/2}\eta$ cancels the $M$.  Only the tail half-edge is changed by
the switch, and each traversal of $e$ by a closed walk passes it once; this
is why the multiplicity is $m_e(c)$ and not $2m_e(c)$.  The exponent $-1/2$
of the determinant comes from the real dimension $2\abs E$ of the mixed
coordinates and the normalisation $\dd^2\zeta/\pi$ of
Lemma~\ref{lem:app-chart}\ref{it:app-density}; the two configurations enter
through $\beta_e(x)\beta'_e(x')$, not $\beta_e(x)^2$.
\end{remark}

\subsection{Evaluation at the mean zeros}

\begin{lemma}\label{lem:app-evaluation}
Let $Q$ be an amplitude on $\Omega_\rho$ and put
$\mathcal A_0(u)=I_M[1](u)$ and $\mathcal A_1(u)=M^{1/3}I_M[x](u)$, so that
$\mathcal A_0=A_M+O(M^{-1})$ and $\mathcal A_1\to A'_\infty/(\ii L)$ locally
uniformly.  Then, uniformly for $\abs u\le R_0$,
\[
 I_M[Q](u)=Q|(0)\,\mathcal A_0(u)+M^{-1/3}(Q|)'(0)\,\mathcal A_1(u)
 +O(M^{-2/3}\|Q\|),
\]
and for an amplitude $Q$ on $\Omega_\rho\times\Omega'_\rho$, uniformly for
$\abs u,\abs{u'}\le R_0$,
\[
 (I_M\otimes I'_M)[Q](u,u')=\sum_{\alpha,\alpha'\in\{0,1\}}
 M^{-(\alpha+\alpha')/3}\,\partial_x^\alpha\partial_{x'}^{\alpha'}Q|(0,0)\,
 \mathcal A_\alpha(u)\mathcal A'_{\alpha'}(u')+E,
\]
\[
 \abs E\le C\|Q\|\bigl(M^{-1}+M^{-2/3}\abs{\mathcal A_0(u)}+M^{-2/3}\abs{\mathcal A'_0(u')}\bigr).
\]
In particular, since $\mathcal A_0(a_{j,M})=O(M^{-1})$, the functional
$D_{j,M}$ of \eqref{eq:linear-functionals} acts on $I_M[Q]$ as $\Lambda_jQ+o(1)$,
and $D_{j,M}$ in one configuration together with $D_{j',M}$, $D_{0,M}$ or
the evaluation at $u'$ in the other acts on $(I_M\otimes I'_M)[Q]$ as the
tensor product of the limit actions, up to $o(1)$.
\end{lemma}

\begin{proof}
Write $Q(x,\delta)=Q|(x)+(\delta-d(x))Q_1(x,\delta)$.  Since $\phi_x$
vanishes exactly on the curve and $\partial_\delta\phi_x(0,0)=\ii L$,
$\phi_x=\ii L(\delta-d(x))e(x,\delta)$ with $e$ holomorphic and $e(0,0)=1$.
Integrating by parts along the tilted contour (the ends are exponentially
small),
\[
 I_M[(\delta-d)Q_1]=-M^{-1}I_M\Bigl[a^{-1}\partial_x\Bigl(\frac{aQ_1}{\ii Le}\Bigr)\Bigr]
 =O(M^{-1}\|Q\|).
\]
Next $Q|(x)=Q|(0)+x(Q|)'(0)+x^2Q_3(x)$ and, with $x=M^{-1/3}v$ on the
contour and the axis bound, $I_M[x^2Q_3]=O(M^{-2/3}\|Q\|)$.  In two
configurations remove the parts vanishing on either curve in the same way
(each costs $O(M^{-1})$), and write the restriction as its bilinear Taylor
part plus $x^2B(x,x')+x'^2B'(x,x')$.  With $B(x,x')=B(x,0)+x'B_1(x,x')$, the
term $x^2B(x,0)$ factorises and gives $O(M^{-2/3}\abs{\mathcal A'_0(u')})$,
and $x^2x'B_1$ is $O(M^{-1})$ by scaling; similarly for $B'$.  The limit
$M^{1/3}I_M[x]\to a(0,0)\int_\Gamma ve^{-\ii B_*v^3+\ii Luv}\dd v=A'_\infty/(\ii L)$
follows from the substitution $x=M^{-1/3}v$ and dominated convergence.  For
the last statement multiply by $-nM^{1/3}/A'_M(a_{j,M})$ and use
$A'_M(a_{j,M})\to A'_\infty(a_j)\ne0$.
\end{proof}

\section{One configuration: the physical branch and the principal edge}
\label{app:one-config}

This appendix proves Lemma~\ref{lem:edge-weights} and the parts of
Propositions~\ref{prop:mean-support} and~\ref{prop:mean-edge} that concern a
single configuration on the circle: the absence of zeros up to and including
the principal edge, and the identification of the edge as a square-root
fold.  Throughout, $G=(V,E)$ is finite, connected and simple, $n=\abs V$, and
the couplings are $J_e>0$, $\tau_e=\tanh J_e$, $\lambda_e=e^{2J_e}>1$.  The
minimum degree is at least three except where stated.  Directed edges
(darts) carry the value of their underlying edge; $\NB$ is as in
Section~\ref{sec:setting-lifts}.

\subsection{Messages and the physical branch}\label{app:oc-branch}

For $z\in\C$ and $w\in\C\setminus\{-\lambda_e\}$ put
$\psi_e(w)=(\lambda_ew+1)/(w+\lambda_e)$.  A \emph{message vector} is
$y=(y_a)_{a\in\Ad}$; with it we associate the cavity ratios and the vertex
ratios
\begin{equation}\label{eq:oc-bp}
  X_a=z\prod_{b:\ \NB_{ba}=1}y_b,\qquad
  F_i=z\prod_{b:\ \mathrm{head}(b)=i}y_b,\qquad
  y_a=\psi_e(X_a)\quad(a\text{ over }e).
\end{equation}
Here $X_a$ is the ratio at the tail of $a$ with the reversed edge removed
($\NB_{ba}=1$ means that $b$ enters the tail of $a$ and $b\ne\rev a$).  In
the lattice-gas normalisation of Section~\ref{sec:setting-angles} the edge
weight is $\bigl(\begin{smallmatrix}1&e^{-2J}\\e^{-2J}&1\end{smallmatrix}\bigr)$,
a positive multiple of
$\bigl(\begin{smallmatrix}\lambda&1\\1&\lambda\end{smallmatrix}\bigr)$, and
\eqref{eq:oc-bp} are the belief-propagation equations for the ratio
occupied/empty.  The magnetisation of vertex $i$ is
$m_i=(F_i-1)/(F_i+1)$.  For a $d$-regular base with uniform coupling,
$X_a=x$, $y_a=y$ solve \eqref{eq:physical-branch} with $a=e^{-2J}$, and
$-m_i=(1-xy)/(1+xy)$.

\begin{lemma}[Physical branch]\label{lem:oc-phys}
For every $z$ in the open unit disc $\mathbb D$ the equations
\eqref{eq:oc-bp} have exactly one solution $y^{\rm ph}(z)\in\mathbb D^{\Ad}$.
It depends holomorphically on $z$, satisfies
$y^{\rm ph}(\bar z)=\overline{y^{\rm ph}(z)}$, takes values in $(0,1)^{\Ad}$
for $z\in[0,1)$, and $\abs{X_a},\abs{F_i}\le\abs z$.  Consequently
$\Re m_i(z)<0$ and $m_i(0)=-1$.
\end{lemma}

\begin{proof}
Let $d_{\mathbb D}$ be the Poincar\'e metric and give $\mathbb D^{\Ad}$ the
maximum of the coordinate metrics; it is complete.  Each $\psi_e$ is an
automorphism of $\mathbb D$, hence an isometry.  Multiplication $w\mapsto zw$
contracts the infinitesimal metric by the factor
$\abs z(1-\abs w^2)/(1-\abs{zw}^2)\le\abs z$.  The product map
$(w_1,\dots,w_k)\mapsto\prod w_l$ does not expand: with $\alpha_l=\abs{w_l}$,
the infinitesimal estimate needs
$\sum_l(1-\alpha_l^2)\prod_{m\ne l}\alpha_m\le1-\prod_l\alpha_l^2$, which for
$k=2$ is $(1-\alpha_1)(1-\alpha_2)(1-\alpha_1\alpha_2)\ge0$ and for larger
$k$ follows by merging the first $k-1$ factors and using the case $k=2$.
Hence the map $y\mapsto(\psi_e(X_a))_a$ is a contraction of $\mathbb D^{\Ad}$
with constant $\abs z$, and the Banach fixed point theorem gives existence
and uniqueness.  The iterates from $y\equiv0$ are polynomials in $z$
converging locally uniformly on $\mathbb D$, so the limit is holomorphic.
Uniqueness and the real coefficients give the symmetry and, for $z\in[0,1)$,
real values; these lie in $(0,1)$ because $\psi_e$ maps $[0,1)$ into
$[1/\lambda_e,1)$.  Finally $\abs{X_a},\abs{F_i}\le\abs z$ since all
$\abs{y_b}<1$, and $w\mapsto(w-1)/(w+1)$ maps $\mathbb D$ onto the left half
plane.
\end{proof}

\begin{definition}[The reference measure]\label{def:oc-nu}
Put $\mathcal H_G(z)=-\frac1n\sum_{i\in V}m_i(z)$ for $z\in\mathbb D$, with
$m_i$ computed from $y^{\rm ph}(z)$.  By Lemma~\ref{lem:oc-phys}
$\mathcal H_G$ is holomorphic with positive real part and
$\mathcal H_G(0)=1$, so by the Herglotz--Riesz theorem there is a unique
probability measure $\nu_G$ on the unit circle with
\begin{equation}\label{eq:oc-herglotz}
  \mathcal H_G(z)=\int\frac{\zeta+z}{\zeta-z}\dd\nu_G(\zeta)\qquad(z\in\mathbb D).
\end{equation}
It is invariant under conjugation.  We write $F_G(t)=\nu_G\{e^{2\ii u}:0<u\le t\}$
for the distribution function of half-angles, $0\le t<\pi$.
\end{definition}

If $\mathcal H_G$ extends continuously from $\mathbb D$ to an open arc $I$
of the circle, then $\nu_G$ restricted to $I$ is absolutely continuous with
density $\frac1{2\pi}\Re\mathcal H_G(e^{\ii\theta})\dd\theta$: this is the
Poisson representation $\Re\mathcal H_G(re^{\ii\theta})=2\pi(P_r*\nu_G)(\theta)$
and weak convergence $P_r*\nu_G\to\nu_G$, with uniform convergence of the
left side on compact subarcs.  In half-angles,
\begin{equation}\label{eq:oc-density}
  \pi F'_G(t)=\Re\mathcal H_G(e^{2\ii t})
  =\frac1n\sum_i\Im\tan\frac{S_i}2\qquad\text{where }F_i=e^{\ii S_i},
\end{equation}
since $m_i=\ii\tan(S_i/2)$ when $F_i=e^{\ii S_i}$.  For a regular base,
$\mathcal H_G=(1-xy)/(1+xy)$ is the Herglotz function of
Section~\ref{sec:setting-regular}, so $F_G=F_J$ there; that $\nu_G$ is the
limit of the zero distribution is the content of
Proposition~\ref{prop:mean-support} and is not used in this appendix.

\subsection{Angle certificates}\label{app:oc-cert}

Put $f_e(s)=2\arctan(\tau_e\tan(s/2))$ for $0\le s<\pi$.  Then
$\psi_e(e^{\ii s})=e^{\ii f_e(s)}$, $f_e(0)=0$, $f_e(s)\uparrow\pi$ as
$s\uparrow\pi$, and
\begin{equation}\label{eq:oc-fprime}
  f'_e(s)=\frac{\tau_e}{\cos^2\frac s2+\tau_e^2\sin^2\frac s2},\qquad
  f''_e(s)=\frac{\tau_e(1-\tau_e^2)\sin s}
     {2\bigl(\cos^2\frac s2+\tau_e^2\sin^2\frac s2\bigr)^2},
\end{equation}
so $f_e$ is increasing and convex on $[0,\pi)$, strictly so on $(0,\pi)$,
with $f'_e(0)=\tau_e$; in particular $f_e(s)\ge\tau_es$.

\begin{lemma}[Argument bound]\label{lem:oc-arg}
If $w\ne0$ and $\abs{\arg w}\le s<\pi$ then
$\abs{\arg\psi_e(w)}\le f_e(s)$.
\end{lemma}

\begin{proof}
For $w=re^{\ii u}$, $0<u<\pi$, numerator and denominator of $\psi_e$ lie
in the upper half plane, and
\[
 \frac{\partial}{\partial r}\arg\psi_e(re^{\ii u})
 =\frac{\lambda_e(\lambda_e^2-1)(1-r^2)\sin u}
 {\abs{\lambda_ere^{\ii u}+1}^2\abs{re^{\ii u}+\lambda_e}^2}.
\]
The argument vanishes at $r=0$ and as $r\to\infty$ and is maximal at $r=1$,
where it equals $f_e(u)$.  Use conjugation and monotonicity of $f_e$.
\end{proof}

A pair $(\theta,q)$ with $\theta\ge0$ and $q\in[0,\pi)^{\Ad}$ is an
\emph{angle certificate} if, with $s_a=\theta+(\NB^{\mathsf T}q)_a$ and
$S_i=\theta+\sum_{\mathrm{head}(b)=i}q_b$,
\begin{equation}\label{eq:oc-cert}
  S_i<\pi\quad(i\in V),\qquad q_a\ge f_e(s_a)\quad(a\in\Ad).
\end{equation}
Since $s_a\le S_{\mathrm{tail}(a)}$, the right side is defined.  Equality is
allowed in the second condition.

\begin{proposition}[Zero-freeness]\label{prop:oc-zerofree}
Let $(\theta,q)$ be an angle certificate.  For every finite lift $H$ of $G$
(more generally every finite graph with a map to $G$ that is injective on
the edges at each vertex) and every choice of non-zero activities $z_u$ with
$\abs{\arg z_u}\le\theta$, the lattice-gas partition function
$\sum_{S}\prod_{u\in S}z_u\prod_{f\in\partial S}e^{-2J_f}$ does not vanish.
In particular $Z_H(t)\ne0$ for $\abs t\le\theta/2$, the real function
$Z_H$ is positive on $[0,\theta/2]$, and $\EE P_H$ has no zero
$e^{2\ii t}$ with $\abs t\le\theta/2$.
\end{proposition}

\begin{proof}
Let $\Gamma$ be such a graph with projection $p$.  We prove by induction on
$\abs{V(\Gamma)}$, for all admissible activities simultaneously: the
partition function $Z_\Gamma$ is non-zero, and for every vertex $u$ the
ratio $R_u=Z_\Gamma[u\in S]/Z_\Gamma[u\notin S]$ satisfies
$\abs{\arg R_u}\le\theta+\sum q_{p(b)}$, the sum over the darts $b$ of
$\Gamma$ entering $u$; this bound is at most $S_{p(u)}<\pi$ by injectivity
at $u$.  One vertex: $R_u=z_u$.  In general let $u$ have neighbours
$v_1,\dots,v_k$ along edges $e_1,\dots,e_k$ (lifts are simple).
Conditioning $u$ to be empty or occupied multiplies the activity of each
$v_l$ by $e^{-2J_{e_l}}$, respectively by $e^{2J_{e_l}}$ together with a
positive constant; these are partition functions of $\Gamma-u$ with
activities of unchanged arguments, non-zero by induction.  Change the
factors one neighbour at a time.  If at step $l$ the neighbours
$v_1,\dots,v_{l-1}$ already carry $e^{2J}$ and the others $e^{-2J}$, and
$R_l$ denotes the ratio at $v_l$ in $\Gamma-u$ with $v_l$ carrying its
original activity, then the step multiplies by
$(1+\lambda_{e_l}R_l)/(1+R_l/\lambda_{e_l})$, and with the prefactor
$\prod_le^{-2J_{e_l}}$,
\[
  R_u=z_u\prod_{l=1}^k\psi_{e_l}(R_l).
\]
In $\Gamma-u$ the dart $u\to v_l$ is missing, so by induction
$\abs{\arg R_l}\le\theta+(\NB^{\mathsf T}q)_{a_l}=s_{a_l}$, where $a_l=p(v_l\to u)$.
Lemma~\ref{lem:oc-arg} and \eqref{eq:oc-cert} give
$\abs{\arg\psi_{e_l}(R_l)}\le f(s_{a_l})\le q_{a_l}$, hence the bound for
$R_u$.  As $\abs{\arg R_u}<\pi$, $Z_\Gamma=Z_\Gamma[u\notin S](1+R_u)\ne0$.

For a lift and $z=e^{2\ii t}$, $\abs t\le\theta/2$, this gives
$P_H(z)\ne0$.  $Z_H(t)=e^{-\ii Nt}P_H(e^{2\ii t})$ is real (real
coefficients and $z^NP_H(1/z)=P_H(z)$), positive at $t=0$ and non-zero on
$[-\theta/2,\theta/2]$, hence positive there; so is its average
$e^{-\ii Nt}\EE P_H(e^{2\ii t})$.
\end{proof}

\subsection{The minimal phase solution and the principal edge}
\label{app:oc-edge}

For $\theta\ge0$ let $\Phi_\theta(q)_a=f_e(\theta+(\NB^{\mathsf T}q)_a)$, and
let $\Theta_G=\sup\{\theta:\text{an angle certificate }(\theta,q)\text{
exists}\}$.  Put
\[
  A_\theta(q)=\diag\bigl(f'_e(s_a)\bigr)\NB^{\mathsf T},\qquad
  A_0=\diag(\tau_e)\NB^{\mathsf T};
\]
$\rho(A_\theta(q))=\rho(\NB\diag(f'_e(s_a)))$, and $\rho(A_0)$ is the
spectral radius in \eqref{eq:high-temp}.  With minimum degree at least
three, every row and column of $\NB$ has at least two ones, so
$(\NB^{\mathsf T}x)_a>0$ for every $x>0$ and $\rho(\NB)\ge2$.  Moreover $\NB$
is irreducible.  Indeed, from a dart $u\to v$ one reaches its reversal: the
graph $G-e$ ($e=\{u,v\}$) has a cycle in the component of $v$ (if $e$ is a
bridge, all vertices of that component other than $v$ keep degree at least
three; otherwise $G-e$ is connected with cycle rank $\abs E-\abs V\ge1$),
so one can walk from $v$ along a shortest path $P$ (avoiding $e$) to a cycle,
go once around it, return along $P$ and traverse $e$ backwards, never
backtracking.  From $u\to v$ one also reaches every $v\to w$, $w\ne u$, in one
step; by connectivity every dart is reached.

\begin{lemma}[Minimal phase solution]\label{lem:oc-minimal}
Assume \eqref{eq:high-temp}.
\begin{enumerate}[label=(\roman*)]
\item\label{it:oc-pos} $\Theta_G>0$.
\item\label{it:oc-min} For $0\le\theta<\Theta_G$ the iteration
$q^{(0)}=0$, $q^{(k+1)}=\Phi_\theta(q^{(k)})$ increases to a fixed point
$q(\theta)$, which is the smallest certificate vector at $\theta$; it has
$S_i(\theta)<\pi$ and $\rho(A_\theta(q(\theta)))<1$.
\item\label{it:oc-analytic} $\theta\mapsto q(\theta)$ is real-analytic on
$[0,\Theta_G)$, $q(0)=0$, and
$q'(\theta)=(I-A_\theta)^{-1}(f'_e(s_a))_a>0$ for $\theta>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:oc-pos} Let $c=(I-A_0)^{-1}(\tau+\bone)>0$, where $\tau$ is the vector
$(\tau_e)_a$, and $q=\theta c$.  Since $f_e(x)=\tau_ex+O(x^3)$,
$\Phi_\theta(q)=\theta(\tau+A_0c)+O(\theta^3)=\theta c-\theta\bone+O(\theta^3)<q$
and $S_i=O(\theta)<\pi$ for small $\theta>0$.

\ref{it:oc-min} Let $\theta<\theta'$ with a certificate $(\theta',q')$.
Then $\Phi_\theta(q')<\Phi_{\theta'}(q')\le q'$ (strict monotonicity of
$f_e$), and by monotonicity of $\Phi_\theta$ the iterates stay below $q'$,
increase, and converge to a fixed point $q(\theta)\le q'$ with
$S_i(\theta)\le\theta+\sum q'_b<\pi$; the same comparison with an arbitrary
certificate at $\theta$ shows minimality.  By convexity of $f_e$,
$A_\theta(q(\theta))(q'-q(\theta))\le\Phi_\theta(q')-\Phi_\theta(q(\theta))
<q'-q(\theta)$; so $\delta=q'-q(\theta)>0$ and $A_\theta\delta<\delta$
entrywise, whence $\rho(A_\theta)<1$.

\ref{it:oc-analytic} If $\theta_1<\theta_2$ then $q(\theta_2)$ is a
certificate at $\theta_1$, so $q$ is non-decreasing.  If $\theta_k\uparrow\theta$
then $\lim q(\theta_k)\le q(\theta)$ is a fixed point at $\theta$, hence equal
to $q(\theta)$ by minimality.  At $(q(\theta),\theta)$ the implicit function
theorem applies ($\rho<1$) and gives a real-analytic solution $\tilde q$
near $\theta$ with $S<\pi$; for $\theta''>\theta$ close, $\tilde q(\theta'')$ is a
certificate, so $q(\theta)\le q(\theta'')\le\tilde q(\theta'')\to q(\theta)$.
Thus $q$ is continuous, and a continuous solution through a non-degenerate
point coincides with $\tilde q$ nearby.  Differentiating
$q=\Phi_\theta(q)$ gives the formula for $q'$, and
$(I-A_\theta)^{-1}=\sum_kA_\theta^k\ge I$.  Finally $q(0)=0$ because $0$ is a
fixed point at $\theta=0$.
\end{proof}

\begin{proposition}[The principal edge is a square-root fold]\label{prop:oc-fold}
Assume minimum degree at least three and \eqref{eq:high-temp}, and let
$q^*=\lim_{\theta\uparrow\Theta_G}q(\theta)$, $s^*$, $S^*$ the corresponding
angles.  Then:
\begin{enumerate}[label=(\roman*)]
\item\label{it:oc-interior} $0<s^*_a<\pi$, $0<q^*_a<\pi$ and $S^*_i<\pi$ for
all darts and vertices; $(\Theta_G,q^*)$ is an angle certificate (with
equality), so Proposition~\ref{prop:oc-zerofree} applies on the closed arc
$\abs{\theta}\le\Theta_G$.
\item\label{it:oc-perron} $A^*=A_{\Theta_G}(q^*)$ is irreducible with
$\rho(A^*)=1$, a simple eigenvalue; let $v,\ell>0$ be right and left
eigenvectors, $\ell^{\mathsf T}v=1$.  The numbers
\[
 b=\ell^{\mathsf T}\bigl(f'_e(s^*_a)\bigr)_a>0,\qquad
 c=\ell^{\mathsf T}\bigl(f''_e(s^*_a)(\NB^{\mathsf T}v)_a^2\bigr)_a>0
\]
are positive, and with $\gamma=\sqrt{2b/c}$ there is a function $Q$,
holomorphic near $0$, with $Q(0)=q^*$, $Q'(0)=-\gamma v$, such that
$q(\theta)=Q(\sqrt{\Theta_G-\theta})$ for $\theta<\Theta_G$ close to
$\Theta_G$.
\item\label{it:oc-phys} On $\{\abs\theta<\Theta_G\}$, and on a half disc
$\{\abs{\theta-\Theta_G}<\eta,\ \Im\theta>0\}$, the physical branch at
$z=e^{\ii\theta}$ is $y^{\rm ph}_a=e^{\ii q_a(\theta)}$, where $q$ is the
analytic continuation of the minimal phase solution (extended to negative
$\theta$ by $q(-\theta)=-q(\theta)$), respectively of
$Q(\sqrt{\Theta_G-\theta})$ with the principal root.  In particular
$y^{\rm ph}$ extends continuously to the closed arc
$\abs{\theta-\Theta_G}<\eta$, and for real $\theta=\Theta_G+\eps$, $\eps>0$,
\[
 q(\Theta_G+\eps)=q^*+\ii\gamma v\sqrt\eps+O(\eps),\qquad
 s_a=s^*_a+\ii\gamma(\NB^{\mathsf T}v)_a\sqrt\eps+O(\eps).
\]
\item\label{it:oc-support} $\nu_G$ has no mass on $\abs\theta\le\Theta_G$,
and on $(\Theta_G,\Theta_G+\eta)$ it has the density
\[
 \frac{\dd\nu_G}{\dd\theta}=\frac{\gamma D}{2\pi n}\sqrt{\theta-\Theta_G}
 +O(\theta-\Theta_G),\qquad
 D=\frac12\sum_i\sec^2\frac{S^*_i}2\sum_{\mathrm{head}(b)=i}v_b>0 .
\]
Hence $t_*:=\Theta_G/2$ is the left end of the support of $\dd F_G$, and
$\pi F'_G(t_*+\eps)=\frac{\gamma D}n\sqrt{2\eps}+O(\eps)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:oc-interior} The limit exists by monotonicity, is a fixed point at
$\Theta_G$, and $S^*_i\le\pi$.  All $q^*_a\ge q_a(\theta)>0$ for $\theta>0$,
since $q'>0$; so $s^*_a\ge\Theta_G>0$.  If some $s^*_a=\pi$, then
$q^*_a=\pi$ and $S^*_{\mathrm{head}(a)}\ge\Theta_G+\pi>\pi$, impossible; so
$s^*_a<\pi$ and $q^*_a=f_e(s^*_a)<\pi$.  Suppose $S^*_i=\pi$ for some $i$.
For a dart $a=i\to j$ we have $s^*_a=\pi-q^*_{\rev a}$, so
$\tan\frac{q^*_a}2=\tau_e\cot\frac{q^*_{\rev a}}2$; since also
$\tan\frac{q^*_{\rev a}}2=\tau_e\tan\frac{s^*_{\rev a}}2$, we get
$q^*_a=\pi-s^*_{\rev a}$, that is $S^*_j=\pi$.  By connectivity
$S^*\equiv\pi$.  Then for every dart $s^*_a=\pi-f_e(s^*_{\rev a})$, and the
identity $f'_e(\pi-f_e(x))f'_e(x)=1$ (from \eqref{eq:oc-fprime} and
$\tan\frac{\pi-f_e(x)}2=1/(\tau_e\tan\frac x2)$) gives
$f'_e(s^*_a)f'_e(s^*_{\rev a})=1$.  A closed non-backtracking walk and its
reversal therefore have reciprocal weights in $A^*$, so
$\tr(A^{*k})\ge\tr(\NB^k)$ for all $k$ by $x+1/x\ge2$.  For a non-negative
matrix $\limsup_k(\tr X^k)^{1/k}=\rho(X)$ (the eigenvalues of maximal
modulus contribute an almost periodic sequence whose mean square is at least
one), so $\rho(A^*)\ge\rho(\NB)\ge2$.  But $\rho(A^*)=\lim\rho(A_\theta)\le1$
by continuity, a contradiction.  Hence $S^*<\pi$ and $(\Theta_G,q^*)$ is a
certificate.

\ref{it:oc-perron} $A^*$ has the pattern of $\NB^{\mathsf T}$, so it is
irreducible, and $\rho(A^*)\le1$.  If $\rho(A^*)<1$ the implicit function
theorem would continue the fixed point to $\theta>\Theta_G$ with $S<\pi$,
giving certificates beyond $\Theta_G$; so $\rho(A^*)=1$, simple by
Perron--Frobenius.  Positivity: $f'_e>0$; $f''_e(s^*_a)>0$ because
$0<s^*_a<\pi$; $(\NB^{\mathsf T}v)_a>0$ because every dart has a
predecessor.  Write $\mathcal F(q,\theta)=q-\Phi_\theta(q)$; then
$D_q\mathcal F=I-A^*$ has kernel $\R v$ and range $\{\ell^{\mathsf T}x=0\}$.
Lyapunov--Schmidt reduction: put $q=q^*+\sigma v+w$ with
$\bone^{\mathsf T}w=0$; the projection of $\mathcal F=0$ to the range is
solved by a real-analytic $w=w(\sigma,\theta)=O(\sigma^2+\abs{\theta-\Theta_G})$,
and since $\ell^{\mathsf T}(I-A^*)=0$, $\partial_\theta s_a=1$ and
$\partial^2_\sigma\Phi=f''_e(s^*_a)(\NB^{\mathsf T}v)_a^2$ at the base point,
the remaining scalar equation is
\[
 g(\sigma,\theta):=\ell^{\mathsf T}\mathcal F(q^*+\sigma v+w(\sigma,\theta),\theta)
 =-b(\theta-\Theta_G)-\frac c2\sigma^2
  +O\bigl(\abs\sigma^3+\abs{\sigma(\theta-\Theta_G)}+\abs{\theta-\Theta_G}^2\bigr).
\]
Since $g_\theta(0,\Theta_G)=-b\ne0$, $g=0$ is solved by
$\theta=\Theta_G-\frac c{2b}\sigma^2u(\sigma)$ with $u$ real-analytic,
$u(0)=1$.  Put $\varsigma=\sigma\sqrt{u(\sigma)}\sqrt{c/2b}$, a local
analytic coordinate, so that $\Theta_G-\theta=\varsigma^2$.  The solution set
near $(q^*,\Theta_G)$ is the analytic curve
$\varsigma\mapsto(\tilde Q(\varsigma),\Theta_G-\varsigma^2)$ with
$\tilde Q'(0)=\gamma v$.  For real $\theta<\Theta_G$ it has two points;
the minimal solution, being continuous, increasing and below $q^*$, is the
one with $\varsigma<0$ (the other one exceeds $q^*$ in the direction $v$
for small $\abs\varsigma$).  So $Q(r)=\tilde Q(-r)$.

\ref{it:oc-phys} The identity $e^{\ii f_e(s)}=\psi_e(e^{\ii s})$ holds for
real $s\in(-\pi,\pi)$, hence for complex $s$ near this interval, so any
analytic continuation of a solution of $q=\Phi_\theta(q)$ gives a solution of
\eqref{eq:oc-bp} at $z=e^{\ii\theta}$ through $y_a=e^{\ii q_a}$.  For
$\theta=\theta_0+\ii\eps$ with $\theta_0$ in a compact subset of
$(-\Theta_G,\Theta_G)$ and $0<\eps<\eps_0$, the continuation satisfies
$\Im q=\eps q'(\theta_0)+O(\eps^2)>0$ (at $\theta_0=0$, $q'(0)>0$ as well),
so $y\in\mathbb D^{\Ad}$, and by uniqueness in Lemma~\ref{lem:oc-phys}
$y=y^{\rm ph}(e^{\ii\theta})$.  On the half disc the function
$Q(\sqrt{\Theta_G-\theta})$ is holomorphic, agrees with $q$ on the real
segment $\theta<\Theta_G$, hence with the continuation of $q$ just above
that segment, and therefore with $-\ii\log y^{\rm ph}$ on the whole
(connected) half disc.  As $\theta$ runs from the left segment through the
upper half plane to $\Theta_G+\eps$, the principal root becomes
$\sqrt{\Theta_G-\theta}=-\ii\sqrt\eps$; inserting into $Q$ gives the
expansions.

\ref{it:oc-support} On the open arc $\abs\theta<\Theta_G$, $F_i=e^{\ii S_i}$
with real $S_i<\pi$, so $\mathcal H_G=-\frac\ii n\sum\tan(S_i/2)$ is purely
imaginary and continuous up to the arc; by the remark after
Definition~\ref{def:oc-nu} $\nu_G$ has no mass there.  Near $\Theta_G$,
$\mathcal H_G$ is continuous up to the arc from the half disc, which excludes
an atom at $e^{\ii\Theta_G}$ (an atom of mass $m$ would make
$\Re\mathcal H_G(re^{\ii\Theta_G})\ge 2m/(1-r)-1$ unbounded).  For
$\theta=\Theta_G+\eps$, $S_i=S^*_i+\ii\gamma\sqrt\eps\sum_{\mathrm{head}(b)=i}v_b+O(\eps)$,
and $\Im\tan(S/2)=\frac12\sec^2(S^*/2)\Im S+O(\abs{\Im S}^2)$; insert into
\eqref{eq:oc-density}.  The conjugate arc is symmetric, and in half-angles
$\theta=2t$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:edge-weights}}\label{app:oc-weights}

By Proposition~\ref{prop:oc-fold}, $t_*=\Theta_G/2$ is the left end of the
support of $\dd F_G$, and the cavity angles of \eqref{eq:edge-weights}
(smallest branch continued from $t=0$) are $s_{i\to j}(t)=s_a(2t)$ for
$a=i\to j$, continued from the upper half plane past $t_*$ as in
Proposition~\ref{prop:oc-fold}\ref{it:oc-phys}.  Write $d_a=f'_e(s^*_a)$
and $c_i=\cos(S^*_i/2)>0$.

\emph{Step 1: the edge gauge.}  For a dart $a=i\to j$ put
$T_a=\tan(s^*_a/2)$; then $\tan(q^*_a/2)=\tau_eT_a$,
$S^*_i=s^*_a+q^*_{\rev a}$ and $S^*_j=s^*_{\rev a}+q^*_a$.  From
\eqref{eq:oc-fprime}, $d_a=\tau_e\cos^2(q^*_a/2)/\cos^2(s^*_a/2)$, and
$\cos\frac{S^*_j}2=\cos\frac{s^*_{\rev a}}2\cos\frac{q^*_a}2(1-\tau_eT_aT_{\rev a})$.
Hence
\begin{equation}\label{eq:oc-gauge}
 d_a=\kappa_e\,c_j^2,\qquad
 \kappa_e=\frac{\tau_e(1+T_a^2)(1+T_{\rev a}^2)}{(1-\tau_eT_aT_{\rev a})^2},
\end{equation}
and $\kappa_e$ is symmetric in $a,\rev a$.  (Here
$1-\tau_eT_aT_{\rev a}=\cos\frac{S^*_j}2/(\cos\frac{s^*_{\rev a}}2\cos\frac{q^*_a}2)>0$.)
Therefore
\[
 \beta_e=\sqrt{d_ad_{\rev a}}=\kappa_ec_ic_j,\qquad
 d_a=\beta_e\,\frac{c_j}{c_i},
\]
and with $C=\diag(c_{\mathrm{head}(b)})_b$,
$C\NB\diag(d)C^{-1}=\NB\diag(\beta)$: indeed
$c_{\mathrm{head}(b)}\NB_{ba}d_a/c_{\mathrm{head}(a)}=\NB_{ba}\beta_e$
because $\mathrm{head}(b)=\mathrm{tail}(a)=i$ and $\mathrm{head}(a)=j$.  So
$\rho(\NB\diag\beta)=\rho(\NB\diag d)=\rho(A^*)=1$, and $\NB\diag\beta$ is
irreducible.  In terms of the beliefs at the edge, $\kappa_e$ is the
covariance and $c_i^{-2}=1-m_i^2$ the variance of the spin
($m_i=\ii\tan(S^*_i/2)$), so $\beta_e$ is the standardised correlation and
$d_a$ the regression coefficient; we do not use this interpretation.

\emph{Step 2: $0<\beta_e<1$.}  $\beta_e>0$ since $d_a>0$.  With $x=s^*_a$
and $y=s^*_{\rev a}$ we have $y=S^*_j-q^*_a<\pi-f_e(x)$.  As $f'_e$ is
increasing on $(0,\pi)$ and $f'_e(\pi-f_e(x))f'_e(x)=1$ (proof of
Proposition~\ref{prop:oc-fold}\ref{it:oc-interior}),
$f'_e(x)f'_e(y)<1$.

\emph{Step 3: $g_e>0$.}  By Proposition~\ref{prop:oc-fold}\ref{it:oc-phys}
with $\theta-\Theta_G=2\eps$, for the dart $a$,
$\log f'_e(s_a)=\log d_a+\ii\gamma\frac{f''_e}{f'_e}(s^*_a)(\NB^{\mathsf T}v)_a\sqrt{2\eps}+O(\eps)$,
so
\[
 \Im\log\beta_e(t_*+\eps)=\frac{\gamma\sqrt{2\eps}}2
 \sum_{a\text{ over }e}\frac{f''_e(s^*_a)}{f'_e(s^*_a)}(\NB^{\mathsf T}v)_a
 +O(\eps).
\]
Dividing by $\pi F'_G(t_*+\eps)$ from Proposition~\ref{prop:oc-fold}\ref{it:oc-support},
\begin{equation}\label{eq:oc-ge}
 g_e=\frac n{2D}\sum_{a\text{ over }e}
   \frac{f''_e(s^*_a)}{f'_e(s^*_a)}(\NB^{\mathsf T}v)_a>0,
\end{equation}
independent of the normalisation of $v$.  In the notation of
\eqref{eq:edge-weights} the cavity angles move as
$s^*_a+\ii v'_a\sqrt\eps+O(\eps)$ with $v'_a=\sqrt2\gamma(\NB^{\mathsf T}v)_a>0$.

\emph{Step 4: vertex gauge.}  Let $r>0$ be a right Perron vector of
$\diag(\beta)\NB^{\mathsf T}$ (equivalently $C^{-1}v$ up to a scalar, by
Step~1), $v^\circ_i=\sum_{\mathrm{head}(b)=i}r_b$, and for $e=\{i,j\}$
\[
 t_{ie}=\sqrt{\beta_er_{j\to i}/r_{i\to j}},\qquad
 p_{ie}=\frac{t_{ie}^2}{1+t_{ie}^2}.
\]
Then $t_{ie}t_{je}=\beta_e$, and the Perron equation
$r_{i\to j}=\beta_e(v^\circ_i-r_{j\to i})$ gives $p_{ie}=r_{j\to i}/v^\circ_i>0$
and $\sum_{e\ni i}p_{ie}=1$.  With degree at least three, $p_{ie}+p_{if}<1$
for $e\ne f$.  These are the numbers $t_{xe},p_{xe}$ used in
Section~\ref{sec:stationary-proof} and Appendix~\ref{app:moments}.

\emph{Step 5: dependence on the couplings.}  Fix $J^0$ in
\eqref{eq:high-temp}.  The map
$\mathcal E(q,\theta,v;J)=\bigl(\mathcal F_J(q,\theta),\ v-A_\theta(q)v,\ \bone^{\mathsf T}v-1\bigr)$
is real-analytic and vanishes at $(q^*,\Theta_G,v)(J^0)$.  Its derivative in
$(q,\theta,v)$ is injective there: if $(\delta q,\delta\theta,\delta v)$ is in
the kernel, applying $\ell^{\mathsf T}$ to the first component gives
$b\,\delta\theta=0$, so $\delta q=\kappa v$; applying $\ell^{\mathsf T}$ to the
second gives $\kappa c=0$; then $\delta v\in\ker(I-A^*)$ with
$\bone^{\mathsf T}\delta v=0$, so $\delta v=0$.  The implicit function theorem
gives a real-analytic family $(\tilde q,\tilde\Theta,\tilde v)(J)$ near
$J^0$.  It is the actual edge.  Let $\delta>0$ be small.  On
$[0,\Theta_G(J^0)-\delta]$ the minimal solution at $J^0$ is non-degenerate,
so it continues analytically to a solution $\hat q_J$ for $J$ near $J^0$
with $\rho<1$, $S<\pi$ and $\hat q_J(0)=0$; each $\hat q_J(\theta)$ is a
certificate, so $\Theta_G(J)\ge\Theta_G(J^0)-\delta$ and $q_J\le\hat q_J$,
and the set where $q_J=\hat q_J$ is non-empty, closed and (by local
uniqueness at non-degenerate solutions) open.  For $\theta$ beyond
$\theta_1=\Theta_G(J^0)-\delta$, $q_J(\theta)$ lies between $\hat
q_J(\theta_1)$ and the lower point of the fold curve of $J$ at $\theta$
(which is a certificate), hence in the neighbourhood where the reduction of
part~\ref{it:oc-perron} holds uniformly in $J$; there it is the lower
branch.  The lower branch has $\rho<1$ before its tip $\tilde\Theta(J)$ and
$\rho=1$ at the tip, while $q_J$ has $\rho<1$ for all $\theta<\Theta_G(J)$
and the lower branch provides certificates up to the tip; so
$\Theta_G(J)=\tilde\Theta(J)$ and $q^*(J)=\tilde q(J)$.  Consequently
$t_*$, $s^*$, $S^*$, $v$, $\ell$, $b$, $c$, $D$, $\beta_e$, $g_e$ and the
normalised Perron vectors of $\NB\diag\beta$ are real-analytic in $J$ on
the open set \eqref{eq:high-temp}.  On a compact subset $K$ there are
therefore constants with
\begin{equation}\label{eq:oc-uniform}
 0<\beta_{\min}\le\beta_e\le\beta_{\max}<1,\qquad
 0<g_{\min}\le g_e\le g_{\max},\qquad
 \frac{\max_au_a}{\min_au_a}\le c_u
\end{equation}
for every right or left Perron vector $u$ of $\NB\diag\beta$, and $t_*$
ranges in a compact subset of $(0,\pi/2)$.

\emph{Step 6: the series.}  $w_c\le G_cb_c\le g_{\max}\ell(c)b_c$.
Entrywise $\NB\diag(\beta^2)\le\beta_{\max}\NB\diag\beta$, so
$\rho(\NB\diag\beta^2)\le\beta_{\max}<1$, and
$\sum_{\ell(c)=\ell}\gamma_cb_c^2=\tr\bigl((\NB\diag\beta^2)^\ell\bigr)/(2\ell)$
(the weighted form of \eqref{eq:mu-ell}; the weights are invariant under
reversal).  Hence $\sum_c\gamma_cw_c^2\le g_{\max}^2\sum_\ell\frac\ell2
\tr\bigl((\NB\diag\beta^2)^\ell\bigr)<\infty$, uniformly on $K$.

\emph{Step 7: regular bases.}  If $G$ is $d$-regular and $J$ uniform, the
iteration of Lemma~\ref{lem:oc-minimal} preserves constant vectors, so
$q(\theta)$ is constant, $A^*=f'(s^*)\NB^{\mathsf T}$ and $\rho(A^*)=qf'(s^*)=1$;
thus $\beta_e=f'(s^*)=1/q$.  Moreover, along the physical branch
$\beta_e(t)=f'(s(t))=X\,\partial_X\log\psi(X)$ at $X=e^{\ii s}$, which is
$(1-a^2)x/((1+ax)(a+x))=\beta(J,t)$ of \eqref{eq:beta} with $x=X$ and
$a=e^{-2J}$.  Since $\beta(J,t_*)=1/q$ is real,
$\Im\log\beta_e(t)=q\,\Im\beta(J,t)\,(1+o(1))$ as $t\downarrow t_*$, and by
\eqref{eq:density-imbeta} the ratio $\Im\beta/(\pi F'_J)$ is the continuous
function $\kappa(J,t)$ of \eqref{eq:D-kappa}, with $\kappa(J,t_*)=k(J)$
(proof of Lemma~\ref{lem:D-continuous}).  Hence $g_e=qk(J)$ and
$G_c=\ell(c)qk(J)$, $b_c=q^{-\ell(c)}$.  Then $w_c=G_c/(q^{\ell(c)}+1)=k(J)\ell(c)q/(q^{\ell(c)}+1)$.
\qed

\begin{remark}[Numerical check]
For $K_4$, $K_{3,3}$, the prism, the Petersen graph, $K_5$ minus an edge and
the wheel with five spokes, with random couplings in \eqref{eq:high-temp},
the fold point computed by Newton's method satisfies
$\rho(\NB\diag\beta)=1$ and the symmetry of $\kappa_e$ to $10^{-14}$, and
\eqref{eq:oc-ge} agrees with the defining limit in
\eqref{eq:edge-weights}, evaluated on the physical branch at $t_*+\eps$, to
relative error $O(\sqrt\eps)$ ($\le10^{-3}$ at $\eps=2.5\cdot10^{-5}$); for
uniform regular bases $g_e=qk(J)$ to $10^{-8}$.
\end{remark}

\subsection{The vertex inequality}\label{app:oc-vertex}

For $d\ge2$, weights $p_1,\dots,p_d>0$ with $\sum_\ell p_\ell=1$,
$t_\ell=\sqrt{p_\ell/(1-p_\ell)}$ and real $s$, let $\mathcal E_s$ and
$T_{p,s}$ be defined as follows.
$\mathcal E_s$ is the linear functional on $\C[\xi]/(\xi^2+2\ii s\xi-1)$
with $\mathcal E_s1=1$, $\mathcal E_s\xi=0$, and
$T_{p,s}(v)=\mathcal E_s\prod_\ell(x_\ell+t_\ell\xi y_\ell)$ for legs
$v_\ell=(x_\ell,y_\ell)\in\C^2$.

We add one algebraic remark.  For $d=3$ the coefficients of $T_{p,s}$ are
$1$ (no $y$), $0$ (one $y$), $t_jt_l$ (two $y$) and $-2\ii st_1t_2t_3$ (three
$y$), since $\mathcal E_s\xi^2=1$ and $\mathcal E_s\xi^3=-2\ii s$; so
$T_{p,s}=\frac{1+s}2T_{p,1}+\frac{1-s}2T_{p,-1}$, and
$T_{p,-1}(x,y)=T_{p,1}(x,-y)$.  With the unitary maps
$U_j=(1+t_j^2)^{-1/2}\bigl(\begin{smallmatrix}1&-\ii t_j\\ t_j&\ii\end{smallmatrix}\bigr)$
and $(X_j,Y_j)=U_jv_j$ one checks directly, using $\sum_jp_j=1$, that
\begin{equation}\label{eq:end-form}
 T_{p,1}(v)=\prod_j(1+t_j^2)^{1/2}\ \sum_{j=1}^3\frac{t_j}{1+t_j^2}\,
 Y_j\prod_{l\ne j}X_l ;
\end{equation}
so in the bases $U_j^{-1}\varepsilon_0,U_j^{-1}\varepsilon_1$ the form
$T_{p,1}$ has non-negative coefficients, and so has $T_{p,-1}$ after the
further unitary $y\mapsto-y$ on every leg.

\begin{lemma}[Vertex inequality]\label{lem:oc-vertex}
\begin{enumerate}[label=(O\arabic*)]
\item\label{it:O-bound} For $d\ge3$ and $\abs s<1$, $\abs{T_{p,s}(v)}\le\prod_\ell\|v_\ell\|$,
and if all legs are non-zero, equality holds only if all $y_\ell=0$.
\item\label{it:O-ends} For $d=3$ the same bound holds at $s=\pm1$.
\end{enumerate}
For $d=2$ one has $t_1t_2=1$ and $\abs{T_{p,s}(v)}=\abs{x_1x_2+y_1y_2}
\le\|v_1\|\|v_2\|$ (Cauchy--Schwarz).
\end{lemma}

\begin{proof}
\emph{(O2).}  Let $d=3$, $s=1$.  By \eqref{eq:end-form}, in the unitary
coordinates $(X_j,Y_j)=U_jv_j$,
$T_{p,1}(v)=\prod_j(1+t_j^2)^{1/2}\sum_jA_jY_j\prod_{l\ne j}X_l$ with
$A_j=t_j/(1+t_j^2)$.  It suffices to show that
$h=\sum_jA_jy_j\prod_{l\ne j}x_l$ is at most $\prod_j(1+t_j^2)^{-1/2}
=\prod_j(1-p_j)^{1/2}$ for $x_j,y_j\ge0$, $x_j^2+y_j^2=1$ (taking moduli
termwise).  Write $x_j=\cos\varphi_j$, $y_j=\sin\varphi_j$,
$\varphi\in[0,\pi/2]^3$.  On the boundary either some $x_j=0$, and then
$h\le A_j$, or some $y_j=0$, and then $h\le A_ky_kx_l+A_ly_lx_k\le\max(A_k,A_l)$.
At an interior critical point put $u_j=\tan\varphi_j>0$ and
$D=\sum_jA_ju_j>0$; the equations $\partial_{\varphi_j}h=0$ read
$A_j=u_j(D-A_ju_j)$, that is $A_j=Du_j/(1+u_j^2)$.  Multiplying by $u_j$ and
summing gives $\sum_jp'_j=1$ for $p'_j=u_j^2/(1+u_j^2)$, so
$A_j^2=D^2p'_j(1-p'_j)=D^2p'_j(p'_k+p'_l)$ and
$A_j^2+A_k^2-A_l^2=2D^2p'_jp'_k$ for $\{j,k,l\}=\{1,2,3\}$.  These three
products determine $p'$ up to the factor $D^2$, which is fixed by
$\sum p'_j=1$; so there is at most one interior critical point.  The point
$u_j=t_j$ is one ($D=\sum_jp_j=1$), with value
$h=D\prod_j\cos\varphi_j=\prod_j(1-p_j)^{1/2}$, and this exceeds every
boundary value because $A_j^2=p_j(1-p_j)<(1-p_j)(p_j+p_kp_l)
=\prod_m(1-p_m)$.  Hence the maximum of $h$ is $\prod_j(1-p_j)^{1/2}$ and
$\abs{T_{p,1}(v)}\le\prod\|v_j\|$.  Since $T_{p,-1}(x,y)=T_{p,1}(x,-y)$,
the case $s=-1$ follows.

\emph{(O1), $d=3$.}  As noted in Section~\ref{sec:stationary-proof},
$T_{p,s}=\frac{1+s}2T_{p,1}+\frac{1-s}2T_{p,-1}$, which gives the bound.  If
the legs have norm one and $\abs{T_{p,s}(v)}=1$ with $\abs s<1$, strict
convexity of the closed disc forces $T_{p,1}(v)=T_{p,-1}(v)$; the two forms
differ only in the coefficient of $y_1y_2y_3$ (by $-4\ii t_1t_2t_3$), so
some $y_k=0$, say $y_3=0$.  Then $T_{p,s}(v)=x_3(x_1x_2+t_1t_2y_1y_2)$, and
$t_1t_2<1$ because $t_1^2t_2^2<1\iff p_1+p_2<1$.  Hence
$\abs{x_1x_2+t_1t_2y_1y_2}\le\abs{x_1}\abs{x_2}+t_1t_2\abs{y_1}\abs{y_2}\le1$
with equality only if $y_1=y_2=0$.

\emph{(O1), $d\ge4$.}  Merge the first two legs.  With $p_{12}=p_1+p_2<1$,
$t_{12}=\sqrt{p_{12}/(1-p_{12})}$ and $\xi^2=1-2\ii s\xi$,
\[
 (x_1+t_1\xi y_1)(x_2+t_2\xi y_2)=X+t_{12}\xi Y,\qquad
 X=x_1x_2+t_1t_2y_1y_2,\quad t_{12}Y=t_1y_1x_2+t_2x_1y_2-2\ii st_1t_2y_1y_2 .
\]
Apply the case $d=3$ to the weights $(p_1,p_2,1-p_{12})$ with a third leg
$v_3$; its parameter is $t_3=1/t_{12}$, so
$T(v_1,v_2,v_3)=\mathcal E_s[(X+t_{12}\xi Y)(x_3+t_{12}^{-1}\xi y_3)]=Xx_3+Yy_3$.
Taking the supremum over unit $v_3$ gives
$\|(X,Y)\|\le\|v_1\|\|v_2\|$, with equality for non-zero legs only if
$y_1=y_2=0$ (choose $v_3$ attaining the supremum and use the equality case
for $d=3$).  The merged leg and the remaining $d-2$ legs have weights
$p_{12},p_3,\dots,p_d$, again positive with sum one, so induction on $d$
gives the bound, and in the case of equality $y_1=y_2=0$ and, by the
induction hypothesis, $Y=0$ and $y_3=\dots=y_d=0$.
\end{proof}

\begin{lemma}[Two configurations: the maximiser]\label{lem:two-config-max}
Let $d\ge3$, let $(p,s)$ and $(p',s')$ be two parameter sets as above with
$\abs s,\abs{s'}<1$, and let
$\mathcal T=T_{p,s}\otimes T_{p',s'}$ act on legs
$X_1,\dots,X_d\in\C^2\otimes\C^2$.  Then
$\abs{\mathcal T(X_1,\dots,X_d)}\le\prod_\ell\|X_\ell\|$, and for unit legs
equality holds only if every $X_\ell$ is a unimodular multiple of
$\varepsilon_0\otimes\varepsilon_0$.
\end{lemma}

\begin{proof}
\emph{Three legs, the bound.}  By \eqref{eq:end-form} and the preceding decomposition,
$\mathcal T=\frac{1+s}2\,T_{p,1}\otimes T_{p',s'}+\frac{1-s}2\,T_{p,-1}\otimes
T_{p',s'}$, and it suffices to bound each term by $\prod\|X_\ell\|$.  Take the
first.  Write each leg in the basis of the first factor in which $T_{p,1}$
has non-negative coefficients $A_{ijk}$, and slice it by the first index:
$X_1=\sum_i\varepsilon_i\otimes u_i$, $X_2=\sum_j\varepsilon_j\otimes v_j$,
$X_3=\sum_k\varepsilon_k\otimes w_k$ with $u_i,v_j,w_k\in\C^2$, so that
$\|X_1\|^2=\sum_i\|u_i\|^2$ and so on.  Then, by \ref{it:O-bound} for the
second factor and \ref{it:O-ends} for the first,
\begin{equation}\label{eq:slices}
\begin{aligned}
 \Bigl|\sum_{ijk}A_{ijk}\,T_{p',s'}(u_i,v_j,w_k)\Bigr|
 &\le\sum_{ijk}A_{ijk}\|u_i\|\|v_j\|\|w_k\|\\
 &=T_{p,1}\bigl((\|u_i\|)_i,(\|v_j\|)_j,(\|w_k\|)_k\bigr)
 \le\|X_1\|\|X_2\|\|X_3\| .
\end{aligned}
\end{equation}
The second term is the same after $y\mapsto-y$.

\emph{Three legs, equality.}  Let the legs be unit vectors and
$\abs{\mathcal T(X)}=1$.  A convex combination with weights in $(0,1)$ of two
complex numbers of modulus at most one has modulus one only if both are
equal and of modulus one; so both terms attain the bound, and we may work
with the first.  Suppose $u_i\ne0$ but $A_{ijk}\|v_j\|\|w_k\|=0$ for all
$j,k$.  Replacing $u_i$ by $0$ does not change the middle sum of
\eqref{eq:slices}, which equals one, but makes the first leg of norm less
than one, so the last inequality of \eqref{eq:slices} for the new legs gives
a value less than one, a contradiction.  Hence every non-zero slice, of
any of the three legs, occurs in a triple $(i,j,k)$ with $A_{ijk}>0$ and all
three slices non-zero, and the first inequality of \eqref{eq:slices} is an
equality term by term on such triples.  By the equality case of
\ref{it:O-bound} for $T_{p',s'}$ (three non-zero legs), all these slices lie
on $\C\varepsilon_0$.  So every leg is a product $X_\ell=a_\ell\otimes\varepsilon_0$
with $a_\ell\in\C^2$ a unit vector (the basis change acts on the first
factor only and can be undone).  Since $T_{p',s'}(\varepsilon_0,\varepsilon_0,
\varepsilon_0)=1$, $\mathcal T(X)=T_{p,s}(a_1,a_2,a_3)$, and the equality case
of \ref{it:O-bound} for $T_{p,s}$ gives $a_\ell\in\C\varepsilon_0$.

\emph{Merging two legs.}  Let $d\ge4$; then $p_{12}=p_1+p_2<1$.  Put
$t_{12}=\sqrt{p_{12}/(1-p_{12})}$ and define the bilinear map
$m(v_1,v_2)=(X,Y)$ by $X=x_1x_2+t_1t_2y_1y_2$,
$t_{12}Y=t_1y_1x_2+t_2x_1y_2-2\ii st_1t_2y_1y_2$.  Since $\xi^2=1-2\ii s\xi$,
$(x_1+t_1\xi y_1)(x_2+t_2\xi y_2)=X+t_{12}\xi Y$, hence
\[
 T_{p,s}(v_1,v_2,v_3,\dots,v_d)=T_{\hat p,s}(m(v_1,v_2),v_3,\dots,v_d),\qquad
 \hat p=(p_{12},p_3,\dots,p_d),
\]
and for the three-leg weights $\tilde p=(p_1,p_2,1-p_{12})$, whose third
leg has $\tilde t_3=1/t_{12}$,
$T_{\tilde p,s}(v_1,v_2,v_3)=Xx_3+Yy_3$, the bilinear pairing of
$m(v_1,v_2)$ with $v_3$.  Define $m'$, $\hat p'$, $\tilde p'$ in the same
way from $(p',s')$; the auxiliary weights $1-p_{12}$ and $1-p'_{12}$ are
chosen in each factor separately.  Extending $m\otimes m'$ bilinearly to
$\C^4\times\C^4$,
\[
 \mathcal T(X_1,\dots,X_d)=(T_{\hat p,s}\otimes T_{\hat p',s'})
 \bigl((m\otimes m')(X_1,X_2),X_3,\dots,X_d\bigr),
\]
\[
 (T_{\tilde p,s}\otimes T_{\tilde p',s'})(X_1,X_2,Z)
 =\bigl\langle(m\otimes m')(X_1,X_2),Z\bigr\rangle,
\]
the pairing being bilinear.  Choosing $Z$ proportional to the complex
conjugate of $(m\otimes m')(X_1,X_2)$, the three-leg case gives
$\|(m\otimes m')(X_1,X_2)\|\le\|X_1\|\|X_2\|$, and by induction on $d$ the
bound follows.  If the unit legs give equality, then
$\|(m\otimes m')(X_1,X_2)\|=1$ and the $(d-1)$-leg form attains its bound,
so by induction $X_3,\dots,X_d\in\C\,\varepsilon_0\otimes\varepsilon_0$; and
the three-leg form with the chosen unit $Z$ attains its bound, so
$X_1,X_2\in\C\,\varepsilon_0\otimes\varepsilon_0$.
\end{proof}

\subsection{The mean polynomial at the principal edge}\label{app:oc-mean-edge}

Fix $J$ in \eqref{eq:high-temp} (minimum degree at least three) and use the
notation of Proposition~\ref{prop:oc-fold} and of the proof of
Lemma~\ref{lem:edge-weights}.  At $t_*$ the vertex and edge beliefs of the
boundary fixed point $y^*_a=e^{\ii q^*_a}$ are
\[
 \pi_x(1)=\frac{F_x}{1+F_x},\ \ \pi_x(0)=\frac1{1+F_x},\qquad
 \pi_e(\epsilon,\epsilon')=\frac{W_e(\epsilon,\epsilon')X_a^{\epsilon}X_{\rev a}^{\epsilon'}}{E_e},
\]
for $e=\{x,y\}$, $a=x\to y$, occupation variables $\epsilon,\epsilon'$,
$W_e=\bigl(\begin{smallmatrix}\lambda_e&1\\1&\lambda_e\end{smallmatrix}\bigr)$
and $E_e=\sum W_eX_a^\epsilon X_{\rev a}^{\epsilon'}=(\lambda_e+X_a)(1+F_y)$.
The normalisers do not vanish: $F_x=e^{\ii S^*_x}\ne-1$ and $\lambda_e>1$.
The beliefs are consistent ($\sum_{\epsilon'}\pi_e=\pi_x$, by the
fixed-point equations).  Let $\sigma=2\epsilon-1$,
$m_x=\ii\tan(S^*_x/2)$, $c_x=\cos(S^*_x/2)$, $s_x=\sin(S^*_x/2)\in(0,1)$, and
$\xi_x=c_x\sigma-\ii s_x=(\sigma-m_x)(1-m_x^2)^{-1/2}$.  Then
$\mathcal E_x\xi_x=0$, $\mathcal E_x\xi_x^2=1$ and $\xi_x^2=1-2\ii s_x\xi_x$,
so $\mathcal E_x=\mathcal E_{s_x}$.

\begin{lemma}[Exact representation]\label{lem:oc-exact}
For $e=\{x,y\}$,
$\pi_e(\sigma,\sigma')=\pi_x(\sigma)\pi_y(\sigma')(1+\beta_e\xi_x\xi_y)$
with $\beta_e$ of \eqref{eq:edge-weights}.  With $t_{xe}$ from Step~4 of
Appendix~\ref{app:oc-weights}, every lift $H$ and every complex $\delta$,
\[
 Z_H(t_*+\delta)=\mathcal Z_*^M\sum_{\sigma\in\{\pm1\}^{V(H)}}
 \prod_{u}\pi_{p(u)}(\sigma_u)e^{\ii\delta\sigma_u}
 \prod_{f=\{u,u'\}}\bigl(1+t_{p(u)e}t_{p(u')e}\xi_{p(u)}(\sigma_u)\xi_{p(u')}(\sigma_{u'})\bigr),
\]
($e=p(f)$) where $\mathcal Z_*\ne0$ does not depend on $H$ or $\delta$.
Consequently, with the vertex forms
$T_x(\delta)(v)=\mathcal E_x\bigl[e^{\ii\delta\sigma}\prod_{e\ni x}(x_e+t_{xe}\xi_xy_e)\bigr]$,
\[
 \EE Z_H(t_*+\delta)=\mathcal Z_*^M(M+1)^{\abs E}\int\prod_{x\in V}T_x(\delta)^M\dd\mu ,
\]
the spherical integral \eqref{eq:spherical} with $k=1$, a unit vector
$v_e\in\C^2$ on the tail leg and $\bar v_e$ on the head leg of every edge.
\end{lemma}

\begin{proof}
For binary variables with given marginals the joint law is determined by
the covariance, and
$\pi_x\otimes\pi_y\,(1+\rho\,\xi_x\xi_y)$ has these marginals and
covariance $\rho\,(\Var\sigma_x\Var\sigma_y)^{1/2}$ (here $\Var$ is computed
with the complex weights and $\Var\sigma_x=1-m_x^2=c_x^{-2}$).  So $\rho$ is
the standardised correlation $\Cov_e/(\Var_x\Var_y)^{1/2}$ of the spins.
On the other hand $d_a=f'_e(s^*_a)$ is the logarithmic derivative of
$\psi_e$ at $X_a$, which is
$\pi_e(\epsilon_x=1\mid\epsilon_y=1)-\pi_e(\epsilon_x=1\mid\epsilon_y=0)
=\Cov_e(\sigma_x,\sigma_y)/\Var\sigma_y$ (conditioning on $\epsilon_y$
removes the factor $X_{\rev a}^{\epsilon_y}$; the ratio is the same in
occupation and spin units).  With $\Var\sigma_y=c_y^{-2}$ and
$d_a=\kappa_ec_y^2$ from \eqref{eq:oc-gauge}, $\Cov_e=\kappa_e$, and so
$\rho=\kappa_ec_xc_y=\beta_e$.

For the identity, the standard reparametrisation at a fixed point gives,
for every configuration of a lift,
$\prod_u\pi(\sigma_u)\prod_f\pi_f/(\pi\otimes\pi)=w(\sigma)/\mathcal P_*^M$,
where $w$ is the lattice-gas weight at $z=e^{2\ii t_*}$ and
$\mathcal P_*=\prod_e(\lambda_e^{-1}E_e)\prod_x(1+F_x)^{1-\deg x}$ (each vertex $x$ collects
the factors $(1+F_x)$ from $\pi_x$ and from its $\deg x$ edges, and the
message factors cancel because $X_a=F_x/y_{\rev a}$. The lattice-gas
interaction is $W_e/\lambda_e$).  Multiplying by
$e^{-\ii Nt_*}$ and by the field change $\prod_ue^{\ii\delta\sigma_u}$
gives the first formula with
$\mathcal Z_*=e^{-\ii nt_*}\mathcal P_*$.  Finally
$1+t_{xe}t_{ye}\xi_x\xi_y=\langle(1,t_{xe}\xi_x),(1,t_{ye}\xi_y)\rangle$
(bilinear pairing), so the sum over $\sigma$ is the contraction of the
vertex tensors $\pi_x(\sigma)e^{\ii\delta\sigma}\bigotimes_{e\ni x}(1,t_{xe}\xi_x)$
along the lifted edges, and \eqref{eq:spherical} with $k=1$ gives the
integral.
\end{proof}

At $\delta=0$, $T_x(0)=T_{p_x,s_x}$ with $p_{xe}$ from Step~4 and
$\abs{s_x}<1$; so by Lemma~\ref{lem:oc-vertex} $\abs{T_x(0)}\le1$ on unit
legs, with equality only on the first coordinate.  Coordinates: write
$v_e=(1,z_e)/\sqrt{1+\abs{z_e}^2}$, $z_e=a_e+\ii b_e$; the tail of $e$ sees
$w_{e,x}=z_e$ and the head sees $w_{e,y}=\bar z_e$.  Let
\[
 f(z,\delta)=\sum_x\log\mathcal E_x\Bigl[e^{\ii\delta\sigma}\prod_{e\ni x}(1+t_{xe}\xi_xw_{e,x})\Bigr]
 -\sum_e\log(1+\abs{z_e}^2)-\sum_x\log\mathcal E_xe^{\ii\delta\sigma},
\]
which is real-analytic near $z=0$ and extends holomorphically in $\delta$
and in the complexified coordinates; $f(0,\delta)=0$.

\begin{lemma}[Structure at the centre]\label{lem:oc-hessian}
Let $r_a>0$ be the Perron vector of Step~4, $\chi_e=t_{xe}^{-1}r_{e\to x}$
(which does not depend on the end $x$ of $e$, and is positive), and
$v^\circ_x=\sum_{e\ni x}r_{e\to x}$.  Split $a=\varrho\chi+a^\perp$ with
$\chi^{\mathsf T}a^\perp=0$, and put $Y=(a^\perp,b)$.  Then at $z=0$,
$\delta=0$: $f_{\varrho\varrho}=0$, $f_{\varrho Y}=0$, $\Re f_{YY}$ is
negative definite, and
\[
 f(\varrho\chi,\delta)=-\ii B_*\varrho^3+\ii L\delta\varrho
 +O(\varrho^4+\abs\delta\varrho^2+\abs\delta^2\abs\varrho),
\]
where
\[
 B_*=2\sum_xs_x\sum_{\{e,f,g\}\subseteq E(x)}r_{e\to x}r_{f\to x}r_{g\to x}>0,\quad
 L=\sum_x\frac{v^\circ_x}{c_x}>0 .
\]
\end{lemma}

\begin{proof}
Since $\mathcal E_x\xi=0$, $\mathcal E_x\xi^2=1$, $\mathcal E_x\xi^3=-2\ii s_x$,
\[
 f(z,0)=\sum_x\Bigl\{\sum_{\{e,f\}\ni x}t_{xe}t_{xf}w_{e,x}w_{f,x}
 -2\ii s_x\!\!\sum_{\{e,f,g\}\ni x}\!\!t_{xe}t_{xf}t_{xg}w_{e,x}w_{f,x}w_{g,x}\Bigr\}
 -\sum_e\abs{z_e}^2+O(\abs z^4).
\]
Let $P_x$ be the symmetric matrix on the edges at $x$ with entries
$t_{xe}t_{xf}$ off the diagonal and $0$ on it.  We have $t_{xe}\chi_e=r_{e\to x}$
and $t_{xe}^2=r_{e\to x}/(v^\circ_x-r_{e\to x})$, so
$(P_x\chi)_e=t_{xe}(v^\circ_x-r_{e\to x})=\chi_e$: the positive vector
$\chi|_x$ is a Perron vector of the irreducible matrix $P_x$ with eigenvalue
one.  That $\chi_e$ is the same at both ends follows from
$\chi_e^2=r_{e\to x}r_{e\to y}/\beta_e$.  With $b_{e,x}=\pm b_e$ ($+$ at the
tail) and $\sum_e\abs{z_e}^2=\frac12\sum_x\sum_{e\ni x}(a_e^2+b_e^2)$, the
quadratic part is
\[
 \tfrac12\sum_xa_x^{\mathsf T}(P_x-I)a_x-\tfrac12\sum_xb_x^{\mathsf T}(P_x+I)b_x
 +\ii\sum_xb_x^{\mathsf T}P_xa_x ,
\]
$a_x=(a_e)_{e\ni x}$, $b_x=(b_{e,x})_{e\ni x}$.  $P_x-I\le0$ with kernel
$\R\chi|_x$; with connectivity, the first term vanishes exactly on
$a\in\R\chi$.  For degree at least three $P_x$ is primitive, so $-1$ is not
an eigenvalue and $P_x+I>0$.  Hence the real part is negative definite on
$Y$ and vanishes on the axis.  The imaginary part at $a=\varrho\chi$ is
$\varrho\sum_x\sum_eb_{e,x}\chi_e=0$, since $b_e$ enters with opposite
signs at the two ends; so $f_{\varrho Y}=0$.  On the axis
$w_{e,x}=\varrho\chi_e$ at both ends, which gives the cubic term.  For the
field, $\partial_\delta$ of the linear term in $z$ is
$\ii\mathcal E_x[\sigma\xi_x]\sum_et_{xe}w_{e,x}$ per vertex, and
$\mathcal E_x[\sigma\xi_x]=c_x-\ii s_xm_x=1/c_x$; on the axis this is
$\ii\varrho\sum_xv^\circ_x/c_x$.  The remaining terms of the expansion are
of the stated orders because $f(0,\delta)=0$.
\end{proof}

\begin{lemma}[Real bound and contour]\label{lem:oc-contour}
Let $Y_*(\varrho)$ be the real-analytic solution near $0$ of
$\partial_Y\Re f(\varrho\chi+Y,0)=0$ for real $\varrho$ (it exists since
$\Re f_{YY}<0$, and $Y_*(\varrho)=O(\varrho^2)$ since $f_{\varrho Y}=0$),
continued holomorphically to complex $\varrho$, and write
$Y=Y_*(\varrho)+\hat Y$ with $\hat Y$ real.  There are $r_0,\eta_0,c,C>0$
such that for real $a$ with $\abs a\le r_0$, $0\le y\le\eta_0\abs a$ and
real $\hat Y$ in a small ball,
\[
 \Re f\bigl((a-\ii y)\chi+Y_*(a-\ii y)+\hat Y,0\bigr)
 \le-c\abs{\hat Y}^2-c\,y\,a^2 ,
\]
and for $\abs a\ge r_0$ (real, in the coordinate box) and the same $\hat Y$,
$\Re f(a\chi+Y_*(a)+\hat Y,0)\le-c(r_0)<0$.
\end{lemma}

\begin{proof}
On the real domain $\Re f\le0$ by Lemma~\ref{lem:oc-vertex}, with equality
only at $z=0$; so $\Re f(a\chi+Y_*(a),0)\le0$, and by the definition of
$Y_*$ and $\Re f_{YY}<0$,
$\Re f(a\chi+Y_*(a)+\hat Y,0)\le\Re f(a\chi+Y_*(a),0)-c_1\abs{\hat Y}^2\le-c_1\abs{\hat Y}^2$.
Strictness away from $z=0$ and compactness give the second claim.  For the
first, $\frac{\dd}{\dd y}\Re f\bigl((a-\ii y)\chi+Y_*(a-\ii y)+\hat Y\bigr)
=\Im\frac{\dd}{\dd\varrho}f(\varrho\chi+Y_*(\varrho)+\hat Y)$ at
$\varrho=a-\ii y$, and by Lemma~\ref{lem:oc-hessian}, $Y_*=O(\varrho^2)$
and $f_{\varrho Y}(0)=0$,
\[
 \frac{\dd}{\dd\varrho}f(\varrho\chi+Y_*(\varrho)+\hat Y)
 =-3\ii B_*\varrho^2+O\bigl(\abs\varrho^3+\abs\varrho\abs{\hat Y}+\abs{\hat Y}^2\bigr).
\]
With $y\le\eta_0\abs a$, $\eta_0\le\frac12$, the imaginary part is at most
$-3B_*(a^2-y^2)+C(\abs a^3+\abs a\abs{\hat Y}+\abs{\hat Y}^2)
\le-B_*a^2+C'\abs{\hat Y}^2$ for $r_0$ small.  Integrating from $0$ to $y$
gives the claim once $C'\eta_0r_0\le c_1/2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mean-edge}]
By Lemma~\ref{lem:oc-exact},
\[
 \EE Z_H(t_*+\delta)=\mathcal Z_*^M\prod_x\bigl(\mathcal E_xe^{\ii\delta\sigma}\bigr)^M
 (M+1)^{\abs E}\int e^{Mf(z,\delta)}\dd\mu ,
\]
the prefactor being analytic and non-vanishing for small $\abs\delta$.  Let
$\delta=M^{-2/3}u$ with $u$ in a complex compact set.  On unit legs the forms
$T_x(\delta)/\mathcal E_xe^{\ii\delta\sigma}$ differ from $T_x(0)$ by
$O(\abs\delta)$.  Outside a fixed neighbourhood $U$ of $z=0$ the integrand
is therefore at most $(1-c_0)^Me^{CM^{1/3}}$ (Lemma~\ref{lem:oc-vertex} and
compactness of the product of projective lines, as in the proof of
Lemma~\ref{lem:localisation}), which is $O(e^{-cM})$, while the main term
found below is of order $M^{1/6-\abs E}$.

In $U$ use the coordinates $(\varrho,\hat Y)$ of Lemma~\ref{lem:oc-contour}
(a real-analytic change of variables with Jacobian $1+O(\varrho)$, folded
into the density).  The part $\abs a\ge r_0$ is $O(e^{-cM})$ by the second
bound of that lemma and $\abs{f(\cdot,\delta)-f(\cdot,0)}=O(\abs\delta)$.  On
$\abs a\le r_0$ move $\varrho$ for each fixed $\hat Y$ from the real segment
to the rays $\varrho=a-\ii\eta_0\abs a$; the integrand is holomorphic in
$\varrho$ on the region swept, and on the two vertical walls at
$a=\pm r_0$ the two bounds combine to
$\Re f\le\Re f(\pm r_0\chi+Y_*(\pm r_0)+\hat Y,0)+C'\eta_0r_0\abs{\hat Y}^2\le-c(r_0)$
(integrate the derivative bound of the proof from $y=0$, where the second
bound applies, and use $C'\eta_0r_0\le c_1/2$), so the walls contribute
$O(e^{-cM})$.  On the rays, $\Re f(\cdot,0)\le-c\abs{\hat Y}^2-c\eta_0\abs a^3$, and
$\abs{f(z,\delta)-f(z,0)}\le C\abs\delta\abs z\le C\abs\delta(\abs\varrho+\abs{\hat Y})$
because $f(0,\delta)=f(0,0)=0$.  Scale
$\varrho=M^{-1/3}v$, $\hat Y=M^{-1/2}\hat Y'$: the integrand is dominated by
$\exp\{-c(\abs v^3+\abs{\hat Y'}^2)+C(1+\abs v+\abs{\hat Y'})\}$, uniformly in
$u$.  By Lemma~\ref{lem:oc-hessian} and Taylor's formula,
\[
 Mf\bigl(M^{-1/3}v\chi+Y_*+M^{-1/2}\hat Y',M^{-2/3}u\bigr)
 \longrightarrow-\ii B_*v^3+\ii Luv-\tfrac12\hat Y'^{\mathsf T}H\hat Y'
\]
locally uniformly, with $-H=f_{YY}(0)$ (real part negative definite): the
terms $f_Y$ and $f_{\varrho Y}$ vanish at the centre, $Y_*=O(\varrho^2)$
contributes $O(M^{-1/3})$, the fourth-order terms $O(M^{-1/3})$, and
$M\delta\cdot O(\abs{\hat Y})=O(M^{-1/6})$.  Dominated convergence gives,
locally uniformly in complex $u$,
\[
 A_M^{\rm edge}(u):=\frac{M^{-1/6}\EE Z_H(t_*+M^{-2/3}u)}
 {\mathcal Z_*^M\prod_x(\mathcal E_xe^{\ii\delta\sigma})^M}
 \longrightarrow a_0\int_\Gamma e^{-\ii B_*v^3+\ii Luv}\dd v
 =\frac{2\pi a_0}{(3B_*)^{1/3}}\Ai\Bigl(-\frac{Lu}{(3B_*)^{1/3}}\Bigr),
\]
where $\Gamma$ is the pair of rays $v=a-\ii\eta_0\abs a$ and
$a_0=\|\chi\|\pi^{-\abs E}\det(H/2\pi)^{-1/2}\ne0$ (the density of $\mu$ at
the centre is $\pi^{-\abs E}$ in the coordinates $z_e$, $\|\chi\|$ is the
Jacobian of $(\varrho,a^\perp)\mapsto a$, and the volume factor
$M^{-1/3-(2\abs E-1)/2}$ against $(M+1)^{\abs E}$ leaves $M^{1/6}$).
For the Airy integral substitute $v=-w(3B_*)^{-1/3}$, so that the exponent
becomes $\ii(w^3/3-\lambda uw)$ with $\lambda=L(3B_*)^{-1/3}$, and move the
rays to the real axis through the sectors where $\Re(\ii w^3)<0$; then
$\frac1{2\pi}\int_\R e^{\ii(w^3/3+xw)}\dd w=\Ai(x)$
\cite[\S9.5]{nistDlmf2026airyKrawtchouk}.  This is the normalised limit
asserted in Proposition~\ref{prop:mean-edge}, with
$\int_\Gamma e^{-\ii B_*v^3+\ii Luv}\dd v$ as stated.

The zeros of $\Ai(-x)$ are real, positive and simple.  By
Propositions~\ref{prop:oc-zerofree} and~\ref{prop:oc-fold}\ref{it:oc-interior},
$\EE P_H$ has no zero with $0<t\le t_*$ for any $M$, and its zeros lie on
the circle.  Rouch\'e's theorem on small discs around the zeros of the
limit, and the uniform convergence on the real segments between them, give
$M^{2/3}(\tbar_j-t_*)\to\lambda^{-1}\times$(the $j$-th zero of $\Ai(-\cdot)$),
which is the $j$-th zero of the limit, and simplicity for large $M$.  All
constants are continuous in $J$, so the convergence is locally uniform in
$J$ on \eqref{eq:high-temp}, by the same argument with $J$ in a compact set
(Step~5 of Appendix~\ref{app:oc-weights}).
\end{proof}

\begin{lemma}[Two configurations: walls and rays]\label{lem:oc-two-walls}
Let $J_0,J'_0\in K$ be real couplings (equal or not), $\delta=\delta'=0$, and
use the two-configuration chart of Appendix~\ref{app:moments}: axes $x,x'$
(those of the two one-configuration charts), non-axis coordinates
$W=(Y,Y',\zeta,\tilde\zeta)$, and $\Phi=\sum_w\log\mathcal T_w$.  Let
$W_*(x,x')$ be the real-analytic solution near the centre of
$\partial_W\Re\Phi(x,x',W)=0$ for real $(x,x')$ and real $W$, continued
holomorphically, and $m(a,a')=\Re\Phi(a,a',W_*(a,a'))$.  Write
$x=a-\ii y$, $x'=a'-\ii y'$ and $W=W_*(x,x')+\hat W$ with $\hat W$ real.  There
are $\rho>r_0>0$, $\eta_0\in(0,\frac12]$ and $c_2>0$, and for every such
$r_0$ a constant $c(r_0)>0$, such that:
\begin{enumerate}[label=(\alph*)]
\item\label{it:tw-real} $m\le0$ on $[-\rho,\rho]^2$, and $m(a,a')\le-c(r_0)$ if
$\max(\abs a,\abs{a'})\ge r_0$;
\item\label{it:tw-bound} for $\abs a,\abs{a'}\le\rho$, $\hat W$ real with
$\abs{\hat W}\le\rho$, and $0\le y\le\eta_0\abs a$ if $\abs a\le r_0$, $y=0$
otherwise (likewise for $y'$),
\[
 \Re\Phi\bigl(x,x',W_*(x,x')+\hat W\bigr)\le m(a,a')-c_2\abs{\hat W}^2
 -c_2(a^2y+a'^2y') .
\]
\end{enumerate}
Consequently, on the walls $\abs a=r_0$ or $\abs{a'}=r_0$ of the contour
deformation and on the parts of the real axes with $\abs a>r_0$ or
$\abs{a'}>r_0$, $\Re\Phi\le-c(r_0)$; and on the product of the rays
$y=\eta_0\abs a$, $y'=\eta_0\abs{a'}$,
$\Re\Phi\le-c_2\abs{\hat W}^2-c_2\eta_0(\abs a^3+\abs{a'}^3)$.
\end{lemma}

\begin{proof}
\emph{Structure.}  By Lemma~\ref{lem:app-chart}\ref{it:app-expansion},
$\Phi=f(x,Y)+f'(x',Y')+\Psi$, where $f,f'$ are the one-configuration
functions (at $\delta=0$ the normalisation of $f$ in
Appendix~\ref{app:oc-mean-edge} is immaterial), $\Psi$ vanishes on
$\{\zeta=\tilde\zeta=0\}$, and its first derivatives in $\zeta$ there are the
products $r_{we}(x,Y)r'_{we}(x',Y')$.  Every $r_{we}$ is $(1+z_e\tilde z_e)$
times a constant-coefficient linear combination of $f_x$ and $f_Y$
(Lemma~\ref{lem:app-legs}\ref{it:app-grad}); since $f_x,f_Y,f_{xx},f_{xY}$
vanish at the centre (Lemma~\ref{lem:oc-hessian}), $r(0,0)=0$ and
$\partial_xr(0,0)=0$.  Consequently every derivative of $\Psi$ that involves
no $\zeta$-derivative vanishes on $\{\zeta=0\}$.  On the real domain
$\Re\Phi\le0$, with equality only at the centre, by
Lemma~\ref{lem:two-config-max}; and $\Re\Phi_{WW}$ is negative definite at the
centre (the blocks $\Re f_{YY}$, $\Re f'_{Y'Y'}$ of Lemma~\ref{lem:oc-hessian}
and the mixed block of Lemma~\ref{lem:app-mixed}\ref{it:app-negdef}, with no
coupling at the centre by Lemma~\ref{lem:app-mixed}\ref{it:app-block}).  Take
$\rho$ so small that $\Re\Phi_{WW}\le-2c_1$ on the real $\rho$-box; then $W_*$
exists and \ref{it:tw-real} follows from uniqueness of the maximiser and
compactness, as does
$\Re\Phi(a,a',W_*(a,a')+\hat W)\le m(a,a')-c_1\abs{\hat W}^2$ for real
arguments.

\emph{The recentring on the coordinate axes.}  For real $x'$ the point
$W=(0,Y'_*(x'),0)$, with $Y'_*$ the one-configuration recentring of
Lemma~\ref{lem:oc-contour}, satisfies $\Re\Phi_W(0,x',W)=0$: $\Phi_Y=f_Y(0,0)=0$,
$\Phi_{Y'}=f'_{Y'}(x',Y'_*)$ has zero real part, and $\Phi_\zeta=r(0,0)r'=0$.  So
$W_*(0,x')=(0,Y'_*(x'),0)$, and symmetrically $W_*(x,0)=(Y_*(x),0,0)$; this
continues to complex arguments.  At $(0,x',W_*(0,x'))$:
$\Phi_{xY}=f_{xY}(0,0)=0$, $\Phi_{xY'}=0$, $\Phi_{x\zeta}=\partial_xr(0,0)\,r'=0$, so
$\Phi_{xW}=0$; differentiating $\Re\Phi_W(x,x',W_*)=0$ in real $x$ gives
$\Re\Phi_{WW}\,\partial_xW_*=-\Re\Phi_{Wx}=0$, so $\partial_xW_*(0,x')=0$.  These
are holomorphic functions vanishing on $\{x=0\}$, hence, on a smaller
polydisc,
\begin{equation}\label{eq:tw-small}
 \abs{\partial_xW_*(x,x')}+\abs{\Phi_{xW}(x,x',W_*(x,x'))}\le C\abs x .
\end{equation}

\emph{The phase along the recentring.}  Let $G(x,x')=\Phi(x,x',W_*(x,x'))$.
Then $G(x,0)=f(x,Y_*(x))$, whose derivative is $-3\ii B_*x^2+O(\abs x^3)$ by
the proof of Lemma~\ref{lem:oc-contour}.  At $x=0$:
$\partial_xG=\Phi_x+\Phi_W\partial_xW_*=f_x(0,0)=0$, and
$\partial_x^2G=\Phi_{xx}+\Phi_W\partial_x^2W_*$, where $\Phi_{xx}=f_{xx}(0,0)=0$
and $\Phi_W=(0,\Phi_{Y'},0)$.  Differentiating $\Re\Phi_W(x,x',W_*)=0$ twice in
real $x$ at $x=0$ (where $\partial_xW_*=0$), the $Y'$-row reads
$\Re\Phi_{Y'Y'}\partial_x^2Y'_*=-\Re\Phi_{Y'xx}-\Re\Phi_{Y'Y}\partial_x^2Y_*-\Re\Phi_{Y'\zeta}\partial_x^2\zeta_*=0$,
because $\Phi_{Y'xx}$ and $\Phi_{Y'Y}$ involve no $\zeta$-derivative and
$\Phi_{Y'\zeta}=r(0,0)\,\partial_{Y'}r'=0$; so $\partial_x^2Y'_*(0,x')=0$ and
$\partial_x^2G(0,x')=0$.  Hence
$I(x,x')=G(x,x')-G(x,0)-G(0,x')+G(0,0)$ vanishes on $\{x'=0\}$ and to third
order on $\{x=0\}$, so $I=x^3x'K$ with $K$ holomorphic and bounded, and
\begin{equation}\label{eq:tw-G}
 \partial_xG(x,x')=-3\ii B_*x^2+O\bigl(\abs x^3+\abs x^2\abs{x'}\bigr).
\end{equation}

\emph{Derivative along the walls.}  With $\hat W$ fixed,
\[
 \frac{\dd}{\dd x}\Phi(x,x',W_*+\hat W)=\partial_xG
 +\bigl[\Phi_x(W_*+\hat W)-\Phi_x(W_*)\bigr]
 +\bigl[\Phi_W(W_*+\hat W)-\Phi_W(W_*)\bigr]\partial_xW_* ,
\]
and by \eqref{eq:tw-small}, \eqref{eq:tw-G} this is
$-3\ii B_*x^2+O(\abs x^3+\abs x^2\abs{x'}+\abs x\abs{\hat W}+\abs{\hat W}^2)$.
For $x=a-\ii y$, $0\le y\le\eta_0\abs a$,
$\frac{\dd}{\dd y}\Re\Phi=\Im\frac{\dd\Phi}{\dd x}\le-3B_*(a^2-y^2)
+C(r_0+\rho)a^2+C\abs a\abs{\hat W}+C\abs{\hat W}^2\le-B_*a^2+C_3\abs{\hat W}^2$,
once $C(r_0+\rho)\le B_*/2$ (all $\abs{x'}\le2\rho$).  The roles of $x$ and
$x'$ are symmetric, and the bounds hold for complex $x'$ (resp.\ $x$) in the
polydisc.

\emph{Integration.}  First move $x$ with $x'=a'$ real: integrating from
$y=0$ and using the real bound,
$\Re\Phi(x,a',W_*+\hat W)\le m(a,a')-c_1\abs{\hat W}^2-B_*a^2y+C_3y\abs{\hat W}^2$.
Then move $x'$ with $x$ already on its contour, integrating from $y'=0$:
the same bound acquires $-B'_*a'^2y'+C_3y'\abs{\hat W}^2$.  With
$2C_3\eta_0r_0\le c_1/2$ this is \ref{it:tw-bound} with
$c_2=\min(c_1/2,B_*,B'_*)$.  The consequences follow from \ref{it:tw-real}
and \ref{it:tw-bound}.  The constants are chosen in the order
$\rho$, $r_0$, $\eta_0$, and are uniform for $(J_0,J'_0)$ in $K\times K$.
\end{proof}

At the fields of the window, $\abs\delta,\abs{\delta'}\le CM^{-2/3}$,
$\Phi$ changes by $O(M^{-2/3})$ on the region of the lemma, so the walls and
the outer real parts contribute $O(e^{-cM})$, exactly as in the proof of
Proposition~\ref{prop:mean-edge}; and on the product of the rays the real
part of the exponent is at most
$-c_2\abs{\hat W}^2-c_2\eta_0(\abs a^3+\abs{a'}^3)+O(M^{-2/3})$, which is the
input for Lemma~\ref{lem:transverse} and Lemma~\ref{lem:interp-decay}.  The
order of the two moves matters only for the bookkeeping: the cross term
$O(\abs x^2\abs{x'})$ of \eqref{eq:tw-G} is absorbed by $-3B_*a^2$ because
the box $\rho$ is small, and the terms with $\hat W$ by the transverse
Gaussian because $\eta_0r_0$ is small.

\subsection{The stationary points and the physical branch}\label{app:oc-ident}

This subsection proves the identification used at the end of
Section~\ref{sec:stationary-proof}.  Fix real $J$ in \eqref{eq:high-temp},
let $\phi(x,\delta)=f(x,Y_*(x,\delta),\delta)$ with $f=\sum_w\log T_w(\delta)$
on normalised inputs as in Section~\ref{sec:stationary-proof} (so that
\eqref{eq:edge-phase} holds, including the term $\phi(0,\delta)$), let
$\delta=d(x)$ be the stationary curve and $\pi^\sharp_w$, $\xi^\sharp_w$,
$h_{we}(x)$, $\beta_e(x)=h_{we}h_{w'e}$ as in Lemma~\ref{lem:app-legs}.

\begin{lemma}[The physical stationary point]\label{lem:oc-ident}
\begin{enumerate}[label=(\alph*)]
\item\label{it:id-bp} At every point of the stationary curve the
$\pi^\sharp_w$ and the laws
$\pi^\sharp_e(\sigma,\sigma')=\pi^\sharp_w(\sigma)\pi^\sharp_{w'}(\sigma')
(1+\beta_e(x)\xi^\sharp_w(\sigma)\xi^\sharp_{w'}(\sigma'))$, $e=\{w,w'\}$, are
the vertex and edge beliefs of a solution of \eqref{eq:oc-bp} at
$z=e^{2\ii(t_*+d(x))}$, and every solution near the boundary fixed point
$y^*$ arises in this way from a point near the centre.  Moreover
$\phi_\delta(x,d(x))=\ii\sum_wm^\sharp_w$, $m^\sharp_w$ the mean of $\sigma$
under $\pi^\sharp_w$, and $\beta_e(x)^2=d_ad_{\rev a}$, where
$d_a=X_a\partial_X\log\psi_e(X_a)$ is computed from that solution.
\item\label{it:id-phys} For small real $\eps>0$ the equation
$\phi_x(x,\eps)=0$ has exactly two roots near $0$,
$x_\pm=\pm(L\eps/3B_*)^{1/2}(1+O(\eps^{1/2}))$.  The physical branch at
$t_*+\eps$ corresponds to $x_-$, and
\[
 \Im\phi_\delta(x_-,\eps)=-n\pi F'_G(t_*+\eps),\qquad
 \beta_e(x_-)=\beta_e(t_*+\eps),
\]
the right side being the weight \eqref{eq:edge-weights} on the physical
branch.
\item\label{it:id-ge} $\beta_e(-\bar x)=\overline{\beta_e(x)}$; in particular
$\partial_x\log\beta_e(0)$ is purely imaginary and
$g_e=-\frac n{\ii L}\partial_x\log\beta_e(0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:id-bp} By the proof of Lemma~\ref{lem:oc-exact}, at field
$t_*+\delta$ the weight of a configuration of $H$ is, up to a constant
factor, $\prod_u\varphi(\sigma_u)\prod_f\psi_{p(f)}(\sigma_u,\sigma_{u'})$ with
$\varphi_w=\pi_we^{\ii\delta\sigma}$ and
$\psi_e=1+t_{we}t_{w'e}\xi_w\xi_{w'}$, and this factor graph is obtained from
the lattice gas at $z=e^{2\ii(t_*+\delta)}$ by multiplying each edge factor
by functions $g_{e,w}(\sigma)g_{e,w'}(\sigma')$ of its two end variables and
each vertex factor by the inverse product (the computation in that proof:
$\pi_w(\epsilon)\prod_{e\ni w}X_{w\to\cdot}^\epsilon/\pi_w(\epsilon)=z^\epsilon(1+F_w)^{\deg w-1}$).
Such a change maps belief-propagation solutions to solutions (messages are
multiplied by the $g$'s) and leaves the beliefs unchanged.  For the factor
graph $(\varphi,\psi)$ write the message from $e$ to $w$ as
$\mu_{e\to w}=1+z_{we}t_{we}\xi_w$, where $z_{we}$ is the coordinate seen at
$w$ ($z_e$ at the tail, $\tilde z_e$ at the head); every message near the
constant one has this form after normalisation.  The belief-propagation
update is
$\mu_{e\to w}(\sigma)\propto\sum_{\sigma'}\psi_e(\sigma,\sigma')\nu_{w'}(\sigma')
\propto1+t_{we}\xi_w(\sigma)\,t_{w'e}\EE_{\nu_{w'}}\xi_{w'}$, with $\nu_{w'}$ the
cavity law at $w'$, so a solution means $z_{we}=t_{w'e}\EE_{\nu_{w'}}\xi_{w'}$
for all half-edges.  On the other hand $\pi^\sharp_{w'}\propto\nu_{w'}\mu_{e\to w'}$
and, with $m_{w'e}$ of Appendix~\ref{app:moments},
$r_{w'e}=\mathcal E^\sharp_{w'}m_{w'e}\propto\EE_{\nu_{w'}}[-z_{we}+t_{w'e}\xi_{w'}]$.
Hence all $r_{we}$ vanish, i.e.\ (Lemma~\ref{lem:app-legs}\ref{it:app-grad})
the point is on the stationary curve, exactly when the messages form a
solution, and then $\pi^\sharp_w\propto\varphi_w\prod_e\mu_{e\to w}$ is its
vertex belief.  The edge belief is
$\propto\nu_w(\sigma)\nu_{w'}(\sigma')\psi_e(\sigma,\sigma')$; inserting
\eqref{eq:app-dual} as in Lemma~\ref{lem:app-cycle},
$\psi_e=(1+z_{we}t_{we}\xi_w)(1+z_{w'e}t_{w'e}\xi_{w'})(1+m_{we}m_{w'e})/(1+z_e\tilde z_e)$,
and $m_{we}=h_{we}\xi^\sharp_w$ on the curve, which gives the stated edge law.
Since $\partial_\delta\log T_w=\mathcal E^\sharp_w[\ii\sigma]$ and $f_Y=0$ at
$Y_*$, $\phi_\delta=f_\delta=\ii\sum_wm^\sharp_w$.  Finally, for a two-point
law $\pi_w\otimes\pi_{w'}(1+\rho\,\xi_w\xi_{w'})$ the standardised
correlation is $\rho$, and $d_a$, $d_{\rev a}$ are the two regression
coefficients $\Cov/\Var$ (proof of Lemma~\ref{lem:oc-exact}; the identity
there is algebraic and holds at every solution), so $d_ad_{\rev a}=\rho^2$.

\ref{it:id-phys} Differentiating \eqref{eq:edge-phase},
$\phi_x=-3\ii B_*x^2+\ii L\delta+O(\abs x^3+\abs\delta\abs x+\abs\delta^2)$;
Rouch\'e's theorem on $\abs x=2(L\eps/3B_*)^{1/2}$ and the implicit function
theorem in $x/\sqrt\eps$ give the two roots.  By
Proposition~\ref{prop:oc-fold}\ref{it:oc-phys} the physical branch at
$t_*+\eps$ is a solution of \eqref{eq:oc-bp} tending to $y^*$ as
$\eps\downarrow0$, so by \ref{it:id-bp} it corresponds to $x_+$ or $x_-$, and
its magnetisations are the $m^\sharp_w$.  By \ref{it:id-bp} and
\eqref{eq:oc-density},
$\Im\phi_\delta=\Re\sum_wm_w=-n\Re\mathcal H_G=-n\pi F'_G(t_*+\eps)<0$ there
(Proposition~\ref{prop:oc-fold}\ref{it:oc-support}).  On the other hand
$\phi_\delta(x,\eps)=\phi_\delta(0,\eps)+\ii Lx+O(\abs x^2+\eps\abs x)$, and
$\phi(0,\delta)=\sum_w\log(\cos\delta+\ii m_w\sin\delta)$ is real for real
$\delta$ because $m_w=\ii\tan(S^*_w/2)$ at $t_*$; so
$\Im\phi_\delta(x_\pm,\eps)=\pm L(L\eps/3B_*)^{1/2}+O(\eps)$, and only $x_-$
is possible.  By \ref{it:id-bp}, $\beta_e(x_-)^2=d_ad_{\rev a}=f'_e(s_a)f'_e(s_{\rev a})$
on the physical branch, which is $\beta_e(t_*+\eps)^2$; both sides are
continuous in $\eps\in[0,\eps_0)$ with the positive value $\beta_e$ at
$\eps=0$, so they are equal.

\ref{it:id-ge} At $t_*$, $\pi_w(\pm1)=e^{\pm\ii S^*_w/2}/(2c_w)$,
$\xi_w(1)=e^{-\ii S^*_w/2}$ and $\xi_w(-1)=-e^{\ii S^*_w/2}$, so
$\overline{\pi_w(\sigma)}=\pi_w(-\sigma)$ and $\overline{\xi_w(\sigma)}=-\xi_w(-\sigma)$.
Thus
\[
\overline{\pi_w(\sigma)e^{\ii\delta\sigma}\prod_e(1+z_{we}t_{we}\xi_w(\sigma))}
=\pi_w(-\sigma)e^{\ii\bar\delta(-\sigma)}\prod_e(1-\bar z_{we}t_{we}\xi_w(-\sigma)).
\]
the antiholomorphic involution $\iota:(z,\tilde z,\delta)\mapsto(-\bar z,-\bar{\tilde z},\bar\delta)$,
which preserves the real domain and sends the axis coordinate $x$ to
$-\bar x$, satisfies $f\circ\iota=\bar f$, maps the stationary curve to
itself ($d(-\bar x)=\overline{d(x)}$), and replaces $\pi^\sharp_w(\sigma)$ by
$\overline{\pi^\sharp_w(-\sigma)}$.  The standardised correlation is invariant
under flipping both spins and is conjugated by complex conjugation, so
$\beta_e(-\bar x)^2=\overline{\beta_e(x)^2}$, and continuity at $x=0$, where
$\beta_e(0)=\beta_e>0$, gives $\beta_e(-\bar x)=\overline{\beta_e(x)}$.
Comparing Taylor coefficients, $\beta_e'(0)\in\ii\R$.  Now
$\log\beta_e(t_*+\eps)=\log\beta_e(x_-)=\log\beta_e+x_-\partial_x\log\beta_e(0)+O(\eps)$
with $x_-=-(L\eps/3B_*)^{1/2}+O(\eps)$, and
$\pi F'_G(t_*+\eps)=-\frac1n\Im\phi_\delta(x_-,\eps)=\frac Ln(L\eps/3B_*)^{1/2}+O(\eps)$;
dividing, the definition \eqref{eq:edge-weights} gives
$g_e=-\frac nL\Im\partial_x\log\beta_e(0)=-\frac n{\ii L}\partial_x\log\beta_e(0)$.
\end{proof}

For clarity, the stationary point calculation and the density in
Proposition~\ref{prop:oc-fold}\ref{it:oc-support} give two expressions
for the same coefficient:
\begin{equation}\label{eq:airy-density}
 n\pi F'_G(t_*+\eps)
 =\frac{L^{3/2}}{\sqrt{3B_*}}\sqrt{\eps}+O(\eps)
 =\sqrt{2}\,\gamma D\sqrt{\eps}+O(\eps).
\end{equation}
The first expansion uses $x_-$ in Lemma~\ref{lem:oc-ident}\ref{it:id-phys}.
The second uses $\theta-\Theta_G=2\eps$ and the density of half-angles.

\subsection{The zero distribution of the mean}\label{app:oc-mean-support}

Let $G$ be connected and simple (the degree condition is not needed here),
$J_e>0$, and let $y=y^{\rm ph}(z)$ be the physical branch.  Define the Bethe
factor per sheet
\[
 \mathcal B_G(z)=\prod_{e\in E}E_e\prod_{x\in V}(1+F_x)^{1-\deg x},\qquad
 E_e=\sum_{\epsilon,\epsilon'}W_e(\epsilon,\epsilon')X_a^\epsilon X_{\rev a}^{\epsilon'}
 =(\lambda_e+X_a)(1+F_y),
\]
($e=\{x,y\}$, $a=x\to y$, $W_e=\bigl(\begin{smallmatrix}\lambda_e&1\\1&\lambda_e\end{smallmatrix}\bigr)$),
which is holomorphic and non-vanishing on $\mathbb D$ because $\abs{X_a},\abs{F_y}<1<\lambda_e$.
Let $\log\mathcal B_G$ be the branch with $\log\mathcal B_G(0)=\sum_e\log\lambda_e$.

\begin{lemma}[Bethe derivative]\label{lem:oc-bethe-derivative}
$z\frac{\dd}{\dd z}\log\mathcal B_G=\sum_x\frac{1+m_x}2$ on $\mathbb D$.
Equivalently $\abs V-2z(\log\mathcal B_G)'=\abs V\mathcal H_G$.
\end{lemma}

\begin{proof}
Regard $\log\mathcal B_G$ as a function of $z$ and of independent messages
$y_b$, with $X_a,F_x$ given by \eqref{eq:oc-bp}.  At a fixed point its
partial derivatives in the $y_b$ vanish: for $b$ entering $x$,
$\partial\log(1+F_x)/\partial\log y_b=\pi_x(1)$, where
$\pi_x(1)=F_x/(1+F_x)$, and $y_b$ enters $X_a$ for the $\deg x-1$ darts $a$
leaving $x$ other than $\rev b$, with
$\partial\log E_{e(a)}/\partial\log X_a=\pi_{e(a)}(\epsilon_x=1)=\pi_x(1)$
(consistency of edge and vertex beliefs, which is the fixed-point
equation); the total is $(1-\deg x)\pi_x(1)+(\deg x-1)\pi_x(1)=0$.  Hence the
total derivative is the partial one, and $z\partial_z$ gives
$\sum_e(\pi_x(1)+\pi_y(1))+\sum_x(1-\deg x)\pi_x(1)=\sum_x\pi_x(1)$.
\end{proof}

\begin{lemma}[Loop expansion near $z=0$]\label{lem:oc-loops}
There is $r_1>0$ such that for every finite lift $H$ and $0<\abs z<r_1$,
\[
 P_H(z)=\mathcal B_G(z)^M\Bigl(\prod_e\lambda_e^{-M}\Bigr)\sum_{C}w_C(z),\qquad
 w_C(z)=\prod_{f\in C}\frac{\Cov_{p(f)}}{\Var_{u}\Var_{u'}}\prod_{u\in V(H)}
 \mathcal E_{p(u)}\bigl[(\sigma-m_{p(u)})^{\deg_Cu}\bigr],
\]
the sum over all edge sets $C\subseteq E(H)$ ($f=\{u,u'\}$; $\Cov$, $\Var$,
$m$ are the edge covariance, vertex variance and mean of the spin $\sigma$
under the beliefs of the physical branch).  Each $w_C$ extends
holomorphically to $\abs z<r_1$ with a zero of order at least $\abs{V(C)}$
at $z=0$, and $w_C=0$ unless every vertex of $C$ has degree at least two in
$C$.  The weight $w_C$ depends only on the isomorphism class of $C$ as a
graph over $G$.
\end{lemma}

\begin{proof}
The lifted messages are the physical branch on $H$ (they solve the
equations on $H$, and the contraction argument of Lemma~\ref{lem:oc-phys}
applies to $H$).  As in the proof of Lemma~\ref{lem:oc-exact}, the weight
of each configuration equals $\prod_e\lambda_e^{-M}\mathcal B_G^M$ times
$\prod_u\pi(\sigma_u)\prod_f\pi_f/(\pi\otimes\pi)$, and
$\pi_f/(\pi\otimes\pi)=1+\Cov\,(\sigma-m)(\sigma'-m')/(\Var\Var)$
(two-point laws with given marginals are determined by the covariance; all
normalisers are non-zero for $0<\abs z<r_1$: $1+F\ne0$, $E_e\ne0$ on
$\mathbb D$, and $\Var_x=4F_x/(1+F_x)^2\ne0$ because $F_x=z\prod y_b$ with
$y_b$ close to $1/\lambda$).  Expanding the product over $f$ and summing
over $\sigma$ vertex by vertex gives the formula; $\mathcal E[\sigma-m]=0$
kills $C$ with a vertex of degree one.  As $z\to0$,
$\pi_x(1)=O(z)$, $\Var_x$ has a simple zero, $\mathcal E[(\sigma-m)^k]=O(z)$
for $k\ge2$, and $\Cov_e=O(z^2)$ (both $\pi_e(1,1)$ and
$\pi_x(1)\pi_y(1)$ are $O(z^2)$).  Hence
$w_C=O\bigl(z^{2\abs C}\cdot z^{\abs{V(C)}}\cdot z^{-\sum_u\deg_Cu}\bigr)
=O(z^{\abs{V(C)}})$, and $w_C$ is holomorphic since only integer powers of
the $\Var$ occur.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mean-support}]
Let $G$ be $d$-regular and put $f_{M,J}(z)=M^{-1}\operatorname{Log}\EE P_H(z)$,
the branch with $f_{M,J}(0)=0$; $\EE P_H$ has no zero in $\mathbb D$ (the
Lee--Yang property of the mean, Section~\ref{sec:setting-angles}), and its
$N=nM$ zeros $\zeta_j$ lie on the circle, so
$f_{M,J}(z)=-\sum_{k\ge1}\frac{z^k}k\hat\mu_M(k)$ with
$\hat\mu_M(k)=M^{-1}\sum_j\zeta_j^{-k}$, $\abs{\hat\mu_M(k)}\le n$.

\emph{Taylor coefficients.}  By Lemma~\ref{lem:oc-loops},
$\EE P_H=\mathcal B_G^M\prod_e\lambda_e^{-M}(1+\Lambda_M(z))$ with
$\Lambda_M=\EE\sum_{C\ne\emptyset}w_C$.  The coefficient of $z^k$ in
$\Lambda_M$ involves only $C$ with $\abs{V(C)}\le k$ and minimum degree two;
every component of such a $C$ has at least as many edges as vertices, so,
by the first-moment computation in the proof of
Lemma~\ref{lem:poisson-cycles}, the expected number of copies of each
isomorphism type is $O(1)$, and there are finitely many types.  (A copy is
an injective map of the type into $H$ over $G$; with $v_x$ vertices over
$x$ and $a_e$ edges over $e$, the expected number of such maps is
$\prod_x(M)_{v_x}/\prod_e(M)_{a_e}\le CM^{\sum_x v_x-\sum_ea_e}$.  This
applies to the whole, possibly disconnected, type at once, also when the
projections of its components overlap, and the exponent is the sum over
the components of $\abs{V}-\abs{E}\le0$.)  The
coefficients of $w_C$ are continuous in $J$.  Hence for each $k$,
$[z^k]\Lambda_M=O(1)$ uniformly in $M$ and in $J\in K$, so
$[z^k]f_{M,J}=[z^k]\log(\mathcal B_G\prod\lambda_e^{-1})+O(M^{-1})$ uniformly
on $K$.  (On the left $\log\prod_e\lambda_e^{-1}\mathcal B_G(0)=0$.)

\emph{Convergence.}  Let $J_M\to J_*$ in $K$.  The functions $f_{M,J_M}$
are bounded by $n\log\frac1{1-r}$ on $\abs z\le r$; their Taylor
coefficients converge to those of $g=\log\mathcal B_{G,J_*}-\sum_e\log\lambda_e$
(the coefficients of $\log\mathcal B_{G,J}$ are continuous in $J$: near
$z=0$ the physical branch is the solution given by the implicit function
theorem at $z=0$, $y\equiv1/\lambda$, where the derivative of the update in
$y$ vanishes, and so it is holomorphic in $(z,J)$ there).  Hence $f_{M,J_M}\to g$ locally uniformly
on $\mathbb D$, and $\hat\mu_M(k)\to-k[z^k]g$ for every $k\ge1$.  By
Lemma~\ref{lem:oc-bethe-derivative},
$n-2zg'(z)=n\mathcal H_G(z)=n+2n\sum_{k\ge1}z^k\hat\nu_G(k)$, where
$\hat\nu_G(k)=\int\zeta^{-k}\dd\nu_G$; so $\hat\mu_M(k)\to n\hat\nu_G(k)$ for
$k\ge1$, and by conjugation for $k\le-1$.  Weak convergence of measures on
the circle follows from convergence of Fourier coefficients and the uniform
mass bound: the empirical measure of the half-angles converges weakly to
$\dd F_{J_*}$ (Definition~\ref{def:oc-nu}).

\emph{Location.}  If $q\tanh J\ge1$ the support of $\dd F_J$ is $[0,\pi]$
(Lemma~\ref{lem:D-continuous}).  If $q\tanh J<1$ it is $[t_*,\pi-t_*]$, and
$\EE P_H$ has no zero with $0<t\le t_*$ (Propositions~\ref{prop:oc-zerofree}
and~\ref{prop:oc-fold}\ref{it:oc-interior}), nor, by the symmetry
$t\mapsto\pi-t$ of the zeros, with $\pi-t_*\le t<\pi$.

\emph{Quantiles.}  $F_{J_*}$ is continuous and strictly increasing on its
support, so weak convergence of the empirical distribution functions is
uniform, and $\tbar_j(J_M)\to T_{J_*}(u)$ whenever $u_j\to u\in(0,1)$.  For
$u\in\{0,1\}$ use in addition $\tbar_j(J_M)\ge t_*(J_M)\to t_*(J_*)$
(continuity of $t_*$, Lemma~\ref{lem:edge-weights} or
Lemma~\ref{lem:D-continuous}) and its reflection.
\end{proof}

\section{The bulk: two waves}\label{app:bulk}

This appendix proves Proposition~\ref{prop:bulk}.  Throughout, $G$ is
finite, connected, simple and $d$-regular with $d\ge3$, $q=d-1$, $n=\abs V$,
$m=\abs E=nd/2$, the coupling $J>0$ is uniform and $a=e^{-2J}$.  For
$(J,t)$ let $x(J,t)$ be the fixed point of $x\mapsto zy(x)^q$,
$y(x)=(a+x)/(1+ax)$, $z=e^{2\ii t}$, singled out in the proof of
Lemma~\ref{lem:D-continuous}: the unique fixed point in the closed disc
with $\abs{g'}\le1$, the boundary value of the physical branch.  By that
proof $\pi F'_J(t)>0$ if and only if $\abs{x(J,t)}<1$.  Let
\[
 \Omega=\{(J,t)\in(0,\infty)\times\R:\ \abs{x(J,t)}<1\}
\]
($t$ is taken modulo $\pi$); it is open, and it is the positive-density
region of Section~\ref{sec:setting-regular} in the $(J,t)$-plane.  We fix a
compact rectangle $\Gamma=K_1\times I\subset\Omega$.

On $\Omega$ the fixed point lies in the open disc, so by the Schwarz lemma
its multiplier satisfies $q\abs\beta=\abs{g'(x)}<1$, $\beta$ as in
\eqref{eq:beta}; hence $x$ is a real-analytic function of $(J,t)$ (implicit
function theorem), and on a simply connected complex neighbourhood $U$ of
$\Gamma$ in $\C^2$ all functions below are holomorphic.  We write
$\lambda=(J,t)$, put $y=y(x)$, $X=xy$, $B=1+2ax+x^2=(1+ax)(1+X)$, and note
$\abs y<1$, $\abs X<1$, $B\ne0$ on $\Gamma$.  The cycle counts $W_c$,
$\gamma_c$, $\mu_\ell$, $C(b)$ and $P_\nu(W)=\prod_c(W_c)_{\nu_c}$ are as in
Sections~\ref{sec:setting-lifts}, \ref{sec:setting-regular} and
\eqref{eq:edge-moments}.

\subsection{A complex orthogonal gauge}\label{app:bulk-gauge}

Let $c_0=\sqrt{(1+a)/2}$, $s_0=\sqrt{(1-a)/2}$,
$P_0=\bigl(\begin{smallmatrix}c_0&s_0\\c_0&-s_0\end{smallmatrix}\bigr)$, so that
$P_0P_0^{\mathsf T}=W_J:=\bigl(\begin{smallmatrix}1&a\\a&1\end{smallmatrix}\bigr)$,
the edge weight in the lattice-gas normalisation with rows and columns
indexed by the occupation $0,1$.  Fix a branch of $\sqrt B$ on $U$ and put
$w=P_0^{\mathsf T}(1,x)^{\mathsf T}/\sqrt B$.  Then $w^{\mathsf T}w=(1,x)W_J(1,x)^{\mathsf T}/B=1$,
so $(w_1+\ii w_2)(w_1-\ii w_2)=1$ and there is a holomorphic
$\vartheta=\alpha+\ii\eta$ on $U$ ($\alpha,\eta$ real on $\Gamma$) with
$w=(\cos\vartheta,\sin\vartheta)^{\mathsf T}$.  Let $R(\varphi)$ be the
rotation matrix by the (complex) angle $\varphi$, $O=R(\ii\eta)$, and
\[
 P=P_0O,\qquad p_0,p_1\ \text{its rows},\qquad
 v_0=O^{\mathsf T}w=(\cos\alpha,\sin\alpha)^{\mathsf T},\qquad
 v_1=Dv_0,\quad D=\diag(1,-1).
\]
For $\lambda\in\Gamma$, $v_0,v_1$ are real unit vectors, and $v_j^{\mathsf T}v_j=1$
on $U$.  The vertex form is the symmetric $d$-linear form
\[
 T_\lambda(u_1,\dots,u_d)=e^{-\ii t}\prod_{l=1}^d(p_0u_l)+e^{\ii t}\prod_{l=1}^d(p_1u_l),
 \qquad u_l\in\C^2 .
\]
Since $PP^{\mathsf T}=W_J$, the pairing $p_\epsilon\cdot p_{\epsilon'}$ is the
edge weight, and $e^{\mp\ii t}=e^{-\ii t}z^\epsilon$ for the occupation
$\epsilon=0,1$; so $Z_H(t)=e^{-\ii Nt}P_H(e^{2\ii t})$ is the
contraction of one copy of $T_\lambda$ per vertex of $H$ along the edges of
$H$, with the bilinear pairing.  By \eqref{eq:spherical} with $k=1$,
\begin{equation}\label{eq:bulk-spherical}
 \EE Z_H(\lambda)=(M+1)^m\int\prod_{x\in V}T_{\lambda,x}^M\dd\mu ,
\end{equation}
where $T_{\lambda,x}$ is $T_\lambda$ evaluated with the unit vector $\xi_e$
on the legs of $x$ at which $x$ is the tail of $e$, and $\bar\xi_e$ on those
at which it is the head.

\begin{lemma}[The gauge]\label{lem:bulk-gauge}
On $U$, with $f=\frac d2\log B-q\log(1+X)$ continued from $z=0$ along the
physical branch and then along $U$:
\begin{enumerate}[label=(\alph*)]
\item\label{it:bulk-gauge-vals} $T_\lambda(v_0)^2=e^{2(f-\ii t)}$.  Define
$g-\ii w$ as the holomorphic logarithm of $T_\lambda(v_0)$ on $U$ ($g,w$ real on
$\Gamma$).  Then $T_\lambda(v_1)=e^{g+\ii w}$ (the holomorphic continuation of
$\overline{T_\lambda(v_0)}$ from $\Gamma$), and $\partial_tw=\pi F'_J(t)>0$ on
$\Gamma$.
\item\label{it:bulk-gauge-crit} $T_\lambda(v_j,\dots,v_j,\cdot)=T_\lambda(v_j)\,v_j^{\mathsf T}$
for $j=0,1$.
\item\label{it:bulk-gauge-hess} Let $e_j$ be the unit vector with
$v_j^{\mathsf T}e_j=0$ ($e_0=(-\sin\alpha,\cos\alpha)^{\mathsf T}$, $e_1=De_0$) and
$A_j=T_\lambda(v_j,\dots,v_j,\cdot,\cdot)/T_\lambda(v_j)$.  Then $A_jv_j=v_j$,
$A_je_j=\beta_je_j$, with $\beta_0=\beta$ and $\beta_1=\beta^\natural$, the
holomorphic continuation of $\bar\beta$ from $\Gamma$; and $q\abs{\beta_j}<1$ on
$\Gamma$.
\item\label{it:bulk-gauge-sep} On $\Gamma$, $\abs{p_1v_0}/\abs{p_0v_0}=\abs y<1$ and
$\abs{p_1v_1}/\abs{p_0v_1}=\abs y^{-1}$; in particular $v_0,v_1$ are not
proportional, and $p_1=\bar p_0D$.
\end{enumerate}
\end{lemma}

\begin{proof}
$PP^{\mathsf T}=P_0OO^{\mathsf T}P_0^{\mathsf T}=W_J$.  Also
$P^{\mathsf T}(1,x)^{\mathsf T}=O^{\mathsf T}P_0^{\mathsf T}(1,x)^{\mathsf T}=\sqrt B\,v_0$,
that is $p_0+xp_1=\sqrt B\,v_0^{\mathsf T}$, and $Pv_0=PP^{\mathsf T}(1,x)^{\mathsf T}/\sqrt B
=(1+ax,a+x)^{\mathsf T}/\sqrt B$.  Write $L_\epsilon=p_\epsilon v_0$; so
$L_1/L_0=y$.

\ref{it:bulk-gauge-crit} for $j=0$:
$T(v_0,\dots,v_0,\cdot)=e^{-\ii t}L_0^qp_0+e^{\ii t}L_1^qp_1
=e^{-\ii t}L_0^q(p_0+zy^qp_1)=e^{-\ii t}L_0^q\sqrt B\,v_0^{\mathsf T}$, because
$zy^q=x$.  Evaluating on $v_0$ gives $T(v_0)=e^{-\ii t}L_0^q\sqrt B$, hence the
claim.

\ref{it:bulk-gauge-vals} From the last formula and $L_0=(1+ax)/\sqrt B$,
$T(v_0)^2=e^{-2\ii t}(1+ax)^{2q}B^{1-q}=e^{-2\ii t}B^d(1+X)^{-2q}$, using
$B=(1+ax)(1+X)$; this is $e^{2(f-\ii t)}$.  Hence
$\partial_t(g-\ii w)=\partial_t(f-\ii t)=2\ii zf'(z)-\ii$ and
$\partial_tw=\Re(1-2zf'(z))$.  Now
$f=\frac1n\log\mathcal B_G-\frac d2\log\lambda_e$ with $\lambda_e=e^{2J}=1/a$ and the
Bethe factor $\mathcal B_G$ of Appendix~\ref{app:oc-mean-support}: indeed
$E_e=(\lambda_e+x)(1+X)$ and $F_x=X$ for the regular base, so
$\frac1n\log\mathcal B_G=\frac d2\log(\lambda_e+x)+(1-\frac d2)\log(1+X)$, and
$\frac d2\log B-q\log(1+X)=\frac d2\log(1+ax)+(1-\frac d2)\log(1+X)$.  By
Lemma~\ref{lem:oc-bethe-derivative}, $zf'=\pi_x(1)=X/(1+X)$, so
$1-2zf'=(1-X)/(1+X)=\mathcal H_G$ and $\partial_tw=\Re\mathcal H_G(e^{2\ii t})
=\pi F'_J(t)$ by \eqref{eq:oc-density}; the identities hold in the disc and
extend to the arc where $\abs x<1$.  For $v_1$ and real $\lambda$: since
$O=R(\ii\eta)$ with $\eta$ real, $\bar O=O^{-1}=DOD$, so
$\bar p_0D=(c_0,s_0)\bar OD=(c_0,s_0)DO=p_1$.  Hence $p_1v_1=\bar p_0v_0=\bar L_0$
and $p_0v_1=\overline{p_1v_0}=\bar L_1$, and
$T(v_1)=e^{-\ii t}\bar L_1^d+e^{\ii t}\bar L_0^d=\overline{T(v_0)}$; the
holomorphic identity follows by continuation.  The same computation gives
\ref{it:bulk-gauge-crit} for $j=1$ and \ref{it:bulk-gauge-sep}.

\ref{it:bulk-gauge-hess} $A_0=P^{\mathsf T}\diag(e^{-\ii t}L_0^{d-2},e^{\ii t}L_1^{d-2})P/T(v_0)$
is symmetric with $A_0v_0=v_0$ by \ref{it:bulk-gauge-crit}; for $e_0$,
$v_0^{\mathsf T}A_0e_0=(A_0v_0)^{\mathsf T}e_0=0$, so $A_0e_0$ is a multiple of $e_0$,
and the multiple is $\det A_0=\det(P)^2(L_0L_1)^{d-2}/T(v_0)^2$.  With
$\det(P)^2=4c_0^2s_0^2=1-a^2$, $L_0L_1=(1+ax)(a+x)/B$ and the formula for
$T(v_0)^2$ this is $(1-a^2)x/((1+ax)(a+x))=\beta$.  For $j=1$ use
$A_1=D\bar A_0D$ on $\Gamma$ and continue.  Finally $q\abs\beta<1$ was noted
above.
\end{proof}

\begin{remark}
The construction uses only $B\ne0$ and $w_1+\ii w_2\ne0$.  At the boundary
fixed points of Lemma~\ref{lem:D-continuous} (the confluence points of
Section~\ref{sec:static-reduction}) $B\ne0$ was shown there, so the same
gauge is available; this is the gauge referred to in
Section~\ref{sec:static-reduction}.
\end{remark}

\subsection{The maximisers}\label{app:bulk-norm}

For a $d$-linear form $S$ on $\C^k$ let $\|S\|$ be the maximum of
$\abs{S(u_1,\dots,u_d)}$ over unit vectors (Hermitian norm).

\begin{lemma}[Maximisers]\label{lem:bulk-norm}
Let $\lambda,\lambda'\in\Gamma$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:bulk-norm-one} $\|T_\lambda\|=e^{g(\lambda)}$, and unit legs attain it
if and only if all of them lie in $\C v_0$ or all of them lie in $\C v_1$.
\item\label{it:bulk-norm-two} $\|T_\lambda\otimes T_{\lambda'}\|=e^{g(\lambda)+g(\lambda')}$
for the form on $(\C^2\otimes\C^2)^d$, and unit legs attain it if and only
if, for some $i,j\in\{0,1\}$, all of them lie in $\C\,v_i(\lambda)\otimes v_j(\lambda')$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: maximisers are diagonal.}  Let $S\ne0$ be a symmetric
$d$-linear form, $d\ge3$, and let unit legs $u_1,\dots,u_d$ attain $\|S\|$.
We show that any two legs are proportional.  Suppose $u=u_1$, $v=u_2$ are
not.  Fix $w=u_3$ and the remaining legs, normalise, and adjust phases
($u\mapsto e^{\ii\varphi}u$, $v\mapsto e^{-\ii\varphi}v$): we get a
symmetric trilinear form $S_3$ with $\|S_3\|\le1$, $S_3(u,v,w)=1$ and
$u^*v$ real.  The symmetric matrix $A$ of $S_3(\cdot,\cdot,w)$ has operator
norm at most one and $u^{\mathsf T}Av=1$, hence $Av=\bar u$ and $Au=\bar v$.  Put
$e=(u+v)/\abs{u+v}$, $f=\ii(u-v)/\abs{u-v}$; they are orthonormal because
$u^*v$ is real, and $Ae=\bar e$, $Af=\bar f$.  For every real unit
combination $b$ of $e,f$, $S_3(b,b,w)=b^{\mathsf T}\bar b=1$, so the functional
$S_3(b,b,\cdot)$ of norm at most one equals $w^*$.  Polarising,
$S_3(e,f,\cdot)=0$.  The matrix $C_e$ of $S_3(e,\cdot,\cdot)$ is a contraction
with $C_ee=\bar w$ and $C_ef=0$; from $\|C_ee\|=\|e\|$ we get
$\bar C_eC_ee=e$, i.e.\ $C_ew=\bar e$, so $\|C_ew\|=1$ and $w\perp f$.
Likewise $w\perp e$.  Hence $S_3(e,e,e)=w^*e=0$, $S_3(e,w,w)=w^{\mathsf T}\bar e=0$,
$S_3(e,e,w)=1$ and, for $\abs\xi=1$,
$\abs{S_3(e+\xi w,e+\xi w,e+\xi w)}=\abs{3\xi+\xi^3S_3(w,w,w)}$, which is at
least $3$ for a suitable $\xi$, while $\|e+\xi w\|^3=2^{3/2}<3$: a
contradiction.  Both $T_\lambda$ and $T_\lambda\otimes T_{\lambda'}$ are
symmetric, so it suffices to maximise them on the diagonal.

\emph{Step 2: one configuration.}  Normalise the rows: there are a real
$\delta_0$, a constant $\kappa\ne0$ and a matrix $U$ with rows $u_0,u_1$ proportional to $p_0,p_1$, such that
$T_\lambda(b,\dots,b)=\kappa\{(u_0b)^d+e^{\ii\delta_0}(u_1b)^d\}$ and
$UU^*=\bigl(\begin{smallmatrix}1&r\\r&1\end{smallmatrix}\bigr)$, $0\le r<1$
(the rows of $P$ have equal Hermitian lengths, $\abs{p_1}=\abs{\bar p_0D}$,
and are independent).  In fact $r>0$: $p_0p_1^*=p_0Dp_0^{\mathsf T}
=a\cosh2\eta+\ii\sqrt{1-a^2}\sinh2\eta\ne0$.  Put $(L,K)=Ub$.  A maximiser of
$\abs{T(b,\dots,b)}^2$ on the unit sphere with $T\ne0$ satisfies the Lagrange
condition $T(b,\dots,b,\cdot)\propto b^*$.  Here
$T(b,\dots,b,\cdot)=\kappa(L^qu_0+e^{\ii\delta_0}K^qu_1)$ and
$b^*=(\bar L,\bar K)(UU^*)^{-1}U$, so the condition reads
$(L^q,e^{\ii\delta_0}K^q)\propto(\bar L-r\bar K,\bar K-r\bar L)$.  If $L=0$ this
forces $r\bar K=0$, impossible; similarly $K\ne0$.  So $\zeta=K/L$ satisfies
\[
 \zeta=\mathcal R(\zeta):=\overline{\Bigl(\frac{r+e^{\ii\delta_0}\zeta^q}{1+re^{\ii\delta_0}\zeta^q}\Bigr)} .
\]
$\mathcal R$ maps the disc to itself antiholomorphically and the circle to
itself, so $\mathcal R\circ\mathcal R$ is a Blaschke product of degree
$q^2\ge4$; it has at most one fixed point in the open disc (Schwarz), and
$\mathcal R(1/\bar\zeta)=1/\overline{\mathcal R(\zeta)}$ gives at most one
outside.  By Lemma~\ref{lem:bulk-gauge}\ref{it:bulk-gauge-crit} and
\ref{it:bulk-gauge-sep}, $v_0$ and $v_1$ are critical points, with
$\abs\zeta=\abs y<1$ and $\abs y^{-1}>1$; so these are the only critical
points off the circle, and $\abs{T(v_0)}=\abs{T(v_1)}=e^g$.  At a critical
point $b$ with unit $e\perp b$ put $\kappa_2=T(b,\dots,b,e,e)/T(b)$; then
\[
 \log\frac{\abs{T(b+\xi e,\dots,b+\xi e)}}{\abs{T(b)}\,\|b+\xi e\|^d}
 =\frac d2\bigl\{q\Re(\kappa_2\xi^2)-\abs\xi^2\bigr\}+O(\abs\xi^3),
\]
so a local maximum needs $q\abs{\kappa_2}\le1$; in the coordinate $\xi$ the
map $\mathcal R$ is $\xi\mapsto q\bar\kappa_2\bar\xi+O(\xi^2)$ (it is the
projectivised conjugate gradient), so the multiplier of $\mathcal
R\circ\mathcal R$ there is $q^2\abs{\kappa_2}^2\le1$.  At a fixed point on
the circle the multiplier of the Blaschke product $\mathcal R\circ\mathcal R$,
which has an interior fixed point, exceeds one: conjugating the interior
fixed point to $0$, the angular derivative at a boundary fixed point is the
sum over the zeros $c_k$ of $(1-\abs{c_k}^2)/\abs{\zeta-c_k}^2$, which is $1$
from $c=0$ plus positive terms (as in the proof of
Lemma~\ref{lem:D-continuous}).  Hence the maximum is attained only at $v_0$
and $v_1$, which proves~\ref{it:bulk-norm-one} with Step~1.

\emph{Step 3: two configurations.}  By Step~1 consider a diagonal input
$X\in\C^2\otimes\C^2$ of norm one, with singular value decomposition
$X=\sum_\nu\sigma_\nu b_\nu\otimes c_\nu$, $\sum\sigma_\nu^2=1$.  Expanding and
using Cauchy--Schwarz with the weights $\prod_l\sigma_{\nu_l}$,
\[
 \abs{(T\otimes T')(X,\dots,X)}^2\le Q_T(A)\,Q_{T'}(A'),\qquad
 A=\sum_\nu\sigma_\nu b_\nu b_\nu^*,\quad A'=\sum_\nu\sigma_\nu c_\nu c_\nu^*,
\]
where for a form $S$ with coefficients $S_\iota$ (multi-indices) and a
positive semidefinite Hermitian $A$,
$Q_S(A)=\sum_{\iota,\kappa}S_\iota\bar S_\kappa\prod_lA_{\iota_l\kappa_l}$; note
$\tr A^2=\tr A'^2=1$ and $Q_S(bb^*)=\abs{S(b,\dots,b)}^2$.  We claim that on
$\{A\ge0,\ \tr A^2=1\}$ the maximum of $Q_T$ is attained only at rank one.
With $UAU^*=\bigl(\begin{smallmatrix}b&u\\\bar u&c\end{smallmatrix}\bigr)$ and
$U,r,\delta_0$ from Step~2, up to the factor $\abs\kappa^2$,
\begin{gather*}
 Q_T=b^d+c^d+2\Re(e^{-\ii\delta_0}u^d),\\
 (1-r^2)^2\tr A^2=b^2+c^2+2r^2bc-4r(b+c)\Re u+2(1+r^2)(\Re u)^2+2(1-r^2)(\Im u)^2 .
\end{gather*}
At an interior maximum ($A>0$) there is a real Lagrange multiplier
$\Lambda$ with
\[
 b^q=\Lambda(b+r^2c-2r\Re u),\quad c^q=\Lambda(c+r^2b-2r\Re u),\quad
 e^{\ii\delta_0}\bar u^q=\Lambda(u+r^2\bar u-r(b+c)).
\]
The right sides are $\Lambda$ times the entries of $\tilde KUAU^*\tilde K$,
$\tilde K=\bigl(\begin{smallmatrix}1&-r\\-r&1\end{smallmatrix}\bigr)$; taking
determinants of the Hermitian matrices on both sides,
$\Lambda^2(1-r^2)^2=((bc)^q-\abs u^{2q})/(bc-\abs u^2)<q(bc)^{q-1}$.  If
$b\ne c$, subtracting the first two equations gives
$\Lambda(1-r^2)=(b^q-c^q)/(b-c)\ge q(bc)^{(q-1)/2}$ (AM--GM); if $b=c$ the
second-order condition along the tangent direction $(1,-1,0)$ gives the same
lower bound.  Since $q^2>q$ this is a contradiction.  So
$\max Q_T=\max_b\abs{T(b,\dots,b)}^2=e^{2g}$ and it is attained only at rank
one.  Equality in the displayed bound therefore forces a single non-zero
$\sigma_\nu$, $X=b\otimes c$, and by~\ref{it:bulk-norm-one} $b\in\C v_i$,
$c\in\C v'_j$; Step~1 gives~\ref{it:bulk-norm-two}.
\end{proof}

By compactness and continuity in $\lambda$, for every $\varrho>0$ there is $c>0$
such that, for $\lambda,\lambda'\in\Gamma$, unit legs at distance at least
$\varrho$ from $\{\C v_0,\C v_1\}$ (resp.\ from the four products) in some leg give
$\abs{T_\lambda}\le(1-c)e^{g}$ (resp.\ $\le(1-c)e^{g+g'}$).

\subsection{Moments}\label{app:bulk-moments}

Put $Y_M(\lambda)=e^{-Ng(\lambda)}Z_H(\lambda)$, a random holomorphic function
on $U$ which is real on $\Gamma$.  Let $\beta_{-}=\beta$, $\beta_+=\beta^\natural$,
and for $\epsilon=\pm$ read $\epsilon$ as $\pm1$ in exponents.

\begin{lemma}[Moments]\label{lem:bulk-moments}
For every finite family $\nu$ of cycle types there are finite covers
of $\Gamma$ and $\Gamma\times\Gamma$ by complex neighbourhoods
$V\subset U$ and $V'\times V''\subset U\times U$, respectively.
On each such chart there are holomorphic functions $D^\nu_{\epsilon,M}$
or $D_{\epsilon\epsilon',M}$, respectively, with
\begin{align*}
 \EE[Y_M(\lambda)P_\nu(W)]&=\sum_{\epsilon=\pm}e^{\ii N\epsilon w(\lambda)}D^\nu_{\epsilon,M}(\lambda),\\
 \EE[Y_M(\lambda)Y_M(\lambda')]&=\sum_{\epsilon,\epsilon'=\pm}
 e^{\ii N(\epsilon w(\lambda)+\epsilon'w(\lambda'))}D_{\epsilon\epsilon',M}(\lambda,\lambda'),
\end{align*}
and, locally uniformly in each chart,
\[
 D^\nu_{\epsilon,M}\to C(\beta_\epsilon)\prod_c\{\gamma_c(1+\beta_\epsilon^{\ell(c)})\}^{\nu_c},\qquad
 D_{\epsilon\epsilon',M}\to C(\beta_\epsilon(\lambda))\,C(\beta_{\epsilon'}(\lambda'))\,
   C(\beta_\epsilon(\lambda)\beta_{\epsilon'}(\lambda')) .
\]
\end{lemma}

\begin{proof}
\emph{One configuration, $\nu=\emptyset$.}  Fix $\lambda_0\in\Gamma$ and
$j\in\{0,1\}$, and let $(v,e)=(v_j(\lambda_0),e_j(\lambda_0))$, a real
orthonormal basis.  On each edge use the coordinates $(z_e,\tilde z_e)$ near
$0$: the tail receives $(v+z_ee)/\sqrt{1+z_e\tilde z_e}$ and the head
$(v+\tilde z_ee)/\sqrt{1+z_e\tilde z_e}$, with $\tilde z_e=\bar z_e$ on the real
domain; the uniform measure has density
$\pi^{-1}(1+z_e\tilde z_e)^{-2}$ per edge (Appendix~\ref{app:mom-setting}),
and the phase of $\xi_e$ cancels between the two ends.  Let
$f_\lambda(z,\tilde z)=\sum_{x\in V}\log T_{\lambda,x}$
be the sum of the logarithms of the vertex forms on these inputs,
the branch being fixed by $f_{\lambda_0}(0)=n\log T_{\lambda_0}(v)$.  Write
$v_j(\lambda)=(v+\zeta e)/\sqrt{1+\zeta^2}$ with $\zeta=\zeta_j(\lambda)$
holomorphic, $\zeta_j(\lambda_0)=0$.  At $z_e=\tilde z_e=\zeta$ for all $e$
every leg is $v_j(\lambda)$; the derivative of $f_\lambda$ in $z_e$ is, up to a
non-zero factor, the value of the tail form with the leg replaced by the
vector $-\tilde z_ev+e$, which at $z_e=\tilde z_e=\zeta$ is proportional to
$e_j(\lambda)$ (as in
Lemma~\ref{lem:app-legs}\ref{it:app-grad}), which vanishes by
Lemma~\ref{lem:bulk-gauge}\ref{it:bulk-gauge-crit}; likewise for $\tilde z_e$.
So $W_*(\lambda)=(\zeta,\zeta)$ is a critical point, with value
$f_\lambda(W_*)=n\log T_\lambda(v_j(\lambda))$.  At $\lambda_0$, $W_*=0$, and
expanding with Lemma~\ref{lem:bulk-gauge}\ref{it:bulk-gauge-crit},\ref{it:bulk-gauge-hess}
(first-order terms vanish, the coefficient of $z_\ell z_{\ell'}$ for two
distinct legs is $A_j(e,e)=\beta_j$, and the normalisations give
$-z_e\tilde z_e$ per edge),
\begin{equation}\label{eq:bulk-quadratic}
 f_{\lambda_0}(z,\tilde z)-f_{\lambda_0}(0)=-\sum_ez_e\tilde z_e
  +\beta_j\sum_x\sum_{\{e,f\}\ni x}y_{xe}y_{xf}+O(\abs z^3),
\end{equation}
where $y_{xe}=z_e$ or $\tilde z_e$ according as $x$ is the tail or the head
of $e$.  On the real domain the real part of the quadratic form is at most
$-(1-q\abs{\beta_j})\sum_e\abs{z_e}^2$, because
$\abs{\sum_{e<f}y_{xe}y_{xf}}\le\frac{d-1}2\sum_{e\ni x}\abs{y_{xe}}^2$ by
Cauchy--Schwarz.  By Lemma~\ref{lem:bulk-norm}\ref{it:bulk-norm-one}, the
integrand of \eqref{eq:bulk-spherical} divided by $e^{Ng(\lambda_0)}$ has
modulus at most one on the real domain, with equality only on the two
configurations ``all legs on $v_0$'' and ``all legs on $v_1$'' (an edge
carries $\xi_e$ and $\bar\xi_e$, and $v_j$ is real, so adjacent vertices
choose the same $j$; $G$ is connected), and it is at most $(1-c)^M$ outside
the $\varrho$-neighbourhoods of these two configurations.  For $\lambda\in U$ close
to $\lambda_0$ the forms change by $O(\abs{\lambda-\lambda_0})$ on unit
legs and $\abs{e^{-Ng(\lambda)}}\le e^{-Ng(\lambda_0)+CN\abs{\lambda-\lambda_0}}$,
so after shrinking $U$ the outside contributes $O(e^{-cM})$ to
$\EE Y_M$.  Inside, the Laplace method with a holomorphic critical point,
in the form of the proof of Lemma~\ref{lem:transverse} (shift the real box
to $W_*+s$, the walls being exponentially small, and expand at $W_*$; here
there is no axis), gives
\[
 e^{-Ng(\lambda)}(M+1)^m\int_{\text{near }v_j}\prod_xT_{\lambda,x}^M\dd\mu
 =e^{\ii N\epsilon_jw(\lambda)}\bigl(\mathcal G_j(\lambda)+O(M^{-1})\bigr),
\]
with $\epsilon_0=-$, $\epsilon_1=+$ (Lemma~\ref{lem:bulk-gauge}\ref{it:bulk-gauge-vals}),
uniformly on a smaller chart. The leading factor
\[
 \mathcal G_j(\lambda)=\mu(W_*)\det(-f_{WW}(W_*)/2\pi)^{-1/2}
\]
(determinant in
the $2m$ real coordinates, continued holomorphically) is the leading
Gaussian factor; the powers of $M$ cancel ($2m$ real dimensions against
$(M+1)^m$, up to $(1+M^{-1})^m$), and $\mathcal G_j$ is holomorphic in
$\lambda$ and non-zero.  For each real $\lambda$ in the chart, recenter the coordinates
at that parameter. The leading factor is unchanged, since the Jacobian
of the density cancels that of the Gaussian determinant at a critical
point (the square root is fixed by the real integration contour).
In this recentered chart $W_*=0$ and the density is $\pi^{-m}$. The substitution
$z_e=u_e/\sqrt M$ turns it into
\[
 \mathcal G_j(\lambda)=\int_{\C^E}\exp\Bigl\{-\sum_e\abs{u_e}^2+\beta_j\sum_x\sum_{\{e,f\}\ni x}y_{xe}y_{xf}\Bigr\}
 \prod_e\frac{\dd^2u_e}\pi=\det(I-\beta_j\NB)^{-1/2}=C(\beta_j),
\]
by the computation in the proof of Lemma~\ref{lem:app-mixed}\ref{it:app-gauss}
with all $\ell_{we}=\sqrt{\beta_j}$ (there $S$ has entries $\beta_j$ between
distinct half-edges at a vertex, every closed non-backtracking walk of length
$\ell$ has weight $\beta_j^\ell$, and the walks of lengths one and two are
absent because $G$ is simple).  The identity extends holomorphically to the chart.  Define $D^\emptyset_{\epsilon_j,M}$ as the
contribution of the neighbourhood of $v_j$ times $e^{-\ii N\epsilon_jw}$, and
add the outside contribution to $D^\emptyset_{-,M}$; since
$\abs{e^{\ii Nw(\lambda)}}\le e^{CN\abs{\Im\lambda}}$, this is
$O(e^{-cM/2})$ after shrinking the chart.

\emph{Prescribed cycles.}  This is the argument of the proof of
Proposition~\ref{prop:app-moments}\ref{it:app-cycles}, with the localisation
of the previous paragraph instead of Lemma~\ref{lem:localisation}: the
expectation is a sum over finitely many shapes of the family of cycles, the
shapes with two intersecting cycles have expected number $O(M^{-1})$, and
for the vertex-disjoint shape the insertion contracts each prescribed cycle
directly.  At the critical point $W_*$, at real $\lambda$, insert
$I=v_jv_j^{\mathsf T}+e_je_j^{\mathsf T}$ on each edge of a prescribed cycle: a lifted
vertex of the cycle has its two cycle legs on distinct base edges, and the
ratio of the form to $T(v_j)$ is $1$, $0$ or $A_j(e_j,e_j)=\beta_j$
according as none, one or both of them carry $e_j$
(Lemma~\ref{lem:bulk-gauge}\ref{it:bulk-gauge-crit},\ref{it:bulk-gauge-hess});
so a cycle of length $\ell$ contributes $1+\beta_j^\ell$, exactly as in
Lemma~\ref{lem:app-cycle}.  The amplitude is holomorphic in $\lambda$, so
this identity continues to $U$, and the expected number of ordered disjoint
families is $\prod_c\gamma_c^{\nu_c}+O(M^{-1})$
(Lemma~\ref{lem:poisson-cycles}).

\emph{Two configurations.}  $Z_H(\lambda)Z_H(\lambda')$ is the contraction
of $T_\lambda\otimes T_{\lambda'}$ along the same lift, so \eqref{eq:spherical}
applies with $k=3$.  By Lemma~\ref{lem:bulk-norm}\ref{it:bulk-norm-two} the
integral localises at the four configurations with all legs on
$v_i(\lambda_0)\otimes v_j(\lambda'_0)$.  Near one of them use on each edge
the coordinates of $\mathbb{CP}^3$ in the real orthonormal basis
$v\otimes v'$, $e\otimes v'$, $v\otimes e'$, $e\otimes e'$; the density is
$3!\pi^{-3}(1+\|z_e\|^2)^{-4}$ and $\binom{M+3}3\,3!\pi^{-3}\sim M^3\pi^{-3}$.
The vertex matrix $A_i\otimes A'_j$ is diagonal in this basis with
eigenvalues $1$, $\beta_i$, $\beta'_j$, $\beta_i\beta'_j$, so the quadratic
part splits into three forms of the type \eqref{eq:bulk-quadratic}, with
$\beta_i$, $\beta'_j$ and $\beta_i\beta'_j$ (all of modulus less than $1/q$),
and the Gaussian factor at real parameters is
$C(\beta_i)C(\beta'_j)C(\beta_i\beta'_j)$.  The rest is as in one
configuration, with $(\lambda,\lambda')$ near $(\lambda_0,\lambda'_0)$;
finitely many such product neighbourhoods cover $\Gamma\times\Gamma$.
The coefficients are local. On real overlaps, the difference between
two choices for a given wave comes from regions away from all the
maximisers and is exponentially small. We need no gluing. Apply the
differential operators below to the exact moment identities within
each chart and use Cauchy's estimates on smaller charts still covering
the compact real parameter sets.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:bulk}}\label{app:bulk-proof}

Since $\partial_tw=\pi F'_J>0$ on $\Gamma$, $(J,t)\mapsto(J,w)$ is a
real-analytic diffeomorphism of a neighbourhood of $\Gamma$ onto its image
(injective because $w(J,\cdot)$ is increasing), and it extends to a
biholomorphism of a thin complex neighbourhood; let $\partial_w$ be the
derivative in $w$ at fixed $J$ and $\mathsf D_N=\partial_w/(\ii N)$.  Let
\[
 H_*(s)=\frac{\int_{-1}^s(1-y^2)^5\dd y}{\int_{-1}^1(1-y^2)^5\dd y},
\]
a real polynomial of degree $11$ with $H_*(s)+H_*(-s)=1$, a zero of order
six at $s=-1$, and $H_*(1+h)=1+O(h^6)$.  Define
\[
 B_N=e^{\ii Nw}H_*(-\mathsf D_N)Y_M ,
\]
a random holomorphic function on a neighbourhood of $\Gamma$.

\emph{The identity.}  On $\Gamma$, $Y_M$ and $w$ are real and
$\overline{\mathsf D_NY_M}=-\mathsf D_NY_M$, so
$\overline{H_*(-\mathsf D_N)Y_M}=H_*(\mathsf D_N)Y_M=Y_M-H_*(-\mathsf D_N)Y_M$, that
is $2\Re\{e^{-\ii Nw}B_N\}=Y_M$, which is \eqref{eq:two-waves}.

\emph{Action on the waves.}  For $h$ holomorphic,
$\mathsf D_N(e^{\ii N\epsilon w}h)=e^{\ii N\epsilon w}(\epsilon+\mathsf D_N)h$, so
\[
 e^{\ii Nw}H_*(-\mathsf D_N)\bigl(e^{\ii N\epsilon w}h\bigr)
 =e^{\ii N(1+\epsilon)w}H_*(-\epsilon-\mathsf D_N)h
 =\begin{cases}h+O(N^{-6}),&\epsilon=-,\\ e^{2\ii Nw}\,O(N^{-6}),&\epsilon=+,\end{cases}
\]
where $O(N^{-6})$ stands for $\sum_{6\le k\le11}c_k(\mp\mathsf D_N)^kh$, bounded
with all its derivatives on a smaller neighbourhood by $CN^{-6}\sup\abs h$
(Cauchy's estimates).  The conjugate operator
$e^{-\ii Nw}H_*(\mathsf D_N)$, which produces $\overline{B_N}$ on $\Gamma$, keeps
the wave $\epsilon=+$ and suppresses $\epsilon=-$ in the same way.

\emph{Moments of $B_N$.}  Apply these operators to Lemma~\ref{lem:bulk-moments}
(in each variable separately for the two-point function, then restrict to
real parameters).  On $\Gamma$, $\abs{e^{\pm2\ii Nw}}=1$, and each derivative
of it costs a factor $CN$; so for all multi-indices
$\abs\alpha,\abs{\alpha'}\le3$ in $(J,t)$, uniformly on $\Gamma$,
\begin{equation}\label{eq:bulk-mom}
\begin{gathered}
 \partial^\alpha\EE[B_N(\lambda)P_\nu(W)]=\partial^\alpha D^\nu_{-,M}(\lambda)+O(N^{-3}),\\
 \partial^\alpha_\lambda\partial^{\alpha'}_{\lambda'}\EE[B_N(\lambda)\overline{B_N(\lambda')}]
 =\partial^\alpha_\lambda\partial^{\alpha'}_{\lambda'}D_{-+,M}(\lambda,\lambda')+O(N^{-3}),
\end{gathered}
\end{equation}
where for the second line we used $\overline{B_N(\lambda')}
=e^{-\ii Nw(\lambda')}H_*(\mathsf D_N)Y_M(\lambda')$ on $\Gamma$, which keeps the
wave $\epsilon'=+$ of the two-point function.
By Lemma~\ref{lem:bulk-moments} and Cauchy's estimates, the right sides
converge uniformly with all derivatives; at $\lambda'=\lambda$ (note
$\beta_+=\bar\beta$ on $\Gamma$)
\[
 \begin{gathered}
 \EE B_N\to C(\beta),\quad
 \EE[B_NP_\nu(W)]\to C(\beta)\prod_c\{\gamma_c(1+\beta^{\ell(c)})\}^{\nu_c},\\
 \EE[B_N(\lambda)\overline{B_N(\lambda')}]\to C(\beta)C(\bar\beta')C(\beta\bar\beta'),
 \end{gathered}
\]
with $\beta'=\beta(\lambda')$, and $\sup_{\Gamma}\EE\abs{\partial^\alpha B_N}^2\le C$
for $\abs\alpha\le3$.

\emph{Tightness.}  Hence $\EE\|B_N\|^2_{H^3(\Gamma^\circ)}\le C$.  On the
rectangle the Sobolev space $H^3$ embeds compactly into $C^1(\Gamma)$
($3-2/2>1$; Sobolev and Arzel\`a--Ascoli), so by Markov's inequality the laws
of $B_N$ are tight in $C^1(\Gamma)$, jointly with the tight family
$(W_c)_c$.

\emph{The limit.}  Let $B(\lambda)=\prod_c(1+\beta(\lambda)^{\ell(c)})^{Y_c}$
with $(Y_c)$ independent Poisson with means $\gamma_c$.  Since
$\sum_c\gamma_c\ell(c)^k\sup_{U}\abs\beta^{\ell(c)}\le C\sum_\ell\ell^kq^\ell\sup\abs\beta^\ell<\infty$,
the logarithm $\sum_cY_c\log(1+\beta^{\ell(c)})$ converges with all
derivatives uniformly on $\Gamma$ almost surely, and
$B=C(\beta)e^{\Lcal(\beta)}$ with $\Lcal$ as in Proposition~\ref{prop:bulk}
(because $\sum_c\gamma_c\beta^{\ell(c)}=\sum_\ell\mu_\ell\beta^\ell$).  The
Poisson generating function $\EE[(Y)_ku^Y]=(\gamma u)^ke^{\gamma(u-1)}$ gives
\[
 \EE[B(\lambda)P_\nu(Y)]=C(\beta)\prod_c\{\gamma_c(1+\beta^{\ell(c)})\}^{\nu_c},\qquad
 \EE[B(\lambda)\overline{B(\lambda')}]=C(\beta)C(\bar\beta')C(\beta\bar\beta'),
\]
the limits found above.  Next, $B(\lambda)$ is an $L^2$-limit of polynomials
in finitely many $Y_c$: with
$B_k=\prod_{\ell(c)\le k}(1+\beta^{\ell(c)})^{Y_c}\exp\sum_{\ell(c)>k}\gamma_c\beta^{\ell(c)}$,
independence gives
\[
 \EE\abs{B-B_k}^2=\EE\abs{B_k}^2\Bigl\{\exp\sum_{\ell(c)>k}\gamma_c\abs\beta^{2\ell(c)}-1\Bigr\}\to0
\]
Indeed the tail factor has mean and second absolute moment
\[
 \exp\sum_{\ell(c)>k}\gamma_c\beta^{\ell(c)},\qquad
 \exp\sum_{\ell(c)>k}\gamma_c(2\Re\beta^{\ell(c)}+\abs\beta^{2\ell(c)}),
\]
respectively. For one Poisson
variable $(1+b)^Y=\sum_{j\ge0}(Y)_jb^j/j!$, where
$\EE(Y)_j^2=\sum_i\binom ji^2i!\gamma^{2j-i}\le j!(1+\gamma)^{2j}$, so the
partial sums converge in $L^2$; products of finitely many independent factors
follow.  Given $\eps>0$, finitely many $\lambda_1,\dots,\lambda_k\in\Gamma$ and
a finite set $\mathcal C$ of cycle types, choose polynomials $p_i$ with
$\EE\abs{B(\lambda_i)-p_i(Y)}^2<\eps^2$.  By the moment limits above and
Lemma~\ref{lem:poisson-cycles} (mixed factorial moments of the $W_c$),
$\EE\abs{B_N(\lambda_i)-p_i(W)}^2\to\EE\abs{B(\lambda_i)-p_i(Y)}^2<\eps^2$, and
$(p_i(W))_i,(W_c)_{c\in\mathcal C}$ converge jointly in law to
$(p_i(Y))_i,(Y_c)_{c\in\mathcal C}$.  Testing against bounded Lipschitz
functions shows that $(B_N(\lambda_i))_i,(W_c)_{c\in\mathcal C}$ converge
jointly in law to $(B(\lambda_i))_i,(Y_c)_{c\in\mathcal C}$.  Point evaluations
generate the Borel $\sigma$-field of $C^1(\Gamma)$ (derivatives are limits of
difference quotients), so with tightness every subsequential limit of
$(B_N,(W_c)_c)$ in $C^1(\Gamma)\times\N^{\mathbb N}$ has the law of
$(B,(Y_c)_c)$.  This proves \eqref{eq:two-waves} and the convergence
$\EE B_N\to C(\beta)$, uniformly on $\Gamma$ with derivatives.  Since $\Gamma$
is an arbitrary compact rectangle, and two parameters in $\Gamma$ are
covered by the joint statement, Proposition~\ref{prop:bulk} follows.
\qed

\begin{remark}[Numerical check]
For $d=3,4,5$ and seven parameter points in the positive-density region the
identities of Lemma~\ref{lem:bulk-gauge} hold to $2\cdot10^{-15}$ and
$\partial_tw=\Re\mathcal H_G$ to $3\cdot10^{-11}$ (finite differences);
alternating maximisation of $\abs{T_\lambda}$ and of
$\abs{T_\lambda\otimes T_{\lambda'}}$ over unit legs reaches $e^g$ and
$e^{g+g'}$ only at the configurations of Lemma~\ref{lem:bulk-norm}.  For
$G=K_4$ the exact mean of $Y_M$ over uniform $M$-lifts, computed from the
occupation numbers with the hypergeometric edge factors, agrees with
$2\Re\{e^{-\ii Nw}C(\beta)\}$ up to an error of the form
$2\Re\{e^{-\ii Nw}c/M\}+O(M^{-2})$, while replacing $C(\beta)$ by $1$ or by
$C(\bar\beta)$ leaves an error that does not decay.
\end{remark}


\begin{thebibliography}{99}
\raggedright

\bibitem{asano1970leeYang}
T.~Asano, Lee--Yang theorem and the Griffiths inequality for the anisotropic
Heisenberg ferromagnet, \emph{Phys. Rev. Lett.} \textbf{24} (1970),
1409--1411.

\bibitem{barbour1988stein}
A.~D.~Barbour, Stein's method and Poisson process convergence,
\emph{J. Appl. Probab.} \textbf{25A} (1988), 175--184.

\bibitem{barbourHolstJanson1992poisson}
A.~D.~Barbour, L.~Holst and S.~Janson, \emph{Poisson Approximation},
Oxford Studies in Probability~2, Clarendon Press, Oxford, 1992.

\bibitem{chioEtAl2019cayley}
I.~Chio, C.~He, A.~L.~Ji and R.~K.~W.~Roeder, Limiting measure of Lee--Yang
zeros for the Cayley tree, arXiv:1806.00403v2 (2019).

\bibitem{cojaEtAl2026fluctuations}
A.~Coja-Oghlan, D.~Kaaser, M.~Rolvien, P.~Zakharov and K.~Zampetakis,
Fluctuations of the Ising free energy on Erd\H{o}s--R\'enyi graphs,
preprint, arXiv:2601.08590v2 (2026).

\bibitem{dumitriuJohnsonPalPaquette2012functional}
I.~Dumitriu, T.~Johnson, S.~Pal and E.~Paquette, Functional limit theorems
for random regular graphs, arXiv:1109.4094v4 (2012).

\bibitem{fabianLoick2021antiferromagnet}
C.~Fabian and P.~Loick, The Ising antiferromagnet in the replica symmetric
phase, arXiv:2103.09775v5 (2021).

\bibitem{feller1971vol2}
W.~Feller, \emph{An Introduction to Probability Theory and Its
Applications, Vol.~II}, 2nd ed., Wiley, New York, 1971.

\bibitem{gangulyPal2014transposition}
S.~Ganguly and S.~Pal, The random transposition dynamics on random regular
graphs and the Gaussian free field, arXiv:1409.7766v2 (2014).

\bibitem{greenhillEtAl2009lifts}
C.~Greenhill, S.~Janson and A.~Ruci\'nski, On the number of perfect
matchings in random lifts, arXiv:0907.0958v3 (2009).

\bibitem{hallHeyde1980martingale}
P.~Hall and C.~C.~Heyde, \emph{Martingale Limit Theory and Its
Application}, Academic Press, New York, 1980.

\bibitem{harrow2013symmetric}
A.~W.~Harrow, The church of the symmetric subspace, arXiv:1308.6595v1 (2013).

\bibitem{huang2024finiteGraphCoverThesis}
Y.~Huang, \emph{Finite-Graph-Cover-Based Analysis of Factor Graphs in
Classical and Quantum Information Processing Systems}, PhD thesis, The
Chinese University of Hong Kong, 2024; arXiv:2412.05942v1.

\bibitem{johnson2015exchangeable}
T.~Johnson, Exchangeable pairs, switchings, and random regular graphs,
\emph{Electron. J. Combin.} \textbf{22} (2015), no.~1, P1.33;
arXiv:1112.0704v5.

\bibitem{johnsonPal2014cycles}
T.~Johnson and S.~Pal, Cycles and eigenvalues of sequentially growing random
regular graphs, \emph{Ann. Probab.} \textbf{42} (2014), 1396--1437;
arXiv:1203.1113v4.

\bibitem{lee2026mesoscopic}
J.~Lee, Mesoscopic eigenvalue statistics for random regular graphs: a case
study, preprint, arXiv:2611.09215v1 (2026).

\bibitem{leeYang1952lattice}
T.~D.~Lee and C.~N.~Yang, Statistical theory of equations of state and phase
transitions.~II. Lattice gas and Ising model, \emph{Phys. Rev.} \textbf{87}
(1952), 410--419.

\bibitem{linialPuder2009words}
N.~Linial and D.~Puder, Word maps and spectra of random graph lifts,
\emph{Random Structures Algorithms} \textbf{37} (2010), 100--135.
\href{https://doi.org/10.1002/rsa.20304}{doi:10.1002/rsa.20304}.
We cite arXiv:0806.1993v3 (2009).

\bibitem{moriTanaka2012asymptotic}
R.~Mori and T.~Tanaka, New generalizations of the Bethe approximation via
asymptotic expansion, arXiv:1210.2592v2 (2012).

\bibitem{nistDlmf2026airyKrawtchouk}
{National Institute of Standards and Technology}, \emph{NIST Digital Library
of Mathematical Functions}, Release 1.2.8 (2026), Chapter~9.
\url{https://dlmf.nist.gov/}.

\bibitem{petersRegts2019bounded}
H.~Peters and G.~Regts, Location of zeros for the partition function of the
Ising model on bounded degree graphs, arXiv:1810.01699v3 (2019).

\bibitem{ruelle2010characterization}
D.~Ruelle, Characterization of Lee--Yang polynomials, \emph{Ann. of Math.}
\textbf{171} (2010), 589--603.

\bibitem{ruozzi2012bethe}
N.~Ruozzi, The Bethe partition function of log-supermodular graphical
models, arXiv:1202.6035v2 (2012).

\bibitem{vontobel2012countingv2}
P.~O.~Vontobel, Counting in graph covers: a combinatorial characterization
of the Bethe entropy function, \emph{IEEE Trans. Inform. Theory}
\textbf{59} (2013), 6018--6048.
\href{https://doi.org/10.1109/TIT.2013.2264715}{doi:10.1109/TIT.2013.2264715}.
We cite arXiv:1012.0065v2 (2012).

\bibitem{wangStoev2009association}
Y.~Wang and S.~A.~Stoev, On the association of sum- and max-stable
processes, arXiv:0910.2069v1 (2009).

\bibitem{coversI}
Y.~Watanabe, \emph{Two Entropy Scales and Phase Coexistence in Ising-Weighted Graph Covers}
(Statistical Mechanics on the Space of Graph Covers, I), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06217v1}{\texttt{hexagon:2612.06217v1}}.

\bibitem{coversII}
Y.~Watanabe, \emph{Cycles, Surfaces, and Phase Diagrams of Ising-Weighted Graph Covers}
(Statistical Mechanics on the Space of Graph Covers, II), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06248v1}{\texttt{hexagon:2612.06248v1}}.

\bibitem{coversIII}
Y.~Watanabe, \emph{Equivalent Large Deviation Problems for Lee--Yang Zeros and Local Statistics of Random Cubic Graphs}
(Statistical Mechanics on the Space of Graph Covers, III), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06346v1}{\texttt{hexagon:2612.06346v1}}.

\bibitem{coversIV}
Y.~Watanabe, \emph{Structural Transitions and Slow Rewiring in Ising-Weighted Graph Covers}
(Statistical Mechanics on the Space of Graph Covers, IV), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06440v1}{\texttt{hexagon:2612.06440v1}}.

\bibitem{coversV}
Y.~Watanabe, \emph{Critical Zeros of Ising Antiferromagnets on Random Lifts with the Same Limiting Pressure}
(Statistical Mechanics on the Space of Graph Covers, V), Hexagon preprint (2026),
\href{https://hexagonmath.org/2612.06472v1}{\texttt{hexagon:2612.06472v1}}.

\bibitem{watanabe2009zeta}
Y.~Watanabe and K.~Fukumizu, Graph zeta function in the Bethe free energy
and loopy belief propagation, in \emph{Advances in Neural Information
Processing Systems} 22 (2009).

\bibitem{watanabe2026firstcover}
Y.~Watanabe, A covering conjecture for the first Lee--Yang zero of the
ferromagnetic Ising model, preprint, arXiv:2612.02542v1 (2026).

\end{thebibliography}
\end{document}